\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\IfFileExists{lmodern.sty}{\usepackage{lmodern}}{\PassOptionsToPackage{expansion=false}{microtype}}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[textwidth=155mm,textheight=225mm]{geometry}
\usepackage{microtype}
\usepackage{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,decorations.pathreplacing}
\definecolor{paperlink}{RGB}{0,0,114}
\usepackage[hypertexnames=false]{hyperref}
\hypersetup{colorlinks=true,linktoc=all,linkcolor=paperlink,citecolor=paperlink,urlcolor=paperlink,pdfstartview=Fit,
pdftitle={Li--Yau inequalities for heat kernels on Dirichlet spaces},pdfauthor={Fabrice Baudoin and Guang Yang}}
\usepackage{fancyhdr}
\numberwithin{equation}{section}
\newtheorem{mainthm}{Theorem}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}\newtheorem{definition}[theorem]{Definition}\newtheorem{assumption}[theorem]{Assumption}
\theoremstyle{remark}\newtheorem{remark}[theorem]{Remark}\newtheorem{example}[theorem]{Example}
\allowdisplaybreaks[2]
\title{Li--Yau inequalities on Dirichlet spaces\footnote{This is an extended version of \url{https://arxiv.org/abs/2612.09973}. Examples in sections 9.1,9.5,9.6,9.7 have been obtained with the model Astra 6.2.}}
\author{Fabrice Baudoin \and Guang Yang}
\date{}
\begin{document}
\maketitle
\begin{abstract}
We study the differential Li--Yau inequality for the heat kernel of a strongly local symmetric  Dirichlet form with carr\'e du champ $\Gamma$. The inequality  yields conservativity of the heat semigroup $P_t$, quantitative volume doubling, two-sided heat kernel Gaussian bounds, $(p,p)$-Poincar\'e inequalities on balls for every $1\le p<\infty$, and the quasi Bakry--\'Emery estimate $\sqrt{\Gamma(P_tf)}\le Ce^{C t}P_t\sqrt{\Gamma(f)}$. We show that under volume doubling  the Li--Yau inequality is equivalent  to the weak Bakry--\'Emery estimate $\| \sqrt{\Gamma (P_t f )} \|_{\infty} \le \frac{C}{\sqrt{t}} \| f \|_\infty$. Examples include compact and unbounded Laakso spaces of every Hausdorff dimension $Q>1$, real trees with linear volume growth, Euclidean books, and H\"ormander operators of arbitrary step on compact manifolds. For left-invariant sub-Laplacians on connected Lie groups we obtain the quasi Bakry--\'Emery estimate, uniformly in time in the polynomial-growth case. On every Carnot group this gives the H.-Q.~Li inequality with a constant depending only on the homogeneous dimension.
%
%
\end{abstract}
\begingroup\small\tableofcontents\endgroup

\section{Introduction}\label{sec:intro}

\subsection{The Li--Yau inequality}\label{sec:intro-background}

The celebrated Li--Yau differential inequality~\cite{LY86} for the Laplacian $\Delta$ of a complete $n$-dimensional Riemannian manifold $M$ of nonnegative Ricci curvature reads
\begin{equation*}
 |\nabla\log u|^2-\partial_t\log u\le \frac{n}{2t}
\end{equation*}
for every positive solution $u$ of the heat equation $\partial_tu=\Delta u$ on $(0,\infty)\times M$. This estimate has become a cornerstone of geometric analysis because it links local parabolic PDE theory directly to global geometry, potential theory, and spectral theory. For instance, integrating the inequality along space-time curves yields the sharp parabolic Harnack inequality, which in turn produces optimal two-sided Gaussian heat kernel bounds, Green's function estimates, and eigenvalue bounds~\cite{LY86}. Specialized to stationary solutions, it recovers the Cheng--Yau gradient estimate for positive harmonic functions~\cite{CY75}, the primary tool behind Liouville theorems and uniform interior Lipschitz regularity.

Classically, Li--Yau inequalities are derived from lower Ricci curvature bounds via the Bochner formula~\cite{BE85,BGL14,LY86}, an approach that extends to finite-dimensional $\mathrm{RCD}^*(K,N)$ spaces~\cite{GM14}. For genuinely subelliptic structures the classical curvature-dimension inequality can fail~\cite{Wang12,RS23}, and generalized curvature-dimension inequalities provide an alternative route~\cite{BG17,BY-GCD}. In many metric and subelliptic settings, however, no curvature-dimension condition is available, and the inequality which can be expected has the weaker form
\begin{equation*}
 |\nabla\log u|^2-\delta\,\partial_t\log u\le \Lambda+\frac At\,,
\end{equation*}
with constants $A>0$, $\Lambda\ge0$ and $\delta\ge1$, in which a multiplicative factor $\delta>1$ can be unavoidable.

In this paper we develop a curvature-free theory of the Li--Yau inequality for the heat kernel of a strongly local symmetric Dirichlet space with carr\'e du champ. We derive its consequences and give criteria for the inequality to hold. 
In place of the Bochner formula and curvature-dimension bounds, we derive the differential inequality from local linear Harnack and gradient estimates applied to $u$ and a shifted time derivative $\partial_t u+\theta u$ and optimized over time. Conceptually, this shows that within the class of Dirichlet spaces satisfying the parabolic Harnack inequality, the Li--Yau inequality is  eventually governed not by curvature, but by quantitative Lipschitz regularity of harmonic functions. The resulting framework applies both to non-smooth branching spaces, including Laakso spaces, real trees, Kirchhoff graphs and Euclidean books, and to subelliptic diffusions, including H\"ormander operators of variable rank and arbitrary bracket step, and left-invariant sub-Laplacians on connected Lie groups.

\subsection{Setting}\label{sec:intro-setting}

Let $(\mathcal E,\mathcal F)$ be a regular, strongly local, symmetric Dirichlet form on $L^2(X,\mu)$, where $X$ is a connected, locally compact, separable metrizable space and $\mu$ is a Radon measure of full support. We write $L$ for its nonpositive generator, $P_t=e^{tL}$ for the heat semigroup, and $\boldsymbol\Gamma(f)$ for the energy measure of $f$, normalized by $\mathcal E(f,f)=\boldsymbol\Gamma(f)(X)$. Throughout the paper the energy measures are absolutely continuous with respect to $\mu$; this is part~\textup{(a)} of Assumption~\ref{ass:analytic} below. We write $\Gamma(f)=d\boldsymbol\Gamma(f)/d\mu$ for their densities, so that $\mathcal E(f,f)=\int_X\Gamma(f)\,d\mu$. For an open set $U\subset X$, the \emph{local form domain} $\mathcal F_{\rm loc}(U)$ consists of the functions on $U$ which, on every relatively compact open subset of $U$, agree almost everywhere with an element of $\mathcal F$. We write $\mathcal F_{\rm loc}=\mathcal F_{\rm loc}(X)$. By strong locality, the energy densities are defined for the functions of $\mathcal F_{\rm loc}(U)$. The intrinsic distance is
\begin{equation}\label{eq:intrinsic-distance}
d(x,y)=\sup\{f(x)-f(y): f\in C(X)\cap\mathcal F_{\rm loc},\ \Gamma(f)\le1\ \mu\text{-almost everywhere}\}\,.
\end{equation}
The precise conventions are in Section~\ref{sec:form}. The following assumption is in force throughout the paper, except where a weaker one is stated.

\begin{assumption}\label{ass:analytic}\leavevmode
\begin{enumerate}
\item[\textup{(a)}] The measure $\mu$ is \emph{energy dominant}: for every $f\in\mathcal F$, the energy measure $\boldsymbol\Gamma(f)$ is absolutely continuous with respect to $\mu$.
\item[\textup{(b)}] The intrinsic distance $d$ is a finite complete metric which induces the topology of~$X$.
\item[\textup{(c)}] The semigroup $P_t$ admits a heat kernel $p_t(x,y)$, $t>0$, which is finite, strictly positive and jointly continuous. We use its symmetric version, which satisfies the semigroup identity at all points.
\end{enumerate}
\end{assumption}

Under Assumption~\ref{ass:analytic}, each heat kernel section $p_t(x,\cdot)$ belongs to $\mathcal F$, its logarithm belongs to $\mathcal F_{\rm loc}$, and $\partial_tp_t(x,y)$ has a jointly continuous version (Lemma~\ref{lem:kernel-L2}). Hence both sides of the kernel inequality below are defined. A subscript on $\Gamma$ indicates the variable in which the energy density is taken: $\Gamma_y(\log p_t(x,y))$ is the value at $y$ of $\Gamma(\log p_t(x,\cdot))$.

\begin{definition}\label{def:LY}
Let $A>0$, $\Lambda\ge0$ and $\delta\ge1$. The heat kernel satisfies $\mathrm{LY}(A,\Lambda,\delta)$ if, for every $t>0$ and every $x\in X$,
\begin{equation}\label{eq:ana-LY}
\Gamma_y(\log p_t(x,y))\le\delta\,\partial_t\log p_t(x,y)+\Lambda+\frac At
\qquad\text{for $\mu$-almost every $y\in X$.}
\end{equation}
We say that the inequality is \emph{scale-invariant} if $\Lambda=0$.
\end{definition}

If $X$ contains at least two points, the kernel inequality~\eqref{eq:ana-LY} forces $\delta\ge1$ as soon as it holds for all sufficiently small times (Lemma~\ref{lem:LY-delta-lower-bound}), which explains our restriction $\delta \ge 1$ in the definition. For the Laplacian of a complete Riemannian manifold of nonnegative Ricci curvature one can take $\delta=1$ and $\Lambda=0$, and under a lower bound on the Ricci curvature every $\delta>1$ is admissible, with $A$ and $\Lambda$ depending on $\delta$~\cite{LY86}. For the sub-Laplacian of Example~\ref{ex:SE2} on $\mathbb R^n\rtimes\mathrm{SO}(n)$ every scale-invariant inequality has $\delta\ge n$.

Here and below, inequalities which involve $\Gamma$ hold almost everywhere in the variable in which the energy density is taken. The kernel and its time derivatives are continuous. We write
\begin{equation*}
B(x,r)=\{y\in X:d(x,y)<r\},\qquad V(x,r)=\mu(B(x,r)),\qquad f_B=\frac1{\mu(B)}\int_Bf\,d\mu\,.
\end{equation*}

\subsection{Consequences of the Li--Yau inequality}\label{sec:intro-consequences}

In the general setting, we prove the following. We emphasize that doubling properties or scale-invariant Poincar\'e inequalities are not assumed a priori.

\begin{mainthm}\label{thm:geometry}
Suppose that Assumption~\ref{ass:analytic} and $\mathrm{LY}(A,\Lambda,\delta)$ hold. There are constants $c,C>0$, depending only on $A$ and $\delta$, with the following properties.
\begin{enumerate}
\item[\textup{(a)}] The semigroup is conservative: $P_t1(x)=1$ for every $x\in X$ and $t>0$.
\item[\textup{(b)}] For all $x\in X$ and $0<r\le R$,
\begin{equation}\label{eq:main-doubling}
 V(x,R)\le C\Bigl(\frac Rr\Bigr)^{2A/\delta} e^{\sqrt\Lambda\,R}\, V(x,r)\,.
\end{equation}
In particular,
\begin{equation}\label{eq:main-entropy}
 \limsup_{R\to\infty}\frac{\log V(x,R)}{R}\le\sqrt\Lambda\,.
\end{equation}
\item[\textup{(c)}] For every $\varepsilon>0$ there is $C_\varepsilon>0$, depending only on $A$, $\delta$ and $\varepsilon$, such that, for all $x,y\in X$ and $t>0$,
\begin{equation}\label{eq:main-heat-bounds}
\begin{aligned}
 p_t(x,y)&\ge \frac{c}{\sqrt{V(x,\sqrt t)V(y,\sqrt t)}}
 \exp\!\left(-C\Lambda t-C\frac{d(x,y)^2}{t}\right),\\
 p_t(x,y)&\le \frac{C_\varepsilon}{\sqrt{V(x,\sqrt t)V(y,\sqrt t)}}
 \exp\!\left(\varepsilon\Lambda t-\frac{d(x,y)^2}{(4+\varepsilon)t}\right).
\end{aligned}
\end{equation}
\item[\textup{(d)}] For every ball $B=B(x,r)$, every $1\le p<\infty$, and every real-valued $f\in\mathcal F_{\rm loc}(U)$, where $U$ is an open set containing $\overline B$, with $\sqrt{\Gamma(f)}\in L^p(B)$,
\begin{equation}\label{eq:main-Poincare}
 \left(\frac1{\mu(B)}\int_B |f-f_B|^p\,d\mu\right)^{1/p}
 \le Cr\, e^{C\sqrt\Lambda\,r}
 \left(\frac1{\mu(B)}\int_B\Gamma(f)^{p/2}\,d\mu\right)^{1/p}.
\end{equation}
\item[\textup{(e)}] For all $t>0$ and $y\in X$, and for $\mu$-almost every $x$,
\begin{equation}\label{eq:gaussian-gradient}
 \sqrt{\Gamma_x(p_t(x,y))}\le
 \frac{C}{\sqrt t\,V(y,\sqrt t)}
 \exp\!\left(C\Lambda t-\frac{d(x,y)^2}{Ct}\right).
\end{equation}
\end{enumerate}
\end{mainthm}

We call~\eqref{eq:main-Poincare} the \emph{$(p,p)$-Poincar\'e inequality} on the ball~$B$. In this paper the name refers to the inequality with the same ball on both sides; when the right-hand side is taken over a dilated ball $\lambda B$, $\lambda>1$, we say so. On manifolds and on strongly local Dirichlet spaces, volume doubling and a $(2,2)$-Poincar\'e inequality characterize the parabolic Harnack inequality~\cite{Gri91,SC92,Sturm96}. Part~\textup{(d)} contains this inequality and also the $(1,1)$-Poincar\'e inequality, with a constant which does not depend on $p$. Since $c$ and $C$ do not depend on $\Lambda$, all estimates are uniform for $r\le\Lambda^{-1/2}$ and $t\le\Lambda^{-1}$. In the scale-invariant case, part~\textup{(b)} gives volume doubling at all radii. For $\Lambda>0$ the coefficient of $R$ in the exponential growth bound~\eqref{eq:main-doubling} is sharp, as the affine group of the line shows (Example~\ref{ex:affine}).

\begin{mainthm}\label{thm:main-semigroup-gradient}
Under the assumptions of Theorem~\ref{thm:geometry}, there is a constant $C\ge1$, depending only on $A$ and $\delta$, such that, for every $f\in\mathcal F$ and every $t>0$,
\begin{equation}\label{eq:main-semigroup-gradient}
 \sqrt{\Gamma(P_t f)}\le C e^{C\Lambda t}\,P_t\bigl(\sqrt{\Gamma(f)}\bigr)
 \qquad \mu\text{-almost everywhere}.
\end{equation}
\end{mainthm}

An estimate of the form $\sqrt{\Gamma(P_tf)}\le\kappa(t)\,P_t\sqrt{\Gamma(f)}$ is called a \emph{quasi Bakry--\'Emery estimate}, following~\cite[Definition~2.15]{ARB20}, where $\kappa$ is constant. For $\kappa(t)=e^{-Kt}$ this is the usual Bakry--\'Emery gradient estimate associated with $\mathrm{CD}(K,\infty)$ in the diffusion setting~\cite{BGL14}. For the passage from the squared-gradient estimate to the first power under that condition, see~\cite[Corollary~3.5]{Savare14}. Theorem~\ref{thm:main-semigroup-gradient} has coefficient $Ce^{C\Lambda t}$ and places the first power of the gradient inside the semigroup at the same time $t$. Its proof uses the lower bound for $\partial_t\log p_t(x,y)$ away from the diagonal (Lemma~\ref{lem:log-time-kernel}) to derive a weighted Poincar\'e inequality for the same heat kernel measure (Lemma~\ref{lem:weighted-heat-Poincare}). The Lie-group application is stated in Theorem~\ref{thm:intro-Li}.

The estimate~\eqref{eq:main-semigroup-gradient} has the following consequences for the heat kernel measures $p_t(x,\cdot)\,\mu$, which are proved in Section~\ref{sec:heat-functional}. Write $\kappa(s)=Ce^{C\Lambda s}$ for the coefficient in~\eqref{eq:main-semigroup-gradient}, and $J_-(t)=\int_0^t\kappa(s)^{-2}\,ds$. Then Poincar\'e, Beckner and logarithmic Sobolev inequalities hold for these measures, with explicit constants (Proposition~\ref{prop:functional}), as well as an inequality of Bobkov type (Proposition~\ref{prop:bobkov}). The reverse logarithmic Sobolev inequality and the resulting Wang--Harnack inequality read
\begin{equation*}
J_-(t)\,\frac{\Gamma(P_tf)}{P_tf}\le P_t(f\log f)-P_tf\,\log P_tf,\qquad
(P_tf(x))^p\le P_t(f^p)(y)\exp\!\left(\frac{p\,d(x,y)^2}{4(p-1)J_-(t)}\right),
\end{equation*}
for bounded positive Borel functions $f$, exponents $p>1$ and $x,y\in X$ (Propositions~\ref{prop:functional} and~\ref{prop:wang}).

\subsection{Characterization at a given scale}\label{sec:intro-characterization}

Fix $0<R_0\le\infty$, with $R_0^{-2}=0$ if $R_0=\infty$. We consider the following conditions. In each of them $C\ge1$ is a constant, $x,y\in X$, radii $r$ and times $t$ are finite, $B=B(x,r)$ and $2B=B(x,2r)$.
\begin{itemize}
\item \emph{Volume doubling.} For $0<r\le R_0$,
\begin{equation}\tag{$\mathrm{VD}_{R_0}$}\label{eq:iii-doubling}
V(x,2r)\le C\,V(x,r)\,.
\end{equation}
\item \emph{$(2,2)$-Poincar\'e inequality.} For $0<r\le R_0$ and every $f\in\mathcal F_{\rm loc}(U)$, where $U$ is an open set containing $\overline B$,
\begin{equation}\tag{$\mathrm{P}_{R_0}$}\label{eq:P-R0}
\int_B|f-f_B|^2\,d\mu\le Cr^2\int_B\Gamma(f)\,d\mu\,.
\end{equation}
\item \emph{Cheng--Yau estimate.} For $0<r\le R_0$ and every positive weakly harmonic function $u$ on $2B$, that is, $u\in\mathcal F_{\rm loc}(2B)$ and $\mathcal E(u,\phi)=0$ for every $\phi\in\mathcal F$ with compact support in $2B$,
\begin{equation}\tag{$\mathrm{CY}_{R_0}$}\label{eq:elliptic-CY}
\sqrt{\Gamma(\log u)}\le\frac Cr\qquad\text{$\mu$-almost everywhere on }B\,.
\end{equation}
\item \emph{Weak Bakry--\'Emery estimate.} For $0<t\le R_0^2$ and every bounded Borel function $f$ with compact support,
\begin{equation}\tag{$\mathrm{wBE}_{R_0}$}\label{eq:iii-gradient}
\bigl\|\sqrt{\Gamma(P_tf)}\bigr\|_\infty\le\frac{C}{\sqrt t}\,\|f\|_\infty\,.
\end{equation}
\item \emph{Gaussian gradient bound.} For $0<t\le R_0^2$, every $y\in X$ and $\mu$-almost every $x\in X$,
\begin{equation}\tag{$\mathrm{GLY}_{R_0}$}\label{eq:gaussian-gradient-R0}
\sqrt{\Gamma_x(p_t(x,y))}\le
 \frac{C}{\sqrt t\,V(y,\sqrt t)}
 \exp\!\left(-\frac{d(x,y)^2}{Ct}\right).
\end{equation}
\item \emph{Quasi Bakry--\'Emery estimate.} For $0<t\le R_0^2$ and every $f\in\mathcal F$,
\begin{equation}\tag{$\mathrm{qBE}_{R_0}$}\label{eq:subcommutation-R0}
 \sqrt{\Gamma(P_t f)}\le C\,P_t\sqrt{\Gamma(f)}\qquad\mu\text{-almost everywhere}\,.
\end{equation}
\end{itemize}
The Cheng--Yau estimate~\cite{CY75} in~\eqref{eq:elliptic-CY}  is imposed together with~\eqref{eq:iii-doubling} and~\eqref{eq:P-R0}, under which weakly harmonic functions have continuous versions (Lemma~\ref{lem:local-PHI}), so that $\log u\in\mathcal F_{\rm loc}(2B)$.

The last condition of the next theorem involves solutions of the heat equation on cylinders. For $t\in\mathbb R$, $x\in X$ and $R>0$ we write
\begin{equation*}
Q_R(t,x)=(t-R^2,t]\times B(x,R)\,,\qquad\overline Q_R(t,x)=[t-R^2,t]\times\overline B(x,R)\,.
\end{equation*}
A solution on a closed cylinder is a solution, in the sense of Definition~\ref{def:weak-solution}, on an open neighborhood of this cylinder. It is nonnegative, or positive, if it has this property on the closed cylinder. Regular solutions are defined in Definition~\ref{def:regular-solution}.

\begin{mainthm}\label{thm:elliptic-LY}
Suppose that Assumption~\ref{ass:analytic} holds, and let $0<R_0\le\infty$, with $R_0^{-2}=0$ if $R_0=\infty$. The following conditions are equivalent.
\begin{enumerate}
\item[\textup{(i)}] There are $A>0$ and $\delta\ge1$ such that, for every $t>0$ and $x\in X$,
\begin{equation}\tag{$\mathrm{LY}_{R_0}$}\label{eq:LY-R0}
 \Gamma_y(\log p_t(x,y))
 \le \delta\,\partial_t\log p_t(x,y)+A\Bigl(\frac1t+\frac1{R_0^{2}}\Bigr)
 \quad\text{for $\mu$-almost every $y$.}
\end{equation}
\item[\textup{(ii)}] There is $C\ge1$ such that~\eqref{eq:iii-doubling}, \eqref{eq:P-R0} and~\eqref{eq:elliptic-CY} hold.
\item[\textup{(iii)}] There is $C\ge1$ such that~\eqref{eq:iii-doubling} and~\eqref{eq:iii-gradient} hold.
\item[\textup{(iv)}] There is $C\ge1$ such that~\eqref{eq:iii-doubling} and~\eqref{eq:gaussian-gradient-R0} hold.
\item[\textup{(v)}] There is $C\ge1$ such that~\eqref{eq:iii-doubling} and~\eqref{eq:subcommutation-R0} hold.
\item[\textup{(vi)}] There are $b,C_{\mathrm H}\ge1$, $C_\Gamma>0$ and $0<\eta<1$ such that, for every $s\in\mathbb R$, $z\in X$ and $h>0$ with $b\sqrt h\le R_0$, every nonnegative regular solution $v$ of the heat equation on the cylinder $\overline Q_{b\sqrt h}(s,z)$ satisfies
\begin{align}
 v(s-h,z)&\le C_{\mathrm H}\,v(s,z)\,,\tag{H}\label{eq:same-point-Harnack}\\
 \sqrt{\Gamma(v(s-h))}(y)&\le \frac{C_\Gamma}{\sqrt h}\,v(s,y)
 \qquad\text{for $\mu$-almost every }y\in B(z,\eta\sqrt h)\,.\tag{G}\label{eq:local-inputs}
\end{align}
\end{enumerate}
The constants in~\textup{(ii)}--\textup{(vi)} can be chosen depending only on $A$ and $\delta$. Conversely, the constants $A$ and $\delta$ in~\textup{(i)} can be chosen depending only on the parameters in any one of the conditions~\textup{(ii)}--\textup{(vi)}. Moreover, under~\textup{(i)}, the same differential inequality holds, with the same constants and at each positive time, for every positive weak solution of the heat equation on $(0,T)\times X$, $0<T\le\infty$.
\end{mainthm}

Condition~\textup{(i)} with the constants $A$ and $\delta$ is $\mathrm{LY}(A,A/R_0^2,\delta)$. Conversely, $\mathrm{LY}(A,\Lambda,\delta)$ with $\Lambda>0$ gives~\textup{(i)} with $R_0=\Lambda^{-1/2}$ and with $\max\{A,1\}$ in place of $A$, and the case $R_0=\infty$ is the scale-invariant inequality. Thus Theorem~\ref{thm:elliptic-LY} characterizes the kernel Li--Yau inequality in general. The scale in~\textup{(ii)}--\textup{(vi)} is uniform over the whole space. Iterating~\eqref{eq:subcommutation-R0} as in Step~4 of Section~\ref{sec:proof-B} gives $\sqrt{\Gamma(P_tf)}\le C\exp\bigl((\log C)t/R_0^2\bigr)P_t\sqrt{\Gamma(f)}$ for every $f\in\mathcal F$ and $t>0$. We note that the Ornstein--Uhlenbeck semigroup satisfies the weak and the quasi Bakry--\'Emery estimates~\eqref{eq:iii-gradient} and~\eqref{eq:subcommutation-R0} at all times but no kernel Li--Yau inequality. Thus volume doubling cannot be removed from~\textup{(iii)} or from~\textup{(v)} (Remark~\ref{rem:OU}). On the other hand, part~\textup{(c)} of Assumption~\ref{ass:analytic} is automatic in~\textup{(ii)}: under parts~\textup{(a)} and~\textup{(b)}, the conditions~\eqref{eq:iii-doubling} and~\eqref{eq:P-R0} imply the existence of a strictly positive, continuous heat kernel (Lemma~\ref{lem:kernel-from-VD-PI}).

The conditions in~\textup{(ii)} are stable under bounded changes of the reference measure, since such a change preserves the weakly harmonic functions. Consequently, if $h$ is a Borel function with $0<a\le h\le b<\infty$, then the heat kernel of the time-changed operator $h^{-2}L$ on $L^2(X,h^2\mu)$ satisfies the Li--Yau inequality at the scale $aR_0$, with constants depending only on $A$, $\delta$ and $b/a$ (Corollary~\ref{cor:bounded-time-change}).

On noncompact doubling Dirichlet spaces, Coulhon, Jiang, Koskela and Sikora relate the spatial Gaussian gradient bound, the $L^\infty$ semigroup gradient estimate, and the endpoint reverse H\"older estimate for gradients of harmonic functions~\cite[Theorem~1.2 and Lemma~2.3]{CJKS20}. Their Theorem~1.2 assumes a Gaussian upper bound and a local $P_\infty$ inequality, both of which hold under their global $(2,2)$-Poincar\'e assumption in Corollary~1.3. As they note in Remark~1.5, the Gaussian upper bound and suitable spatial gradient information also yield the $(2,2)$-Poincar\'e inequality. Compare~\cite[Theorem~3.4]{BCF16} for the recovery of the Gaussian lower bound from semigroup regularity in the presence of a Gaussian upper bound. On unbounded strongly recurrent spaces, with a volume regularity condition and a heat kernel upper bound which may be sub-Gaussian, Gao and Yang prove that a H\"older-type version of the weak Bakry--\'Emery estimate is equivalent to H\"older regularity of harmonic functions, to H\"older continuity of the heat kernel and to the near-diagonal lower bound~\cite[Theorem~2.1]{GY26}. In Theorem~\ref{thm:elliptic-LY}, doubling and weak smoothing give the $(2,2)$-Poincar\'e inequality without assuming a Gaussian upper bound (Proposition~\ref{prop:semigroup-PI}). The equivalence is quantitative at a fixed scale and includes the differential inequality with $\partial_t\log p_t$. The notation $(\mathrm{LY})$ in~\cite{CJKS20} refers instead to two-sided Gaussian bounds.

The estimates~\eqref{eq:iii-gradient} and~\eqref{eq:subcommutation-R0} are the finite-scale forms of the weak and the quasi Bakry--\'Emery estimates of~\cite[Definitions~2.13 and~2.15]{ARB20}. See also~\cite{AB21}. In particular, Theorems~\ref{thm:elliptic-LY} and~\ref{thm:geometry}\textup{(d)} give the same-ball $(1,1)$-Poincar\'e inequality at scale $R_0$ from doubling and weak Bakry--\'Emery smoothing under Assumption~\ref{ass:analytic}. This addresses, in the present setting, the issue raised in the introduction to~\cite{ARB20} and in the discussion after its Example~2.14.

The two estimates of~\textup{(vi)} are local, and so is the argument of Section~\ref{sec:mechanism} which derives the Li--Yau inequality from them. This leads to two further characterizations, in terms of solutions on cylinders. The parabolic Harnack inequality~\eqref{eq:local-PHI} and the interior Poisson estimate~\eqref{eq:local-poisson} are stated in Definition~\ref{def:hub}.

\begin{mainthm}[Local characterizations]\label{thm:local-characterizations}
Suppose that Assumption~\ref{ass:analytic} holds, and let $0<R_0\le\infty$. Each of the following conditions is quantitatively equivalent to the conditions of Theorem~\ref{thm:elliptic-LY} at the scale $R_0$.
\begin{enumerate}
\item[\textup{(a)}] The parabolic Harnack inequality~\eqref{eq:local-PHI} and the interior Poisson estimate~\eqref{eq:local-poisson} hold up to the radius $cR_0$, for some $0<c\le1$.
\item[\textup{(b)}] There are $C>0$ and $\delta\ge1$ such that every positive regular solution $u$ on a cylinder $\overline Q_R(t,x)$ with $0<R\le R_0$ satisfies, for each $s\in(t-R^2/16,t]$,
\begin{equation*}
 \Gamma(\log u(s))\le\delta\,\partial_s\log u(s,\cdot)+\frac{C}{R^2}
 \qquad\text{$\mu$-almost everywhere on }B(x,R/4)\,.
\end{equation*}
\end{enumerate}
Under either condition, every positive weak solution $u$ on $\overline Q_R(t,x)$, $0<R\le R_0$, has a continuous version. Its distributional time derivative is locally bounded on $(t-R^2,t)\times B(x,R)$, and the estimate in~\textup{(b)} holds $ds\,d\mu$-almost everywhere on $Q_{R/4}(t,x)$.
\end{mainthm}

\subsection{Examples}\label{sec:intro-examples}

For trees with linear volume growth we deduce the Li--Yau inequality from volume doubling, the $(2,2)$-Poincar\'e
inequality, and the Cheng--Yau estimate by Theorem~\ref{thm:elliptic-LY}\textup{(ii)}. For H\"ormander operators we verify the two estimates in Theorem~\ref{thm:elliptic-LY}\textup{(vi)} on cylinders centered in a compact set. On a complete manifold, uniformity of the radius and constants over all centers gives the kernel inequality at that scale.

\paragraph{Laakso spaces.}
For each $Q>1$, Theorem~\ref{thm:laakso} gives a compact and an unbounded Ahlfors $Q$-regular Laakso space whose heat kernel satisfies $\mathrm{LY}(A,0,\delta)$. The Cheng--Yau estimate follows from the fact that a harmonic function is affine in the height coordinate over each sufficiently fine graph edge (Lemma~\ref{lem:laakso-affine}).

\paragraph{Trees and graphs.}
Let $X$ be a proper geodesic local tree, equipped with the one-dimensional Hausdorff measure $\mu=\mathcal H^1$, assumed locally finite, and with the energy $\int|\partial f|^2\,d\ell$ of Section~\ref{sec:graph-tree}. If
\begin{equation*}
V(x,r)\le Kr,\qquad x\in X,\quad 0<r\le2R_0\,,
\end{equation*}
then~\eqref{eq:LY-R0} holds with $A$ and $\delta$ depending only on $K$, and on a real tree the converse holds (Theorem~\ref{thm:tree-linear}). In particular, on a real tree the scale-invariant inequality is equivalent to $V(x,r)\asymp r$ for $0<r\le\operatorname{diam}X$.

\paragraph{Euclidean books.}
Gluing $N\ge3$ Euclidean half-spaces of dimension $n$ along their common boundary gives an unbounded Ahlfors $n$-regular branching space. Its heat kernel satisfies the scale-invariant Li--Yau inequality with optimal coefficient $\delta=(N-1)^2$ (Proposition~\ref{prop:euclidean-books}). In particular, three half-planes glued along a line give a two-dimensional example with $\delta=4$.

\paragraph{Subelliptic operators.}
Section~\ref{sec:Hormander} treats smooth, symmetric, locally subelliptic diffusion operators on manifolds, whose symbol may have variable rank. For a H\"ormander sum of squares $L=-\sum_jX_j^*X_j$, the two interior estimates of Danielli and Garofalo~\cite{DG08} give the local Li--Yau estimate at every bracket step (Proposition~\ref{prop:Hormander-local-LY}). Cao and Yau~\cite{CY92} studied the step-two case, and higher-step estimates under curvature-dimension hypotheses were proved in~\cite{CCL20}. We obtain the following results.
\begin{itemize}
\item On a compact manifold, the kernel satisfies the scale-invariant inequality, and the quasi Bakry--\'Emery estimate $\sqrt{\Gamma(P_tf)}\le Ce^{-\lambda_1t}P_t\sqrt{\Gamma(f)}$ holds, where $\lambda_1$ is the first positive eigenvalue of $-L$ (Theorem~\ref{thm:compact-LY}).
\item For sums of squares on $\mathbb R^n$ which are homogeneous with respect to a family of dilations, such as the Grushin operators $\partial_x^2+x^{2k}\partial_y^2$, the kernel satisfies the scale-invariant inequality (Proposition~\ref{prop:homogeneous-LY}).
\item On a connected Lie group, every left-invariant sub-Laplacian satisfies $\mathrm{LY}(A,\Lambda,\delta)$ for some constants. One can take $\Lambda=0$ if and only if the group has polynomial volume growth, and every admissible $\Lambda$ is at least the square of the exponential volume growth rate (Theorem~\ref{thm:Lie-groups}).
\item Under the generalized curvature-dimension inequality $\mathrm{CD}(\rho_1,\rho_2,\kappa,N)$ of Baudoin and Garofalo~\cite{BG17}, the heat kernel satisfies the Li--Yau inequality. If $\rho_1\ge0$, the same-ball $(1,1)$-Poincar\'e inequality holds at all radii (Corollaries~\ref{cor:BG-LY} and~\ref{cor:BG-Poincare}).
\end{itemize}

\subsection{The H.-Q.~Li inequality}\label{sec:intro-Li}

On Lie groups, Theorem~\ref{thm:main-semigroup-gradient} gives the following gradient bound, which is part of Corollary~\ref{cor:poly-gradient}. We emphasize this application explicitly since this gradient bound in specific settings has been the object of several works in the literature. For left-invariant vector fields $X_1,\ldots,X_m$ which generate the Lie algebra of a Lie group $G$, we write $\nabla_{\mathcal H}f=(X_1f,\ldots,X_mf)$.

\begin{mainthm}[H.-Q.~Li inequality]\label{thm:intro-Li}
Let $G$ be a connected Lie group of polynomial volume growth, with a left Haar measure, and let $P_t$ be the heat semigroup of the sub-Laplacian $L=-\sum_{j=1}^mX_j^*X_j$. There is a constant $C\ge1$ such that, for every $f\in C_c^\infty(G)$ and every $t>0$,
\begin{equation*}
 |\nabla_{\mathcal H}P_tf|\le C\,P_t|\nabla_{\mathcal H}f|\,.
\end{equation*}
On a Carnot group, where $X_1,\ldots,X_m$ is an orthonormal basis of the first layer of the Lie algebra, the constant $C$ can be chosen depending only on the homogeneous dimension.
\end{mainthm}

Driver and Melcher proved gradient estimates with powers $p>1$ on the Heisenberg group~\cite{DM05}, and Melcher extended such estimates to Lie groups~\cite[Theorem~1.8]{Mel08}. Stefani's estimate on arbitrary-step Carnot groups uses the squared gradient~\cite[Theorem~5.18(i)]{Stefani22}. Li proved the first-power endpoint on the Heisenberg group $\mathbb H^1$~\cite[Th\'eor\`eme~1.1]{Li06}. See also~\cite{BBBC08} for further proofs. Eldredge and Hu--Li established the estimate on H-type groups~\cite{Eldredge10,HL10}. Zhang proved preservation results under tensorization and suitable projections in the step-two setting~\cite{Zhang23}. Mao and Zhang obtained the endpoint under a weighted measure-contraction hypothesis, verified in particular for the free step-two group with three generators~\cite[Theorem~1.5 and Section~5.4]{MZ25}.

In the closing paragraph of~\cite{Eldredge10}, Eldredge asks for an extension of the first-power estimate to more general classes, such as nilpotent Lie groups, and suggests finding a proof independent of precise pointwise kernel formulas. Theorem~\ref{thm:intro-Li} applies to all connected Lie groups of polynomial growth, including Carnot groups of every step. Its proof uses no heat kernel asymptotics.

On a Carnot group $G$ of homogeneous dimension $Q$, the proof starts from two properties of $G$. The dilations give $V(x,2r)=2^Q\,V(x,r)$ for $x\in G$ and $r>0$, and the reverse Poincar\'e inequality of Baudoin and Bonnefont~\cite[Propositions~2.5--2.6]{BB16} gives
\begin{equation*}
 \Gamma(P_tf)\le\frac Q{2t}\bigl(P_t(f^2)-(P_tf)^2\bigr)\le\frac Q{2t}\,\|f\|_\infty^2\,,\qquad t>0\,.
\end{equation*}
These are the conditions~\eqref{eq:iii-doubling} and~\eqref{eq:iii-gradient} with $R_0=\infty$, with constants which depend only on $Q$. The implication \textup{(iii)}$\Rightarrow$\textup{(i)} of Theorem~\ref{thm:elliptic-LY} then gives $\mathrm{LY}(A,0,\delta)$, with $A$ and $\delta$ depending only on $Q$ (Proposition~\ref{prop:Carnot-LY}). This implication passes through the $(2,2)$-Poincar\'e inequality, the Cheng--Yau estimate and the local criterion of Section~\ref{sec:mechanism}. Finally, Theorem~\ref{thm:main-semigroup-gradient} applies with $\Lambda=0$. Besides the Gaussian bounds of Theorem~\ref{thm:geometry}\textup{(c)}, its proof uses two pointwise consequences of $\mathrm{LY}(A,0,\delta)$ (Corollary~\ref{cor:score} and Lemma~\ref{lem:log-time-kernel}):
\begin{equation*}
 \sqrt{\Gamma_y(\log p_t(x,y))}\le C\Bigl(\frac1{\sqrt t}+\frac{d(x,y)}t\Bigr)\,,\qquad t\,\partial_t\log p_t(x,y)\ge c\,\frac{d(x,y)^2}t-C\,.
\end{equation*}
With $W=1+d(x,\cdot)/\sqrt t$ and $B=B(x,R_*\sqrt t)$, where $R_*$ depends only on $A$ and $\delta$, they give
\begin{equation*}
 \sqrt{\Gamma(P_tf)}(x)\le\frac C{\sqrt t}\,P_t\bigl(W\,|f-f_B|\bigr)(x)\le C\,P_t\sqrt{\Gamma(f)}(x)\,.
\end{equation*}
The first inequality follows from the spatial gradient bound and symmetry of the kernel. The second is the weighted Poincar\'e inequality of Lemma~\ref{lem:weighted-heat-Poincare}. The use of a weighted inequality follows the Heisenberg argument in~\cite[Lemmas~5.1--5.3]{BBBC08}, but here the lower bound for $\partial_t\log p_t$ controls the tail.

On a noncompact Lie group of polynomial volume growth, the volume is doubling~\cite[Chapter~VIII]{VSC92}, and the Gaussian bound of Saloff-Coste for $\nabla_{\mathcal H}p_t$~\cite[Proposition~1]{SC90} is the condition~\eqref{eq:gaussian-gradient-R0} with $R_0=\infty$. The implication \textup{(iv)}$\Rightarrow$\textup{(i)} of Theorem~\ref{thm:elliptic-LY} then gives $\mathrm{LY}(A,0,\delta)$; on a compact Lie group, Theorem~\ref{thm:compact-LY} gives it (Theorem~\ref{thm:Lie-groups}\textup{(b)}). The rest of the proof is the same.

\subsection{Organization and conventions}\label{sec:intro-organization}

Section~\ref{sec:preliminaries} collects the facts on the energy density (also called carr\'e du champ) $\Gamma$, on the intrinsic distance and on the heat kernel which are used throughout, and proves the equivalence between the kernel inequality and the Harnack inequality. The rest of the paper has three parts, which can be read separately. 
\begin{itemize}
\item \emph{Part~I: consequences of the kernel inequality} (Sections~\ref{sec:consequences}--\ref{sec:heat-functional}). Section~\ref{sec:consequences} proves parts~\textup{(a)}--\textup{(d)} of Theorem~\ref{thm:geometry}. Section~\ref{sec:gradients} proves part~\textup{(e)} and Theorem~\ref{thm:main-semigroup-gradient}; it also passes from the kernel to all positive solutions and treats compact spaces. Section~\ref{sec:heat-functional} derives the inequalities for the heat kernel measures.
\item \emph{Part~II: the local criterion and the characterization} (Sections~\ref{sec:mechanism}--\ref{sec:elliptic}). Section~\ref{sec:mechanism} contains the local criterion; it uses none of the results of Part~I. Section~\ref{sec:elliptic} proves Theorems~\ref{thm:elliptic-LY} and~\ref{thm:local-characterizations}, and Section~\ref{sec:time-change} shows that the kernel inequality is stable under bounded time changes. The equivalence of the conditions~\textup{(i)}, \textup{(ii)}, \textup{(iii)} and~\textup{(vi)} of Theorem~\ref{thm:elliptic-LY} does not use Sections~\ref{sec:gradients} and~\ref{sec:heat-functional}.
\item \emph{Part~III: examples} (Sections~\ref{sec:Hormander}--\ref{sec:nonsmooth-examples}). Section~\ref{sec:Hormander} treats subelliptic operators on manifolds and Lie groups and proves Theorem~\ref{thm:intro-Li}. Section~\ref{sec:nonsmooth-examples} treats Laakso spaces, trees, metric graphs, Euclidean books, weighted lines and Riemannian cones, and gives a counterexample on the harmonic gasket.
\end{itemize}
Appendix~\ref{app:DG} reduces the local estimates for H\"ormander operators to those of~\cite{DG08}.

\vspace{0.6cm}

\paragraph{Conventions and  notations.} Unless otherwise indicated, $c$ and $C$ denote positive constants which may change from line to line; their dependence is stated in each section. Constants with a subscript keep their meaning. A \emph{solution} is a local weak solution of the heat equation (Definition~\ref{def:weak-solution}). The conditions and hypotheses used in the proofs are listed in Table~\ref{tab:conditions}.
\begin{table}[ht]
\centering
\renewcommand{\arraystretch}{1.25}
\begin{tabular}{lll}
\hline
Name & Content & Introduced in\\
\hline
$\mathrm{LY}(A,\Lambda,\delta)$ & kernel Li--Yau inequality~\eqref{eq:ana-LY} & Definition~\ref{def:LY}\\
\eqref{eq:LY-R0} & $\mathrm{LY}(A,A/R_0^2,\delta)$ & Theorem~\ref{thm:elliptic-LY}\\
\eqref{eq:iii-doubling} & volume doubling at scale $R_0$ & Section~\ref{sec:intro-characterization}\\
\eqref{eq:P-R0} & $(2,2)$-Poincar\'e inequality at scale $R_0$ & Section~\ref{sec:intro-characterization}\\
\eqref{eq:elliptic-CY} & Cheng--Yau estimate at scale $R_0$ & Section~\ref{sec:intro-characterization}\\
\eqref{eq:iii-gradient} & weak Bakry--\'Emery estimate up to time $R_0^2$ & Section~\ref{sec:intro-characterization}\\
\eqref{eq:gaussian-gradient-R0} & Gaussian gradient bound for $p_t$ up to time $R_0^2$ & Section~\ref{sec:intro-characterization}\\
\eqref{eq:subcommutation-R0} & quasi Bakry--\'Emery estimate up to time $R_0^2$ & Section~\ref{sec:intro-characterization}\\
\eqref{eq:same-point-Harnack} & $v(s-h,z)\le C_{\mathrm H}\,v(s,z)$ & Theorem~\ref{thm:elliptic-LY}\textup{(vi)}\\
\eqref{eq:local-inputs} & $\sqrt{\Gamma(v(s-h))}\le C_\Gamma\,h^{-1/2}\,v(s)$ near $z$ & Theorem~\ref{thm:elliptic-LY}\textup{(vi)}\\
\eqref{eq:local-PHI}, \eqref{eq:local-poisson} & parabolic Harnack, interior Poisson estimate & Definition~\ref{def:hub}\\
\hline
\end{tabular}
\caption{Conditions and hypotheses used in the proofs.}\label{tab:conditions}
\end{table}

\section{Preliminaries}\label{sec:preliminaries}

In this section, we collect several basic facts about Dirichlet spaces and heat kernels we will need.  Throughout this section, Assumption~\ref{ass:analytic} is in force. The kernel inequality $\mathrm{LY}(A,\Lambda,\delta)$ is assumed only where this is stated.

\subsection{The Dirichlet form and the energy density}\label{sec:form}

We keep the setting of Section~\ref{sec:intro-setting}: $(\mathcal E,\mathcal F)$ is a symmetric, strongly local, regular Dirichlet form on $L^2(X,\mu)$, $L$ is its nonpositive self-adjoint generator and $P_t=e^{tL}$. We write $\langle\cdot,\cdot\rangle$ and $\|\cdot\|_2$ for the inner product and the norm of $L^2(X,\mu)$, and
\begin{equation*}
\|f\|_{\mathcal F}^2=\mathcal E(f,f)+\|f\|_2^2
\end{equation*}
for the form norm. Recall the local form domains $\mathcal F_{\rm loc}(U)$ of Section~\ref{sec:intro-setting}. For a compact set $K\subset X$, we say that $f$ \emph{belongs to the local form domain of a neighborhood of $K$} if $f\in\mathcal F_{\rm loc}(U)$ for some open set $U\supset K$; equivalently, $f$ agrees almost everywhere on a neighborhood of $K$ with an element of $\mathcal F$. This is the class of functions in the $(p,p)$-Poincar\'e inequalities on a ball $B$, where $K=\overline B$.

The energy measure $\boldsymbol\Gamma(f,g)$ of $f,g\in\mathcal F$ is the signed Radon measure determined, for bounded $f\in\mathcal F$ and $\phi\in\mathcal F\cap C_c(X)$, by
\begin{equation*}
\int_X\phi\,d\boldsymbol\Gamma(f)=\mathcal E(f,f\phi)-\tfrac12\mathcal E(f^2,\phi)\,,\qquad \boldsymbol\Gamma(f)=\boldsymbol\Gamma(f,f)\,,
\end{equation*}
and by polarization. With this normalization, $\mathcal E(f,g)=\int_X d\boldsymbol\Gamma(f,g)$ for $f,g\in\mathcal F$. By strong locality, the restriction of $\boldsymbol\Gamma(f,g)$ to an open set depends only on the restrictions of $f$ and $g$ to this set. Hence $\boldsymbol\Gamma(f,g)$ is defined as a Radon measure on $U$ for $f,g\in\mathcal F_{\rm loc}(U)$. By Assumption~\ref{ass:analytic}\textup{(a)}, the measures $\boldsymbol\Gamma(f)$, $f\in\mathcal F_{\rm loc}(U)$, are absolutely continuous with respect to $\mu$, and so are the measures $\boldsymbol\Gamma(f,g)$, by the Cauchy--Schwarz inequality $|\boldsymbol\Gamma(f,g)(E)|^2\le\boldsymbol\Gamma(f)(E)\,\boldsymbol\Gamma(g)(E)$ for Borel sets $E\Subset U$. We write
\begin{equation*}
\Gamma(f,g)=\frac{d\boldsymbol\Gamma(f,g)}{d\mu}\,,\qquad\Gamma(f)=\Gamma(f,f)\,,\qquad f,g\in\mathcal F_{\rm loc}(U)\,.
\end{equation*}
Thus $\mathcal E(f,g)=\int_X\Gamma(f,g)\,d\mu$ for $f,g\in\mathcal F$. Only the densities will be used in the sequel. The map $(f,g)\mapsto\Gamma(f,g)$ is bilinear and symmetric, and $\Gamma(f)\ge0$. We shall use the following rules~\cite[Sections~3.2 and~5.2]{FOT}, in which $f,g,h\in\mathcal F_{\rm loc}(U)$ and the identities and inequalities hold $\mu$-almost everywhere on $U$.
\begin{itemize}
\item \emph{Product rule.} If $f$ and $g$ are locally bounded, then $fg\in\mathcal F_{\rm loc}(U)$ and $\Gamma(fg,h)=f\,\Gamma(g,h)+g\,\Gamma(f,h)$.
\item \emph{Chain rule.} Let $\Phi\in C^1(I)$, where $I$ is an open interval. Suppose that on each open $V\Subset U$ the quasi-continuous representative of $f$ takes values in a compact subinterval of $I$ outside a set of zero capacity. Then $\Phi(f)\in\mathcal F_{\rm loc}(U)$ and $\Gamma(\Phi(f),h)=\Phi'(f)\,\Gamma(f,h)$. On each such subinterval $\Phi'$ is bounded. In particular, the rule applies to $\log f$ when $f$ is continuous and strictly positive on $U$.
\item \emph{Truncation.} If $\Phi:\mathbb R\to\mathbb R$ is $1$-Lipschitz, then $\Phi(f)\in\mathcal F_{\rm loc}(U)$ and $\Gamma(\Phi(f))\le\Gamma(f)$. This applies to $|f|$, to $f_+$ and to the truncations $(-N)\vee(f\wedge N)$.
\item \emph{Cauchy--Schwarz inequality and its consequences.} For finite sums with real coefficients $c_i$,
\begin{equation}\label{eq:Gamma-calculus}
\begin{gathered}
|\Gamma(f,g)|\le\sqrt{\Gamma(f)}\sqrt{\Gamma(g)}\,,\qquad
\Bigl|\sqrt{\Gamma(f)}-\sqrt{\Gamma(g)}\Bigr|\le\sqrt{\Gamma(f-g)}\,,\\
\sqrt{\Gamma\Bigl(\sum_ic_if_i\Bigr)}\le\sum_i|c_i|\sqrt{\Gamma(f_i)}\,.
\end{gathered}
\end{equation}
\end{itemize}
The product rule and the Cauchy--Schwarz inequality give, for locally bounded $f$ and $g$,
\begin{equation}\label{eq:Minkowski}
\sqrt{\Gamma(fg)}\le|f|\sqrt{\Gamma(g)}+|g|\sqrt{\Gamma(f)}\qquad\mu\text{-almost everywhere on }U\,.
\end{equation}
By the second inequality in~\eqref{eq:Gamma-calculus}, $f\mapsto\sqrt{\Gamma(f)}$ is a contraction from $\mathcal F$ into $L^2(X,\mu)$. Moreover,
\begin{equation}\label{eq:IBP}
\int_X (Lv)h\,d\mu=-\int_X\Gamma(v,h)\,d\mu\,,\qquad v\in\operatorname{Dom}(L),\quad h\in\mathcal F\,.
\end{equation}
The function $\sqrt{\Gamma(f)}$ is the pointwise norm of the differential of $f$ in the Hilbert space of square integrable one-forms~\cite[Section~2]{HRT13}; we shall only use the three inequalities~\eqref{eq:Gamma-calculus}. All bounds for $\sqrt\Gamma$ are understood almost everywhere in the differentiated variable. For a function of two variables we indicate this variable by a subscript: $\Gamma_x(p_t(x,y))$ denotes the value at $x$ of the energy density of $p_t(\cdot,y)$. A function of $\mathcal F_{\rm loc}(U)$ whose support is a compact subset of $U$ belongs to $\mathcal F$ when it is extended by zero.

\subsection{The intrinsic distance}\label{sec:intrinsic}

Recall the intrinsic distance $d$ defined in~\eqref{eq:intrinsic-distance}. Under Assumption~\ref{ass:analytic}\textup{(b)} it is a length distance~\cite[Theorem~1.2]{DSS21}. Since $X$ is locally compact and $d$ is complete, the metric space $(X,d)$ is proper and geodesic~\cite[Theorem~2.5.23]{BBI}: closed balls are compact, and any two points are joined by a curve whose length is their distance. In particular $0<V(x,r)<\infty$ for all $x\in X$ and $r>0$.

Let $f:X\to\mathbb R$ be continuous and $k\ge0$. Then $f$ is $k$-Lipschitz with respect to $d$ if and only if $f\in\mathcal F_{\rm loc}$ and $\Gamma(f)\le k^2$ almost everywhere. The forward implication is the intrinsic Rademacher theorem. For the converse, the continuous representative $f$ makes $\pm f/(k+\varepsilon)$ admissible in the definition of $d$, and one lets $\varepsilon\downarrow0$. On an open subset $U$, part~\textup{(c)} of the following lemma gives the corresponding local slope bound for a continuous representative.

\begin{lemma}\label{lem:Lipschitz-calculus}
Let $U\subset X$ be open.
\begin{enumerate}
\item[\textup{(a)}] If $f:U\to\mathbb R$ is Lipschitz with constant $k$, then $f\in\mathcal F_{\rm loc}(U)$ and $\Gamma(f)\le k^2$ almost everywhere on $U$.
\item[\textup{(b)}] If $\phi$ is a bounded Lipschitz function on $X$ and $f\in\mathcal F$, then $\phi f\in\mathcal F$ and
\begin{equation*}
\mathcal E(\phi f,\phi f)\le2\|\phi\|_\infty^2\,\mathcal E(f,f)+2\operatorname{Lip}(\phi)^2\,\|f\|_2^2\,.
\end{equation*}
\item[\textup{(c)}] Let $f\in C(U)\cap\mathcal F_{\rm loc}(U)$, and let $q$ be a continuous nonnegative function on $U$ such that $\Gamma(f)\le q$ almost everywhere on $U$. Then
\begin{equation}\label{eq:intrinsic-slope}
\limsup_{z\to x,\ z\ne x}\frac{|f(z)-f(x)|}{d(z,x)}\le\sqrt{q(x)}\,,\qquad x\in U\,.
\end{equation}
More precisely, for every $x\in U$ and every $k>\sqrt{q(x)}$, the function $f$ is Lipschitz with constant $k$ on a neighborhood of $x$.
\end{enumerate}
\end{lemma}

\begin{proof}
\textup{(a)} We may assume $k>0$. The function $\bar f(z)=\inf_{w\in U}\{f(w)+k\,d(z,w)\}$ is a Lipschitz extension of $f$ to $X$, with constant $k$. By the intrinsic Rademacher theorem~\cite[Theorem~1.1(a)]{DSS21}, the $1$-Lipschitz function $\bar f/k$ belongs to $\mathcal F_{\rm loc}$ and $\Gamma(\bar f/k)\le1$ almost everywhere. The assertion follows by locality.

\textup{(b)} Fix $x\in X$. For $j\ge1$ the function
\begin{equation}\label{eq:cutoffs}
\chi_j(z)=\min\{1,(2-d(x,z)/j)_+\}
\end{equation}
is Lipschitz with constant $1/j$, equals $1$ on $B(x,j)$ and vanishes outside the compact ball $\overline B(x,2j)$. By~\textup{(a)}, $\chi_j\in\mathcal F\cap C_c(X)$ and $\Gamma(\chi_j)\le j^{-2}$. Suppose first that $f$ is bounded. The function $\chi_j\phi$ is bounded, Lipschitz and compactly supported, so that it belongs to $\mathcal F$ by~\textup{(a)}. Hence $\chi_j\phi f\in\mathcal F$, as a product of bounded elements of $\mathcal F$. Since $\Gamma(\chi_j\phi)\le(\operatorname{Lip}(\phi)+\|\phi\|_\infty/j)^2$, the inequality~\eqref{eq:Minkowski} gives
\begin{equation*}
\mathcal E(\chi_j\phi f,\chi_j\phi f)\le2\|\phi\|_\infty^2\,\mathcal E(f,f)+2\bigl(\operatorname{Lip}(\phi)+\|\phi\|_\infty/j\bigr)^2\|f\|_2^2\,.
\end{equation*}
Thus the sequence $\chi_j\phi f$ is bounded in $\mathcal F$ and converges to $\phi f$ in $L^2(X,\mu)$. Since the form is closed, $\phi f\in\mathcal F$ and $\mathcal E(\phi f,\phi f)\le\liminf_j\mathcal E(\chi_j\phi f,\chi_j\phi f)$. For unbounded $f$, apply the preceding case to the truncations $f_N=(-N)\vee(f\wedge N)$, which satisfy $\mathcal E(f_N,f_N)\le\mathcal E(f,f)$ and converge to $f$ in $L^2(X,\mu)$.

\textup{(c)} Fix $x\in U$ and $\varepsilon>0$. Let $B\subset U$ be a ball centered at $x$ whose closure is contained in $U$, and let $0\le\chi\le1$ be a Lipschitz function supported in $B$ and equal to $1$ on a neighborhood of $x$. Let $T_\varepsilon(v)=(-\varepsilon)\vee(v\wedge\varepsilon)$. The function
\begin{equation*}
g=\chi\,T_\varepsilon(f-f(x))\,,
\end{equation*}
extended by zero, is continuous, has compact support and belongs to $\mathcal F$. By the truncation rule, $\Gamma(T_\varepsilon(f-f(x)))\le\Gamma(f)\le q$ on $U$, and $\Gamma(\chi)\le\operatorname{Lip}(\chi)^2$ by~\textup{(a)}. Hence~\eqref{eq:Minkowski} gives
\begin{equation*}
\sqrt{\Gamma(g)}\le k_\varepsilon\quad\text{almost everywhere},\qquad k_\varepsilon=\sup_B\sqrt q+\varepsilon\operatorname{Lip}(\chi)\,.
\end{equation*}
If $k_\varepsilon>0$, the function $g/k_\varepsilon$ is admissible in the definition of $d$, so that $|g(z)-g(w)|\le k_\varepsilon\,d(z,w)$ for all $z,w\in X$; if $k_\varepsilon=0$, apply this argument with any positive constant in place of $k_\varepsilon$. By continuity of $f$, we have $g=f-f(x)$ on a neighborhood of $x$. Therefore $f$ is Lipschitz with constant $k_\varepsilon$ on this neighborhood. Since $k_\varepsilon$ is arbitrarily close to $\sqrt{q(x)}$ when $\varepsilon$ and the radius of $B$ are small, both assertions follow.
\end{proof}

We keep the notation $\chi_j$ of~\eqref{eq:cutoffs} for the cutoff functions centered at a point $x$ which is clear from the context. They increase to $1$ as $j\to\infty$.

\subsection{The heat kernel}\label{sec:kernel}

For a bounded Borel function $g$, or for $g\in L^2(X,\mu)$, we always denote by $P_tg$ the function
\begin{equation*}
P_tg(x)=\int_Xp_t(x,y)g(y)\,d\mu(y)\,,\qquad x\in X\,,
\end{equation*}
which is a version of the image of $g$ under the semigroup. It is classical that the integral converges for bounded $g$, since
\begin{equation}\label{eq:mass}
m_x(t)=\int_X p_t(x,y)\,d\mu(y)\le1\,
\end{equation}
Indeed, let $0\le\phi\le1$ be continuous with compact support. The function $P_t\phi$ is continuous, by the joint continuity of the kernel, and it is at most $1$ almost everywhere, by the sub-Markov property. Hence it is at most $1$ everywhere, since $\mu$ has full support. Letting $\phi$ increase to $1$ gives the first inequality. Moreover, we have the inequality $ m_x(t+s)\le m_x(t)$ which follows from the semigroup identity $m_x(t+s)=\int_Xp_t(x,z)\,m_z(s)\,d\mu(z)\le m_x(t)$.

\begin{lemma}\label{lem:kernel-L2}
\begin{enumerate}
\item[\textup{(a)}] For every $t>0$, the map $x\mapsto p_t(x,\cdot)$ is continuous from $X$ into $\mathcal F$, equipped with the form norm.
\item[\textup{(b)}] For every $x\in X$, the map $t\mapsto p_t(x,\cdot)$ is smooth from $(0,\infty)$ into $\mathcal F$, and its derivative of order $k$ is $L^kp_t(x,\cdot)$.
\item[\textup{(c)}] The functions $L^kp_t(x,\cdot)$ have versions $\partial_t^kp_t(x,y)$ which are jointly continuous in $(t,x,y)\in(0,\infty)\times X\times X$, symmetric in $(x,y)$, and equal to the derivatives of $t\mapsto p_t(x,y)$.
\item[\textup{(d)}] For $g\in L^2(X,\mu)$ and $t>0$, the function $P_tg$ is continuous.
\end{enumerate}
\end{lemma}

\begin{proof}
Fix $a>0$. Symmetry and the semigroup identity give $\langle p_a(x,\cdot),p_a(y,\cdot)\rangle=p_{2a}(x,y)$, so that
\begin{equation*}
\|p_a(x,\cdot)-p_a(y,\cdot)\|_2^2=p_{2a}(x,x)-2p_{2a}(x,y)+p_{2a}(y,y)\,.
\end{equation*}
By the continuity of $p_{2a}$, the map $x\mapsto p_a(x,\cdot)$ is continuous from $X$ into $L^2(X,\mu)$. This proves~\textup{(d)}, since $P_ag(x)=\langle g,p_a(x,\cdot)\rangle$. For $t>a$ the semigroup identity reads $p_t(x,\cdot)=P_{t-a}\,p_a(x,\cdot)$. By the spectral theorem, for every $\tau>0$ and $k\ge0$ the operator $L^kP_\tau$ is bounded from $L^2(X,\mu)$ into $\mathcal F$, and for every $g\in L^2(X,\mu)$ the map $\tau\mapsto P_\tau g$ is smooth from $(0,\infty)$ into $\mathcal F$, with derivatives $L^kP_\tau g$. This gives~\textup{(a)} and~\textup{(b)}.

For~\textup{(c)}, let $t>2a$. The semigroup identity gives $p_t(x,y)=\langle p_a(x,\cdot),P_{t-2a}\,p_a(y,\cdot)\rangle$. We set
\begin{equation*}
\partial_t^kp_t(x,y)=\langle p_a(x,\cdot),L^kP_{t-2a}\,p_a(y,\cdot)\rangle\,.
\end{equation*}
The map $(\tau,y)\mapsto L^kP_\tau\,p_a(y,\cdot)$ is continuous from $(0,\infty)\times X$ into $L^2(X,\mu)$, so that the right-hand side is jointly continuous in $(t,x,y)$. It is the derivative of order $k$ of $t\mapsto p_t(x,y)$, and it is symmetric in $(x,y)$ because $L^kP_{t-2a}$ is symmetric. Finally, for fixed $t$ and $x$, the function $y\mapsto\langle L^kP_{t-2a}\,p_a(x,\cdot),p_a(y,\cdot)\rangle$ is the continuous version of $P_aL^kP_{t-2a}\,p_a(x,\cdot)=L^kp_t(x,\cdot)$.
\end{proof}

Each kernel section $p_t(x,\cdot)$ is continuous and strictly positive. Hence it is bounded from below on compact sets, and $\log p_t(x,\cdot)\in\mathcal F_{\rm loc}$ by the chain rule. Thus the two sides of the kernel inequality~\eqref{eq:ana-LY} are well defined. We write
\begin{equation}\label{eq:q-def}
q_t(x,y)=\delta\,\partial_t\log p_t(x,y)+\Lambda+\frac At
\end{equation}
for its right-hand side. By Lemma~\ref{lem:kernel-L2}, $q_t(x,y)$ is jointly continuous in $(t,x,y)$ and symmetric in $(x,y)$. If $\mathrm{LY}(A,\Lambda,\delta)$ holds, then
\begin{equation}\label{eq:q-nonnegative}
q_t(x,y)\ge0\qquad\text{for all }t>0\text{ and }x,y\in X\,.
\end{equation}
Indeed, for fixed $t$ and $x$ we have $q_t(x,\cdot)\ge\Gamma(\log p_t(x,\cdot))\ge0$ almost everywhere, and everywhere since $q_t(x,\cdot)$ is continuous and $\mu$ has full support.

\begin{remark}[On energy dominance]\label{rem:energy-dominance}
Assumption~\ref{ass:analytic}\textup{(a)} is not restrictive in the study of the heat kernel Li--Yau inequality. Suppose that only parts~\textup{(b)} and~\textup{(c)} of Assumption~\ref{ass:analytic} hold, the intrinsic distance being defined by the condition $\boldsymbol\Gamma(f)\le\mu$, and that, at one time $t>0$ and for almost every $x\in X$,
\begin{equation*}
d\boldsymbol\Gamma_y(\log p_t(x,\cdot))\le\Bigl(\delta\,\partial_t\log p_t(x,y)+\Lambda+\frac At\Bigr)\,d\mu(y)
\end{equation*}
as an inequality between Radon measures in the variable $y$. Then $\mu$ is energy dominant. Indeed, Lemma~\ref{lem:kernel-L2} does not use part~\textup{(a)}, and the chain rule for energy measures gives $d\boldsymbol\Gamma(p_t(x,\cdot))=p_t(x,\cdot)^2\,d\boldsymbol\Gamma(\log p_t(x,\cdot))$, so that $\boldsymbol\Gamma(p_t(x,\cdot))$ is absolutely continuous with respect to $\mu$ for almost every $x$. Let $N$ be a Borel set with $\mu(N)=0$. By the Cauchy--Schwarz inequality for energy measures, $v\mapsto\boldsymbol\Gamma(v)(N)^{1/2}$ is a seminorm on $\mathcal F$ which is bounded by $\mathcal E(v,v)^{1/2}$. Hence
\begin{equation*}
\mathcal F_N=\{v\in\mathcal F:\boldsymbol\Gamma(v)(N)=0\}
\end{equation*}
is a closed linear subspace of $\mathcal F$, and it contains $p_t(x,\cdot)$ for almost every $x$. Let $g$ be a bounded Borel function with compact support. By Lemma~\ref{lem:kernel-L2}\textup{(a)}, the function $P_tg=\int_Xg(x)\,p_t(x,\cdot)\,d\mu(x)$ is a Bochner integral in $\mathcal F$, so that $P_tg\in\mathcal F_N$. Since such functions $g$ are dense in $L^2(X,\mu)$ and $P_t$ is bounded from $L^2(X,\mu)$ into $\mathcal F$, we get $P_t(L^2(X,\mu))\subset\mathcal F_N$. This range is dense in $\mathcal F$: if $f\in\mathcal F$ and $\mathbf 1_{[0,n]}(-L)$ denotes the spectral projection of $-L$ on $[0,n]$, then $f_n=\mathbf 1_{[0,n]}(-L)f$ converges to $f$ in $\mathcal F$, and $f_n=P_t\bigl(e^{-tL}\mathbf 1_{[0,n]}(-L)f\bigr)$. Therefore $\mathcal F_N=\mathcal F$ for every $\mu$-null Borel set $N$.
\end{remark}

We shall use the following classical estimate.

\begin{lemma}[Davies--Gaffney estimate]\label{lem:Davies-Gaffney}
Suppose that Assumption~\ref{ass:analytic} holds. For all Borel sets $E,F\subset X$ and $s>0$,
\begin{equation*}
 \|\mathbf1_E P_s \mathbf1_F\|_{2\to2}\le \exp\left(-\frac{d(E,F)^2}{4s}\right).
\end{equation*}
In particular, if $E$ and $F$ have finite measure, then
\begin{equation}\label{eq:ana-Davies-Gaffney}
 \int_E\int_Fp_s(z,w)\,d\mu(w)\,d\mu(z)
 \le \sqrt{\mu(E)\mu(F)}\,\exp\left(-\frac{d(E,F)^2}{4s}\right).
\end{equation}
\end{lemma}

\begin{proof}
This is the exponential weight argument of~\cite[Theorem~1.8]{Sturm95}. We may assume that $E$ and $F$ are nonempty. The function $h=\min\{d(\cdot,F),d(E,F)\}$ is bounded and $1$-Lipschitz, so that $\Gamma(h)\le1$ by Lemma~\ref{lem:Lipschitz-calculus}\textup{(a)}. Let $f\in L^2(X,\mu)$ vanish outside $F$, let $v=P_sf$ and $\lambda\ge0$. By Lemma~\ref{lem:Lipschitz-calculus}\textup{(b)}, $e^{\lambda h}v$ and $e^{2\lambda h}v$ belong to $\mathcal F$, and the product rule gives
\begin{equation*}
 \tfrac12\,\partial_s\|e^{\lambda h}v\|_2^2=-\mathcal E(e^{2\lambda h}v,v)
 =-\mathcal E(e^{\lambda h}v,e^{\lambda h}v)
    +\lambda^2\int_X e^{2\lambda h}v^2\,\Gamma(h)\,d\mu
 \le\lambda^2\,\|e^{\lambda h}v\|_2^2\,.
\end{equation*}
Since $h=0$ on $F$ and $h=d(E,F)$ on $E$, integration gives $\|\mathbf1_E P_s f\|_2\le e^{\lambda^2s-\lambda d(E,F)}\|f\|_2$. The choice $\lambda=d(E,F)/(2s)$ proves the first assertion. For the second one, write the double integral as $\langle\mathbf 1_E,P_s\mathbf 1_F\rangle$ and apply the Cauchy--Schwarz inequality.
\end{proof}

Finally, part~\textup{(c)} of Assumption~\ref{ass:analytic} follows from parts~\textup{(a)} and~\textup{(b)} under a local volume doubling and a local Poincar\'e inequality. The conditions~\eqref{eq:iii-doubling} and~\eqref{eq:P-R0} of Section~\ref{sec:intro-characterization} involve only $d$, $\mu$ and $\Gamma$, and part~\textup{(c)} is not assumed in the following lemma.

\begin{lemma}\label{lem:kernel-from-VD-PI}
Suppose that parts~\textup{(a)} and~\textup{(b)} of Assumption~\ref{ass:analytic} hold and that, for some $0<R_0\le\infty$ and some constant $C\ge1$, the volume doubling~\eqref{eq:iii-doubling} and the $(2,2)$-Poincar\'e inequality~\eqref{eq:P-R0} hold. Then the semigroup $P_t$ admits a heat kernel which satisfies part~\textup{(c)} of Assumption~\ref{ass:analytic}.
\end{lemma}

\begin{proof}
Local volume doubling and the local $(2,2)$-Poincar\'e inequality imply that the semigroup has a continuous heat kernel, which satisfies the parabolic Harnack inequality and a near-diagonal lower bound~\cite[Theorem~2.7]{HSC01}, \cite[Theorem~3.5]{Sturm96}. The space $(X,d)$ is geodesic, by Section~\ref{sec:intrinsic}, which uses only parts~\textup{(a)} and~\textup{(b)}. Chaining the lower bound along a geodesic shows that the kernel is positive at all points and all positive times.
\end{proof}

\subsection{Gradients of kernel integrals}\label{sec:kernel-integrals}

We shall differentiate $P_tg(z)=\int_Xp_t(z,y)g(y)\,d\mu(y)$ under the integral sign. This requires a version of the energy density of the kernel which is measurable in both variables.

\begin{lemma}\label{lem:kernel-gradient}
Fix $t>0$.
\begin{enumerate}
\item[\textup{(a)}] There is a Borel function $G_t\ge0$ on $X\times X$ such that, for almost every $y\in X$, the function $G_t(\cdot,y)$ is a version of $\sqrt{\Gamma(p_t(\cdot,y))}$. It is unique up to a $\mu\otimes\mu$-null set. We write $\sqrt{\Gamma_z(p_t(z,y))}=G_t(z,y)$.
\item[\textup{(b)}] If $g$ is a bounded Borel function with compact support, then
\begin{equation}\label{eq:kernel-gradient}
\sqrt{\Gamma(P_tg)}(z)\le\int_X |g(y)|\sqrt{\Gamma_z(p_t(z,y))}\,d\mu(y)
\end{equation}
for almost every $z\in X$.
\item[\textup{(c)}] Let $g$ be a bounded Borel function and let $U$ be a relatively compact open set. Suppose that there is $F\in L^1(X,\mu)$ such that
\begin{equation}\label{eq:kernel-gradient-hyp}
|g(y)|\sqrt{\Gamma_z(p_t(z,y))}\le F(y)
\quad\text{for }\mu\otimes\mu\text{-almost every }(z,y)\in U\times X\,.
\end{equation}
Then $P_tg\in\mathcal F_{\rm loc}(U)$, and~\eqref{eq:kernel-gradient} holds for almost every $z\in U$.
\end{enumerate}
\end{lemma}

\begin{proof}
\textup{(a)} and \textup{(b)}. Let $K$ be a compact set and let $g$ be a bounded Borel function supported in $K$. For $n\ge1$, let $K=\bigcup_iK_{n,i}$ be a finite partition into Borel sets of diameter at most $1/n$, choose $y_{n,i}\in K_{n,i}$, and consider the Riemann sums
\begin{equation}\label{eq:Riemann-sums}
S_ng=\sum_i\left(\int_{K_{n,i}}g\,d\mu\right)p_t(y_{n,i},\cdot)\in\mathcal F\,.
\end{equation}
By Lemma~\ref{lem:kernel-L2}\textup{(a)}, the map $y\mapsto p_t(y,\cdot)$ is uniformly continuous from $K$ into $\mathcal F$. Hence $(S_ng)$ is a Cauchy sequence in $\mathcal F$. Its limit is $P_tg$, since $\langle S_ng,\phi\rangle\to\int_Kg\,P_t\phi\,d\mu=\langle P_tg,\phi\rangle$ for every $\phi\in L^2(X,\mu)$. Fix Borel versions of the functions $\sqrt{\Gamma(p_t(\cdot,y_{n,i}))}$ and put
\begin{equation*}
G^{(n)}(z,y)=\sum_i\mathbf 1_{K_{n,i}}(y)\sqrt{\Gamma(p_t(\cdot,y_{n,i}))}(z)\,,\qquad(z,y)\in X\times K\,.
\end{equation*}
By the second inequality in~\eqref{eq:Gamma-calculus}, for $y\in K_{n,i}\cap K_{m,j}$,
\begin{equation*}
\int_X\bigl|G^{(n)}(z,y)-G^{(m)}(z,y)\bigr|^2\,d\mu(z)\le\mathcal E\bigl(p_t(\cdot,y_{n,i})-p_t(\cdot,y_{m,j}),\,p_t(\cdot,y_{n,i})-p_t(\cdot,y_{m,j})\bigr)\,,
\end{equation*}
which tends to zero uniformly in $y\in K$ as $n,m\to\infty$, by the uniform continuity of $y\mapsto p_t(\cdot,y)$ from $K$ into $\mathcal F$. Hence $(G^{(n)})$ converges in $L^2(X\times K,\mu\otimes\mu)$ to a function $G$. The same estimate shows that $G^{(n)}(\cdot,y)\to\sqrt{\Gamma(p_t(\cdot,y))}$ in $L^2(X,\mu)$ for every $y\in K$. By Fubini's theorem, $G(\cdot,y)$ is therefore a version of $\sqrt{\Gamma(p_t(\cdot,y))}$ for almost every $y\in K$. An exhaustion of $X$ by compact sets gives~\textup{(a)}.

The third inequality in~\eqref{eq:Gamma-calculus} gives, almost everywhere in $z$,
\begin{equation*}
\sqrt{\Gamma(S_ng)}(z)\le\sum_i\left|\int_{K_{n,i}}g\,d\mu\right|\sqrt{\Gamma(p_t(\cdot,y_{n,i}))}(z)\le\int_K|g(y)|\,G^{(n)}(z,y)\,d\mu(y)\,.
\end{equation*}
As $n\to\infty$, the left-hand side converges to $\sqrt{\Gamma(P_tg)}$ in $L^2(X,\mu)$. By the Cauchy--Schwarz inequality in the variable $y$, the right-hand side converges in $L^2(X,\mu)$ to $\int_K|g(y)|\,G(z,y)\,d\mu(y)$. This proves~\eqref{eq:kernel-gradient}.

\textup{(c)} Let $K_n$ be an increasing sequence of compact sets whose union is $X$, and put $g_n=g\,\mathbf 1_{K_n}$. Then $|P_tg_n|\le\|g\|_\infty$ and $P_tg_n\to P_tg$ pointwise, hence in $L^2(U,\mu)$. For $m<n$, we apply~\textup{(b)} to $g_n-g_m$ and use~\eqref{eq:kernel-gradient-hyp}: for almost every $z\in U$,
\begin{equation*}
\sqrt{\Gamma(P_tg_n-P_tg_m)}(z)\le\int_{X\setminus K_m}|g(y)|\sqrt{\Gamma_z(p_t(z,y))}\,d\mu(y)\le\int_{X\setminus K_m}F\,d\mu\,.
\end{equation*}
The right-hand side tends to zero as $m\to\infty$. Let $O$ be an open set with $\overline O\subset U$, and let $\chi$ be a Lipschitz function with compact support in $U$ such that $0\le\chi\le1$ and $\chi=1$ on $O$. By~\eqref{eq:Minkowski},
\begin{equation*}
\mathcal E\bigl(\chi(P_tg_n-P_tg_m),\chi(P_tg_n-P_tg_m)\bigr)^{1/2}\le\bigl\|\sqrt{\Gamma(P_tg_n-P_tg_m)}\bigr\|_{L^2(U)}+\operatorname{Lip}(\chi)\,\|P_tg_n-P_tg_m\|_{L^2(U)}\,.
\end{equation*}
Hence $\chi P_tg_n$ converges in $\mathcal F$, and its limit is $\chi P_tg$. Thus $P_tg\in\mathcal F_{\rm loc}(U)$ and $\sqrt{\Gamma(P_tg_n)}\to\sqrt{\Gamma(P_tg)}$ in $L^2(O,\mu)$. Since the right-hand side of~\eqref{eq:kernel-gradient} for $g_n$ increases to its value for $g$, the inequality~\eqref{eq:kernel-gradient} holds almost everywhere on $O$. The set $U$ is a countable union of such sets $O$.
\end{proof}

\subsection{Solutions of the heat equation}\label{sec:solutions}

\begin{definition}\label{def:weak-solution}
Let $I\subset\mathbb R$ be an open interval and let $U\subset X$ be open. A \emph{solution} of the heat equation on $I\times U$ is a measurable function $u$ on $I\times U$ with the following two properties.
\begin{enumerate}
\item[\textup{(a)}] For every compact interval $J\subset I$ and every relatively compact open set $O$ with $\overline O\subset U$, the function $u$ agrees almost everywhere on $J\times O$ with an element of $L^2(J;\mathcal F)$.
\item[\textup{(b)}] For every $\zeta\in C_c^\infty(I)$ and every $\phi\in\mathcal F$ with compact support in $U$,
\begin{equation*}
 \int_I\zeta'(s)\int_U u(s,z)\phi(z)\,d\mu(z)\,ds
 =\int_I\zeta(s)\,\mathcal E(u(s),\phi)\,ds\,.
\end{equation*}
\end{enumerate}
\end{definition}

In~\textup{(b)}, $\mathcal E(u(s),\phi)$ is computed with any element of $\mathcal F$ which agrees with $u(s)$ on a neighborhood of the support of $\phi$; by strong locality the value does not depend on this choice. By density, \textup{(b)} extends to the test functions of the usual local weak formulation. Moreover, on a smaller cylinder $J\times O$, multiplying $u$ by a spatial cutoff function with bounded energy density gives a function whose time derivative belongs to $L^2(J;\mathcal F^*)$, by the product rule and the Cauchy--Schwarz inequality. Thus solutions in the sense of Definition~\ref{def:weak-solution} are the local weak solutions of~\cite[Section~2]{ESC14}. For every $x\in X$, the function $(t,y)\mapsto p_t(x,y)$ is a solution on $(0,\infty)\times X$, by Lemma~\ref{lem:kernel-L2}.

\subsection{The space-time Harnack inequality}\label{sec:Harnack}

The following lemma gives the equivalence between the differential inequality and the space-time Harnack inequality. For the Legendre-duality argument in the smooth setting, see~\cite[Theorem~4.6 and Remark~4.7]{BBG17}. Here the link is the intrinsic distance. A bound $\Gamma(f)\le q$ with a continuous function $q$ is a bound $\sqrt q$ for the slope of $f$ (Lemma~\ref{lem:Lipschitz-calculus}\textup{(c)}). Applied to the functions $\log u(r,\cdot)$, $s\le r\le t$, it is integrated along a geodesic from $x$ to $y$ which is traversed at constant speed during the time interval $[s,t]$. Conversely, the Harnack inequality between two nearby points, at two times whose difference is proportional to their distance, bounds the Lipschitz constant of $\log u(t,\cdot)$ near each point, and Lemma~\ref{lem:Lipschitz-calculus}\textup{(a)} returns to the energy density.

\begin{lemma}\label{lem:Harnack-form}
Let $A>0$, $\Lambda\ge0$ and $\delta\ge1$. Let $I\subset(0,\infty)$ be an open interval, and let $u>0$ be a function on $I\times X$ such that $f=\log u$ and $\partial_tf$ are jointly continuous. The following two conditions are equivalent.
\begin{enumerate}
\item[\textup{(1)}] For every $t\in I$, the function $f(t,\cdot)$ belongs to $\mathcal F_{\rm loc}$ and
\begin{equation}\label{eq:slice-LY}
\Gamma(f(t,\cdot))\le\delta\,\partial_tf(t,\cdot)+\Lambda+\frac At\qquad\mu\text{-almost everywhere}\,.
\end{equation}
\item[\textup{(2)}] For all $s<t$ in $I$ and all $x,y\in X$,
\begin{equation}\label{eq:ana-Harnack}
u(s,x)\le u(t,y)\left(\frac ts\right)^{A/\delta}
\exp\left(\frac{\Lambda(t-s)}\delta+\frac{\delta\,d(x,y)^2}{4(t-s)}\right)\,.
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
Put $q(t,x)=\delta\,\partial_tf(t,x)+\Lambda+A/t$. This function is continuous on $I\times X$.

\emph{\textup{(1)} implies \textup{(2)}.} As in~\eqref{eq:q-nonnegative}, the inequality~\eqref{eq:slice-LY} implies that $q\ge0$ everywhere. Fix $s<t$ in $I$ and $x,y\in X$, and let $\gamma:[s,t]\to X$ be a geodesic from $x$ to $y$ with constant speed $v=d(x,y)/(t-s)$. Let $M$ be the maximum of $\sqrt q$ on the compact set $[s,t]\times\gamma([s,t])$. By Lemma~\ref{lem:Lipschitz-calculus}\textup{(c)}, for every $r\in[s,t]$ the continuous function $a\mapsto f(r,\gamma(a))$ satisfies
\begin{equation}\label{eq:slope-along-geodesic}
\limsup_{a'\to a}\frac{|f(r,\gamma(a'))-f(r,\gamma(a))|}{|a'-a|}\le v\sqrt{q(r,\gamma(a))}\le vM\,,\qquad a\in[s,t]\,,
\end{equation}
and it is therefore Lipschitz with constant $vM$. Since $\partial_tf$ is bounded on $[s,t]\times\gamma([s,t])$, the function $\varphi(r)=f(r,\gamma(r))$ is Lipschitz on $[s,t]$. Let $r$ be a point at which $\varphi$ is differentiable, and write
\begin{equation*}
\varphi(r')-\varphi(r)=\bigl[f(r',\gamma(r'))-f(r,\gamma(r'))\bigr]+\bigl[f(r,\gamma(r'))-f(r,\gamma(r))\bigr]\,.
\end{equation*}
As $r'\downarrow r$, the first bracket divided by $r'-r$ tends to $\partial_tf(r,\gamma(r))$, by the joint continuity of $\partial_tf$. The second bracket divided by $r'-r$ is bounded from below, in the limit, by $-v\sqrt{q(r,\gamma(r))}$, by~\eqref{eq:slope-along-geodesic}. Since $\partial_tf=(q-\Lambda-A/r)/\delta$ and $q/\delta-v\sqrt q\ge-\delta v^2/4$,
\begin{equation*}
\varphi'(r)\ge\partial_tf(r,\gamma(r))-v\sqrt{q(r,\gamma(r))}
\ge-\frac{\Lambda+A/r}{\delta}-\frac{\delta}{4}\,v^2\,.
\end{equation*}
Integrating from $s$ to $t$ gives $f(t,y)-f(s,x)\ge-\Lambda(t-s)/\delta-(A/\delta)\log(t/s)-\delta\,d(x,y)^2/(4(t-s))$, which is~\eqref{eq:ana-Harnack}.

\emph{\textup{(2)} implies \textup{(1)}.} Fix $t\in I$. Taking $x=y$ and the times $t<t+h$ in~\eqref{eq:ana-Harnack}, then taking logarithms, dividing by $h$ and letting $h\downarrow0$, we get $q(t,x)\ge0$ for every $x\in X$. Fix $x\in X$, $\varepsilon>0$ and $k>0$. By continuity, there are $\rho>0$ and $\tau>0$ such that $q\le q(t,x)+\varepsilon$ on $[t,t+\tau]\times B(x,\rho)$. Let $y,z$ be distinct points of $B(x,\rho)$ with $h=k\,d(y,z)\le\tau$. The logarithm of~\eqref{eq:ana-Harnack} between $(t,y)$ and $(t+h,z)$, together with $f(t+h,z)-f(t,z)=\int_t^{t+h}\partial_rf(r,z)\,dr$, gives
\begin{equation*}
f(t,y)-f(t,z)\le\frac1\delta\int_t^{t+h}q(r,z)\,dr+\frac{\delta\,d(y,z)^2}{4h}
\le\left(\frac{k\,(q(t,x)+\varepsilon)}{\delta}+\frac{\delta}{4k}\right)d(y,z)\,.
\end{equation*}
With $k=\delta/(2\sqrt{q(t,x)+\varepsilon})$, and after exchanging $y$ and $z$, we conclude that $f(t,\cdot)$ is Lipschitz with constant $\sqrt{q(t,x)+\varepsilon}$ on a ball centered at $x$. We may choose this ball so small that $q(t,\cdot)\ge q(t,x)-\varepsilon$ on it. By Lemma~\ref{lem:Lipschitz-calculus}\textup{(a)}, $f(t,\cdot)$ belongs to the local form domain of this ball, and there
\begin{equation*}
\Gamma(f(t,\cdot))\le q(t,x)+\varepsilon\le q(t,\cdot)+2\varepsilon\qquad\text{almost everywhere}\,.
\end{equation*}
Countably many such balls cover $X$. Hence $f(t,\cdot)\in\mathcal F_{\rm loc}$ and $\Gamma(f(t,\cdot))\le q(t,\cdot)+2\varepsilon$ almost everywhere on $X$. Letting $\varepsilon\downarrow0$ gives~\eqref{eq:slice-LY}.
\end{proof}

By Lemma~\ref{lem:kernel-L2}, Lemma~\ref{lem:Harnack-form} applies to $u(t,y)=p_t(z,y)$ for every $z\in X$, with $I=(0,\infty)$. Together with the symmetry of the kernel, this gives the following statement.

\begin{corollary}\label{cor:kernel-Harnack}
The kernel satisfies $\mathrm{LY}(A,\Lambda,\delta)$ if and only if, for all $x,y,z\in X$,
\begin{equation}\label{eq:kernel-Harnack}
p_s(x,z)\le p_t(y,z)\left(\frac ts\right)^{A/\delta}
\exp\left(\frac{\Lambda(t-s)}\delta+\frac{\delta\,d(x,y)^2}{4(t-s)}\right)\,,\qquad 0<s<t\,.
\end{equation}
By symmetry, the same inequality holds with the roles of the two variables of the kernel exchanged.
\end{corollary}

\begin{remark}\label{rem:Harnack-solutions}
Lemma~\ref{lem:Harnack-form} also applies to a positive solution $u$ on $I\times X$, provided that $u$ and its distributional time derivative have jointly continuous versions. Indeed, testing the weak equation against functions $\phi\in\mathcal F\cap C_c(X)$ shows that the continuous version of $u$ is continuously differentiable in time at every point, since $\mu$ has full support.
\end{remark}

\begin{remark}\label{rem:small-times}
It suffices to verify the kernel inequality for small times: if~\eqref{eq:ana-LY} holds for $0<t<t_0$, then $\mathrm{LY}(A,\Lambda+A/t_0,\delta)$ holds. Indeed, by Lemma~\ref{lem:Harnack-form} on the interval $(0,t_0)$, the inequality~\eqref{eq:kernel-Harnack} holds for $0<s<t<t_0$. Fix $a>0$ and $x\in X$, and integrate this inequality, written in the second variable of the kernel, against $p_a(x,z)\,d\mu(z)$. By the semigroup identity, the function $u(s,y)=p_{a+s}(x,y)$ satisfies~\eqref{eq:ana-Harnack} for $0<s<t<t_0$. Lemma~\ref{lem:Harnack-form} then gives
\begin{equation*}
\Gamma_y(\log p_{a+s}(x,y))\le\delta\,\partial_t\log p_{a+s}(x,y)+\Lambda+\frac As\qquad\text{for almost every }y\,,\quad0<s<t_0\,.
\end{equation*}
For a fixed time $t\ge t_0$, take $a=t-s$ and let $s\uparrow t_0$.
\end{remark}

\begin{lemma}\label{lem:LY-delta-lower-bound}
Suppose that Assumption~\ref{ass:analytic} holds and that $X$ contains at least two points. Let $A,\Lambda\ge0$, $T>0$ and $\delta\in\mathbb R$. If, for every $z\in X$ and every $0<t<T$,
\begin{equation*}
 \Gamma_x(\log p_t(z,x))
 \le \delta\,\partial_t\log p_t(z,x)+\Lambda+\frac At\qquad\text{for $\mu$-almost every }x\,,
\end{equation*}
then $\delta\ge1$.
\end{lemma}

\begin{proof}
Suppose that $\delta<1$. Choose $a>1$ sufficiently close to $1$ that $b=1-a\delta>0$. We first show that, uniformly in $x,y,z\in X$ and all sufficiently small $t>0$,
\begin{equation}\label{eq:LY-delta-comparison}
 p_{bt}(z,x)\le C\exp\left(\frac{d(x,y)^2}{4at}\right)p_t(z,y)\,.
\end{equation}
Fix $z$ and write $f(s,w)=\log p_s(z,w)$ and $q=\delta\,\partial_s f+\Lambda+A/s$. By Lemma~\ref{lem:kernel-L2}, $q$ is continuous. The inequality, the continuity of $q$ and the full support of $\mu$ give $q\ge0$ everywhere, and Lemma~\ref{lem:Lipschitz-calculus}\textup{(c)} bounds the spatial slope of $f$ by $\sqrt q$. Let $\gamma:[0,1]\to X$ be a constant-speed geodesic from $x$ to $y$, and put $\tau(r)=bt+(1-b)tr$. As in the proof of Lemma~\ref{lem:Harnack-form}, the composition $r\mapsto f(\tau(r),\gamma(r))$ is absolutely continuous. Since $\tau'=a\delta t$, its derivative satisfies, almost everywhere,
\begin{align*}
 \frac{d}{dr}f(\tau(r),\gamma(r))
 &\ge at\left(q-\Lambda-\frac A{\tau(r)}\right)-d(x,y)\sqrt q\\
 &\ge -\frac{d(x,y)^2}{4at}-at\left(\Lambda+\frac A{\tau(r)}\right),
\end{align*}
where $q$ is evaluated at $(\tau(r),\gamma(r))$. Since $\tau(r)\ge t\min\{1,b\}$, integration gives~\eqref{eq:LY-delta-comparison} with $C=\exp(a\Lambda+aA/\min\{1,b\})$ for $0<t<\min\{1,T/\max\{1,b\}\}$.

Choose two points at distance $D>0$ and let $E,F$ be balls of radius $\varepsilon$ about them. Take $0<2\varepsilon<D$ so small that $(D+2\varepsilon)^2<a(D-2\varepsilon)^2$. Integrate~\eqref{eq:LY-delta-comparison} in $z\in E$ and average over $x\in E$ and $y\in F$. By symmetry and the Davies--Gaffney estimate~\eqref{eq:ana-Davies-Gaffney}, due in this setting to Sturm~\cite[Theorem~1.8]{Sturm95}, we obtain
\begin{equation*}
 \frac{\langle\mathbf1_E,P_{bt}\mathbf1_E\rangle}{\mu(E)}
 \le C\sqrt{\frac{\mu(E)}{\mu(F)}}\,
 \exp\left(\frac{(D+2\varepsilon)^2/a-(D-2\varepsilon)^2}{4t}\right)\,.
\end{equation*}
As $t\downarrow0$, the left-hand side tends to $1$ by strong continuity on $L^2(X,\mu)$, while the right-hand side tends to $0$.
\end{proof}

\section{Volume growth, Gaussian bounds and Poincar\'e inequalities}\label{sec:consequences}

Throughout this section, Assumption~\ref{ass:analytic} holds and we assume that the kernel satisfies $\mathrm{LY}(A,\Lambda,\delta)$. The constants $c$ and $C$ depend only on $A$ and $\delta$. We prove parts~\textup{(a)}--\textup{(d)} of Theorem~\ref{thm:geometry} in this order. Each part uses the preceding ones.
%
%
\subsection{Integrated gradient estimates}\label{sec:Fisher}

With $q_t$ defined by~\eqref{eq:q-def}, which is nonnegative by~\eqref{eq:q-nonnegative}, we set
\begin{equation}\label{eq:H-def}
 H_t(x,y)=p_t(x,y)\sqrt{q_t(x,y)}=\Bigl[p_t(x,y)\Bigl\{\delta\,\partial_t p_t(x,y)
                +\Bigl(\Lambda+\frac At\Bigr)p_t(x,y)\Bigr\}\Bigr]^{1/2}.
\end{equation}
The function $H_t(x,y)$ is jointly continuous in $(t,x,y)$ and symmetric in $(x,y)$. By the chain rule, the Li--Yau heat kernel inequality~\eqref{eq:ana-LY} reads $\Gamma_y(p_t(x,y))\le p_t(x,y)^2\,q_t(x,y)$, that is, for every $t>0$ and $x\in X$,
\begin{equation}\label{eq:gradient-H}
 \sqrt{\Gamma_y(p_t(x,y))}\le H_t(x,y)\qquad\text{for $\mu$-almost every $y$.}
\end{equation}
Thus the continuous function $H_t$ dominates the gradient of the kernel. The following integrated estimate uses an idea from~\cite[Proposition~2.2]{BK14}.

\begin{lemma}\label{lem:ana-gradients}
For every $t>0$,
\begin{equation}\label{eq:ana-Fisher}
 \sup_{x\in X}\int_X\frac{\Gamma_y(p_t(x,y))}{p_t(x,y)}\,d\mu(y)
 \le \sup_{x\in X}\int_X\frac{H_t(x,y)^2}{p_t(x,y)}\,d\mu(y)
 \le \Lambda+\frac At\,,
\end{equation}
and
\begin{equation}\label{eq:ana-L1-gradient}
 \sup_{x\in X}\int_X H_t(x,y)\,d\mu(y)\le \sqrt{\Lambda+\frac At}\,.
\end{equation}
Consequently, for every $T>0$, the symmetric kernel
\begin{equation}\label{eq:ana-K}
 K_T(x,y)=\int_0^T H_t(x,y)\,dt
\end{equation}
satisfies
\begin{equation}\label{eq:ana-K-bounds}
 \sup_{x\in X}\int_X K_T(x,y)\,d\mu(y)
 =\sup_{y\in X}\int_X K_T(x,y)\,d\mu(x)\le\sqrt\Lambda\,T+2\sqrt{AT}\,.
\end{equation}
\end{lemma}

\begin{proof}
The first inequality in~\eqref{eq:ana-Fisher} follows from~\eqref{eq:gradient-H}. Put $w(t)=e^{\Lambda t/\delta}\,t^{A/\delta}$. Since $\delta w'/w=\Lambda+A/t$, the definition~\eqref{eq:H-def} of $H_t$ gives
\begin{equation*}
\partial_t\bigl(w(t)\,p_t(x,y)\bigr)=\frac{w(t)}\delta\,\frac{H_t(x,y)^2}{p_t(x,y)}\ge0\,.
\end{equation*}
Fix $x$ and $t$. For $\varepsilon>0$ the difference quotients $[w(t+\varepsilon)p_{t+\varepsilon}(x,y)-w(t)p_t(x,y)]/\varepsilon$ are nonnegative and converge to the left-hand side as $\varepsilon\downarrow0$. By Fatou's lemma and~\eqref{eq:mass},
\begin{equation*}
 \frac{w(t)}{\delta}\int_X\frac{H_t(x,y)^2}{p_t(x,y)}\,d\mu(y)
 \le \liminf_{\varepsilon\downarrow0}\frac{w(t+\varepsilon)\,m_x(t+\varepsilon)-w(t)\,m_x(t)}\varepsilon
 \le w'(t)\,m_x(t)\le w'(t)\,.
\end{equation*}
This proves~\eqref{eq:ana-Fisher}. The Cauchy--Schwarz inequality and $m_x(t)\le1$ then give~\eqref{eq:ana-L1-gradient}. Finally, $\int_0^T\sqrt{\Lambda+A/t}\,dt\le\sqrt\Lambda\,T+2\sqrt{AT}$, and~\eqref{eq:ana-K-bounds} follows from~\eqref{eq:ana-L1-gradient} and the symmetry of $H_t$.
\end{proof}

\begin{corollary}\label{cor:SD-LY}
For every bounded Borel function $g$ with compact support and every $t>0$,
\begin{equation}\label{eq:smoothing}
 \bigl\|\sqrt{\Gamma(P_tg)}\bigr\|_\infty\le\sqrt{\Lambda+\frac At}\;\|g\|_\infty\,.
\end{equation}
\end{corollary}

\begin{proof}
By~\eqref{eq:gradient-H} and Fubini's theorem, $\sqrt{\Gamma_z(p_t(z,y))}\le H_t(z,y)$ for $\mu\otimes\mu$-almost every $(z,y)$. Hence Lemma~\ref{lem:kernel-gradient}\textup{(b)} and~\eqref{eq:ana-L1-gradient} give, for almost every $z$,
\begin{equation*}
 \sqrt{\Gamma(P_tg)}(z)\le\int_X|g(y)|\,H_t(z,y)\,d\mu(y)
 \le \sqrt{\Lambda+\frac At}\;\|g\|_\infty\,.\qedhere
\end{equation*}
\end{proof}

We then use the integration by parts argument for semigroup Poincar\'e estimates as in~\cite[Proposition~2.3]{BK14}.

\begin{lemma}\label{lem:first-variation}
\begin{enumerate}
\item[\textup{(a)}] For every $h\in C_c(X)$, $P_th\to h$ uniformly on $X$ as $t\downarrow0$.
\item[\textup{(b)}] For $h\in\mathcal F\cap C_c(X)$, $T>0$ and every $x\in X$,
\begin{equation}\label{eq:first-variation}
 |P_Th(x)-h(x)|\le\int_X K_T(x,z)\sqrt{\Gamma(h)(z)}\,d\mu(z)\,.
\end{equation}
\item[\textup{(c)}] For $h\in\mathcal F$ and $T>0$, the inequality~\eqref{eq:first-variation} holds for almost every $x\in X$, for any measurable version of $h$.
\end{enumerate}
The right-hand side of~\eqref{eq:first-variation} may be infinite.
\end{lemma}

\begin{proof}
Let $h\in\mathcal F$ and $x\in X$. By Lemma~\ref{lem:kernel-L2}, the function $s\mapsto P_sh(x)=\langle p_s(x,\cdot),h\rangle$ is differentiable on $(0,\infty)$, and by~\eqref{eq:IBP}, \eqref{eq:Gamma-calculus} and~\eqref{eq:gradient-H},
\begin{equation*}
 \Bigl|\frac{d}{ds}P_s h(x)\Bigr|=\bigl|\langle Lp_s(x,\cdot),h\rangle\bigr|
 =\Bigl|\int_X\Gamma(p_s(x,\cdot),h)\,d\mu\Bigr|\le\int_X H_s(x,z)\sqrt{\Gamma(h)(z)}\,d\mu(z)\,.
\end{equation*}
Integrating in $s$, we obtain, for $0<s<T$,
\begin{equation}\label{eq:first-variation-s}
 |P_Th(x)-P_sh(x)|\le\int_s^T\!\!\int_X H_r(x,z)\sqrt{\Gamma(h)(z)}\,d\mu(z)\,dr\le\int_X K_T(x,z)\sqrt{\Gamma(h)(z)}\,d\mu(z)\,.
\end{equation}

\textup{(a)} Suppose first that $h$ is Lipschitz with compact support. Then $\sqrt{\Gamma(h)}\le\operatorname{Lip}(h)$ by Lemma~\ref{lem:Lipschitz-calculus}\textup{(a)}, and the first inequality in~\eqref{eq:first-variation-s}, together with~\eqref{eq:ana-L1-gradient}, gives
\begin{equation*}
 \|P_T h-P_s h\|_\infty\le\operatorname{Lip}(h)\bigl(\sqrt\Lambda\,(T-s)+2\sqrt A\,(\sqrt T-\sqrt s)\bigr)\,,\qquad0<s<T\,.
\end{equation*}
Hence the continuous functions $P_sh$ converge uniformly as $s\downarrow0$. Their limit is continuous, and it equals $h$ almost everywhere, by the strong continuity of the semigroup in $L^2(X,\mu)$. Since $\mu$ has full support, the limit is $h$. For a general $h\in C_c(X)$ and $\varepsilon>0$, there is a Lipschitz function $h_\varepsilon$ with compact support such that $\|h-h_\varepsilon\|_\infty\le\varepsilon$. Since $\|P_s\|_{\infty\to\infty}\le1$ by~\eqref{eq:mass}, we get $\limsup_{s\downarrow0}\|P_sh-h\|_\infty\le2\varepsilon$.

\textup{(b)} Let $s\downarrow0$ in~\eqref{eq:first-variation-s} and use~\textup{(a)}.

\textup{(c)} By the strong continuity of the semigroup, there is a sequence $s_j\downarrow0$ such that $P_{s_j}h\to h$ almost everywhere. Let $s=s_j\to0$ in~\eqref{eq:first-variation-s} at each point of convergence.
\end{proof}

\subsection{Conservativity, first moments and volume growth}\label{sec:volume}

\begin{proposition}\label{prop:ana-moment}
The semigroup is conservative: $P_t1=1$ for every $t>0$. Moreover, for all $x\in X$ and $t>0$,
\begin{equation}\label{eq:ana-moment}
 \int_X d(x,z)\,p_t(x,z)\,d\mu(z)\le\sqrt\Lambda\,t+2\sqrt{At}\,.
\end{equation}
\end{proposition}

\begin{proof}
Recall the notation $m_x(t)$ from \eqref{eq:mass}. For $R>0$, the function $h(z)=(R-d(x,z))_+$ is $1$-Lipschitz, and it has compact support because $(X,d)$ is proper. Hence $h\in\mathcal F\cap C_c(X)$ and $\sqrt{\Gamma(h)}\le1$. Since $R-h=\min\{R,d(x,\cdot)\}$, the inequalities~\eqref{eq:first-variation} and~\eqref{eq:ana-K-bounds} give
\begin{equation*}
 R\,(1-m_x(t))+\int_X\min\{R,d(x,z)\}\,p_t(x,z)\,d\mu(z)
 =h(x)-P_th(x)\le\sqrt\Lambda\,t+2\sqrt{At}\,.
\end{equation*}
Both terms on the left-hand side are nonnegative. Letting $R\to\infty$ in the first one gives $m_x(t)=1$. Letting $R\to\infty$ in the second one gives~\eqref{eq:ana-moment}, by monotone convergence.
\end{proof}

This proves Theorem~\ref{thm:geometry}\textup{(a)}. The moment bound~\eqref{eq:ana-moment} shows that the heat kernel measure $p_t(x,\cdot)\,\mu$ keeps half of its mass in $B(x,r)$ up to a time of order $r^2$. This gives a lower bound for the kernel on the diagonal.

\begin{lemma}\label{lem:on-diagonal}
Choose $0<\theta_A\le1/4$, depending only on $A$, such that $\theta_A+2\sqrt{A\theta_A}\le1/2$, and for $r>0$ put
\begin{equation}\label{eq:retention-time}
 t_r=\frac{\theta_A\,r^2}{1+\sqrt\Lambda\,r}\,.
\end{equation}
Then, for every $x\in X$,
\begin{equation}\label{eq:ana-on-diagonal}
 \int_{B(x,r)}p_{t_r}(x,z)\,d\mu(z)\ge\frac12\,,\qquad
 p_{2t_r}(x,x)\ge \frac1{4\,V(x,r)}\,.
\end{equation}
\end{lemma}

\begin{proof}
We have $\sqrt\Lambda\,t_r+2\sqrt{At_r}\le\theta_A\,r+2\sqrt{A\theta_A}\,r\le r/2$. By~\eqref{eq:ana-moment} and Markov's inequality, the mass of $p_{t_r}(x,\cdot)\,\mu$ outside $B(x,r)$ is at most $(\sqrt\Lambda\,t_r+2\sqrt{At_r})/r\le1/2$. Since the semigroup is conservative, the first inequality follows. By the symmetry of the kernel, the semigroup identity and the Cauchy--Schwarz inequality,
\begin{equation*}
 p_{2t_r}(x,x)=\int_X p_{t_r}(x,z)^2\,d\mu(z)\ge\frac1{V(x,r)}\left(\int_{B(x,r)}p_{t_r}(x,z)\,d\mu(z)\right)^2\ge\frac1{4\,V(x,r)}\,.\qedhere
\end{equation*}
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:geometry}\textup{(b)}]
We use the Harnack argument of~\cite[Theorem~3.1]{BBG14}. Their on-diagonal lower bound~\cite[Theorem~3.6]{BBG14} uses stochastic completeness and a reverse Harnack inequality. Here it follows from the first moment bound of Proposition~\ref{prop:ana-moment}, which also gives conservativity. Let $0<r\le R$ and $s>0$. The Harnack inequality~\eqref{eq:kernel-Harnack} between $(2t_r,x)$ and $(2t_r+s,y)$ gives, for $y\in B(x,R)$,
\begin{equation*}
p_{2t_r}(x,x)\le p_{2t_r+s}(y,x)\left(1+\frac{s}{2t_r}\right)^{A/\delta}
  \exp\left(\frac{\Lambda s}{\delta}+\frac{\delta R^2}{4s}\right).
\end{equation*}
We integrate over $y\in B(x,R)$, and use~\eqref{eq:mass} and~\eqref{eq:ana-on-diagonal}:
\begin{equation*}
 \frac{V(x,R)}{4\,V(x,r)}\le\left(1+\frac{s}{2t_r}\right)^{A/\delta}
  \exp\left(\frac{\Lambda s}{\delta}+\frac{\delta R^2}{4s}\right).
\end{equation*}
Take $s=\delta R^2/[2(1+\sqrt\Lambda\,R)]$. Then
\begin{equation*}
\frac{\Lambda s}{\delta}+\frac{\delta R^2}{4s}=\sqrt\Lambda\,R+\frac1{2(1+\sqrt\Lambda\,R)}\,,\qquad
\frac{s}{2t_r}=\frac{\delta}{4\theta_A}\,\frac{R^2}{r^2}\,\frac{1+\sqrt\Lambda\,r}{1+\sqrt\Lambda\,R}\le\frac{\delta}{4\theta_A}\Bigl(\frac Rr\Bigr)^2.
\end{equation*}
This proves~\eqref{eq:main-doubling}. Taking the logarithm of~\eqref{eq:main-doubling}, dividing by $R$ and letting $R\to\infty$ gives~\eqref{eq:main-entropy}.
\end{proof}

In particular, for all $x\in X$ and $r>0$,
\begin{equation}\label{eq:ana-doubling}
 V(x,2r)\le C e^{C\sqrt\Lambda\,r}\,V(x,r)\,.
\end{equation}

\subsection{Gaussian heat kernel estimates}\label{sec:Gaussian}

The upper bound combines the Harnack inequality~\eqref{eq:kernel-Harnack} with the Davies--Gaffney estimate of Lemma~\ref{lem:Davies-Gaffney}.

\begin{proof}[Proof of Theorem~\ref{thm:geometry}\textup{(c)}]
\emph{The upper bound.} Let $E=B(x,\sqrt t)$, $F=B(y,\sqrt t)$ and $\eta>0$. For $z\in E$ and $w\in F$, apply~\eqref{eq:kernel-Harnack} in each variable of the kernel, with the time increment $\eta t$ each time. Since $d(x,z)^2<t$ and $d(y,w)^2<t$, this gives
\begin{equation*}
 p_t(x,y)\le (1+2\eta)^{A/\delta}\exp\left(\frac{2\Lambda\eta t}{\delta}+\frac{\delta}{2\eta}\right)
 p_{(1+2\eta)t}(z,w)\,.
\end{equation*}
We average over $(z,w)\in E\times F$ and use~\eqref{eq:ana-Davies-Gaffney}, with $d(E,F)\ge(d(x,y)-2\sqrt t)_+$:
\begin{equation*}
 p_t(x,y)\le\frac{C_\eta\,e^{2\eta\Lambda t/\delta}}{\sqrt{V(x,\sqrt t)V(y,\sqrt t)}}
 \exp\left(-\frac{(d(x,y)-2\sqrt t)_+^2}{4(1+2\eta)t}\right).
\end{equation*}
Given $\varepsilon>0$, choose $0<\eta<\min\{\varepsilon/8,\varepsilon\delta/2\}$. Then $2\eta/\delta<\varepsilon$, and the function $a\mapsto a^2/(4+\varepsilon)-(a-2)_+^2/[4(1+2\eta)]$ is bounded from above on $[0,\infty)$. This proves the upper bound in~\eqref{eq:main-heat-bounds}.

\emph{The lower bound.} Let $s=t_{\sqrt t}=\theta_A\,t/(1+\sqrt{\Lambda t})$, in the notation~\eqref{eq:retention-time}. Then $2s\le t/2$. By~\eqref{eq:ana-on-diagonal} and by~\eqref{eq:kernel-Harnack} between $(2s,x)$ and $(t,y)$,
\begin{align*}
 p_t(x,y)&\ge p_{2s}(x,x)\Bigl(\frac{2s}t\Bigr)^{A/\delta}\exp\left(-\frac{\Lambda t}{\delta}-\frac{\delta\,d(x,y)^2}{2t}\right)\\
 &\ge\frac1{4\,V(x,\sqrt t)}
 \left(\frac{2\theta_A}{1+\sqrt{\Lambda t}}\right)^{A/\delta}
 \exp\left(-\frac{\Lambda t}{\delta}-\frac{\delta\,d(x,y)^2}{2t}\right).
\end{align*}
Since $1+\sqrt a\le2e^a$ for $a\ge0$, the factor raised to the power $A/\delta$ is at least $c\,e^{-C\Lambda t}$. Exchanging $x$ and $y$ and taking the geometric mean of the two bounds gives the lower bound in~\eqref{eq:main-heat-bounds}.
\end{proof}

\subsection{Poincar\'e inequalities}\label{sec:Poincare}

We first prove the $(p,p)$-Poincar\'e inequalities at scales $r\le\Lambda^{-1/2}$, with an enlarged ball on the right hand side. 
\begin{lemma}\label{lem:ana-local-PI}
There are constants $C\ge1$ and $\lambda\ge1$, depending only on $A$ and $\delta$, with the following property. Let $B=B(o,r)$ with $\sqrt\Lambda\,r\le1$, and let $\lambda B=B(o,\lambda r)$. For every $1\le p<\infty$ and every $f$ in the local form domain of a neighborhood of $\overline{\lambda B}$,
\begin{equation}\label{eq:ana-weak-PI}
 \|f-f_B\|_{L^p(B)}\le Cr\,\bigl\|\sqrt{\Gamma(f)}\bigr\|_{L^p(\lambda B)}\,.
\end{equation}
\end{lemma}

\begin{proof}
Set $T=r^2$, so that $\Lambda T\le1$ and $\sqrt\Lambda\,T+2\sqrt{AT}\le(1+2\sqrt A)\,r$.

\emph{Step 1: a common lower bound.} For $x\in B$ and $z\in X$, the Harnack inequality~\eqref{eq:kernel-Harnack} between $(T/2,o)$ and $(T,x)$ gives
\begin{equation}\label{eq:common-lower-bound}
p_T(x,z)\ge m_0\,p_{T/2}(o,z)\,,\qquad m_0=2^{-A/\delta}e^{-(\delta+1/\delta)/2}\,.
\end{equation}
We put $\lambda=1+4(1+2\sqrt A)/m_0$.

\emph{Step 2: a pointwise estimate for bounded $f$.} Suppose that $f$ is bounded, and fix a version of $f$. Let
\begin{equation*}
\chi=\left(1-\frac{d(\cdot,B)}{(\lambda-1)r}\right)_+,
\end{equation*}
which equals $1$ on $B$, vanishes outside $\lambda B$, and is Lipschitz with constant $1/((\lambda-1)r)$. For rational numbers $a<b$, put $\Delta=b-a$ and
\begin{equation*}
 h=\chi\,\min\{\Delta,(f-a)_+\}\quad\text{on }\lambda B\,,\qquad h=0\quad\text{outside }\lambda B\,.
\end{equation*}
Then $h\in\mathcal F$, $0\le h\le\Delta$, and by the product rule and the truncation rule,
\begin{equation}\label{eq:gradient-test}
 \sqrt{\Gamma(h)}\le\mathbf 1_{\lambda B}\sqrt{\Gamma(f)}
                      +\frac{\Delta}{(\lambda-1)r}\qquad\mu\text{-almost everywhere}.
\end{equation}
By Lemma~\ref{lem:first-variation}\textup{(c)}, there is a subset $B'\subset B$ of full measure on which~\eqref{eq:first-variation} holds, at the time $T$, for all these countably many functions $h$. Let $x,y\in B'$ with $f(x)\le a<b\le f(y)$. Then $h(x)=0$ and $h(y)=\Delta$. Since $h\ge0$ and $\Delta-h\ge0$, the lower bound~\eqref{eq:common-lower-bound} and the conservativity of the semigroup give
\begin{equation*}
P_Th(x)+P_T(\Delta-h)(y)\ge m_0\bigl(P_{T/2}h(o)+P_{T/2}(\Delta-h)(o)\bigr)=m_0\,\Delta\,.
\end{equation*}
On the other hand, $P_Th(x)=P_Th(x)-h(x)$ and $P_T(\Delta-h)(y)=h(y)-P_Th(y)$. Hence~\eqref{eq:first-variation}, \eqref{eq:gradient-test} and~\eqref{eq:ana-K-bounds} give
\begin{equation*}
m_0\,\Delta\le\int_{\lambda B}\bigl(K_T(x,z)+K_T(y,z)\bigr)\sqrt{\Gamma(f)(z)}\,d\mu(z)+\frac{2(1+2\sqrt A)\,\Delta}{\lambda-1}\,.
\end{equation*}
By the choice of $\lambda$, the last term is at most $m_0\Delta/2$. If $f(x)<f(y)$, we let $a\downarrow f(x)$ and $b\uparrow f(y)$ through rational numbers. After exchanging $x$ and $y$ if necessary, we obtain, for all $x,y\in B'$,
\begin{equation}\label{eq:pointwise-oscillation}
 |f(x)-f(y)|\le\frac{2}{m_0}\int_{\lambda B}
   \bigl(K_T(x,z)+K_T(y,z)\bigr)\sqrt{\Gamma(f)(z)}\,d\mu(z)\,.
\end{equation}

\emph{Step 3: integration.} By the two bounds~\eqref{eq:ana-K-bounds} and interpolation, the integral operator with kernel $K_T$ has norm at most $(1+2\sqrt A)\,r$ on $L^p(X,\mu)$ for every $1\le p\le\infty$. Let $g=\mathbf 1_{\lambda B}\sqrt{\Gamma(f)}$ and $K_Tg(x)=\int_XK_T(x,z)g(z)\,d\mu(z)$. Averaging~\eqref{eq:pointwise-oscillation} over $y\in B$ gives $|f(x)-f_B|\le(2/m_0)\bigl(K_Tg(x)+(K_Tg)_B\bigr)$ for almost every $x\in B$. Since $\|(K_Tg)_B\|_{L^p(B)}\le\|K_Tg\|_{L^p(B)}$, we conclude that
\begin{equation*}
\|f-f_B\|_{L^p(B)}\le\frac{4(1+2\sqrt A)}{m_0}\;r\,\|g\|_{L^p(X)}=\frac{4(1+2\sqrt A)}{m_0}\;r\,\bigl\|\sqrt{\Gamma(f)}\bigr\|_{L^p(\lambda B)}\,.
\end{equation*}

\emph{Step 4: unbounded $f$.} The truncations $f_N=(-N)\vee(f\wedge N)$ satisfy $\sqrt{\Gamma(f_N)}\le\sqrt{\Gamma(f)}$, and $(f_N)_B\to f_B$ because $f\in L^1(B)$. Applying the bounded case to $f_N$ and Fatou's lemma gives~\eqref{eq:ana-weak-PI}.
\end{proof}

To pass from the local inequality to a same-ball estimate, we use the classical chain argument of Haj{\l}asz and Koskela~\cite[Corollary~9.5 and Theorem~9.10]{HK}. We record the scale dependence and a bound uniform in~$p$.

\begin{lemma}\label{lem:remove-dilation}
Let $(X,d,\mu)$ be a geodesic metric space with a Borel measure which is positive and finite on balls. Let $B=B(o,r)$, $1\le p<\infty$, $\lambda\ge1$, $0<\varepsilon\le1/(8\lambda)$ and $M\ge1$. Suppose that
\begin{equation*}
V(z,4\rho)\le M\,V(z,\varepsilon\rho)\qquad\text{for all }z\in X\text{ and }0<\rho\le r\,.
\end{equation*}
Let $f\in L^1(B)$, let $g\ge0$ be a measurable function on $B$, and suppose that there is a constant $C_{\mathrm P}$ such that, for every ball $U$ of radius $s\le3\varepsilon r$ with $\overline{\lambda U}\subset B$,
\begin{equation*}
 \|f-f_U\|_{L^p(U)}\le C_{\mathrm P}\,s\,\|g\|_{L^p(\lambda U)}\,.
\end{equation*}
If $g\in L^p(B)$, then
\begin{equation*}
\|f-f_B\|_{L^p(B)}\le12\,C_{\mathrm P}\,M^{2/p}\,r\,\|g\|_{L^p(B)}\,.
\end{equation*}
\end{lemma}

\begin{proof}
For~$x\in B$, put~$r_j=(1-\varepsilon)^j r$ and~$U_j=B(x_j,\varepsilon r_j)$, where~$x_j$ is the point at distance~$\min\{r_j,d(x,o)\}$ from~$x$ on a geodesic from~$x$ to~$o$. Then~$U_0=B(o,\varepsilon r)$, and~$d(x_j,x_{j+1})\le\varepsilon r_j$. Since~$3\lambda\varepsilon\le3/8$, we have
\begin{equation*}
 U_j\cup U_{j+1}\subset3U_j\,,\qquad \overline{3\lambda U_j}\subset B\,,\qquad
 3\lambda U_j\subset B(x,2r_j)\,.
\end{equation*}
For~$i=j,j+1$, one has~$2r_j+d(x,x_i)\le4r_i$. The volume hypothesis therefore gives~$V(x,2r_j)\le M\min\{\mu(U_j),\mu(U_{j+1})\}$.

Compare both averages with~$f_{3U_j}$. H\"older's inequality and the Poincar\'e inequality on~$3U_j$ give
\begin{equation*}
 |f_{U_j}-f_{U_{j+1}}|\le6C_{\mathrm P}M^{1/p}\varepsilon r_j F_j(x)^{1/p}\,,\qquad
 F_j(x)=\frac{1}{V(x,2r_j)}\int_{B\cap B(x,2r_j)}g^p\,d\mu\,.
\end{equation*}
The volume hypothesis implies local doubling, and the same volume comparison gives~$f_{U_j}\to f(x)$ at Lebesgue points. The function~$F_j$ is Borel, since~$x\mapsto V(x,2r_j)$ and~$x\mapsto\int_{B\cap B(x,2r_j)}g^p\,d\mu$ are lower semicontinuous by Fatou's lemma. If~$d(x,z)<2r_j$, then~$V(z,2r_j)\le V(x,4r_j)\le M V(x,2r_j)$. Hence Fubini's theorem gives~$\int_B F_j\,d\mu\le M\int_B g^p\,d\mu$. Telescoping the averages, we obtain at every Lebesgue point~$x\in B$ of~$f$
\begin{equation*}
 |f(x)-f_{U_0}|\le6C_{\mathrm P}M^{1/p}\sum_{j\ge0}\varepsilon r_j\,F_j(x)^{1/p}\,.
\end{equation*}
The points~$x_j$ depend on the choice of a geodesic from~$x$ to~$o$, but the ball~$U_0=B(o,\varepsilon r)$ and the right-hand side do not. Thus no measurable choice of geodesics is needed. Applying Minkowski's inequality to the right-hand side, and using the bound for~$\int_BF_j\,d\mu$ and~$\sum_{j\ge0}\varepsilon r_j=r$, we obtain
\begin{equation*}
 \|f-f_{U_0}\|_{L^p(B)}\le6C_{\mathrm P}M^{2/p}r\|g\|_{L^p(B)}\,.
\end{equation*}
Replacing~$f_{U_0}$ by~$f_B$ costs at most a factor of~$2$ by H\"older's inequality.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:geometry}\textup{(d)}]
Let $B=B(o,r)$, and let $f$ belong to the local form domain of a neighborhood of $\overline B$, with $g=\sqrt{\Gamma(f)}\in L^p(B)$. Then $f\in L^2(B)\subset L^1(B)$. Let $\lambda$ be the constant of Lemma~\ref{lem:ana-local-PI}, and take
\begin{equation*}
\varepsilon=\frac1{8\lambda+3\sqrt\Lambda\,r}\,.
\end{equation*}
A ball $U$ of radius $s\le3\varepsilon r$ satisfies $\sqrt\Lambda\,s\le1$. Hence, if $\overline{\lambda U}\subset B$, Lemma~\ref{lem:ana-local-PI} gives the inequality required in Lemma~\ref{lem:remove-dilation}, with a constant $C_{\mathrm P}$ depending only on $A$ and $\delta$. By~\eqref{eq:main-doubling}, for $z\in X$ and $0<\rho\le r$,
\begin{equation*}
 V(z,4\rho)\le M\,V(z,\varepsilon\rho)\,,\qquad M=C\Bigl(\frac4\varepsilon\Bigr)^{2A/\delta}e^{4\sqrt\Lambda\,r}\le C'e^{C'\sqrt\Lambda\,r}\,.
\end{equation*}
Since $M^{2/p}\le M^2$, Lemma~\ref{lem:remove-dilation} gives $\|f-f_B\|_{L^p(B)}\le C r\,e^{C\sqrt\Lambda\,r}\,\|g\|_{L^p(B)}$. Dividing by $\mu(B)^{1/p}$ gives~\eqref{eq:main-Poincare}. For $p=1$ and $p=2$ the condition $\sqrt{\Gamma(f)}\in L^p(B)$ holds for every such $f$.
\end{proof}

\section{Gradients bounds of the heat kernel and  the semigroup}\label{sec:gradients}

Assumption~\ref{ass:analytic} is in force throughout this section, and Section~\ref{sec:interpolation} uses nothing else. From Section~\ref{sec:bridge} on, except in Section~\ref{sec:compact-abstract}, we assume in addition that the kernel satisfies $\mathrm{LY}(A,\Lambda,\delta)$; this hypothesis is recalled in each statement which uses it. The constants $c$ and $C$ then depend only on $A$ and $\delta$, and $q_t$ is defined in~\eqref{eq:q-def}; it is nonnegative by~\eqref{eq:q-nonnegative}.

The Li--Yau inequality reads $\Gamma_y(\log p_t(x,y))\le\delta\,\partial_t\log p_t(x,y)+\Lambda+A/t$. Hence an upper bound for $\partial_t\log p_t$ controls the gradient of the kernel; this gives Theorem~\ref{thm:geometry}\textup{(e)}. A lower bound for $\partial_t\log p_t$ is the additional ingredient in the proof of Theorem~\ref{thm:main-semigroup-gradient}. Both bounds are proved in Lemma~\ref{lem:log-time-kernel}:
\begin{equation*}
 c\,\frac{d(x,y)^2}{t}-C(1+\Lambda t)\le t\,\partial_t\log p_t(x,y)\le C\Bigl(1+\Lambda t+\frac{d(x,y)^2}{t}\Bigr)\,.
\end{equation*}

In Theorem~\ref{thm:main-semigroup-gradient} the derivative must be transferred from the kernel to $f$ without changing the time of the kernel. For $\Lambda t\le1$ this is done by using the weight $W=1+d(x,\cdot)/\sqrt t$. The upper bound gives $\sqrt{\Gamma_x(p_t(x,y))}\le Ct^{-1/2}\,W(y)\,p_t(x,y)$, and the lower bound leads to the Cheeger-type weighted Poincar\'e inequality $P_t(W|f-f_B|)(x)\le C\sqrt t\,P_t\sqrt{\Gamma(f)}(x)$ of Section~\ref{sec:weighted-Poincare}, where $B$ is a ball centered at $x$ whose radius is a fixed multiple of $\sqrt t$. The two estimates give the theorem (Section~\ref{sec:proof-B}), by adapting the method of~\cite[Section~5.1]{BBBC08}.

The last two subsections extend the kernel inequality beyond its initial scope. Section~\ref{sec:positive-solutions} passes from the heat kernel to all positive solutions on $(0,T)\times X$, using both bounds of Lemma~\ref{lem:log-time-kernel}. Section~\ref{sec:compact-abstract} passes, on a compact space, from small times to all times, with $\Lambda=0$, and improves Theorem~\ref{thm:main-semigroup-gradient} for large times.

\subsection{The interpolation identity and the reverse Poincar\'e inequality}\label{sec:interpolation}

We start with a general interpolation identity used in the proof of Lemma~\ref{lem:bridge-estimates}. This type of interpolation is classical in the $\Gamma$-calculus of Bakry--\'Emery~\cite{BGL14}. We adapt it to the Dirichlet space setting. For a bounded function $f$ and a function $\Phi$ defined on the ranges of $f$ and $P_tf$, write
\begin{equation*}
 \operatorname{Ent}^{\Phi}_t(f)=P_t\Phi(f)-\Phi(P_tf)\,.
\end{equation*}
For $\Phi(v)=v\log v$, with $0\log0=0$, write $\operatorname{Ent}_t(f)$. The following identity will be applied first to kernel sections and later to bounded initial data.

\begin{lemma}\label{lem:phi-interpolation}
Suppose that Assumption~\ref{ass:analytic} holds. Let $\Phi$ be twice continuously differentiable on an interval $I$, with $\Phi''\ge0$ on $I$ or $\Phi''\le0$ on $I$. Let $f$ be a bounded Borel function with values in a compact subinterval of $I$, such that $f-c\in L^2(X,\mu)$ for some constant $c$. Suppose that the semigroup is conservative, or that $\Phi(v)=v^2$ and $c=0$. Then, for $t>0$ and $v_s=P_{t-s}f$,
\begin{equation}\label{eq:phi-interpolation}
 \operatorname{Ent}^{\Phi}_t(f)=\int_0^t P_s\bigl(\Phi''(v_s)\,\Gamma(v_s)\bigr)\,ds\qquad\mu\text{-almost everywhere}.
\end{equation}
\end{lemma}

\begin{proof}
In the conservative case choose a compact interval $[a,b]\subset I$ containing the values of $f$. If $\mu(X)=\infty$, then $f-c\in L^2$ forces $c\in[a,b]$. For finite $\mu$ we can choose $c\in[a,b]$. Thus $v_s=c+P_{t-s}(f-c)$ takes values in $[a,b]$. In the quadratic case use $\Phi(v)=v^2$ on $\mathbb R$, take $c=0$ and choose $[a,b]$ containing $0$ and the range of $f$. Then $v_s\in[a,b]$ by the sub-Markov property. In either case $v_s-c\in\operatorname{Dom}(L)$ for $0<s<t$. The functions $\Phi(v_s)-\Phi(c)$ and $\Phi'(v_s)-\Phi'(c)$ are bounded elements of $\mathcal F$ by the chain rule.

Fix a bounded nonnegative Borel function $h$ with compact support. Both $P_sh$ and $P_sh\,\Phi'(v_s)$ belong to $\mathcal F$. To differentiate $\langle P_sh,\Phi(v_s)-\Phi(c)\rangle$, expand $\Phi(v_{s'})$ at $v_s$. After pairing with $P_{s'}h$, the absolute value of the Taylor remainder is at most
$\tfrac12\|h\|_\infty\sup_{[a,b]}|\Phi''|\,\|v_{s'}-v_s\|_2^2$.
Since $P_sh$ and $v_s-c$ are differentiable into $L^2$ on $(0,t)$, we obtain
\begin{align*}
 \frac{d}{ds}\langle P_sh,\Phi(v_s)-\Phi(c)\rangle
 &=\langle LP_sh,\Phi(v_s)-\Phi(c)\rangle
   -\langle P_sh\,\Phi'(v_s),L(v_s-c)\rangle\\
 &=\int_X P_sh\,\Phi''(v_s)\,\Gamma(v_s)\,d\mu\,.
\end{align*}
The second equality follows from the chain and product rules, since the terms containing $\Phi'(v_s)\,\Gamma(P_sh,v_s)$ cancel. The derivative is locally bounded by $\|h\|_\infty\sup_{[a,b]}|\Phi''|\,\mathcal E(v_s-c,v_s-c)$. We can therefore integrate over compact subintervals of $(0,t)$. Strong continuity in $L^2$ and the Lipschitz bound for $\Phi$ on $[a,b]$ give the limits at both endpoints. On the right, $\Phi''$ has constant sign, so monotone convergence and symmetry give
\begin{equation*}
 \langle h,P_t(\Phi(f)-\Phi(c))-\Phi(P_tf)+\Phi(c)\rangle
 =\int_0^t\bigl\langle h,P_s\bigl(\Phi''(v_s)\,\Gamma(v_s)\bigr)\bigr\rangle\,ds\,.
\end{equation*}
In both cases $P_t\Phi(c)=\Phi(c)$, by conservativity or by $\Phi(c)=0$. Since $h$ is arbitrary, this proves~\eqref{eq:phi-interpolation}.
\end{proof}

The quadratic case of Lemma~\ref{lem:phi-interpolation} gives a reverse Poincar\'e inequality even before conservativity is known~\cite[Remark~3.2]{BBBC08}. The following lemma assumes neither the kernel inequality nor the conservativity of the semigroup. It will be used in Section~\ref{sec:heat-functional} and in the proof of Theorem~\ref{thm:elliptic-LY} (Section~\ref{sec:from-i}).

\begin{lemma}\label{lem:variance-subcommutation}
Suppose that Assumption~\ref{ass:analytic} holds. Let $t>0$, and let $\kappa$ be a positive measurable function on $(0,t)$ such that $\kappa^{-2}$ is integrable and
\begin{equation*}
\sqrt{\Gamma(P_sg)}\le\kappa(s)\,P_s\sqrt{\Gamma(g)}\qquad\mu\text{-almost everywhere, for all }g\in\mathcal F\text{ and }0<s<t\,.
\end{equation*}
Then every bounded function $f\in L^2(X,\mu)$ satisfies
\begin{equation}\label{eq:variance-subcommutation}
 2\left(\int_0^t \kappa(s)^{-2}\,ds\right)\Gamma(P_tf)
 \le P_t(f^2)-(P_tf)^2\qquad\mu\text{-almost everywhere}.
\end{equation}
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:phi-interpolation} with $\Phi(v)=v^2$ and $c=0$,
\begin{equation*}
P_t(f^2)-(P_tf)^2=2\int_0^tP_s\bigl(\Gamma(v_s)\bigr)\,ds\,,\qquad v_s=P_{t-s}f\,.
\end{equation*}
For $0<s<t$ we have $v_s\in\mathcal F$. By the Cauchy--Schwarz inequality and the sub-Markov bound~\eqref{eq:mass},
\begin{equation*}
P_s\bigl(\Gamma(v_s)\bigr)\ge\bigl(P_s\sqrt{\Gamma(v_s)}\bigr)^2\ge\kappa(s)^{-2}\,\Gamma(P_sv_s)=\kappa(s)^{-2}\,\Gamma(P_tf)\,.\qedhere
\end{equation*}
\end{proof}

\subsection{Bridge measures}\label{sec:bridge}

Fix $t>0$ and $x,y\in X$. For $0<s<t$, the semigroup identity shows that
\begin{equation*}
\frac{p_s(x,z)\,p_{t-s}(y,z)}{p_t(x,y)}\,d\mu(z)
\end{equation*}
is a probability measure. Probabilistically, it is the distribution at time $s$ of the Brownian bridge from $x$ to $y$ of duration $t$,  see~\cite[Theorem~3.4 and Section~4.1]{Leonard14} for some details.

\begin{lemma}\label{lem:bridge}
Let $0<s<t$.
\begin{enumerate}
\item[\textup{(a)}] The time derivative of the kernel is given by
\begin{equation}\label{eq:kernel-time-derivatives}
 \partial_tp_t(x,y)=\int_X Lp_s(x,\cdot)\,p_{t-s}(y,\cdot)\,d\mu
 =\int_X p_s(x,\cdot)\,Lp_{t-s}(y,\cdot)\,d\mu.
\end{equation}
Equivalently
\begin{equation}\label{eq:bridge-cross}
 \partial_tp_t(x,y)=-\int_X\Gamma\bigl(p_s(x,\cdot),p_{t-s}(y,\cdot)\bigr)\,d\mu\,.
\end{equation}
\item[\textup{(b)}] Let $\phi$ be a Lipschitz function with compact support. The integral $\int_X\phi\,p_s(x,\cdot)\,p_{t-s}(y,\cdot)\,d\mu$ is a differentiable function of $s\in(0,t)$, and
\begin{multline}\label{eq:bridge-derivative}
 \frac{d}{ds}\int_X\phi\,p_s(x,\cdot)\,p_{t-s}(y,\cdot)\,d\mu\\
 =\int_X\Bigl(p_s(x,\cdot)\,\Gamma\bigl(\phi,p_{t-s}(y,\cdot)\bigr)-p_{t-s}(y,\cdot)\,\Gamma\bigl(\phi,p_s(x,\cdot)\bigr)\Bigr)\,d\mu\,.
\end{multline}
Moreover, if the kernel satisfies $\mathrm{LY}(A,\Lambda,\delta)$, then $\int_X\phi\,p_s(x,\cdot)\,p_{t-s}(y,\cdot)\,d\mu$ tends to $\phi(x)\,p_t(x,y)$ as $s\downarrow0$ and to $\phi(y)\,p_t(x,y)$ as $s\uparrow t$.
\end{enumerate}
\end{lemma}

\begin{proof}
\textup{(a)} By Lemma~\ref{lem:kernel-L2}, the identity $p_{a+b}(x,y)=\langle p_a(x,\cdot),p_b(y,\cdot)\rangle$ can be differentiated in $a$ and in $b$. With $a=s$ and $b=t-s$ this gives~\eqref{eq:kernel-time-derivatives}. The identity~\eqref{eq:bridge-cross} follows from~\eqref{eq:IBP}.

\textup{(b)} The maps $s\mapsto p_s(x,\cdot)$ and $s\mapsto p_{t-s}(y,\cdot)$ are differentiable from $(0,t)$ into $L^2(X,\mu)$, with derivatives $Lp_s(x,\cdot)$ and $-Lp_{t-s}(y,\cdot)$. Since $\phi$ is bounded,
\begin{equation*}
 \frac{d}{ds}\bigl\langle p_s(x,\cdot),\phi\,p_{t-s}(y,\cdot)\bigr\rangle
 =\bigl\langle Lp_s(x,\cdot),\phi\,p_{t-s}(y,\cdot)\bigr\rangle-\bigl\langle Lp_{t-s}(y,\cdot),\phi\,p_s(x,\cdot)\bigr\rangle\,.
\end{equation*}
By Lemma~\ref{lem:Lipschitz-calculus}\textup{(b)}, $\phi\,p_{t-s}(y,\cdot)$ and $\phi\,p_s(x,\cdot)$ belong to $\mathcal F$. By~\eqref{eq:IBP} and the product rule, the terms containing $\phi\,\Gamma\bigl(p_s(x,\cdot),p_{t-s}(y,\cdot)\bigr)$ cancel, and the right-hand side equals the right-hand side of~\eqref{eq:bridge-derivative}. For the limit as $s\downarrow0$, write
\begin{equation*}
 \int_X\phi\,p_s(x,\cdot)\,p_{t-s}(y,\cdot)\,d\mu
 =P_s\bigl(\phi\,p_{t-s}(y,\cdot)\bigr)(x)\,.
\end{equation*}
By the joint continuity of the kernel, $\phi\,p_{t-s}(y,\cdot)\to\phi\,p_t(y,\cdot)$ uniformly as $s\downarrow0$. Since $\|P_s\|_{\infty\to\infty}\le1$, Lemma~\ref{lem:first-variation}\textup{(a)} gives $P_s\bigl(\phi\,p_{t-s}(y,\cdot)\bigr)(x)\to\phi(x)\,p_t(y,x)$. Exchanging $x$ and $y$ and replacing $s$ by $t-s$ gives the limit as $s\uparrow t$.
\end{proof}

The next lemma contains the two estimates of the gradients of $\log p_s(x,\cdot)$ and $\log p_{t-s}(y,\cdot)$ along the bridge. The first one is the kernel inequality integrated against the bridge measure. The second one is the dissipation of entropy along the heat flow.

\begin{lemma}\label{lem:bridge-estimates}
Suppose that the kernel satisfies $\mathrm{LY}(A,\Lambda,\delta)$.
\begin{enumerate}
\item[\textup{(a)}] For $0<s<t$,
\begin{equation}\label{eq:bridge-Fisher}
\begin{aligned}
 \int_X\frac{\Gamma(p_s(x,\cdot))}{p_s(x,\cdot)}\,p_{t-s}(y,\cdot)\,d\mu&\le\Bigl(q_t(x,y)+\frac As\Bigr)\,p_t(x,y)\,,\\
 \int_X\frac{\Gamma(p_{t-s}(y,\cdot))}{p_{t-s}(y,\cdot)}\,p_s(x,\cdot)\,d\mu&\le\Bigl(q_t(x,y)+\frac A{t-s}\Bigr)\,p_t(x,y)\,.
\end{aligned}
\end{equation}
\item[\textup{(b)}] Let $S_x=\sup_{z\in X}p_{t/4}(x,z)$ and $S_y=\sup_{z\in X}p_{t/4}(y,z)$. Then
\begin{equation}\label{eq:sup-kernel}
 S_x\le \frac{2^{A/\delta}\exp\bigl(\delta+\Lambda t/(4\delta)\bigr)}{V(x,\sqrt t)}\,,
\end{equation}
and
\begin{equation}\label{eq:bridge-entropy}
\begin{aligned}
 \int_{t/4}^{3t/4}\!\!\int_X\frac{\Gamma(p_s(x,\cdot))}{p_s(x,\cdot)}\,p_{t-s}(y,\cdot)\,d\mu\,ds
 &\le p_t(x,y)\log\frac{S_x}{p_t(x,y)}\,,\\
 \int_{t/4}^{3t/4}\!\!\int_X\frac{\Gamma(p_{t-s}(y,\cdot))}{p_{t-s}(y,\cdot)}\,p_s(x,\cdot)\,d\mu\,ds
 &\le p_t(x,y)\log\frac{S_y}{p_t(x,y)}\,.
\end{aligned}
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
\textup{(a)} By Lemma~\ref{lem:kernel-L2}\textup{(c)}, $\partial_sp_s(x,\cdot)=Lp_s(x,\cdot)$ almost everywhere. Hence the Li--Yau  inequality~\eqref{eq:ana-LY} at the time $s$ reads
\begin{equation*}
\frac{\Gamma(p_s(x,\cdot))}{p_s(x,\cdot)}\le\delta\,Lp_s(x,\cdot)+\Bigl(\Lambda+\frac As\Bigr)p_s(x,\cdot)\qquad\text{almost everywhere.}
\end{equation*}
We multiply by $p_{t-s}(y,\cdot)$, integrate, and use~\eqref{eq:kernel-time-derivatives} and the semigroup identity:
\begin{equation*}
\int_X\frac{\Gamma(p_s(x,\cdot))}{p_s(x,\cdot)}\,p_{t-s}(y,\cdot)\,d\mu\le\delta\,\partial_tp_t(x,y)+\Bigl(\Lambda+\frac As\Bigr)p_t(x,y)\le\Bigl(q_t(x,y)+\frac As\Bigr)\,p_t(x,y)\,.
\end{equation*}
The second inequality in~\eqref{eq:bridge-Fisher} is proved in the same way.

\textup{(b)} Let $z\in X$. The Harnack inequality~\eqref{eq:kernel-Harnack} between $(t/4,x)$ and $(t/2,w)$ gives, for $w\in B(x,\sqrt t)$,
\begin{equation*}
p_{t/4}(x,z)\le2^{A/\delta}\exp\Bigl(\frac{\Lambda t}{4\delta}+\delta\Bigr)\,p_{t/2}(w,z)\,.
\end{equation*}
Averaging over $w\in B(x,\sqrt t)$ and using $\int_Xp_{t/2}(w,z)\,d\mu(w)\le1$ gives~\eqref{eq:sup-kernel}. In particular $S_x$ and $S_y$ are finite, and for $t/4\le s\le3t/4$ the semigroup identity gives $p_s(x,\cdot)\le S_x$ and $p_{t-s}(y,\cdot)\le S_y$.

For $\varepsilon>0$ let  $F_\varepsilon(v)=v\log(v+\varepsilon)$. Its second derivative is $(v+2\varepsilon)/(v+\varepsilon)^2$ for $v\ge0$. The function $p_{t/4}(x,\cdot)$ is bounded by $S_x$ and belongs to $L^2(X,\mu)$ by Lemma~\ref{lem:kernel-L2}. Apply~\eqref{eq:phi-interpolation} to this function with $\Phi=F_\varepsilon$ and duration $t/2$, and integrate the identity against $p_{t/4}(y,\cdot)\,d\mu$. This last integration is valid for every $y$. Writing $u$ for the integration variable in~\eqref{eq:phi-interpolation}, we put $s=3t/4-u$. Tonelli's theorem and the semigroup identity give
\begin{multline*}
 \int_{t/4}^{3t/4}\!\!\int_X p_{t-s}(y,\cdot)\,F_\varepsilon''\bigl(p_s(x,\cdot)\bigr)\,\Gamma\bigl(p_s(x,\cdot)\bigr)\,d\mu\,ds\\
 =P_{3t/4}\bigl(F_\varepsilon(p_{t/4}(x,\cdot))\bigr)(y)
    -P_{t/4}\bigl(F_\varepsilon(p_{3t/4}(x,\cdot))\bigr)(y)\,.
\end{multline*}
The first term on the right is at most $p_t(x,y)\log(S_x+\varepsilon)$. Since $P_{t/4}1(y)=1$, Jensen's inequality bounds the second term from below by $F_\varepsilon(p_t(x,y))$. As $\varepsilon\downarrow0$, $F_\varepsilon''(v)$ increases to $1/v$ for $v>0$. Monotone convergence gives the first inequality in~\eqref{eq:bridge-entropy}. Exchanging $x$ and $y$ and replacing $s$ by $t-s$ gives the second inequality.
\end{proof}

\subsection{The logarithmic time derivative}\label{sec:log-time}

We are now ready to prove the crucial ingredient.

\begin{lemma}\label{lem:log-time-kernel}
Suppose that the kernel satisfies $\mathrm{LY}(A,\Lambda,\delta)$. For all $x,y\in X$ and $t>0$,
\begin{equation}\label{eq:log-time-kernel}
 c\,\frac{d(x,y)^2}{t}-C(1+\Lambda t)
 \le t\,\partial_t\log p_t(x,y)
 \le C\left(1+\Lambda t+\frac{d(x,y)^2}{t}\right)\,.
\end{equation}
More precisely, the lower bound holds in the form
\begin{equation}\label{eq:log-time-lower}
 t\,\partial_t\log p_t(x,y)\ge\frac{d(x,y)^2}{8\delta t}-\frac{5A+\Lambda t}{\delta}\,.
\end{equation}
\end{lemma}

\begin{proof}
\emph{The lower bound.} Let $\phi$ be a $1$-Lipschitz function with compact support, so that $\Gamma(\phi)\le1$. By~\eqref{eq:bridge-derivative} and~\eqref{eq:Gamma-calculus},
\begin{equation*}
 \left|\frac{d}{ds}\int_X\phi\,p_s(x,\cdot)\,p_{t-s}(y,\cdot)\,d\mu\right|
 \le\int_X\Bigl(p_s(x,\cdot)\sqrt{\Gamma(p_{t-s}(y,\cdot))}+p_{t-s}(y,\cdot)\sqrt{\Gamma(p_s(x,\cdot))}\Bigr)\,d\mu\,.
\end{equation*}
By the Cauchy--Schwarz inequality, $\int_Xp_s(x,\cdot)\,p_{t-s}(y,\cdot)\,d\mu=p_t(x,y)$ and~\eqref{eq:bridge-Fisher}, the right-hand side is at most
\begin{equation*}
 p_t(x,y)\left(\sqrt{q_t(x,y)+\frac A{t-s}}+\sqrt{q_t(x,y)+\frac As}\,\right)
 \le p_t(x,y)\left(2\sqrt{q_t(x,y)}+\sqrt{\frac As}+\sqrt{\frac A{t-s}}\,\right).
\end{equation*}
Take $\phi=(d(x,y)-d(x,\cdot))_+$, which has compact support because $(X,d)$ is proper. Then $\phi(x)=d(x,y)$ and $\phi(y)=0$. Integrating over $s\in(0,t)$, using the two limits in Lemma~\ref{lem:bridge}\textup{(b)} and dividing by $p_t(x,y)$, we get
\begin{equation*}
d(x,y)\le 2t\sqrt{q_t(x,y)}+4\sqrt{At}\,.
\end{equation*}
Hence $d(x,y)^2\le8t^2\,q_t(x,y)+32At$. Since $q_t=\delta\,\partial_t\log p_t+\Lambda+A/t$, this is~\eqref{eq:log-time-lower}.

\emph{The upper bound.} By~\eqref{eq:bridge-cross}, \eqref{eq:Gamma-calculus} and the inequality $ab\le(a^2+b^2)/2$, for every $0<s<t$,
\begin{equation*}
|\partial_tp_t(x,y)|\le\frac12\int_X\left(\frac{\Gamma(p_s(x,\cdot))}{p_s(x,\cdot)}\,p_{t-s}(y,\cdot)+\frac{\Gamma(p_{t-s}(y,\cdot))}{p_{t-s}(y,\cdot)}\,p_s(x,\cdot)\right)d\mu\,.
\end{equation*}
Integrating over $s\in[t/4,3t/4]$, using~\eqref{eq:bridge-entropy} and dividing by $p_t(x,y)$ gives
\begin{equation*}
 t\,|\partial_t\log p_t(x,y)|\le\log\frac{S_x S_y}{p_t(x,y)^2}\,.
\end{equation*}
By~\eqref{eq:sup-kernel} and the Gaussian lower bound in~\eqref{eq:main-heat-bounds},
\begin{equation*}
\frac{S_xS_y}{p_t(x,y)^2}\le C\exp\Bigl(C\Lambda t+C\,\frac{d(x,y)^2}t\Bigr)\,,
\end{equation*}
because the volume factors cancel. This proves the upper bound in~\eqref{eq:log-time-kernel}.
\end{proof}

\subsection{The gradient of the kernel}\label{sec:kernel-score}

The estimate below follows from the upper bound for the logarithmic time derivative in Lemma~\ref{lem:log-time-kernel}.

\begin{corollary}\label{cor:score}
Suppose that the kernel satisfies $\mathrm{LY}(A,\Lambda,\delta)$. For all $t>0$ and $x\in X$,
\begin{equation}\label{eq:score}
 \sqrt{\Gamma_y(\log p_t(x,y))}
 \le C\left(\sqrt\Lambda+\frac1{\sqrt t}+\frac{d(x,y)}{t}\right)
 \qquad\text{for $\mu$-almost every $y$.}
\end{equation}
By symmetry, the same estimate holds in the first variable of the kernel, for every fixed value of the second one.
\end{corollary}

\begin{proof}
By~\eqref{eq:ana-LY} and the upper bound in~\eqref{eq:log-time-kernel},
\begin{equation*}
\Gamma_y(\log p_t(x,y))\le q_t(x,y)\le C\Bigl(\Lambda+\frac1t+\frac{d(x,y)^2}{t^2}\Bigr)\,.\qedhere
\end{equation*}
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:geometry}\textup{(e)}]
Fix $y\in X$ and $t>0$, and write $a=d(x,y)/\sqrt t$. By~\eqref{eq:score} in the variable $x$ and by the Gaussian upper bound~\eqref{eq:main-heat-bounds} with $\varepsilon=1$, for almost every $x$,
\begin{equation*}
\sqrt{\Gamma_x(p_t(x,y))}=p_t(x,y)\sqrt{\Gamma_x(\log p_t(x,y))}
\le\frac{C\,(1+a+\sqrt{\Lambda t})}{\sqrt t\,\sqrt{V(x,\sqrt t)V(y,\sqrt t)}}\,\exp\Bigl(\Lambda t-\frac{a^2}5\Bigr)\,.
\end{equation*}
Since $B(y,\sqrt t)\subset B(x,(1+a)\sqrt t)$, the volume estimate~\eqref{eq:main-doubling} gives
\begin{equation*}
 \frac{V(y,\sqrt t)}{V(x,\sqrt t)}
 \le C(1+a)^{2A/\delta}\exp\bigl((1+a)\sqrt{\Lambda t}\bigr)\,.
\end{equation*}
Consequently,
\begin{equation*}
 \sqrt{\Gamma_x(p_t(x,y))}
 \le \frac{C\,(1+a+\sqrt{\Lambda t})(1+a)^{A/\delta}}{\sqrt t\,V(y,\sqrt t)}
 \,\exp\Bigl(\Lambda t+\tfrac12(1+a)\sqrt{\Lambda t}-\frac{a^2}5\Bigr)\,.
\end{equation*}
By Young's inequality, $a\sqrt{\Lambda t}/2\le a^2/20+5\Lambda t/4$. Moreover $(1+a+\sqrt{\Lambda t})(1+a)^{A/\delta}\le C\exp(a^2/20+\Lambda t)$ and $\sqrt{\Lambda t}\le1+\Lambda t$. Hence
\begin{equation*}
\sqrt{\Gamma_x(p_t(x,y))}\le\frac{C}{\sqrt t\,V(y,\sqrt t)}\,\exp\Bigl(C\Lambda t-\frac{a^2}{10}\Bigr)\,,
\end{equation*}
which is~\eqref{eq:gaussian-gradient}.
\end{proof}

We shall also differentiate $P_tg$ for bounded functions $g$ which do not have compact support. Recall the jointly measurable version of $\sqrt{\Gamma_x(p_t(x,y))}$ given by Lemma~\ref{lem:kernel-gradient}\textup{(a)}.

\begin{lemma}\label{lem:bounded-data}
Suppose that the kernel satisfies $\mathrm{LY}(A,\Lambda,\delta)$, and let $t>0$.
\begin{enumerate}
\item[\textup{(a)}] For $\mu\otimes\mu$-almost every $(x,y)$,
\begin{equation}\label{eq:kernel-gradient-domination}
 \sqrt{\Gamma_x(p_t(x,y))}
 \le C\left(\sqrt\Lambda+\frac{1}{\sqrt t}+\frac{d(x,y)}{t}\right)p_t(x,y)\,,
\end{equation}
and for almost every $x$ the integral in $y$ of the right-hand side is at most $C(\sqrt\Lambda+1/\sqrt t)$.
\item[\textup{(b)}] For every bounded Borel function $g$, the function $P_tg$ belongs to $\mathcal F_{\rm loc}$ and
\begin{equation}\label{eq:kernel-gradient-bounded}
\sqrt{\Gamma(P_tg)}(x)\le\int_X |g(y)|\sqrt{\Gamma_x(p_t(x,y))}\,d\mu(y)\qquad\text{for almost every }x\in X\,.
\end{equation}
\item[\textup{(c)}] If $(g_n)$ is a uniformly bounded sequence of Borel functions which converges pointwise to $g$, then $\sqrt{\Gamma(P_tg_n-P_tg)}\to0$ almost everywhere.
\end{enumerate}
\end{lemma}

\begin{proof}
\textup{(a)} The inequality~\eqref{eq:kernel-gradient-domination} follows from Corollary~\ref{cor:score} in the first variable of the kernel, the chain rule and Fubini's theorem. The bound for the integral follows from~\eqref{eq:ana-moment}, since $(\sqrt\Lambda\,t+2\sqrt{At})/t=\sqrt\Lambda+2\sqrt{A/t}$.

\textup{(b)} Let $o\in X$. For $x\in B(o,\sqrt t)$, the Harnack inequality~\eqref{eq:kernel-Harnack} between $(t,x)$ and $(2t,o)$ gives $p_t(x,y)\le C e^{\Lambda t/\delta}\,p_{2t}(o,y)$, and the triangle inequality gives $d(x,y)\le\sqrt t+d(o,y)$. By~\textup{(a)}, for $\mu\otimes\mu$-almost every $(x,y)\in B(o,\sqrt t)\times X$,
\begin{equation*}
|g(y)|\sqrt{\Gamma_x(p_t(x,y))}\le
 C e^{\Lambda t/\delta}\,\|g\|_\infty\left(\sqrt\Lambda+\frac2{\sqrt t}+\frac{d(o,y)}{t}\right)p_{2t}(o,y)\,.
\end{equation*}
The right-hand side is integrable in $y$, by~\eqref{eq:ana-moment}. Hence Lemma~\ref{lem:kernel-gradient}\textup{(c)} applies on $U=B(o,\sqrt t)$. Countably many such balls cover $X$.

\textup{(c)} Apply~\textup{(b)} to $g_n-g$ and use dominated convergence in the integral over $y$, which is justified for almost every $x$ by~\textup{(a)}.
\end{proof}

\subsection{A weighted Poincar\'e inequality}\label{sec:weighted-Poincare}

When evaluating $\Gamma (P_t f)$, to transfer the gradient from the heat kernel to the function, we use a weighted  Poincar\'e inequality for the heat kernel measure $p_t(x,\cdot)\,\mu$. 
%

\begin{lemma}\label{lem:weighted-heat-Poincare}
Suppose that the kernel satisfies $\mathrm{LY}(A,\Lambda,\delta)$. There are constants $R_*\ge1$ and $C\ge1$, depending only on $A$ and $\delta$, with the following property. Let $x\in X$ and $t>0$ with $\Lambda t\le1$, and put
\begin{equation*}
B=B(x,R_*\sqrt t)\,,\qquad W(y)=1+\frac{d(x,y)}{\sqrt t}\,.
\end{equation*}
Then, for every $f\in\mathcal F\cap C_c(X)$,
\begin{equation}\label{eq:weighted-heat-Poincare}
 P_t\bigl(W\,|f-f_B|\bigr)(x)\le C\sqrt t\,P_t\bigl(\sqrt{\Gamma(f)}\bigr)(x)\,.
\end{equation}
\end{lemma}

\begin{proof}
Put $\rho=p_t(x,\cdot)$. Since $L\rho=\partial_tp_t(x,\cdot)$, $\Lambda t\le1$ and $W^2\le2+2d(x,\cdot)^2/t$, the lower bound~\eqref{eq:log-time-lower} and the estimate~\eqref{eq:score} give
\begin{equation}\label{eq:kernel-drift-and-score}
 t\,L\rho\ge(cW^2-C)\,\rho\,,\qquad
 \sqrt{t\,\Gamma(\rho)}\le CW\rho
 \qquad\mu\text{-almost everywhere.}
\end{equation}

\emph{Step 1.} Let $a\in\mathbb R$ and $\phi=|f-a|$. We prove that
\begin{equation}\label{eq:weighted-Poincare-before}
 c\int_X W\phi\,\rho\,d\mu\le C\sqrt t\int_X \rho\,\sqrt{\Gamma(f)}\,d\mu+C\int_X \frac{\phi\,\rho}W\,d\mu\,.
\end{equation}
Let $\chi_j$ be the cutoff functions~\eqref{eq:cutoffs} centered at $x$. The function $\chi_j\phi/W$ is nonnegative and bounded, and it belongs to $\mathcal F$, by the product rule and since it has compact support. By Lemma~\ref{lem:Lipschitz-calculus}\textup{(a)} and the truncation rule, $\Gamma(\phi)\le\Gamma(f)$, $\Gamma(W)\le1/t$ and $\Gamma(\chi_j)\le j^{-2}$. Hence
\begin{equation*}
\sqrt{\Gamma(\chi_j\phi/W)}\le\frac{\chi_j\sqrt{\Gamma(f)}}{W}+\frac{\chi_j\,\phi}{\sqrt t\,W^2}+\frac{\phi}{j\,W}\,.
\end{equation*}
We multiply the first inequality in~\eqref{eq:kernel-drift-and-score} by $\chi_j\phi/W$, integrate, and use~\eqref{eq:IBP} and the second inequality in~\eqref{eq:kernel-drift-and-score}:
\begin{align*}
 c\int_X\chi_jW\phi\,\rho\,d\mu
 &\le -t\int_X\Gamma(\rho,\chi_j \phi/W)\,d\mu+C\int_X\frac{\chi_j\,\phi\,\rho}W\,d\mu\\
 &\le C\sqrt t\int_X \rho\,\sqrt{\Gamma(f)}\,d\mu
       +C\int_X \frac{\phi\,\rho}W\,d\mu
       +\frac{C\sqrt t}{j}\,\|\phi\|_\infty\,.
\end{align*}
All integrals are finite, since $\rho\,\mu$ is a probability measure and $\rho\in L^2(X,\mu)$. Letting $j\to\infty$ gives~\eqref{eq:weighted-Poincare-before}.

\emph{Step 2.} Choose $R_*\ge1$ such that $C/(1+R_*)^2\le c/2$ in~\eqref{eq:weighted-Poincare-before}, and take $a=f_B$. Outside $B$ we have $\phi\rho/W\le(1+R_*)^{-2}\,W\phi\rho$. The left-hand side of~\eqref{eq:weighted-Poincare-before} is finite, by the moment bound~\eqref{eq:ana-moment}. Hence the part of the last integral which is outside $B$ can be absorbed:
\begin{equation*}
 \int_X W\,|f-f_B|\,\rho\,d\mu\le C\sqrt t\int_X \rho\,\sqrt{\Gamma(f)}\,d\mu+C\int_B|f-f_B|\,\rho\,d\mu\,.
\end{equation*}

\emph{Step 3.} For $z\in B$ we have $B(x,\sqrt t)\subset B(z,(1+R_*)\sqrt t)$ and $B(z,\sqrt t)\subset B(x,(1+R_*)\sqrt t)$. Since $\Lambda t\le1$, the volume estimate~\eqref{eq:main-doubling} gives $c\,V(x,\sqrt t)\le V(z,\sqrt t)\le C\,V(x,\sqrt t)$, and the two Gaussian bounds~\eqref{eq:main-heat-bounds} give
\begin{equation*}
\frac c{V(x,\sqrt t)}\le\rho(z)\le\frac C{V(x,\sqrt t)}\,,\qquad z\in B\,.
\end{equation*}
By Theorem~\ref{thm:geometry}\textup{(d)} with $p=1$ on the ball $B$, whose radius $R_*\sqrt t$ satisfies $\sqrt\Lambda\,R_*\sqrt t\le R_*$,
\begin{equation*}
 \int_B |f-f_B|\,\rho\,d\mu\le\frac C{V(x,\sqrt t)}\int_B|f-f_B|\,d\mu\le\frac{C\sqrt t}{V(x,\sqrt t)}\int_B\sqrt{\Gamma(f)}\,d\mu
 \le C\sqrt t\int_B \rho\,\sqrt{\Gamma(f)}\,d\mu\,.
\end{equation*}
Together with Step~2, this proves~\eqref{eq:weighted-heat-Poincare}.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:main-semigroup-gradient}}\label{sec:proof-B}

We are now ready for the proof of the quasi Bakry--\'Emery estimate.

\begin{proof}[Proof of Theorem~\ref{thm:main-semigroup-gradient}]
We first assume that $\Lambda t\le1$. Let $R_*$, $B=B(x,R_*\sqrt t)$ and $W(y)=1+d(x,y)/\sqrt t$ be as in Lemma~\ref{lem:weighted-heat-Poincare}.

\emph{Step 1: a bound for the gradient of the kernel.} Since $\Lambda t\le1$, Lemma~\ref{lem:bounded-data}\textup{(a)} gives
\begin{equation}\label{eq:kernel-gradient-W}
 \sqrt{\Gamma_x(p_t(x,y))}
 \le \frac{C}{\sqrt t}\left(1+\frac{d(x,y)}{\sqrt t}\right)p_t(x,y)\qquad\text{for $\mu\otimes\mu$-almost every $(x,y)$,}
\end{equation}
and for almost every $x$ the integral in $y$ of the right-hand side is at most $C/\sqrt t$.

\emph{Step 2: subtraction of a constant.} Let $f\in\mathcal F\cap C_c(X)$. For $a\in\mathbb Q$, apply Lemma~\ref{lem:bounded-data}\textup{(b)} to the bounded function $g=f-a$. Since the semigroup is conservative, $P_tg=P_tf-a$. Hence there is a set of full measure on which
\begin{equation}\label{eq:gradient-kernel-representation}
 \sqrt{\Gamma(P_tf)}(x)\le \int_X |f(y)-a|\sqrt{\Gamma_x(p_t(x,y))}\,d\mu(y)
\end{equation}
for every rational $a$. By Step~1, we may assume that on this set the right-hand side is a Lipschitz function of $a$. Thus~\eqref{eq:gradient-kernel-representation} holds for every real $a$ on this set, and we may take $a=f_B$, which depends on $x$. By~\eqref{eq:kernel-gradient-W} and~\eqref{eq:weighted-heat-Poincare},
\begin{equation}\label{eq:horizontal-semigroup-gradient}
 \sqrt{\Gamma(P_tf)}(x)\le \frac{C}{\sqrt t}\, P_t\bigl(W\,|f-f_B|\bigr)(x)
 \le C_1\, P_t\sqrt{\Gamma(f)}(x)
 \qquad\text{for almost every }x\in X\,,
\end{equation}
where $C_1\ge1$ depends only on $A$ and $\delta$.

\emph{Step 3: extension to $\mathcal F$.} Since the form is regular, $\mathcal F\cap C_c(X)$ is dense in $\mathcal F$. Let $f\in\mathcal F$ and let $f_n\in\mathcal F\cap C_c(X)$ converge to $f$ in $\mathcal F$. Then $P_tf_n\to P_tf$ in $\mathcal F$, and by~\eqref{eq:Gamma-calculus},
\begin{equation*}
 \Bigl|\sqrt{\Gamma(f_n)}-\sqrt{\Gamma(f)}\Bigr|\le\sqrt{\Gamma(f_n-f)}\,,\qquad \Bigl|\sqrt{\Gamma(P_tf_n)}-\sqrt{\Gamma(P_tf)}\Bigr|\le\sqrt{\Gamma(P_tf_n-P_tf)}\,.
\end{equation*}
Since $P_t$ is a contraction of $L^2(X,\mu)$, both sides of the inequality $\sqrt{\Gamma(P_tf_n)}\le C_1P_t\sqrt{\Gamma(f_n)}$ converge in $L^2(X,\mu)$. Hence $\sqrt{\Gamma(P_tf)}\le C_1P_t\sqrt{\Gamma(f)}$ almost everywhere, for every $f\in\mathcal F$ and every $t>0$ with $\Lambda t\le1$.

\emph{Step 4: large times.} We iterate the short-time estimate as in~\cite[Theorem~2.4]{BK19}. Suppose that $\Lambda t>1$. Let $n=\lceil\Lambda t\rceil$ and $s=t/n$, so that $\Lambda s\le1$. Each function $P_{ks}f$ belongs to $\mathcal F$. Applying Step~3 successively to $P_{(n-1)s}f,\dots,P_sf,f$ at the time $s$, and using the positivity of $P_s$, we get
\begin{equation*}
 \sqrt{\Gamma(P_tf)}
 \le C_1^n\, P_t\sqrt{\Gamma(f)}
 \le C_1\exp\bigl((\log C_1)\,\Lambda t\bigr)\,P_t\sqrt{\Gamma(f)}
 \qquad\mu\text{-almost everywhere.}\qedhere
\end{equation*}
\end{proof}

\subsection{The large-time quasi Bakry--\'Emery estimate on a compact space}\label{sec:compact-abstract}

In this subsection the standing hypothesis $\mathrm{LY}(A,\Lambda,\delta)$ of this section is replaced by the hypotheses of Proposition~\ref{prop:compact-abstract}. If the kernel inequality~\eqref{eq:ana-LY} holds for small times, then it holds for all times with a larger constant $\Lambda$, by Remark~\ref{rem:small-times}.  Baudoin and Kelleher~\cite[Theorem~2.5]{BK19} obtained the gradient estimate with rate $e^{-\lambda_1t}$ for sufficiently large $t$ under spectral and fixed-time heat-kernel and gradient bounds. Here these ingredients  follow from compactness and the short-time Li--Yau inequality. 

\begin{proposition}\label{prop:compact-abstract}
Suppose that $X$ is compact and contains at least two points. Let $A>0$, $\Lambda\ge0$, $\delta\ge1$ and $t_0>0$, and suppose that the kernel inequality~\eqref{eq:ana-LY} holds for $0<t\le t_0$ and all $x\in X$.
\begin{enumerate}
\item[\textup{(a)}] There is $A'<\infty$ such that $\mathrm{LY}(A',0,\delta)$ holds.
\item[\textup{(b)}] Let $\lambda_1$ be the first positive eigenvalue of $-L$. There is $C<\infty$ such that, for every $f\in\mathcal F$ and $t>0$,
\begin{equation}\label{eq:compact-decay}
 \sqrt{\Gamma(P_t f)}\le C e^{-\lambda_1 t}\,P_t\sqrt{\Gamma(f)}
 \qquad \mu\text{-almost everywhere}\,.
\end{equation}
\end{enumerate}
The constants $A'$ and $C$ may depend on the space and on $t_0$. The exponent $\lambda_1$ in~\eqref{eq:compact-decay} cannot be improved.
\end{proposition}

\begin{proof}
In this proof $C$ denotes a constant which may depend on the space and on $t_0$.

\emph{Step 1: the spectral gap.} Since $X$ is compact, the regularity of the form gives a function $\phi\in\mathcal F\cap C(X)$ with $\phi\ge1/2$. Hence $1=\min\{2\phi,1\}\in\mathcal F$, and $\mathcal E(1,1)=0$ by strong locality. Thus $P_t1=1$. Fix $s=t_0/4$. The operator $P_s$ is compact on $L^2(X,\mu)$, because its kernel is bounded and $\mu(X)<\infty$. Its fixed functions are the constants: if $P_sf=f$ with $f$ real, then $f$ is continuous, and evaluating $f=P_sf$ at a point where $f$ is maximal shows that $f$ is constant, since $p_s>0$. Hence $-L$ has discrete spectrum, the eigenvalue $0$ is simple, and there is a first positive eigenvalue $\lambda_1$, since $L^2(X,\mu)$ has dimension at least two. Let $\Pi$ be the orthogonal projection onto the constants. By the spectral theorem,
\begin{equation}\label{eq:spectral-gap}
 \|P_v-\Pi\|_{2\to2}=e^{-\lambda_1 v}\,,\qquad v\ge0\,.
\end{equation}

\emph{Step 2: decay of the kernel.} We claim that, for $t\ge3s$ and all $x,y\in X$,
\begin{equation}\label{eq:abstract-compact-decay}
 \bigl|p_t(x,y)-\mu(X)^{-1}\bigr|+|\partial_t p_t(x,y)|\le Ce^{-\lambda_1 t}\,,
 \qquad \bigl\|\sqrt{\Gamma(p_t(y,\cdot))}\bigr\|_\infty\le Ce^{-\lambda_1 t}\,.
\end{equation}
Indeed, the semigroup identity gives
\begin{align*}
 p_t(x,y)-\mu(X)^{-1}
 &=\langle p_s(x,\cdot),(P_{t-2s}-\Pi)\,p_s(y,\cdot)\rangle\,,\\
 \partial_tp_t(x,y)&=\langle p_s(x,\cdot),LP_{s/2}\,(P_{t-5s/2}-\Pi)\,p_s(y,\cdot)\rangle\,.
\end{align*}
The norms $\|p_s(x,\cdot)\|_2=p_{2s}(x,x)^{1/2}$ are bounded on $X$, and $LP_{s/2}$ is a bounded operator. Hence~\eqref{eq:spectral-gap} gives the first bound in~\eqref{eq:abstract-compact-decay}. For the second one, we use the kernel inequality at the time $s\le t_0$. Multiplying the kernel inequality by $p_s^2$ and using boundedness of $p_s$ and $\partial_sp_s$ on $X\times X$ gives $\sqrt{\Gamma_x(p_s(x,z))}\le C$ for every $z$ and almost every $x$. By Lemma~\ref{lem:kernel-gradient}\textup{(b)} and the Cauchy--Schwarz inequality, $\|\sqrt{\Gamma(P_sg)}\|_\infty\le C\,\|g\|_2$ for every bounded $g$, and then for every $g\in L^2(X,\mu)$ by truncation. We apply this to $g=(P_{t-2s}-\Pi)\,p_s(y,\cdot)$, for which $P_sg=p_t(y,\cdot)-\mu(X)^{-1}$ and $\|g\|_2\le Ce^{-\lambda_1t}$.

\emph{Step 3: proof of~\textup{(a)}.} For $t\ge3s$ the semigroup identity and $P_{t-s}1=1$ give $p_t\ge\min_{X\times X}p_s>0$. By~\eqref{eq:abstract-compact-decay}, for $t\ge3s$ and every $x$,
\begin{equation*}
\Gamma_y(\log p_t(x,y))-\delta\,\partial_t\log p_t(x,y)\le Ce^{-\lambda_1 t}\le\frac{C}{t}\qquad\text{for almost every }y\,.
\end{equation*}
For $0<t\le t_0$, the right-hand side of~\eqref{eq:ana-LY} is at most $(A+\Lambda t_0)/t$. Since $3s<t_0$, this proves~\textup{(a)}.

\emph{Step 4: proof of~\textup{(b)}.} By~\textup{(a)}, Theorem~\ref{thm:main-semigroup-gradient} applies with $\Lambda=0$, and gives~\eqref{eq:compact-decay} for $t\le3s$. Let $t\ge3s$, let $f\in\mathcal F$ be bounded, and let $f_X$ be its average on $X$. By Lemma~\ref{lem:kernel-gradient}\textup{(b)} applied to $f-f_X$, by~\eqref{eq:abstract-compact-decay}, and by Theorem~\ref{thm:geometry}\textup{(d)} with $p=1$ on a ball which contains $X$,
\begin{equation*}
 \sqrt{\Gamma(P_t f)}\le C e^{-\lambda_1t}\int_X |f-f_X|\,d\mu
 \le C e^{-\lambda_1t}\int_X\sqrt{\Gamma(f)}\,d\mu\le\frac{C e^{-\lambda_1t}}{\min p_s}\,P_t\sqrt{\Gamma(f)}\,.
\end{equation*}
The last inequality uses $p_t\ge\min p_s$. By regularity, $\mathcal F\cap C(X)$ is dense in $\mathcal F$ for the form norm. The continuity of $f\mapsto\sqrt{\Gamma(f)}$ into $L^2(X,\mu)$ and the contractivity of $P_t$ extend~\eqref{eq:compact-decay} to every $f\in\mathcal F$.

\emph{Step 5: optimality.} Let $\varphi_1$ be an eigenfunction for $\lambda_1$. Then $P_t\varphi_1=e^{-\lambda_1t}\varphi_1$, and $\sqrt{\Gamma(\varphi_1)}$ is bounded, by the estimate $\|\sqrt{\Gamma(P_sg)}\|_\infty\le C\|g\|_2$ of Step~2. Thus $\sqrt{\Gamma(P_t\varphi_1)}=e^{-\lambda_1t}\sqrt{\Gamma(\varphi_1)}$, while $P_t\sqrt{\Gamma(\varphi_1)}$ is bounded. Since $\varphi_1$ is not constant, an estimate~\eqref{eq:compact-decay} with an exponent larger than $\lambda_1$ is impossible.
\end{proof}

\subsection{From the kernel to positive solutions}\label{sec:positive-solutions}

To conclude the section, we prove as a consequence of the estimates proved in the section that the Li--Yau inequality for the heat kernel is enough to imply the Li--Yau inequality for every positive solution of the heat equation.

\begin{proposition}\label{prop:positive}
Suppose that the kernel satisfies $\mathrm{LY}(A,\Lambda,\delta)$, and let $0<T\le\infty$. Every positive solution $u$ of the heat equation on $(0,T)\times X$ has a continuous version whose time derivative is continuous, and for every $0<t<T$,
\begin{equation*}
 \Gamma(\log u(t,\cdot))-\delta\,\partial_t\log u(t,\cdot)
 \le \Lambda+\frac At\qquad \mu\text{-almost everywhere}\,.
\end{equation*}
\end{proposition}

\begin{proof}
\emph{Step 1: representation.} The intrinsic distance of~\cite{ESC14} coincides with $d$. Indeed, $(d(x,y)-d(x,\cdot))_+$ is a compactly supported admissible test by Lemma~\ref{lem:Lipschitz-calculus}\textup{(a)}. Closed balls are compact, and Theorem~\ref{thm:geometry}\textup{(b)} and~\textup{(d)} give volume doubling and the $(2,2)$-Poincar\'e inequality with constants uniform in the center on bounded ranges of radii. Thus (ID1) and (ID2) of~\cite[Section~4.1]{ESC14} hold, the latter locally uniformly. We take the continuous version of $u$ given by Lemma~\ref{lem:local-PHI}\textup{(a)}. By~\cite[Corollary~4.2 and Theorem~6.2]{ESC14}, there is a positive Radon measure $\mu_0$ on $X$ such that
\begin{equation}\label{eq:representation}
 u(t,x)=\int_X p_t(x,z)\,d\mu_0(z)\qquad\text{for almost every }(t,x)\in(0,T)\times X\,.
\end{equation}
The locally uniform condition (ID2) rules out the term with zero initial trace in the Widder decomposition~\cite[Section~7, item~5]{ESC14}.

\emph{Step 2: regularity.} The measure $\mu_0$ may be infinite, and we justify the differentiation of~\eqref{eq:representation}. Fix $0<a<b<c<T$ and a compact set $K\subset X$. By~\eqref{eq:representation}, there are $c'\in(c,T)$ and $o\in X$ such that $\int_Xp_{c'}(o,z)\,d\mu_0(z)<\infty$. In this step the constants may depend on these data and on $A$, $\Lambda$, $\delta$. By the two bounds in~\eqref{eq:log-time-kernel}, for $a\le s\le b$ and $x,z\in X$,
\begin{equation*}
 |\partial_s p_s(x,z)|\le C\bigl(1+d(x,z)^2\bigr)\,p_s(x,z)\,.
\end{equation*}
Integrating the lower bound in~\eqref{eq:log-time-kernel} for $\partial_v\log p_v(x,z)$ over $v\in[s,c]$ gives
\begin{equation*}
 p_s(x,z)\le C\exp\bigl(-c_1\,d(x,z)^2\bigr)\,p_c(x,z)\,,
\end{equation*}
where $c_1>0$ is a multiple of $1/b-1/c$. Finally, the Harnack inequality~\eqref{eq:kernel-Harnack} gives $p_c(x,z)\le C\,p_{c'}(o,z)$ for $x\in K$. Hence, for $a\le s\le b$ and $x\in K$, both $p_s(x,z)$ and $|\partial_sp_s(x,z)|$ are bounded by $C\,p_{c'}(o,z)$. By dominated convergence, the integral in~\eqref{eq:representation} and its time derivative are jointly continuous on $(0,T)\times X$. Thus~\eqref{eq:representation} holds everywhere for the continuous version of $u$.

\emph{Step 3: the inequality.} Integrating the kernel Harnack inequality~\eqref{eq:kernel-Harnack} against $\mu_0$ shows that $u$ satisfies the Harnack inequality~\eqref{eq:ana-Harnack} on $I=(0,T)$, with the same constants. By Lemma~\ref{lem:Harnack-form}, every slice $\log u(t,\cdot)$ is locally Lipschitz, belongs to $\mathcal F_{\rm loc}$, and satisfies the asserted inequality.
\end{proof}

\section{Inequalities for the heat kernel measures}\label{sec:heat-functional}

In this section, we give some consequences of the quasi Bakry--\'Emery estimate.  A quasi Bakry--\'Emery estimate $\sqrt{\Gamma(P_sg)}\le\kappa(s)\,P_s\sqrt{\Gamma(g)}$ implies functional inequalities for the heat kernel measures $p_t(x,\cdot)\,\mu$. We apply the interpolation identity~\eqref{eq:phi-interpolation}, following~\cite[Sections~6.1--6.3]{BBBC08} with a coefficient $\kappa$ which depends on time. The results of this section are consequences of Theorem~\ref{thm:main-semigroup-gradient}, and they are not used in the rest of the paper.

Throughout this section, Assumption~\ref{ass:analytic} holds and the kernel satisfies $\mathrm{LY}(A,\Lambda,\delta)$. We write $\kappa(s)=Ce^{C\Lambda s}$ for the coefficient in Theorem~\ref{thm:main-semigroup-gradient}, and
\begin{equation}\label{eq:J-def}
 J_-(t)=\int_0^t \kappa(s)^{-2}\,ds\,,\qquad J_+(t)=\int_0^t \kappa(s)^{2}\,ds\,,\qquad
 \beta(t)=\int_0^t\frac{\kappa(s)}{\sqrt{2J_-(s)}}\,ds\,.
\end{equation}
The three quantities are finite. If $\Lambda=0$, then $J_-(t)=t/C^2$, $J_+(t)=C^2t$ and $\beta(t)=C^2\sqrt{2t}$.

\subsection{Entropy inequalities}\label{sec:entropies}

The interpolation argument for the $\Phi$-entropy bounds is the one in~\cite[Theorem~6.1 and (20)--(23)]{BBBC08}, with the time-dependent factors retained in $J_-(t)$ and $J_+(t)$.

\begin{proposition}\label{prop:functional}
Let $t>0$, and let $J_-$ and $J_+$ be defined by~\eqref{eq:J-def}.
\begin{enumerate}
\item[\textup{(a)}] Let $\Phi$ be twice continuously differentiable on an interval $I$, with $\Phi''>0$ and $1/\Phi''$ concave. Let $f$ be a bounded function with values in a compact subinterval of $I$, such that $f-c\in\mathcal F$ for some constant $c$. Then
\begin{equation}\label{eq:phi-entropies}
 J_-(t)\,\Phi''(P_tf)\,\Gamma(P_tf)
 \le \operatorname{Ent}^{\Phi}_t(f)
 \le J_+(t)\,P_t\bigl(\Phi''(f)\,\Gamma(f)\bigr)
 \qquad\mu\text{-almost everywhere}.
\end{equation}
The first inequality holds more generally if $f-c\in L^2(X,\mu)$.
\item[\textup{(b)}] In particular, the heat kernel measures satisfy the Poincar\'e inequalities \textup{($\Phi(v)=v^2$)}, the Beckner inequalities \textup{($\Phi(v)=v^a$ with $1<a<2$, on $I=(0,\infty)$)}, and the logarithmic Sobolev inequalities \textup{($\Phi(v)=v\log v$)}. For instance, for every bounded $g\in\mathcal F$,
\begin{equation}\label{eq:log-Sobolev}
\operatorname{Ent}_t(g^2)\le4\,J_+(t)\,P_t\Gamma(g)\qquad\mu\text{-almost everywhere}.
\end{equation}
\item[\textup{(c)}] For every bounded positive Borel function $f$, the function $P_tf$ belongs to $\mathcal F_{\rm loc}$ and
\begin{equation}\label{eq:reverse-entropy}
 J_-(t)\,\frac{\Gamma(P_t f)}{P_t f}\le\operatorname{Ent}_t(f)\qquad\mu\text{-almost everywhere}.
\end{equation}
\end{enumerate}
\end{proposition}

\begin{proof}
\textup{(a)} Let $s>0$, let $v$ be a bounded Borel function with values in a compact subinterval of $I$, and let $w\ge0$ be a Borel function. Since $p_s(x,\cdot)\,\mu$ is a probability measure, the Cauchy--Schwarz inequality and Jensen's inequality for the concave function $1/\Phi''$ give
\begin{equation}\label{eq:weighted-CS}
(P_sw)^2\le P_s\bigl(\Phi''(v)\,w^2\bigr)\,P_s\Bigl(\frac1{\Phi''(v)}\Bigr)\le\frac{P_s\bigl(\Phi''(v)\,w^2\bigr)}{\Phi''(P_sv)}\,.
\end{equation}
We use the identity~\eqref{eq:phi-interpolation}. Let $0<s<t$, so that $v_s-c\in\mathcal F$. For the lower bound, apply~\eqref{eq:weighted-CS} with $v=v_s$ and $w=\sqrt{\Gamma(v_s)}$, and then Theorem~\ref{thm:main-semigroup-gradient} to $v_s-c$ at the time $s$:
\begin{equation*}
P_s\bigl(\Phi''(v_s)\,\Gamma(v_s)\bigr)\ge\Phi''(P_tf)\,\bigl(P_s\sqrt{\Gamma(v_s)}\bigr)^2\ge\kappa(s)^{-2}\,\Phi''(P_tf)\,\Gamma(P_tf)\,.
\end{equation*}
Integrating over $s\in(0,t)$ gives the first inequality in~\eqref{eq:phi-entropies}; this argument only uses $f-c\in L^2(X,\mu)$. For the upper bound, suppose that $f-c\in\mathcal F$. Theorem~\ref{thm:main-semigroup-gradient} at the time $t-s$ and~\eqref{eq:weighted-CS} with $v=f$ and $w=\sqrt{\Gamma(f)}$ give
\begin{equation*}
\Phi''(v_s)\,\Gamma(v_s)\le\kappa(t-s)^2\,\Phi''(P_{t-s}f)\,\bigl(P_{t-s}\sqrt{\Gamma(f)}\bigr)^2\le\kappa(t-s)^2\,P_{t-s}\bigl(\Phi''(f)\,\Gamma(f)\bigr)\,.
\end{equation*}
Applying $P_s$ and integrating over $s\in(0,t)$ gives the second inequality.

\textup{(b)} The three functions $\Phi$ satisfy the hypotheses of~\textup{(a)}: $1/\Phi''$ is equal to $1/2$, to $v^{2-a}/(a(a-1))$ and to $v$, respectively. For~\eqref{eq:log-Sobolev}, apply the second inequality in~\eqref{eq:phi-entropies} to $\Phi(v)=v\log v$ and $f=g^2+\varepsilon$, for which $\Phi''(f)\,\Gamma(f)=4g^2\,\Gamma(g)/(g^2+\varepsilon)\le4\,\Gamma(g)$, and let $\varepsilon\downarrow0$.

\textup{(c)} Suppose first that $\varepsilon=\inf f>0$, and let $f_n$ be equal to $f$ on $B(o,n)$ and to $\varepsilon$ outside, for a fixed $o\in X$. Then $f_n-\varepsilon\in L^2(X,\mu)$, and~\textup{(a)} gives~\eqref{eq:reverse-entropy} for $f_n$. As $n\to\infty$, $P_tf_n\to P_tf$ and $\operatorname{Ent}_t(f_n)\to\operatorname{Ent}_t(f)$ pointwise, by bounded convergence. By Lemma~\ref{lem:bounded-data}, $P_tf\in\mathcal F_{\rm loc}$ and $\Gamma(P_tf_n)\to\Gamma(P_tf)$ almost everywhere. This proves~\eqref{eq:reverse-entropy} when $\inf f>0$. For a general bounded positive $f$, apply this case to $f+\varepsilon$ and let $\varepsilon\downarrow0$: since the semigroup is conservative, $\Gamma(P_t(f+\varepsilon))=\Gamma(P_tf)$, and $\operatorname{Ent}_t(f+\varepsilon)\to\operatorname{Ent}_t(f)$ by bounded convergence.
\end{proof}

\subsection{The Wang--Harnack inequality}\label{sec:wang}

The reverse logarithmic Sobolev inequality~\eqref{eq:reverse-entropy} gives the power Harnack inequality of Wang~\cite[Lemma~2.1]{Wang97}, in the normalization of~\cite[(2.11)]{BGS26}.

\begin{proposition}\label{prop:wang}
For every bounded nonnegative Borel function $f$, every $p>1$, $t>0$ and $x,y\in X$,
\begin{equation}\label{eq:wang-harnack}
 (P_t f(x))^p\le P_t(f^p)(y)\,
 \exp\!\left(\frac{p\,d(x,y)^2}{4(p-1)J_-(t)}\right)\,.
\end{equation}
\end{proposition}

\begin{proof}
Suppose first that $\varepsilon\le f\le M$ for some constants $0<\varepsilon<M$. For $b\in[1,p]$ and $z\in X$, put
\begin{equation*}
u_b(z)=P_t(f^b)(z)\,,\qquad E_b(z)=\frac{\operatorname{Ent}_t(f^b)(z)}{u_b(z)}\ge0\,.
\end{equation*}
The functions $u_b(z)$ and $E_b(z)$ are jointly continuous in $(b,z)$. Indeed, $f^b$ and $f^b\log f$ depend continuously on $b$ in the supremum norm, and the probability densities $p_t(z,\cdot)$ depend continuously on $z$ in $L^1(X,\mu)$, since they are continuous in $z$ pointwise and have the same mass. A direct computation gives
\begin{equation}\label{eq:wang-b}
\frac{\partial}{\partial b}\Bigl(\frac1b\log u_b(z)\Bigr)=\frac{E_b(z)}{b^2}\,,
\end{equation}
and~\eqref{eq:reverse-entropy}, applied to $f^b$, gives $\Gamma(\log u_b)\le E_b/J_-(t)$ almost everywhere. By Lemma~\ref{lem:Lipschitz-calculus}\textup{(c)}, the slope of $\log u_b$ at $z$ is at most $\sqrt{E_b(z)/J_-(t)}$.

Let $\gamma:[0,1]\to X$ be a geodesic from $x$ to $y$ with constant speed $d(x,y)$, and put
\begin{equation*}
b(r)=1+(p-1)r\,,\qquad\varphi(r)=\frac1{b(r)}\log u_{b(r)}(\gamma(r))\,,\qquad r\in[0,1]\,.
\end{equation*}
Arguing as in the proof of Lemma~\ref{lem:Harnack-form}, with~\eqref{eq:wang-b} in place of the time derivative, we find that $\varphi$ is Lipschitz and that, at almost every $r$, with $E=E_{b(r)}(\gamma(r))$ and $b=b(r)$,
\begin{equation*}
\varphi'(r)\ge\frac{(p-1)\,E}{b^2}-\frac{d(x,y)}{b}\sqrt{\frac{E}{J_-(t)}}
 \ge -\frac{d(x,y)^2}{4(p-1)J_-(t)}\,.
\end{equation*}
Integrating over $[0,1]$ gives $\frac1p\log P_t(f^p)(y)-\log P_tf(x)\ge-d(x,y)^2/(4(p-1)J_-(t))$, which is~\eqref{eq:wang-harnack}. For a general bounded nonnegative $f$, apply this to $f+\varepsilon$ and let $\varepsilon\downarrow0$.
\end{proof}

\subsection{The Bobkov inequality}\label{sec:bobkov}

Let $\mathcal I=\varphi_0\circ\Phi_0^{-1}$ be the Gaussian isoperimetric function on $[0,1]$, where $\varphi_0$ and $\Phi_0$ are the density and the distribution function of the standard normal law, with $\mathcal I(0)=\mathcal I(1)=0$. It is continuous on $[0,1]$, positive and smooth on $(0,1)$, and $\mathcal I''=-1/\mathcal I$.

\begin{proposition}\label{prop:bobkov}
Let $t>0$.
\begin{enumerate}
\item[\textup{(a)}] For every $f\in\mathcal F$ with $0\le f\le1$,
\begin{equation}\label{eq:bobkov-heat}
 \mathcal I(P_tf)-P_t \mathcal I(f)\le \beta(t)\,P_t\sqrt{\Gamma(f)}\qquad\mu\text{-almost everywhere}.
\end{equation}
\item[\textup{(b)}] For every bounded $f\in\mathcal F$ and almost every $x\in X$,
\begin{equation}\label{eq:L1-heat-Poincare}
 P_t\bigl(|f-P_tf(x)|\bigr)(x)\le 2\,\beta(t)\,P_t\sqrt{\Gamma(f)}(x)\,.
\end{equation}
\end{enumerate}
\end{proposition}

\begin{proof}
\textup{(a)} We follow~\cite[Lemma~6.4 and Theorem~6.5]{BBBC08}. Let $0<\varepsilon<1/2$ and $f_\varepsilon=\varepsilon+(1-2\varepsilon)f$, so that $f_\varepsilon$ takes its values in $[\varepsilon,1-\varepsilon]$ and $f_\varepsilon-\varepsilon\in\mathcal F$. Let
\begin{equation*}
v_s=P_{t-s}f_\varepsilon\,,\qquad\psi_s=P_s\mathcal I(v_s)\,,\qquad D_s=P_s\Bigl(\frac{\Gamma(v_s)}{\mathcal I(v_s)}\Bigr)\,,\qquad0\le s\le t\,,
\end{equation*}
so that $\psi_0=\mathcal I(P_tf_\varepsilon)$ and $\psi_t=P_t\mathcal I(f_\varepsilon)$. The map $s\mapsto v_s-\varepsilon$ is continuous in the form norm on $[0,t]$, so that $s\mapsto\Gamma(v_s)$ is continuous in $L^1(X,\mu)$. Using the kernel and the lower bound for $\mathcal I$ on $[\varepsilon,1-\varepsilon]$, we take jointly measurable versions of $\psi_s$, $D_s$ and $P_s\sqrt{\Gamma(v_s)}$. For each $0<r\le t$, Lemma~\ref{lem:phi-interpolation} applied to $\mathcal I$ and $v_r$ gives
\begin{equation*}
 \psi_0-\psi_r=\int_0^rD_s\,ds\qquad\mu\text{-almost everywhere}\,.
\end{equation*}
The identity at $r=t$ implies that $D_s(x)$ is integrable in $s$ for almost every $x$. By Fubini, for almost every $x$ the function $s\mapsto\psi_s(x)$ agrees for almost every $s$, and at $s=0,t$, with an absolutely continuous function whose derivative is $-D_s(x)$. By Cauchy--Schwarz and Theorem~\ref{thm:main-semigroup-gradient}, again using Fubini, for almost every $x$ and almost every $s$ we have
\begin{equation*}
 -\frac{d}{ds}\psi_s^2
 =2\,\psi_s\,D_s
 \ge 2\bigl(P_s\sqrt{\Gamma(v_s)}\bigr)^2
 \ge 2\,\kappa(s)^{-2}\,\Gamma(P_t f_\varepsilon)\,.
\end{equation*}
Integrating over $(0,t)$ gives $2J_-(t)\,\Gamma(P_t f_\varepsilon)\le \mathcal I(P_t f_\varepsilon)^2-(P_t \mathcal I(f_\varepsilon))^2\le \mathcal I(P_tf_\varepsilon)^2$. We apply this bound at the time $t-s$, which gives $\sqrt{\Gamma(v_s)}\le \mathcal I(v_s)/\sqrt{2J_-(t-s)}$, to one factor $\sqrt{\Gamma(v_s)}$ in $D_s$, and Theorem~\ref{thm:main-semigroup-gradient} at the time $t-s$ to the other one:
\begin{equation*}
D_s\le\frac{1}{\sqrt{2J_-(t-s)}}\,P_s\sqrt{\Gamma(v_s)}\le\frac{\kappa(t-s)}{\sqrt{2J_-(t-s)}}\,P_t\sqrt{\Gamma(f_\varepsilon)}\,.
\end{equation*}
Integrating this bound, which holds for almost every $(s,x)$, gives $\mathcal I(P_tf_\varepsilon)-P_t\mathcal I(f_\varepsilon)\le\beta(t)\,P_t\sqrt{\Gamma(f_\varepsilon)}\le\beta(t)\,P_t\sqrt{\Gamma(f)}$. Letting $\varepsilon\downarrow0$ proves~\eqref{eq:bobkov-heat}.

\textup{(b)} Let $g\in C_c(X)$ with $|g|\le1$. Polarizing the identity~\eqref{eq:phi-interpolation} for $\Phi(v)=v^2$ gives
\begin{equation*}
P_t(fg)-P_tf\,P_tg=2\int_0^tP_s\bigl(\Gamma(P_{t-s}f,P_{t-s}g)\bigr)\,ds\,.
\end{equation*}
By Lemma~\ref{lem:variance-subcommutation}, $\sqrt{\Gamma(P_rg)}\le(2J_-(r))^{-1/2}$ for $r>0$, and by Theorem~\ref{thm:main-semigroup-gradient}, $\sqrt{\Gamma(P_{t-s}f)}\le\kappa(t-s)\,P_{t-s}\sqrt{\Gamma(f)}$. Hence
\begin{equation*}
\bigl|P_t(fg)-P_tf\,P_tg\bigr|\le2\,\beta(t)\,P_t\sqrt{\Gamma(f)}\qquad\mu\text{-almost everywhere}.
\end{equation*}
Let $\mathcal D$ be a countable subset of $\{g\in C_c(X):|g|\le1\}$ which is dense in the unit ball of $C_0(X)$. For almost every $x$ the preceding inequality holds at $x$ for every $g\in\mathcal D$. For such $x$, the total variation of the finite measure $(f-P_tf(x))\,p_t(x,\cdot)\,\mu$ is
\begin{equation*}
P_t\bigl(|f-P_tf(x)|\bigr)(x)=\sup_{g\in\mathcal D}\int_X\bigl(f(y)-P_tf(x)\bigr)g(y)\,p_t(x,y)\,d\mu(y)=\sup_{g\in\mathcal D}\bigl(P_t(fg)-P_tf\,P_tg\bigr)(x)\,,
\end{equation*}
which proves~\eqref{eq:L1-heat-Poincare}.
\end{proof}

\section{A local criterion for the Li--Yau inequality}\label{sec:mechanism}

This section gives a criterion for a differential inequality of Li--Yau type on a cylinder. It is independent of Sections~\ref{sec:consequences}--\ref{sec:heat-functional}. The criterion (Proposition~\ref{prop:local-mechanism}) has two hypotheses on the nonnegative solutions on small cylinders: the Harnack inequality at a fixed point~\eqref{eq:same-point-Harnack} and the gradient estimate~\eqref{eq:local-inputs}. These are the two estimates of Theorem~\ref{thm:elliptic-LY}\textup{(vi)}. Section~\ref{sec:hub} derives them from the parabolic Harnack inequality and an interior Poisson estimate. Throughout this section, Assumption~\ref{ass:analytic} holds.

\subsection{Regular solutions and cylinder estimates}\label{sec:mechanism-setting}

Recall from Section~\ref{sec:intro-characterization} the cylinders
\begin{equation*}
Q_R(t,x)=(t-R^2,t]\times B(x,R)\,,\qquad\overline Q_R(t,x)=[t-R^2,t]\times\overline B(x,R)\,,
\end{equation*}
where $t\in\mathbb R$, $x\in X$ and $R>0$. A solution on a closed cylinder is a solution, in the sense of Definition~\ref{def:weak-solution}, on an open neighborhood of this cylinder. It is nonnegative, or positive, if it has this property on the closed cylinder. Constants are solutions. We first work with the following class of solutions, and we remove this restriction at the end of the section by a mollification in time.

\begin{definition}\label{def:regular-solution}
A solution $v$ on an open cylinder $I\times U$ is \emph{regular} if
\begin{enumerate}
\item[\textup{(a)}] $v$ and all its time derivatives $\partial_t^kv$ have jointly continuous versions on $I\times U$, and
\item[\textup{(b)}] for every Lipschitz function $\chi$ with compact support in $U$, the map $s\mapsto\chi\,v(s)$ is smooth from $I$ into $\mathcal F$.
\end{enumerate}
\end{definition}

If $v$ is a regular solution, then so is $\partial_tv$, and for every $s\in I$ the function $v(s)$ satisfies $Lv(s)=\partial_tv(s)$ on $U$ in the weak sense:
\begin{equation}\label{eq:slice-equation}
\mathcal E(v(s),\phi)=-\int_U\partial_tv(s)\,\phi\,d\mu\qquad\text{for every $\phi\in\mathcal F$ with compact support in $U$.}
\end{equation}
Indeed, by~\textup{(a)} and~\textup{(b)} both sides of the weak equation in Definition~\ref{def:weak-solution} are continuous in time. By Lemma~\ref{lem:kernel-L2} and Lemma~\ref{lem:Lipschitz-calculus}\textup{(b)}, the kernel sections $(t,y)\mapsto p_t(x,y)$ are regular solutions on $(0,\infty)\times X$.

Fix a cylinder $\overline Q_R(t_0,x_0)$ and constants $b\ge1$, $C_{\mathrm H}\ge1$, $C_\Gamma>0$ and $0<\eta<1$. We consider two hypotheses on the nonnegative regular solutions $v$ on the subcylinders $\overline Q_{b\sqrt h}(s,z)\subset\overline Q_R(t_0,x_0)$, where $h>0$, namely the two estimates of Theorem~\ref{thm:elliptic-LY}\textup{(vi)}:
\begin{equation}\tag{H}
 v(s-h,z)\le C_{\mathrm H}\,v(s,z)\,,
\end{equation}
\begin{equation}\tag{G}
 \sqrt{\Gamma(v(s-h))}(y)\le\frac{C_\Gamma}{\sqrt h}\,v(s,y)
 \qquad\text{for $\mu$-almost every }y\in B(z,\eta\sqrt h)\,.
\end{equation}
Lemma~\ref{lem:temporal} uses~\eqref{eq:same-point-Harnack} to bound the logarithmic time derivative from below. Proposition~\ref{prop:local-mechanism} combines this bound with~\eqref{eq:local-inputs} to obtain the interior Li--Yau inequality.

\subsection{A lower bound for the time derivative}\label{sec:temporal}

Let $u$ be a positive regular solution. If $m>\sup(-\partial_t\log u)_+$ on a cylinder, then $w=\partial_tu+mu$ is a positive regular solution on this cylinder, and $\partial_\sigma\bigl(e^{-m\sigma}u(s-\sigma)\bigr)=-e^{-m\sigma}w(s-\sigma)$. Applying~\eqref{eq:same-point-Harnack} to $u$ and to $w$, we bound $-\partial_t\log u$ on a smaller cylinder by a fixed fraction of $m$, up to a multiple of the inverse square of the difference of the two radii. An iteration on concentric cylinders gives the following lemma.

\begin{lemma}\label{lem:temporal}
Let $b\ge1$ and $C_{\mathrm H}\ge1$. There is a constant $\theta_0=\theta_0(b,C_{\mathrm H})\ge0$ with the following property. Suppose that~\eqref{eq:same-point-Harnack} holds for every nonnegative regular solution on every subcylinder $\overline Q_{b\sqrt h}(s,z)\subset\overline Q_R(t_0,x_0)$. Then every positive regular solution $u$ on $\overline Q_R(t_0,x_0)$ satisfies
\begin{equation}\label{eq:temporal}
 \partial_t\log u\ge-\frac{\theta_0}{(R-r)^2}
 \quad\text{on }\overline Q_r(t_0,x_0),\qquad 0<r<R\,.
\end{equation}
In particular, $\partial_t\log u(t_0,x_0)\ge-\theta_0/R^2$.
\end{lemma}

\begin{proof}
For $0<r\le R$ put
\begin{equation*}
F(r)=\sup_{\overline Q_r(t_0,x_0)}(-\partial_t\log u)_+\,.
\end{equation*}
This quantity is finite, since $u$ is continuous and positive and $\partial_tu$ is continuous on the compact set $\overline Q_R(t_0,x_0)$.

\emph{Step 1: a recursive inequality.} Let $0<r<a\le R$. We prove that
\begin{equation}\label{eq:temporal-recursion}
F(r)\le \lambda\,F(a)+\frac{\lambda\,b^2}{(a-r)^2}\,,\qquad \lambda=1-\frac1{C_{\mathrm H}}\,.
\end{equation}
Let $h=(a-r)^2/b^2$ and $m>F(a)$. The function $w=\partial_tu+mu$ is a positive regular solution on $\overline Q_a(t_0,x_0)$. Let $(s,z)\in\overline Q_r(t_0,x_0)$ and $0<\sigma\le h$. Since $r+b\sqrt\sigma\le a$ and $r^2+(a-r)^2\le a^2$, we have $\overline Q_{b\sqrt\sigma}(s,z)\subset\overline Q_a(t_0,x_0)$. Hence~\eqref{eq:same-point-Harnack} applies to $u$ with the step $h$ and to $w$ with the step $\sigma$. Since $\partial_\sigma\bigl(e^{-m\sigma}u(s-\sigma,z)\bigr)=-e^{-m\sigma}w(s-\sigma,z)$, we get at the point $z$
\begin{equation*}
 \bigl(1-C_{\mathrm H}\,e^{-mh}\bigr)u(s)
 \le u(s)-e^{-mh}u(s-h)
 =\int_0^h e^{-m\sigma}w(s-\sigma)\,d\sigma
 \le C_{\mathrm H}\,\frac{1-e^{-mh}}m\,w(s)\,.
\end{equation*}
Dividing by $u(s)$ and using $w/u=\partial_t\log u+m$, this reads
\begin{equation*}
-\partial_t\log u(s,z)\le\frac{\lambda\,m}{1-e^{-mh}}\le \lambda\,\Bigl(m+\frac1h\Bigr)\,,
\end{equation*}
because $e^{mh}-1\ge mh$. Taking the supremum over $(s,z)$ and letting $m\downarrow F(a)$ gives~\eqref{eq:temporal-recursion}.

\emph{Step 2: iteration.} If $\lambda=0$, then $F=0$ and we take $\theta_0=0$. Otherwise choose $\tau=(1+\sqrt \lambda)/2$, so that $\sqrt \lambda<\tau<1$, and let $N=\sup_{0<r<R}(R-r)^2F(r)$, which is finite. For $0<r<R$ take $a=R-\tau(R-r)$ in~\eqref{eq:temporal-recursion}. Since $R-a=\tau(R-r)$ and $a-r=(1-\tau)(R-r)$,
\begin{equation*}
(R-r)^2F(r)\le\frac \lambda{\tau^2}\,(R-a)^2F(a)+\frac{\lambda\,b^2}{(1-\tau)^2}\le\frac \lambda{\tau^2}\,N+\frac{\lambda\,b^2}{(1-\tau)^2}\,.
\end{equation*}
Hence $N\le\theta_0:=\lambda\,b^2\,(1-\tau)^{-2}\,(1-\lambda/\tau^2)^{-1}$, which is~\eqref{eq:temporal}. The last assertion follows by letting $r\downarrow0$.
\end{proof}

\subsection{The differential inequality}\label{sec:local-mechanism}

Let $u$ be a positive regular solution on $\overline Q_R(t_0,x_0)$. By Lemma~\ref{lem:temporal}, the function $w=\partial_tu+\theta u$ is a nonnegative regular solution on a smaller cylinder, where $\theta$ is a fixed multiple of $R^{-2}$. Since $\partial_\sigma\bigl(e^{-\theta\sigma}u(s-\sigma)\bigr)=-e^{-\theta\sigma}w(s-\sigma)$, the function $u(s)$ is the sum of $e^{-\theta h}u(s-h)$ and of an integral of $w(s-\sigma)$ over $0<\sigma<h$. Applying~\eqref{eq:local-inputs} to $u$ and to $w$, we obtain $\sqrt{\Gamma(\log u(s))}\le C_\Gamma\bigl(h^{-1/2}+2E\sqrt h\bigr)$ with $E=\partial_t\log u(s)+\theta$, for all steps $0<h\le h_1$, where $h_1$ is a fixed multiple of $R^2$. The choice $h=(E+h_1^{-1})^{-1}$ gives the inequality.

\begin{proposition}\label{prop:local-mechanism}
Let $b\ge1$, $C_{\mathrm H}\ge1$, $C_\Gamma>0$ and $0<\eta<1$. Suppose that~\eqref{eq:same-point-Harnack} and~\eqref{eq:local-inputs} hold for every nonnegative regular solution on every subcylinder $\overline Q_{b\sqrt h}(s,z)\subset\overline Q_R(t_0,x_0)$. Let $\theta_0=\theta_0(b,C_{\mathrm H})$ be the constant of Lemma~\ref{lem:temporal} and let $\delta=\max\{1,9C_\Gamma^2\}$. Then every positive regular solution $u$ on $\overline Q_R(t_0,x_0)$ satisfies, for every $s\in(t_0-R^2/16,t_0]$,
\begin{equation}\label{eq:local-mechanism}
 \Gamma(\log u(s))-\delta\,\partial_t\log u(s)
 \le \frac{\delta\,(4\theta_0+16b^2)}{R^2}\qquad\mu\text{-almost everywhere on }B(x_0,R/4)\,.
\end{equation}
\end{proposition}

\begin{proof}
\emph{Step 1: an auxiliary solution.} By Lemma~\ref{lem:temporal} with $r=R/2$,
\begin{equation*}
w=\partial_tu+\theta\,u\ge0\quad\text{on }\overline Q_{R/2}(t_0,x_0)\,,\qquad\theta=\frac{4\theta_0}{R^2}\,.
\end{equation*}
The function $w$ is a regular solution. Put $h_1=R^2/(16b^2)$ and fix $s\in(t_0-R^2/16,t_0]$. For $0<h\le h_1$ and $z\in B(x_0,R/4)$, the cylinder $\overline Q_{b\sqrt h}(s,z)$ is contained in $\overline Q_{R/2}(t_0,x_0)$. Since countably many balls $B(z,\eta\sqrt h)$ with $z\in B(x_0,R/4)$ cover $B(x_0,R/4)$, the hypothesis~\eqref{eq:local-inputs}, applied to $u$ and to $w$, gives, almost everywhere on $B(x_0,R/4)$,
\begin{equation}\label{eq:G-u-w}
 \sqrt{\Gamma(u(s-h))}\le\frac{C_\Gamma}{\sqrt h}\,u(s)\,,\qquad
 \sqrt{\Gamma(w(s-h))}\le\frac{C_\Gamma}{\sqrt h}\,w(s)\,.
\end{equation}

\emph{Step 2: integration in time.} Fix $0<h\le h_1$. Since $\partial_\sigma\bigl(e^{-\theta\sigma}u(s-\sigma)\bigr)=-e^{-\theta\sigma}w(s-\sigma)$,
\begin{equation}\label{eq:time-integral}
u(s)=e^{-\theta h}\,u(s-h)+\int_0^he^{-\theta\sigma}\,w(s-\sigma)\,d\sigma\,.
\end{equation}
We claim that, almost everywhere on $B(x_0,R/4)$,
\begin{equation}\label{eq:gradient-time-integral}
\sqrt{\Gamma(u(s))}\le e^{-\theta h}\sqrt{\Gamma(u(s-h))}+2\,C_\Gamma\sqrt h\,w(s)\,.
\end{equation}
Let $\chi$ be a Lipschitz function with compact support in $B(x_0,R/2)$ which equals $1$ on $B(x_0,R/4)$. By Definition~\ref{def:regular-solution}\textup{(b)}, the map $\sigma\mapsto\chi\,w(s-\sigma)$ is continuous from $[0,h]$ into $\mathcal F$. Hence~\eqref{eq:time-integral}, multiplied by $\chi$, is an identity in $\mathcal F$, in which the integral is a limit in $\mathcal F$ of Riemann sums. By~\eqref{eq:Gamma-calculus}, the map $v\mapsto\sqrt{\Gamma(v)}$ is sublinear and it is a contraction from $\mathcal F$ into $L^2(X,\mu)$. Applying it to the Riemann sums and passing to the limit, we obtain
\begin{equation*}
\sqrt{\Gamma(\chi\,u(s))}\le e^{-\theta h}\sqrt{\Gamma(\chi\,u(s-h))}+\int_0^he^{-\theta\sigma}\sqrt{\Gamma(\chi\,w(s-\sigma))}\,d\sigma\qquad\mu\text{-almost everywhere},
\end{equation*}
where the last integral is the Riemann integral of a continuous map from $[0,h]$ into $L^2(X,\mu)$. On $B(x_0,R/4)$ we have $\chi=1$, and the second inequality in~\eqref{eq:G-u-w} gives $\sqrt{\Gamma(w(s-\sigma))}\le C_\Gamma\,\sigma^{-1/2}\,w(s)$ almost everywhere, for each $\sigma\in(0,h]$. Testing against nonnegative functions of $L^2(B(x_0,R/4))$, we conclude that on this ball the integral is at most $C_\Gamma\,w(s)\int_0^h\sigma^{-1/2}\,d\sigma=2\,C_\Gamma\sqrt h\,w(s)$. This proves~\eqref{eq:gradient-time-integral}.

\emph{Step 3: optimization.} By~\eqref{eq:gradient-time-integral} and the first inequality in~\eqref{eq:G-u-w}, after division by $u(s)$,
\begin{equation}\label{eq:score-h}
 \sqrt{\Gamma(\log u(s))}\le C_\Gamma\Bigl(\frac1{\sqrt h}+2E\sqrt h\Bigr)\,,\qquad E=\frac{w(s)}{u(s)}=\partial_t\log u(s)+\theta\ge0\,,
\end{equation}
almost everywhere on $B(x_0,R/4)$. There is a set of full measure in $B(x_0,R/4)$ on which~\eqref{eq:score-h} holds for all rational $h\in(0,h_1]$, hence for all $h\in(0,h_1]$, since the right-hand side is continuous in $h$. At each point of this set we take $h=(E+h_1^{-1})^{-1}\le h_1$. Then $h^{-1/2}=\sqrt{E+h_1^{-1}}$ and $2E\sqrt h\le2\sqrt{E+h_1^{-1}}$, so that
\begin{equation*}
\Gamma(\log u(s))\le9\,C_\Gamma^2\,\bigl(E+h_1^{-1}\bigr)\le\delta\Bigl(\partial_t\log u(s)+\frac{4\theta_0+16b^2}{R^2}\Bigr)\,.\qedhere
\end{equation*}
\end{proof}

\subsection{Parabolic Harnack inequality and interior Poisson estimate}\label{sec:hub}

We now give two conditions on the Dirichlet space which imply~\eqref{eq:same-point-Harnack} and~\eqref{eq:local-inputs}. The parabolic Harnack inequality gives~\eqref{eq:same-point-Harnack}. Through Lemma~\ref{lem:temporal} it also bounds the time derivative of a nonnegative solution $v$, so that each function $v(s-h,\cdot)$ solves a Poisson equation with a bounded right-hand side, and the interior Poisson estimate gives~\eqref{eq:local-inputs} (Lemma~\ref{lem:backward-harmonic}). Let $U\subset X$ be open, let $f\in\mathcal F_{\rm loc}(U)$ and $g\in L^\infty(U)$. We say that $Lf=g$ on $U$ in the weak sense if $\mathcal E(f,\phi)=-\int_Ug\,\phi\,d\mu$ for every $\phi\in\mathcal F$ with compact support in $U$.

\begin{definition}\label{def:hub}
Let $0<r_0\le\infty$, $C_{\mathrm{PH}}\ge1$ and $C_{\mathrm{PE}}\ge1$.
\begin{enumerate}
\item[\textup{(a)}] The \emph{parabolic Harnack inequality} holds up to the radius $r_0$ if, for all $s\in\mathbb R$, $z\in X$ and $0<r\le r_0$, every nonnegative solution $v$ on $[s-4r^2,s]\times\overline B(z,2r)$ satisfies
\begin{equation}\tag{PHI}\label{eq:local-PHI}
 \sup_{[s-3r^2,s-2r^2]\times B(z,r)}v
 \le C_{\mathrm{PH}}\inf_{[s-r^2,s]\times B(z,r)}v\,.
\end{equation}
\item[\textup{(b)}] The \emph{interior Poisson estimate} holds up to the radius $r_0$ if, for all $z\in X$ and $0<r\le r_0$, every bounded function $f\in\mathcal F_{\rm loc}(B(z,2r))$ such that $Lf$ is bounded on $B(z,2r)$ in the weak sense satisfies
\begin{equation}\tag{PE}\label{eq:local-poisson}
 \bigl\|\sqrt{\Gamma(f)}\bigr\|_{L^\infty(B(z,r))}
 \le C_{\mathrm{PE}}\left(\frac1r\,\|f\|_{L^\infty(B(z,2r))}
            +r\,\|Lf\|_{L^\infty(B(z,2r))}\right).
\end{equation}
\end{enumerate}
\end{definition}

In~\eqref{eq:local-PHI} the supremum and the infimum are essential ones. For continuous solutions they are the ordinary ones, since $\mu$ has full support.

\begin{lemma}\label{lem:backward-harmonic}
Suppose that~\eqref{eq:local-PHI} and~\eqref{eq:local-poisson} hold up to the radius $r_0$. Then~\eqref{eq:same-point-Harnack} and~\eqref{eq:local-inputs} hold for every nonnegative regular solution on every cylinder $\overline Q_{3\sqrt h}(s,z)$ with $3\sqrt h\le r_0$, with the constants
\begin{equation*}
b=3\,,\qquad C_{\mathrm H}=C_{\mathrm{PH}}\,,\qquad\eta=\frac18\,,\qquad C_\Gamma=8\,C_{\mathrm{PE}}\,C_{\mathrm{PH}}\,(1+\theta_0)\,,\qquad\theta_0=\theta_0(3,C_{\mathrm{PH}})\,.
\end{equation*}
\end{lemma}

\begin{proof}
Put $\rho=\sqrt h$, and let $v$ be a nonnegative regular solution on $\overline Q_{3\rho}(s,z)$. We apply~\eqref{eq:local-PHI} with the radius $r=\sqrt{2h/5}$, for which $[s-4r^2,s]\times\overline B(z,2r)\subset\overline Q_{3\rho}(s,z)$ and $r\ge\rho/2$:
\begin{equation}\label{eq:PHI-applied}
 \sup_{[s-6h/5,\,s-4h/5]\times B(z,\rho/2)}v
 \le S:=C_{\mathrm{PH}}\inf_{y\in B(z,\rho/2)}v(s,y)\,.
\end{equation}
In particular $v(s-h,z)\le C_{\mathrm{PH}}\,v(s,z)$, which is~\eqref{eq:same-point-Harnack}.

Let $y\in B(z,\rho/4)$. The cylinder $\overline Q_{\rho/8}(s-h,y)$ is contained in $[s-6h/5,s-4h/5]\times B(z,\rho/2)$. For $\varepsilon>0$, the functions $v+\varepsilon$ and $S-v+\varepsilon$ are positive regular solutions on this cylinder, by~\eqref{eq:PHI-applied}. By what we have just proved, \eqref{eq:same-point-Harnack} holds on its subcylinders with $b=3$ and $C_{\mathrm H}=C_{\mathrm{PH}}$. Lemma~\ref{lem:temporal}, applied to these two solutions at the point $(s-h,y)$, gives after $\varepsilon\downarrow0$
\begin{equation*}
 -\frac{64\,\theta_0}{h}\,v(s-h,y)\le\partial_t v(s-h,y)\le\frac{64\,\theta_0}{h}\,\bigl(S-v(s-h,y)\bigr)\,.
\end{equation*}
Thus the function $f=v(s-h,\cdot)$ satisfies $0\le f\le S$ and $|\partial_tv(s-h,\cdot)|\le64\,\theta_0\,S/h$ on $B(z,\rho/4)$, and $Lf=\partial_tv(s-h,\cdot)$ there in the weak sense, by~\eqref{eq:slice-equation}. The estimate~\eqref{eq:local-poisson} with the radius $\rho/8$ gives
\begin{equation*}
\bigl\|\sqrt{\Gamma(v(s-h))}\bigr\|_{L^\infty(B(z,\rho/8))}\le C_{\mathrm{PE}}\Bigl(\frac8\rho\,S+\frac\rho8\,\frac{64\,\theta_0\,S}{h}\Bigr)=\frac{8\,C_{\mathrm{PE}}\,(1+\theta_0)}{\sqrt h}\,S\,.
\end{equation*}
Since $S\le C_{\mathrm{PH}}\,v(s,y)$ for $y\in B(z,\rho/8)$, this is~\eqref{eq:local-inputs}.
\end{proof}

\begin{proposition}[Local Li--Yau inequality]\label{prop:hub-LY}
Suppose that~\eqref{eq:local-PHI} holds for all nonnegative solutions, and that~\eqref{eq:local-poisson} holds, up to the radius $r_0$. There are constants $\delta\ge1$ and $C$, depending only on $C_{\mathrm{PH}}$ and $C_{\mathrm{PE}}$, with the following properties.
\begin{enumerate}
\item[\textup{(a)}] Every positive weak solution $u$ on $\overline Q_R(t_0,x_0)$ with $R\le r_0$ has a continuous version. Its distributional time derivative is locally bounded on $(t_0-R^2,t_0)\times B(x_0,R)$, and
\begin{equation}\label{eq:elliptic-local-LY}
 \Gamma(\log u)-\delta\,\partial_t\log u\le\frac C{R^2}
 \quad\text{$ds\,d\mu$-almost everywhere on }Q_{R/4}(t_0,x_0)\,.
\end{equation}
If $u$ is regular, the inequality holds at each time $s\in(t_0-R^2/16,t_0]$, almost everywhere on $B(x_0,R/4)$.
\item[\textup{(b)}] For every $x\in X$ and $t>0$,
\begin{equation}\label{eq:hub-kernel-LY}
 \Gamma_y(\log p_t(x,y))-\delta\,\partial_t\log p_t(x,y)
 \le C\Bigl(\frac4t+\frac1{r_0^{2}}\Bigr)\qquad\text{for $\mu$-almost every $y$.}
\end{equation}
\end{enumerate}
\end{proposition}

\begin{proof}
\emph{Regular solutions.} Let $u$ be a positive regular solution on $\overline Q_R(t_0,x_0)$ with $R\le r_0$. Every subcylinder $\overline Q_{3\sqrt h}(s,z)\subset\overline Q_R(t_0,x_0)$ satisfies $3\sqrt h\le r_0$. Hence Lemma~\ref{lem:backward-harmonic} and Proposition~\ref{prop:local-mechanism} give~\eqref{eq:elliptic-local-LY} at each time, with $\delta=\max\{1,9C_\Gamma^2\}$ and $C=\delta\,(4\theta_0+144)$.

\emph{The heat kernel.} Fix $x\in X$ and $t>0$, and let $R=\min\{\sqrt t/2,r_0\}$. For every $x_0\in X$ the kernel section $u(s,y)=p_s(x,y)$ is a positive regular solution on $\overline Q_R(t,x_0)$. Hence~\eqref{eq:elliptic-local-LY} holds at the time $t$ almost everywhere on $B(x_0,R/4)$. Countably many such balls cover $X$, and $R^{-2}\le4/t+r_0^{-2}$. This proves~\textup{(b)}.

\emph{General solutions.} Let $u$ be a positive solution on $\overline Q_R(t_0,x_0)$. The parabolic Harnack inequality and the oscillation argument give a locally H\"older continuous version~\cite[Proposition~3.1]{Sturm96}. By~\eqref{eq:local-PHI}, this version is strictly positive in the interior of $\overline Q_R(t_0,x_0)$. Fix $R'<R$ and $t_0'<t_0$ such that $\overline Q_{R'}(t_0',x_0)$ is contained in that interior. Let $(\zeta_\varepsilon)_{\varepsilon>0}$ be a nonnegative smooth approximate identity with $\zeta_\varepsilon$ supported in $(-\varepsilon,\varepsilon)$. For sufficiently small $\varepsilon$,
\begin{equation*}
 u_\varepsilon(s,y)=\int_{\mathbb R}\zeta_\varepsilon(\tau)\,u(s-\tau,y)\,d\tau
\end{equation*}
is defined and positive on a neighborhood of $\overline Q_{R'}(t_0',x_0)$. Since the form does not depend on time, $u_\varepsilon$ and all its time derivatives are continuous solutions. For each Lipschitz function $\chi$ with compact support in the spatial domain, $s\mapsto\chi\,u_\varepsilon(s)$ is a time convolution of an element of $L^2_{\rm loc}(ds;\mathcal F)$, so it is smooth into $\mathcal F$. Thus $u_\varepsilon$ is regular and satisfies~\eqref{eq:elliptic-local-LY} with $R'$ and $t_0'$ in place of $R$ and $t_0$.

On compact subsets of the interior, $u_\varepsilon\to u$ uniformly and $\chi\,u_\varepsilon\to\chi\,u$ in $L^2(ds;\mathcal F)$. Positivity and the chain rule then give $\Gamma(\log u_\varepsilon)\to\Gamma(\log u)$ in $L^1_{\rm loc}$ and distributional convergence of the time derivatives of $u_\varepsilon$ and $\log u_\varepsilon$ to those of $u$ and $\log u$, respectively. Let $M$ be a uniform bound for $u_\varepsilon$ on a relatively compact interior cylinder. Lemma~\ref{lem:temporal} applied to $u_\varepsilon+1$ and $M+1-u_\varepsilon$ bounds $|\partial_tu_\varepsilon|$ on every smaller cylinder, independently of $\varepsilon$. Since $u$ is bounded away from zero on compact subsets of the interior, the same holds for $|\partial_t\log u_\varepsilon|$. These bounds pass to the distributional derivatives of $u$ and $\log u$ in the open cylinder. Passing to the weak-$*$ limit in the time derivative and the $L^1_{\rm loc}$ limit in the energy density gives the differential inequality for $u$ almost everywhere on $Q_{R'/4}(t_0',x_0)$. Letting $R'\uparrow R$ and $t_0'\uparrow t_0$ along a sequence of interior cylinders gives~\eqref{eq:elliptic-local-LY}, since the terminal time slice has zero space--time measure. For related time regularity results under cutoff and off-diagonal hypotheses, see~\cite[Theorem~5 and Corollary~1]{HSC24} and~\cite[Theorem~1.1]{HSC23}.
\end{proof}

\section{Characterizations of the Li--Yau inequality}\label{sec:elliptic}

In this section we prove Theorems~\ref{thm:elliptic-LY} and~\ref{thm:local-characterizations}. Assumption~\ref{ass:analytic} holds throughout, and $0<R_0\le\infty$ is fixed, with $R_0^{-2}=0$ if $R_0=\infty$.

\subsection{Scheme of the proof}\label{sec:scheme}

In the diagram below, \eqref{eq:local-PHI} and~\eqref{eq:local-poisson} denote the parabolic Harnack inequality and the interior Poisson estimate at scales up to $cR_0$, as in Theorem~\ref{thm:local-characterizations}\textup{(a)}.
\begin{equation*}
\begin{tikzpicture}[baseline=(iii.base),
  imp/.style={double equal sign distance,-{Implies},shorten <=1.5pt,shorten >=1.5pt}]
 \node (i) at (0,0) {\textup{(i)}};
 \node (iv) at (1.6,.7) {\textup{(iv)}};
 \node (v) at (1.6,-.7) {\textup{(v)}};
 \node (iii) at (3.2,0) {\textup{(iii)}};
 \node (ii) at (5.1,.7) {\textup{(ii)}};
 \node (local) at (7.2,0) {\eqref{eq:local-PHI}\,$+$\,\eqref{eq:local-poisson}};
 \node (vi) at (3.2,-1.5) {\textup{(vi)}};
 \draw[imp] (i) -- (iv);
 \draw[imp] (i) -- (v);
 \draw[imp] (i) -- (iii);
 \draw[imp] (iv) -- (iii);
 \draw[imp] (v) -- (iii);
 \draw[imp] (iii) -- (ii);
 \draw[imp] (ii) -- (local);
 \draw[imp] (iii) -- (local);
 \draw[imp] (local.south) |- (vi.east);
 \draw[imp] (vi.west) -| (i.south);
\end{tikzpicture}
\end{equation*}
The implication \textup{(i)}$\Rightarrow$\textup{(iii)} follows from Corollary~\ref{cor:SD-LY} and Theorem~\ref{thm:geometry}\textup{(b)}. The implications from~\textup{(i)} to~\textup{(iv)} and to~\textup{(v)} are consequences of Theorems~\ref{thm:geometry}\textup{(e)} and~\ref{thm:main-semigroup-gradient}, and the implications \textup{(iv)}$\Rightarrow$\textup{(iii)} and \textup{(v)}$\Rightarrow$\textup{(iii)} are short (Section~\ref{sec:from-i}). In particular, the cycle \textup{(i)}$\Rightarrow$\textup{(iii)}$\Rightarrow$\textup{(ii)}$\Rightarrow$\textup{(vi)}$\Rightarrow$\textup{(i)} does not use Section~\ref{sec:gradients}, which serves only to add the conditions~\textup{(iv)} and~\textup{(v)} to the list. Under~\textup{(iii)}, the weak Bakry--\'Emery estimate and a first-moment estimate for the heat kernel yield, at every scale $r\le R_0$, cutoff functions $\chi$ with $\|L\chi\|_\infty\le C/r^2$ (Lemma~\ref{lem:rev-cut}). These cutoffs control the loss of heat on a larger ball in the proof of the $(2,2)$-Poincar\'e inequality, and they localize the interior Poisson estimate, which contains the Cheng--Yau estimate (Section~\ref{sec:rev-iii}). Under~\textup{(ii)}, volume doubling and the $(2,2)$-Poincar\'e inequality give the parabolic Harnack inequality~\cite{Gri91,SC92,Sturm96}, and harmonic replacement on concentric balls gives the interior Poisson estimate from the Cheng--Yau estimate (Section~\ref{sec:rev-ii}). Finally,~\eqref{eq:local-PHI} and~\eqref{eq:local-poisson} imply the two estimates of~\textup{(vi)} (Lemma~\ref{lem:backward-harmonic}), and the local criterion of Section~\ref{sec:mechanism} gives~\textup{(i)} (Section~\ref{sec:proof-C}).

\

\emph{Conventions.} All radii and times are finite, also when $R_0=\infty$. In each implication, the constants $c$ and $C$ depend only on the constants in its hypotheses. We denote by $C_{\mathrm D}$ the constant in~\eqref{eq:iii-doubling} and by $C_{\mathrm{wBE}}$ the constant in~\eqref{eq:iii-gradient}. Weak equations $Lf=g$ on an open set are understood as in Section~\ref{sec:hub}.

\subsection{Volume comparison and the local parabolic Harnack inequality}\label{sec:rev-vol}

\begin{lemma}\label{lem:rev-vol}
Suppose that~\eqref{eq:iii-doubling} holds. There are constants $C,a,\nu>0$, depending only on $C_{\mathrm D}$, such that, for all $x,y\in X$, $0<s\le R_0$, $R>0$ and $0<\varepsilon\le1$,
\begin{equation}\label{eq:rev-vol}
 V(x,R)\le C\,e^{aR/s}\,V(x,s)\,,\qquad
 V(y,s)\le C\,e^{a\,d(x,y)/s}\,V(x,s)\,,\qquad
 V(x,s)\le C\,\varepsilon^{-\nu}\,V(x,\varepsilon s)\,.
\end{equation}
\end{lemma}

\begin{proof}
We use the covering argument of~\cite[Lemma~5.2.7]{SC01}. Fix~$s\le R_0$ and~$\rho\ge s$, and take a maximal~$s$-separated set in~$B(x,\rho-s/2)$. The balls of radius~$s/2$ about these points are disjoint and lie in~$B(x,\rho)$. The concentric balls of radius~$2s$ cover~$B(x,\rho+s/2)$, since each point of this ball can be moved by less than~$s$ along a geodesic toward~$x$ into~$B(x,\rho-s/2)$. Two applications of~\eqref{eq:iii-doubling} give~$V(x,\rho+s/2)\le C_{\mathrm D}^2 V(x,\rho)$. Iteration from~$\rho=s$ gives the first estimate in~\eqref{eq:rev-vol}, and~$B(y,s)\subset B(x,s+d(x,y))$ gives the second. Iterating doubling at dyadic radii below~$s$ gives the third.
\end{proof}

Volume doubling and the $(2,2)$-Poincar\'e inequality imply the parabolic Harnack inequality, by the theorem of Grigor'yan, Saloff-Coste and Sturm. We use its version at a fixed scale.

\begin{lemma}\label{lem:local-PHI}
Suppose that~\eqref{eq:iii-doubling} and~\eqref{eq:P-R0} hold. There are constants $c\in(0,1)$ and $C\ge1$, depending only on the constants in these two conditions, with the following properties.
\begin{enumerate}
\item[\textup{(a)}] The parabolic Harnack inequality~\eqref{eq:local-PHI} holds for all nonnegative solutions up to the radius $cR_0$, with the constant $C$. Solutions of the heat equation and weakly harmonic functions have continuous versions.
\item[\textup{(b)}] For $0<s\le cR_0$ and $z,w\in X$ with $d(z,w)\le4s$,
\begin{equation}\label{eq:rev-ndl}
 p_{s^2}(z,w)\ge\frac c{V(z,s)}\,.
\end{equation}
\item[\textup{(c)}] For $0<s\le cR_0/2$, every positive weakly harmonic function $u$ on a neighborhood of $\overline B(w,4s)$ satisfies $\sup_{B(w,2s)}u\le C\inf_{B(w,2s)}u$.
\end{enumerate}
\end{lemma}

\begin{proof}
At the prescribed scale,~\cite[Theorem~2.7, \textup{(1)}$\Rightarrow$\textup{(2)},\textup{(3)}]{HSC01} gives the parabolic Harnack inequality and the lower bound. For the Harnack inequality and H\"older regularity, see also~\cite[Theorem~3.5 and Proposition~3.1]{Sturm96}, respectively. Part~\textup{(c)} follows from~\eqref{eq:local-PHI} with the radius $2s$, applied to $u$ as a solution which does not depend on time.
\end{proof}

\subsection{The implications from \textup{(i)}, \textup{(iv)} and \textup{(v)}}\label{sec:from-i}

\begin{proof}[Proof of \textup{(i)}$\Rightarrow$\textup{(iii)}]
Condition~\textup{(i)} is $\mathrm{LY}(A,\Lambda,\delta)$ with $\Lambda=A/R_0^2$. By Theorem~\ref{thm:geometry}\textup{(b)} with $R=2r$, we have $V(x,2r)\le C\,e^{2\sqrt A\,r/R_0}\,V(x,r)$, which gives~\eqref{eq:iii-doubling}. For $0<t\le R_0^2$ we have $\Lambda+A/t\le2A/t$, and Corollary~\ref{cor:SD-LY} gives~\eqref{eq:iii-gradient} with the constant $\max\{1,\sqrt{2A}\}$.
\end{proof}

\begin{proof}[Proof of \textup{(i)}$\Rightarrow$\textup{(v)} and of \textup{(i)}$\Rightarrow$\textup{(iv)}]
Volume doubling was obtained in the preceding proof. For $0<t\le R_0^2$ we have $\Lambda t\le A$, where $\Lambda=A/R_0^2$. On this time interval Theorem~\ref{thm:main-semigroup-gradient} therefore gives~\eqref{eq:subcommutation-R0} with a constant depending only on $A$ and $\delta$, and Theorem~\ref{thm:geometry}\textup{(e)} gives~\eqref{eq:gaussian-gradient-R0}.
\end{proof}

\begin{proof}[Proof of \textup{(v)}$\Rightarrow$\textup{(iii)}]
Let $f$ be a bounded Borel function with compact support, and let $0<t\le R_0^2$. Lemma~\ref{lem:variance-subcommutation} with $\kappa(s)=C$ for $0<s<t$ gives
\begin{equation*}
 \frac{2t}{C^2}\,\Gamma(P_tf)\le P_t(f^2)-(P_tf)^2\le\|f\|_\infty^2\,.
\end{equation*}
This is~\eqref{eq:iii-gradient}.
\end{proof}

\begin{proof}[Proof of \textup{(iv)}$\Rightarrow$\textup{(iii)}]
Let $0<t\le R_0^2$ and $s=\sqrt t$. By~\eqref{eq:gaussian-gradient-R0}, Fubini's theorem and the second estimate in~\eqref{eq:rev-vol} with $x$ and $y$ exchanged, for $\mu\otimes\mu$-almost every $(x,y)$,
\begin{equation*}
\sqrt{\Gamma_x(p_t(x,y))}\le\frac{C}{s\,V(y,s)}\exp\Bigl(-\frac{d(x,y)^2}{Cs^2}\Bigr)\le\frac{C}{s\,V(x,s)}\exp\Bigl(\frac{a\,d(x,y)}{s}-\frac{d(x,y)^2}{Cs^2}\Bigr)\,.
\end{equation*}
As in~\cite[Proposition~4.2]{CJKS20}, we integrate over the annuli $\{y:js\le d(x,y)<(j+1)s\}$, $j\ge0$, whose measure is at most $V(x,(j+1)s)\le C\,e^{a(j+1)}\,V(x,s)$ by the first estimate in~\eqref{eq:rev-vol}. For almost every $x$,
\begin{equation*}
 \int_X \sqrt{\Gamma_x(p_t(x,y))}\,d\mu(y)
 \le \frac Cs\sum_{j\ge0}\exp\Bigl(2a(j+1)-\frac{j^2}C\Bigr)
 \le \frac{C'}{\sqrt t}\,.
\end{equation*}
By Lemma~\ref{lem:kernel-gradient}\textup{(b)}, this gives~\eqref{eq:iii-gradient}.
\end{proof}

\subsection{From \textup{(iii)} to \textup{(ii)}}\label{sec:rev-iii}

Throughout this subsection we assume~\textup{(iii)}, that is, \eqref{eq:iii-doubling} and~\eqref{eq:iii-gradient}. We prove successively Gaussian tail estimates, the $(2,2)$-Poincar\'e inequality, an interior Poisson estimate, and the Cheng--Yau estimate.

\paragraph{Gaussian tails and cutoff functions.}
We first record the form in which the weak Bakry--\'Emery estimate~\eqref{eq:iii-gradient} is used. Let $f$ be bounded and belong to $L^2(X,\mu)$, and let $0<t\le R_0^2$. Then
\begin{equation}\label{eq:G-Lipschitz}
\bigl\|\sqrt{\Gamma(P_tf)}\bigr\|_\infty\le\frac{C_{\mathrm{wBE}}}{\sqrt t}\,\|f\|_\infty\,,\qquad|P_tf(x)-P_tf(y)|\le\frac{C_{\mathrm{wBE}}}{\sqrt t}\,\|f\|_\infty\,d(x,y)\,,\quad x,y\in X\,.
\end{equation}
Indeed, the first bound holds for $f\,\mathbf 1_K$ with $K$ compact, and $P_t(f\,\mathbf 1_K)\to P_tf$ in $\mathcal F$ as $K$ increases to $X$. The function $P_tf$ is continuous, by Lemma~\ref{lem:kernel-L2}\textup{(d)}. By Lemma~\ref{lem:Lipschitz-calculus}\textup{(c)} it is locally Lipschitz with a constant arbitrarily close to $C_{\mathrm{wBE}}\,t^{-1/2}\|f\|_\infty$, and the second bound follows since $(X,d)$ is geodesic.

Under Assumption~\ref{ass:analytic} alone, \eqref{eq:iii-gradient} is equivalent to the following total variation bound for $0<T\le R_0^2$ and $x,y\in X$:
\begin{equation}\label{eq:rev-TV}
 \int_X |p_T(x,z)-p_T(y,z)|\,d\mu(z)
 \le \frac{C_{\mathrm{wBE}}\,d(x,y)}{\sqrt T}\,.
\end{equation}
Indeed, taking the supremum in~\eqref{eq:G-Lipschitz} over compactly supported Borel functions with $|f|\le1$ gives~\eqref{eq:rev-TV}. Conversely, integration against $f$ in the kernel formula shows that \eqref{eq:rev-TV} gives $\operatorname{Lip}(P_Tf)\le C_{\mathrm{wBE}}T^{-1/2}\|f\|_\infty$ for every bounded Borel function $f$ of compact support. Lemma~\ref{lem:Lipschitz-calculus}\textup{(a)} then gives~\eqref{eq:iii-gradient}.

\begin{lemma}\label{lem:rev-SD}
Assume~\textup{(iii)}.
\begin{enumerate}
\item[\textup{(a)}] The semigroup is conservative, and $\int_Xp_t(x,y)\,d\mu(y)=1$ for all $x\in X$ and $t>0$.
\item[\textup{(b)}] For $0<t\le R_0^2$, $x\in X$ and $k\ge0$,
\begin{equation}\label{eq:rev-tail}
 \int_{X\setminus B(x,k\sqrt t)}p_t(x,y)\,d\mu(y)\le Ce^{-k^2/C}\,.
\end{equation}
\item[\textup{(c)}] For every Lipschitz function $\psi$ with compact support and $0<t\le R_0^2$,
\begin{equation}\label{eq:rev-Lipschitz}
\|P_t\psi-\psi\|_\infty\le C\sqrt t\,\operatorname{Lip}(\psi)\,.
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
\textup{(b)} Put $s=\sqrt t$ and $A_j=B(x,(j+1)s)\setminus B(x,js)$ for $j\ge2$. Let $0<\varepsilon\le1$. By~\eqref{eq:G-Lipschitz}, the function $P_t\mathbf 1_{A_j}$ is Lipschitz with constant $C_{\mathrm{wBE}}/s$. We compare its value at $x$ with its average over $B(x,\varepsilon s)$, and we apply the Davies--Gaffney estimate~\eqref{eq:ana-Davies-Gaffney}, with $d(B(x,\varepsilon s),A_j)\ge(j-1)s$:
\begin{equation*}
 P_t\mathbf1_{A_j}(x)
 \le C_{\mathrm{wBE}}\,\varepsilon+
 \left(\frac{V(x,(j+1)s)}{V(x,\varepsilon s)}\right)^{1/2}
 e^{-(j-1)^2/4}\,.
\end{equation*}
By~\eqref{eq:rev-vol}, the volume ratio is at most $C\varepsilon^{-\nu}e^{a(j+1)}$. With $\varepsilon=\exp(-(j-1)^2/(4(1+\nu)))$ we obtain $P_t\mathbf 1_{A_j}(x)\le Ce^{-j^2/C}$. Summing over $j\ge\lfloor k\rfloor$ proves~\eqref{eq:rev-tail} for $k\ge2$, and for $k<2$ the bound follows from~\eqref{eq:mass}.

\textup{(a)} By the first estimate in~\eqref{eq:rev-vol}, the volume of balls grows at most exponentially with the radius. Hence the semigroup is conservative, by Sturm's criterion~\cite[Theorem~4]{Sturm94}, which applies to the complete intrinsic distance. Thus $P_t1=1$ almost everywhere. Let $o\in X$ and $0<t\le R_0^2$. By~\eqref{eq:rev-tail}, the continuous functions $P_t\mathbf 1_{B(o,n)}$ converge locally uniformly to $P_t1$ as $n\to\infty$. Hence $P_t1$ is continuous, and it is equal to $1$ everywhere, since $\mu$ has full support. The semigroup identity extends this to all $t>0$.

\textup{(c)} Integrating~\eqref{eq:rev-tail} over $k\in(0,\infty)$ gives $\int_Xd(x,y)\,p_t(x,y)\,d\mu(y)\le C\sqrt t$. By~\textup{(a)},
\begin{equation*}
|P_t\psi(x)-\psi(x)|=\Bigl|\int_Xp_t(x,y)\bigl(\psi(y)-\psi(x)\bigr)\,d\mu(y)\Bigr|\le\operatorname{Lip}(\psi)\int_Xd(x,y)\,p_t(x,y)\,d\mu(y)\,.\qedhere
\end{equation*}
\end{proof}

The first-moment estimate gives cutoffs with bounded Laplacian. The construction uses heat smoothing followed by composition with a smooth truncation, as in~\cite[Theorem~2.37]{HondaSun26}. There the input is a Poincar\'e inequality and quantitative Lipschitz regularity of harmonic functions. Here we use doubling and weak Bakry--\'Emery smoothing before establishing the Poincar\'e inequality.

\begin{lemma}\label{lem:rev-cut}
Assume~\textup{(iii)}. For every $z\in X$ and $0<r\le R_0$, there is a continuous function $\chi\in\operatorname{Dom}(L)$ with $0\le\chi\le1$ such that
\begin{equation}\label{eq:rev-cut}
 \chi=1\text{ on } B(z,r/2)\,,\qquad
 \chi=0\text{ outside }B(z,3r/4)\,,\qquad
 \bigl\|\sqrt{\Gamma(\chi)}\bigr\|_\infty\le\frac Cr\,,\qquad \|L\chi\|_\infty\le\frac C{r^2}\,.
\end{equation}
Moreover, $L\chi=0$ and $\Gamma(\chi)=0$ almost everywhere on $B(z,r/2)$ and outside $B(z,3r/4)$.
\end{lemma}

\begin{proof}
Let $\psi=\bigl(1-4\,d(\cdot,B(z,r/2))/r\bigr)_+$. It takes its values in $[0,1]$, equals $1$ on $B(z,r/2)$, vanishes outside $B(z,3r/4)$, and has Lipschitz constant $4/r$. For $\varepsilon>0$ and $s=\varepsilon r^2$, put
\begin{equation*}
\chi_0=\frac1s\int_s^{2s}P_v\psi\,dv\,.
\end{equation*}
By~\eqref{eq:rev-Lipschitz}, we can choose $\varepsilon\le1/2$, depending only on the constants in~\textup{(iii)}, such that $\|\chi_0-\psi\|_\infty\le1/4$. The function $\chi_0$ is continuous. By the spectral theorem, $\chi_0\in\operatorname{Dom}(L)$ and $L\chi_0=(P_{2s}\psi-P_s\psi)/s$, so that $\|L\chi_0\|_\infty\le2/s$. By~\eqref{eq:G-Lipschitz} and the sublinearity of $\sqrt\Gamma$, we have $\|\sqrt{\Gamma(\chi_0)}\|_\infty\le C_{\mathrm{wBE}}/\sqrt s$. Let $\Theta:\mathbb R\to[0,1]$ be a fixed smooth function which equals $0$ on $(-\infty,1/4]$ and $1$ on $[3/4,\infty)$, and let $\chi=\Theta(\chi_0)$. Then $\chi$ is continuous, $\chi=1$ on $B(z,r/2)$ and $\chi=0$ outside $B(z,3r/4)$. For every bounded $\phi\in\mathcal F$, the chain rule, the product rule and~\eqref{eq:IBP} give
\begin{align*}
 \mathcal E(\chi,\phi)
 &=\int_X\Gamma(\chi_0,\Theta'(\chi_0)\,\phi)\,d\mu
   -\int_X\Theta''(\chi_0)\,\Gamma(\chi_0)\,\phi\,d\mu\\
 &=-\int_X\bigl(\Theta'(\chi_0)\,L\chi_0+\Theta''(\chi_0)\,\Gamma(\chi_0)\bigr)\,\phi\,d\mu\,.
\end{align*}
The function $\Theta'(\chi_0)\,L\chi_0+\Theta''(\chi_0)\,\Gamma(\chi_0)$ is bounded by $C/s$, and it vanishes outside $\overline B(z,3r/4)\setminus B(z,r/2)$. Hence it belongs to $L^2(X,\mu)$, so that $\chi\in\operatorname{Dom}(L)$ and $L\chi$ is this function. This proves all the assertions.
\end{proof}

\paragraph{The $(2,2)$-Poincar\'e inequality.}
The total variation bound which is dual to the weak Bakry--\'Emery estimate~\eqref{eq:iii-gradient}, together with the cutoff functions of Lemma~\ref{lem:rev-cut}, gives the $(2,2)$-Poincar\'e inequality.

\begin{proposition}\label{prop:semigroup-PI}
Conditions~\eqref{eq:iii-doubling} and~\eqref{eq:iii-gradient} imply~\eqref{eq:P-R0}.
\end{proposition}

\begin{proof}
\emph{Overlap of the transition measures.}
Let $B=B(o,r)$, set $\kappa_0=16\max\{1,C_{\mathrm{wBE}}\}^2$ and choose $T=\kappa_0r^2$. If $T\le R_0^2$ and $x,y\in B$, the right-hand side of~\eqref{eq:rev-TV} is at most $1/2$. By conservativity (Lemma~\ref{lem:rev-SD}\textup{(a)}),
\begin{equation*}
 \int_X\min\{p_T(x,z),p_T(y,z)\}\,d\mu(z)
 =1-\frac12\int_X|p_T(x,z)-p_T(y,z)|\,d\mu(z)\ge\frac34\,.
\end{equation*}

\emph{Restriction to a larger ball.}
Let $C$ be the constant in~\eqref{eq:rev-cut}. Choose $\lambda>2$ so that $C\kappa_0/\lambda^2\le1/8$, and suppose for now that $\lambda r\le R_0$. Write $U=\lambda B$, and let $L^U$ and $P_t^U$ denote the generator and the semigroup of the part form on $U$. On nonnegative functions, $P_t^U$ is dominated by $P_t$ after extension by zero~\cite[Section~4.4]{FOT}. In particular it has a symmetric kernel $p_t^U\le p_t$ almost everywhere, which we extend by zero outside $U\times U$.

Lemma~\ref{lem:rev-cut} at radius $\lambda r$ gives a cutoff $\chi$ equal to one on $B$, compactly supported in $U$, with $\|L\chi\|_\infty\le C/(\lambda r)^2$. Thus $\chi$ belongs to the part form domain. Testing the identity for $L\chi$ against this domain yields $\chi\in\operatorname{Dom}(L^U)$ and $L^U\chi=(L\chi)|_U$. As $0\le\chi\le\mathbf1_U$ and $P_s^U$ is sub-Markovian, we obtain almost everywhere on $B$
\begin{equation*}
 P_T^U\mathbf1_U\ge P_T^U\chi
 =\chi+\int_0^T P_s^U L^U\chi\,ds
 \ge 1-T\|L\chi\|_\infty\ge\frac78\,.
\end{equation*}
Each transition measure from $B$ therefore loses at most $1/8$ of its mass, for almost every starting point. The common mass decreases by at most $2/8$, so for almost every pair $x,y\in B$,
\begin{equation}\label{eq:killed-common}
 \int_Um_{x,y}(z)\,d\mu(z)\ge\frac12\,,\qquad
 m_{x,y}(z)=\min\{p^U_T(x,z),p^U_T(y,z)\}\,.
\end{equation}

\emph{The $(2,2)$-Poincar\'e inequality.}
Let $f$ belong to the local form domain of a neighborhood of $\overline U$. By compactness, we may take $f\in\mathcal F$ agreeing with the given function near $\overline U$. Integrating $|f(x)-f(y)|^2\le2|f(x)-f(z)|^2+2|f(y)-f(z)|^2$ against $m_{x,y}(z)\,d\mu(z)$ and averaging over $B\times B$, we obtain from~\eqref{eq:killed-common}
\begin{equation*}
 \int_B|f-f_B|^2\,d\mu
 \le4\int_U\int_U |f(x)-f(z)|^2\,p_T^U(x,z)\,d\mu(z)\,d\mu(x)\,.
\end{equation*}

To bound the last integral by the energy on $U$, we give a perturbation proof of the estimate in~\cite[(8.7)--(8.9)]{GHL15}. For $0<\varepsilon\le1$, define on $\mathcal F$ the form
\begin{equation*}
 \mathcal E_\varepsilon(g,g)=\int_U\Gamma(g)\,d\mu
                +\varepsilon\int_{X\setminus U}\Gamma(g)\,d\mu\,.
\end{equation*}
This is a regular, strongly local Dirichlet form with a norm equivalent to the original form norm. The two forms agree on the part core $\mathcal F\cap C_c(U)$, so their part forms on $U$ coincide. Thus the semigroup $P_T^\varepsilon$ of $\mathcal E_\varepsilon$ dominates $P_T^U$ on nonnegative functions, extended by zero~\cite[Section~4.4]{FOT}. By~\cite[Lemma~1.4.1]{FOT}, there is a symmetric Radon measure $J_T^\varepsilon$ on $X\times X$ with both marginals bounded by $\mu$ and satisfying $\int\phi(x)\psi(z)\,J_T^\varepsilon(dx,dz)=\langle\phi,P_T^\varepsilon\psi\rangle$ for $\phi,\psi\in C_c(X)$. Applying the same representation to the positivity-preserving difference $P_T^\varepsilon-P_T^U$ shows that $J_T^\varepsilon$ dominates $p_T^U(x,z)\,\mu(dx)\,\mu(dz)$. Expanding the square and then applying the spectral theorem gives
\begin{align*}
 \int_U\int_U |f(x)-f(z)|^2\,p_T^U(x,z)\,d\mu(z)\,d\mu(x)
 &\le \int_{X\times X}|f(x)-f(z)|^2\,J_T^\varepsilon(dx,dz)\\
 &\le 2\langle f,(I-P_T^\varepsilon)f\rangle
 \le 2T\mathcal E_\varepsilon(f,f)\,.
\end{align*}
Letting $\varepsilon\downarrow0$ yields the bound $2T\int_U\Gamma(f)\,d\mu$. We conclude that whenever $\lambda r\le R_0$ and $\kappa_0 r^2\le R_0^2$,
\begin{equation}\label{eq:rev-weak-PI}
 \int_B|f-f_B|^2\,d\mu\le8\kappa_0r^2\int_{\lambda B}\Gamma(f)\,d\mu\,.
\end{equation}

Finally take any $B=B(o,r)$ with $r\le R_0$ and $f$ in the local form domain of a neighborhood of $\overline B$. Apply Lemma~\ref{lem:remove-dilation} with $p=2$, $g=\sqrt{\Gamma(f)}$ and
\begin{equation*}
 \varepsilon=\min\Bigl\{\frac1{8\lambda},\frac1{3\sqrt{\kappa_0}}\Bigr\}\,.
\end{equation*}
Each radius $s\le3\varepsilon r$ satisfies $\lambda s\le R_0$ and $\kappa_0s^2\le R_0^2$, as required in~\eqref{eq:rev-weak-PI}. For $0<\rho\le r$ we have $\rho\le R_0$, although $4\rho$ may exceed $R_0$. The first and the third estimates in~\eqref{eq:rev-vol}, with $s=\rho$, give
\begin{equation*}
 V(z,4\rho)\le C\,e^{4a}\,V(z,\rho)\le C\,\varepsilon^{-\nu}\,V(z,\varepsilon\rho)\,,\qquad z\in X\,,\quad0<\rho\le r\,.
\end{equation*}
The lemma now gives~\eqref{eq:P-R0}.
\end{proof}

\paragraph{The interior Poisson estimate.}
The Cheng--Yau estimate will follow from an interior Poisson estimate. We use the cutoffs of Lemma~\ref{lem:rev-cut} together with the following global gradient bound for functions with bounded Laplacian.

\begin{lemma}\label{lem:rev-resolvent}
Assume~\textup{(iii)}. For every $g\in\operatorname{Dom}(L)$ such that $g$ and $Lg$ are bounded,
\begin{equation}\label{eq:rev-resolvent}
 \bigl\|\sqrt{\Gamma(g)}\bigr\|_\infty\le\frac{C_{\mathrm{wBE}}}{\sqrt T}\,\|g\|_\infty+
                           2\,C_{\mathrm{wBE}}\sqrt T\,\|Lg\|_\infty\,,\qquad 0<T\le R_0^2\,.
\end{equation}
\end{lemma}

\begin{proof}
By the spectral theorem, $g=P_Tg-\int_0^T P_s Lg\,ds$, where the integral converges in $\mathcal F$, since $\mathcal E(P_sLg,P_sLg)^{1/2}\le C s^{-1/2}\|Lg\|_2$. By the sublinearity of $\sqrt\Gamma$ and by~\eqref{eq:G-Lipschitz}, applied to $g$ and to $Lg$,
\begin{equation*}
\sqrt{\Gamma(g)}\le\sqrt{\Gamma(P_Tg)}+\int_0^T\sqrt{\Gamma(P_sLg)}\,ds\le\frac{C_{\mathrm{wBE}}}{\sqrt T}\,\|g\|_\infty+\int_0^T\frac{C_{\mathrm{wBE}}}{\sqrt s}\,ds\;\|Lg\|_\infty\,.\qedhere
\end{equation*}
\end{proof}

\begin{proposition}\label{prop:smoothing-poisson}
Assume~\textup{(iii)}. Let $o\in X$ and $0<\rho\le R_0$, and let $f$ be a bounded function of $\mathcal F_{\rm loc}(B(o,\rho))$ such that $Lf$ is bounded on $B(o,\rho)$ in the weak sense. Then
\begin{equation}\label{eq:smoothing-poisson}
 \bigl\|\sqrt{\Gamma(f)}\bigr\|_{L^\infty(B(o,\rho/2))}
 \le C\left(\frac1\rho\,\|f\|_{L^\infty(B(o,\rho))}
                  +\rho\,\|Lf\|_{L^\infty(B(o,\rho))}\right).
\end{equation}
In particular, the interior Poisson estimate~\eqref{eq:local-poisson} holds up to the radius $R_0/2$.
\end{proposition}

\begin{proof}
Write $S=\|f\|_{L^\infty(B(o,\rho))}$ and $M=\|Lf\|_{L^\infty(B(o,\rho))}$.

\emph{Step 1: localization.} Let $B(w,r)\subset B(o,\rho)$, let $\chi$ be the function of Lemma~\ref{lem:rev-cut} for the ball $B(w,r)$, and let $g=\chi f$, extended by zero. Since $\chi$ vanishes outside $\overline B(w,3r/4)$, only the values of $f$ on a neighborhood of this compact set matter in what follows. For every bounded $\phi\in\mathcal F$, the product rule and the weak equation for $f$, tested against $\chi\phi$, give
\begin{equation*}
\mathcal E(g,\phi)=\mathcal E(f,\chi\phi)+\mathcal E(\chi,f\phi)-2\int_X\Gamma(\chi,f)\,\phi\,d\mu=-\int_X\bigl(\chi\,Lf+f\,L\chi+2\,\Gamma(\chi,f)\bigr)\,\phi\,d\mu\,.
\end{equation*}
Since $\Gamma(\chi,f)$ is square integrable and supported in $\overline B(w,3r/4)$, this shows that
\begin{equation}\label{eq:L-cutoff}
g\in\operatorname{Dom}(L)\,,\qquad Lg=\chi\,Lf+f\,L\chi+2\,\Gamma(\chi,f)\,.
\end{equation}

\emph{Step 2: the estimate when $\sqrt{\Gamma(f)}$ is locally bounded.} Suppose that $\sqrt{\Gamma(f)}$ is essentially bounded on every ball $B(o,\rho')$ with $\rho'<\rho$. Fix $\rho'<\rho$ and let
\begin{equation*}
 N=\operatorname*{ess\,sup}_{z\in B(o,\rho')}
      \bigl(\rho'-d(o,z)\bigr)\sqrt{\Gamma(f)}(z)<\infty\,.
\end{equation*}
Let $w\in B(o,\rho')$ and $r=\rho'-d(o,w)$, and let $g$ be as in Step~1. For $z\in B(w,3r/4)$ we have $\rho'-d(o,z)\ge r/4$, hence $\sqrt{\Gamma(f)}\le4N/r$ almost everywhere on $B(w,3r/4)$. By~\eqref{eq:L-cutoff} and~\eqref{eq:rev-cut},
\begin{equation*}
\|g\|_\infty\le S\,,\qquad\|Lg\|_\infty\le M+\frac{C\,(S+N)}{r^2}\,.
\end{equation*}
Let $0<\eta<1$. Since $g=f$ on $B(w,r/2)$, the estimate~\eqref{eq:rev-resolvent} with $T=\eta r^2$ gives, almost everywhere on $B(w,r/2)$,
\begin{equation*}
 r\sqrt{\Gamma(f)}
 \le C\bigl(\eta^{-1/2}+\sqrt\eta\bigr)\,S+
 C\sqrt\eta\,\bigl(N+\rho^2M\bigr)\,.
\end{equation*}
For $z\in B(w,r/2)$ we have $\rho'-d(o,z)\le3r/2$. Since countably many balls $B(w,r/2)$ of this form cover $B(o,\rho')$, taking the essential supremum gives $N\le\frac32\,C(\eta^{-1/2}+\sqrt\eta)\,S+\frac32\,C\sqrt\eta\,(N+\rho^2M)$. We choose $\eta$ such that $\frac32\,C\sqrt\eta\le1/2$ and conclude that $N\le C\,(S+\rho^2M)$. Letting $\rho'\uparrow\rho$ gives~\eqref{eq:smoothing-poisson}.

\emph{Step 3: regularization.} For a general $f$, let $\chi$ be the function of Lemma~\ref{lem:rev-cut} for the ball $B(o,\rho)$ and let $g=\chi f$. By~\eqref{eq:L-cutoff},
\begin{equation*}
 Lg=\chi\,Lf+F\,,\qquad F=f\,L\chi+2\,\Gamma(\chi,f)\in L^2(X,\mu)\,,
\end{equation*}
and $F$ vanishes almost everywhere on $B(o,\rho/2)$. We claim that
\begin{equation}\label{eq:F-vanishes}
\sup_{B(o,\rho/4)}|P_\varepsilon F|\longrightarrow0\qquad\text{as }\varepsilon\downarrow0\,.
\end{equation}
By Proposition~\ref{prop:semigroup-PI} and Lemma~\ref{lem:local-PHI}, the parabolic Harnack inequality~\eqref{eq:local-PHI} holds up to the radius $cR_0$. Let $w\in B(o,\rho/4)$, and let $\varepsilon>0$ be so small that $a=\sqrt{\varepsilon/3}$ satisfies $a<\min\{\rho/8,cR_0\}$. We apply~\eqref{eq:local-PHI} to the solution $(s,y)\mapsto P_s|F|(y)$, with the center $w$, the radius $a$ and the final time $2\varepsilon$. It bounds $P_\varepsilon|F|(w)$ by a multiple of the infimum, hence of the mean value, of $P_{2\varepsilon}|F|$ over $B(w,a)$. By the Cauchy--Schwarz inequality and the Davies--Gaffney estimate of Lemma~\ref{lem:Davies-Gaffney}, with $d\bigl(B(w,a),X\setminus B(o,\rho/2)\bigr)\ge\rho/8$,
\begin{equation*}
 |P_\varepsilon F(w)|
 \le \frac{C}{\sqrt{V(w,a)}}\,\bigl\|\mathbf1_{B(w,a)}\,P_{2\varepsilon}|F|\bigr\|_2
 \le \frac{C}{\sqrt{V(w,a)}}\,e^{-c\rho^2/\varepsilon}\,\|F\|_2\,.
\end{equation*}
By~\eqref{eq:rev-vol}, $V(w,a)\ge c\,(a/\rho)^\nu\,V(o,\rho)$ for all $w\in B(o,\rho/4)$. This proves~\eqref{eq:F-vanishes}.

Let $g_\varepsilon=P_\varepsilon g$. Then $\|g_\varepsilon\|_\infty\le S$, the function $\sqrt{\Gamma(g_\varepsilon)}$ is bounded by~\eqref{eq:G-Lipschitz}, and $Lg_\varepsilon=P_\varepsilon(\chi\,Lf)+P_\varepsilon F$, so that $\|Lg_\varepsilon\|_{L^\infty(B(o,\rho/4))}\le M+o(1)$ by~\eqref{eq:F-vanishes}. Step~2, applied to $g_\varepsilon$ on $B(o,\rho/4)$, gives
\begin{equation*}
 \bigl\|\sqrt{\Gamma(g_\varepsilon)}\bigr\|_{L^\infty(B(o,\rho/8))}
 \le C\Bigl(\frac S\rho+\rho\,\bigl(M+o(1)\bigr)\Bigr)\,.
\end{equation*}
Since $g_\varepsilon\to g$ in $\mathcal F$ and $g=f$ on $B(o,\rho/2)$, the same bound, without the term $o(1)$, holds for $\sqrt{\Gamma(f)}$ on $B(o,\rho/8)$. Finally, we apply this bound on the balls $B(o',\rho/2)\subset B(o,\rho)$ with $o'\in B(o,\rho/2)$. Countably many balls $B(o',\rho/16)$ cover $B(o,\rho/2)$, which proves~\eqref{eq:smoothing-poisson}.
\end{proof}

\paragraph{The Cheng--Yau estimate.}
The following implication can be compared with~\cite[Theorem~4.9]{CJKS20}, which derives a harmonic gradient estimate from semigroup gradient bounds under a Gaussian upper bound.

\begin{proof}[Proof of \textup{(iii)}$\Rightarrow$\textup{(ii)}]
Volume doubling is assumed, and Proposition~\ref{prop:semigroup-PI} gives~\eqref{eq:P-R0}. Let $0<r\le R_0$, and let $u$ be a positive weakly harmonic function on $B(o,2r)$; it has a continuous version by Lemma~\ref{lem:local-PHI}. Let $c$ and $C$ be the constants of that lemma, and let $s=cr/8$. For $w\in B(o,r)$ we have $\overline B(w,4s)\subset B(o,2r)$, and Lemma~\ref{lem:local-PHI}\textup{(c)} gives $\sup_{B(w,2s)}u\le C\inf_{B(w,2s)}u$. By Proposition~\ref{prop:smoothing-poisson} on the ball $B(w,2s)$, with $Lu=0$,
\begin{equation*}
\sqrt{\Gamma(u)}\le\frac C{s}\,\sup_{B(w,2s)}u\le\frac{C}{r}\,u\qquad\text{almost everywhere on }B(w,s)\,.
\end{equation*}
Dividing by $u$ and covering $B(o,r)$ by countably many balls $B(w,s)$ gives~\eqref{eq:elliptic-CY}.
\end{proof}

\subsection{The Poisson estimate from the Cheng--Yau estimate}\label{sec:rev-ii}

Under~\textup{(ii)}, we obtain the interior Poisson estimate by harmonic replacement on concentric balls, as in~\cite[Theorem~3.2, case $q=\infty$]{CJKS20}. For the corresponding local estimates for the Cheeger energy, see~\cite[Theorem~3.1 and Proposition~3.2]{JKY14} and~\cite[Theorems~2.33--2.34]{HondaSun26}. On the balls $U_j=B(x,2^{-j}r)$, the function $f$ is compared with the harmonic function $h_j=f+G^{U_j}(Lf)$, where $G^{U_j}$ is the Green operator of $U_j$, and the Cheng--Yau estimate is applied to $h_0$ and to the differences $h_i-h_{i-1}$.

\begin{proposition}\label{prop:local-poisson}
Suppose that~\eqref{eq:iii-doubling}, \eqref{eq:P-R0} and~\eqref{eq:elliptic-CY} hold. Then the interior Poisson estimate~\eqref{eq:local-poisson} holds up to the radius $c'R_0$, where $c'>0$ and the constant $C_{\mathrm{PE}}$ depend only on the constants in these three conditions.
\end{proposition}

\begin{proof}
If $X$ is a singleton, then $\Gamma\equiv0$ and the estimate is immediate. Otherwise let $D=\operatorname{diam}X\in(0,\infty]$ and let $c$ be the constant of Lemma~\ref{lem:local-PHI}. By~\eqref{eq:iii-doubling} and the Lebesgue differentiation theorem, almost every point is a Lebesgue point of a given locally integrable function; at such a point the function is given its Lebesgue value.

\emph{Step 1: the Green operator of a small ball.} Let $U=B(x,s)$ with $s\le\min\{cR_0/4,D/16\}$. Let $P^U_t$ be the semigroup of the part of the form on $U$ and $G^U=\int_0^\infty P^U_t\,dt$. We claim that $G^U$ is the inverse of the generator $-L^U$ of the part form, and that
\begin{equation}\label{eq:Green-bound}
\|G^Ug\|_\infty\le C\,s^2\,\|g\|_\infty\,,\qquad g\in L^\infty(U)\,.
\end{equation}
Since $(X,d)$ is geodesic and $\sup_yd(x,y)\ge D/2$, there is a point $z$ with $d(x,z)=2s$. The ball $B(z,s/2)$ is disjoint from $U$. For $w\in U$ and $y\in B(z,s/2)$ we have $d(w,y)<4s$, and $V(w,s)\le C\,V(z,s/2)$ by~\eqref{eq:iii-doubling}. Hence~\eqref{eq:rev-ndl} gives, for almost every $w\in U$,
\begin{equation*}
 P^U_{s^2}\mathbf1_U(w)\le\int_Up_{s^2}(w,y)\,d\mu(y)\le 1-
 \int_{B(z,s/2)}p_{s^2}(w,y)\,d\mu(y)\le 1-c_1\,,
\end{equation*}
with $c_1>0$. Iterating, we get $\|P^U_t\|_{\infty\to\infty}\le Ce^{-ct/s^2}$. By symmetry and interpolation the same bound holds on $L^2(U)$, and the claim follows.

\emph{Step 2: bounded harmonic functions.} Let $v$ be a bounded weakly harmonic function on a ball $B(z,2s)$ with $s\le R_0$. For $\varepsilon>0$, the function $v+\|v\|_\infty+\varepsilon$ is positive and weakly harmonic. By~\eqref{eq:elliptic-CY} and the chain rule, and after letting $\varepsilon\downarrow0$,
\begin{equation}\label{eq:CY-bounded}
  \sqrt{\Gamma(v)}\le\frac{C}{s}\,\|v\|_\infty
  \qquad\text{almost everywhere on }B(z,s)\,.
\end{equation}

\emph{Step 3: harmonic replacement.} Let $r\le\min\{cR_0/4,D/16\}$, let $x\in X$, and let $f$ be a bounded function of $\mathcal F_{\rm loc}(B(x,r))$ such that $Lf$ is bounded on $B(x,r)$ in the weak sense. Write $S=\|f\|_{L^\infty(B(x,r))}$ and $M=\|Lf\|_{L^\infty(B(x,r))}$, and for $j\ge0$ let
\begin{equation*}
s_j=2^{-j}r\,,\qquad U_j=B(x,s_j)\,,\qquad h_j=f+G^{U_j}(Lf)\quad\text{on }U_j\,.
\end{equation*}
By Step~1, the function $h_j$ is weakly harmonic on $U_j$, and $\|h_j-f\|_{L^\infty(U_j)}\le C\,s_j^2\,M$ by~\eqref{eq:Green-bound}. By Lemma~\ref{lem:local-PHI}, $h_j$ has a continuous version. We apply~\eqref{eq:CY-bounded} to $h_0$ on $U_0$, and to $h_i-h_{i-1}$ on $U_i$ for $1\le i\le j$. Since $\|h_0\|_\infty\le S+Cr^2M$ and $\|h_i-h_{i-1}\|_{L^\infty(U_i)}\le C\,s_i^2\,M$,
\begin{equation*}
\sqrt{\Gamma(h_0)}\le C\Bigl(\frac Sr+rM\Bigr)\quad\text{on }U_1\,,\qquad
\sqrt{\Gamma(h_i-h_{i-1})}\le C\,s_iM\quad\text{on }U_{i+1}\,,
\end{equation*}
almost everywhere. Since $h_j=h_0+\sum_{i=1}^j(h_i-h_{i-1})$ and $\sum_is_i\le r$, the third inequality in~\eqref{eq:Gamma-calculus} gives
\begin{equation}\label{eq:replacement-energy}
 \sqrt{\Gamma(h_j)}\le
 C\Bigl(\frac Sr+rM\Bigr)\qquad\text{almost everywhere on }U_{j+1}\,.
\end{equation}

\emph{Step 4: a Lipschitz estimate.} In the situation of Step~3, suppose that $x$ is a Lebesgue point of $f$, and let $y$ be another Lebesgue point of $f$ with $0<d(x,y)<r/2$. Choose $j\ge0$ such that $s_j/4\le d(x,y)<s_j/2$. A geodesic from $x$ to $y$ is contained in $U_{j+1}$. By~\eqref{eq:replacement-energy} and Lemma~\ref{lem:Lipschitz-calculus}\textup{(c)}, the continuous function $h_j$ satisfies $|h_j(x)-h_j(y)|\le C\,(S/r+rM)\,d(x,y)$. Moreover $|f-h_j|\le C\,s_j^2\,M$ at $x$ and at $y$, since $h_j$ is continuous. As $s_j^2\le4r\,d(x,y)$, we conclude that
\begin{equation}\label{eq:Lebesgue-Lipschitz}
 |f(y)-f(x)|\le C\Bigl(\frac Sr+rM\Bigr)\,d(x,y)\,.
\end{equation}

\emph{Step 5: the Poisson estimate for small radii.} Let $r\le\min\{cR_0/4,D/16\}$, let $z\in X$, and let $f$ be a bounded function of $\mathcal F_{\rm loc}(B(z,2r))$ such that $Lf$ is bounded on $B(z,2r)$ in the weak sense. Let now $S$ and $M$ be the supremum norms of $f$ and $Lf$ on $B(z,2r)$. For every $x\in B(z,r)$ we have $B(x,r)\subset B(z,2r)$. Hence~\eqref{eq:Lebesgue-Lipschitz} holds for all Lebesgue points $x,y\in B(z,r)$ of $f$ with $d(x,y)<r/2$. Since the Lebesgue points are dense, $f$ has a version which is Lipschitz with constant $C(S/r+rM)$ on each of the open sets $B(z',r/4)\cap B(z,r)$, $z'\in B(z,r)$. By Lemma~\ref{lem:Lipschitz-calculus}\textup{(a)}, applied on these sets,
\begin{equation}\label{eq:PE-small}
\sqrt{\Gamma(f)}\le C\Bigl(\frac Sr+rM\Bigr)\qquad\text{almost everywhere on }B(z,r)\,.
\end{equation}

\emph{Step 6: large radii.} Let $r\le cR_0/4$, and let $z$ and $f$ be as in Step~5. If $D/16<r\le D$, we apply Step~5 with the radius $r/16$ on the balls $B(z',r/8)$, $z'\in B(z,r)$; this gives~\eqref{eq:PE-small} with a larger constant. Suppose that $r>D$. Then $X=B(z,2r)$ is compact and $D<cR_0$. As in the proof of Proposition~\ref{prop:compact-abstract}, $1\in\mathcal F$ and $P_t1=1$. The weak equation on $X$ shows that $f\in\operatorname{Dom}(L)$, hence $\|P_{D^2}f-f\|_\infty\le D^2M$. By~\eqref{eq:rev-ndl}, $p_{D^2}(w,y)\ge c/V(w,D)\ge c/\mu(X)$ for all $w,y\in X$. Subtracting this common part of the probability measures $p_{D^2}(w,\cdot)\,\mu$, we see that the essential oscillation of $P_{D^2}f$ is at most $(1-c)$ times that of $f$. Therefore
\begin{equation*}
\operatorname{osc}f\le(1-c)\operatorname{osc}f+2D^2M\,,\qquad\text{that is,}\qquad\operatorname{osc}f\le\frac{2D^2M}{c}\,.
\end{equation*}
We apply Step~5, with the radius $D/16$, to the function $f-\operatorname*{ess\,inf}f$, whose supremum norm is at most $2D^2M/c$. This gives $\sqrt{\Gamma(f)}\le C\,DM\le C\,rM$ almost everywhere on $X$. Thus~\eqref{eq:PE-small} holds for all $r\le c'R_0$, with $c'=c/4$. This is~\eqref{eq:local-poisson}.
\end{proof}

\subsection{Proof of Theorems~\ref{thm:elliptic-LY} and~\ref{thm:local-characterizations}, and remarks}\label{sec:proof-C}

\begin{proof}[Proof of Theorems~\ref{thm:elliptic-LY} and~\ref{thm:local-characterizations}]
In view of Sections~\ref{sec:from-i} and~\ref{sec:rev-iii}, it remains to pass from~\textup{(ii)} to~\textup{(vi)} and from~\textup{(vi)} to~\textup{(i)}. In this proof, \textup{(a)} and~\textup{(b)} denote the two conditions of Theorem~\ref{thm:local-characterizations}. Under~\textup{(ii)}, Lemma~\ref{lem:local-PHI} and Proposition~\ref{prop:local-poisson} give~\textup{(a)}. To pass from~\textup{(a)} to~\textup{(vi)}, take $b=3/c$. If $b\sqrt h\le R_0$, then $3\sqrt h\le cR_0$, so Lemma~\ref{lem:backward-harmonic} applies on $\overline Q_{3\sqrt h}(s,z)$ inside $\overline Q_{b\sqrt h}(s,z)$.

Assume~\textup{(vi)}. Then~\eqref{eq:same-point-Harnack} and~\eqref{eq:local-inputs} hold on the subcylinders of every $\overline Q_R(t,x)$ with $R\le R_0$. Proposition~\ref{prop:local-mechanism} yields~\textup{(b)} with $\delta=\max\{1,9C_\Gamma^2\}$. Finally, applying~\textup{(b)} to the heat kernel at time $t$ with $R=\min\{\sqrt t/2,R_0\}$ gives~\eqref{eq:LY-R0} with $A=4C$, as in the proof of Proposition~\ref{prop:hub-LY}\textup{(b)}.

All implications are quantitative, with $c$ included among the parameters of~\textup{(a)}. For positive weak solutions on cylinders, the Harnack inequality in~\textup{(a)} gives continuity, and time mollification in~\textup{(b)} gives the stated extension by the argument of Proposition~\ref{prop:hub-LY}\textup{(a)}. For positive weak solutions on $(0,T)\times X$, Proposition~\ref{prop:positive} with $\Lambda=A/R_0^2$ gives the kernel inequality with the same constants.
\end{proof}

\begin{remark}[Dilated balls]\label{rem:dilated-balls}
Under~\eqref{eq:iii-doubling}, Lemma~\ref{lem:remove-dilation} also allows the $(2,2)$-Poincar\'e inequality in Theorem~\ref{thm:elliptic-LY}\textup{(ii)} to be stated with a dilated ball $\lambda B$ on its right-hand side. The constants then depend on $\lambda$.
\end{remark}

\begin{remark}[The role of doubling]\label{rem:OU}
Volume doubling cannot be removed from~\textup{(iii)} or~\textup{(v)}. On the real line with the standard Gaussian measure $\mu$, consider the Ornstein--Uhlenbeck operator $Lf=f''-xf'$, for which $d(x,y)=|x-y|$. Mehler's formula~\cite[Section~2.7.1]{BGL14} gives, after differentiation of its Gaussian density,
\begin{equation*}
 (P_tf)'(x)=\frac1{\sqrt{e^{2t}-1}}\int_{\mathbb R}
  f\bigl(e^{-t}x+\sqrt{1-e^{-2t}}\,z\bigr)\,z\,d\mu(z)\,.
\end{equation*}
Hence $\|(P_tf)'\|_\infty\le (\pi t)^{-1/2}\|f\|_\infty$ for every $t>0$. Differentiating $f$ in Mehler's formula gives $(P_tf)'=e^{-t}P_t(f')$ for smooth $f$, and by approximation $|(P_tf)'|\le e^{-t}P_t|f'|$ for every $f\in\mathcal F$. Thus the weak and the quasi Bakry--\'Emery estimates~\eqref{eq:iii-gradient} and~\eqref{eq:subcommutation-R0} hold with $R_0=\infty$. However, volume doubling fails at every scale: for fixed $r>0$ and $x>2r$, the interval $(x-2r,x-3r/2)$ is contained in $B(x,2r)$, while the Gaussian density on $B(x,r)$ is at most its value at $x-r$, so that
\begin{equation*}
\frac{V(x,2r)}{V(x,r)}\ge\frac14\exp\Bigl(\frac{(x-r)^2-(x-3r/2)^2}2\Bigr)\longrightarrow\infty\qquad\text{as }x\to\infty\,.
\end{equation*}
By Theorem~\ref{thm:geometry}\textup{(b)}, no inequality $\mathrm{LY}(A,\Lambda,\delta)$ holds.
\end{remark}

\subsection{Stability under bounded time changes}\label{sec:time-change}

Changing the reference measure while keeping the energy form and its local domain fixed preserves the weak harmonic equation~\cite[Introduction and Section~5]{BM18}. We use this observation to apply Theorem~\ref{thm:elliptic-LY} to the heat kernel of the time-changed diffusion.

Let $h$ be a Borel function such that $0<a\le h\le b<\infty$ $\mu$-almost everywhere. Following the time-change convention of~\cite[Definition~4]{HanSturm22}, set $d\mu_h=h^2\,d\mu$ and consider $(\mathcal E,\mathcal F)$ on $L^2(X,\mu_h)$. The two $L^2$ norms are equivalent, so the form is again closed, regular and strongly local, with the same local domain. Its energy measures are the original ones. Consequently its energy density $\Gamma_h$ and its generator $L_h$ satisfy
\begin{equation}\label{eq:time-change-form}
 \Gamma_h(f)=h^{-2}\Gamma(f)\,,\qquad L_h f=h^{-2}Lf\quad(f\in\operatorname{Dom}(L_h)=\operatorname{Dom}(L))\,.
\end{equation}
The generator identity follows from~\eqref{eq:IBP}. We denote the intrinsic distance of this form by $d_h$ and its balls by $B_h(x,r)$.

\begin{corollary}[Bounded time changes]\label{cor:bounded-time-change}
Suppose that Assumption~\ref{ass:analytic} holds and that the heat kernel satisfies~\eqref{eq:LY-R0} at scale $0<R_0\le\infty$ with constants $A$ and $\delta$. Then the time-changed form satisfies Assumption~\ref{ass:analytic}, and its heat kernel satisfies~\eqref{eq:LY-R0} at scale $aR_0$, with constants depending only on $A$, $\delta$ and $b/a$. In particular, the scale-invariant Li--Yau inequality holds for $L_h$ if and only if it holds for $L$.
\end{corollary}

\begin{proof}
By~\eqref{eq:intrinsic-distance} and~\eqref{eq:time-change-form},
\begin{equation}\label{eq:time-change-balls}
 a\,d\le d_h\le b\,d\,,\qquad B(x,r/b)\subset B_h(x,r)\subset B(x,r/a)\,.
\end{equation}
Thus $\mu_h$ is energy dominant and $d_h$ is complete and induces the original topology. In particular $(X,d_h)$ is geodesic by Section~\ref{sec:intrinsic}. Theorem~\ref{thm:elliptic-LY}\textup{(ii)} gives volume doubling, the $(2,2)$-Poincar\'e inequality and the Cheng--Yau estimate for the original form at scale $R_0$. Write $\lambda=b/a$. By~\eqref{eq:time-change-balls},
\begin{equation*}
 \frac{\mu_h(B_h(x,2r))}{\mu_h(B_h(x,r))}
 \le\lambda^2\,\frac{V(x,2r/a)}{V(x,r/b)}\,.
\end{equation*}
For $r\le aR_0$ the right-hand side is bounded in terms of $A$, $\delta$ and $\lambda$ by~\eqref{eq:main-doubling} with $\Lambda=A/R_0^2$.

Put $B=B_h(x,r)$ and $B'=B(x,r/a)$, so that $B\subset B'\subset\lambda B$, where $\lambda B=B_h(x,\lambda r)$. For $f$ in the local form domain of a neighborhood of $\overline{\lambda B}$, let $f_{B'}$ be its $\mu$-average on $B'$. The original Poincar\'e inequality gives
\begin{equation*}
 \inf_{s\in\mathbb R}\int_B|f-s|^2\,d\mu_h
 \le b^2\int_{B'}|f-f_{B'}|^2\,d\mu
 \le C\lambda^2 r^2\int_{\lambda B}\Gamma_h(f)\,d\mu_h\,.
\end{equation*}
Applying the same ball comparison and~\eqref{eq:main-doubling} at radii $4\rho$ and $\varepsilon\rho$, with $\varepsilon=(8\lambda)^{-1}$, gives the volume hypothesis of Lemma~\ref{lem:remove-dilation} uniformly for $0<\rho\le aR_0$. That lemma removes the dilation. Volume doubling and this same-ball Poincar\'e inequality give a strictly positive, jointly continuous heat kernel by Lemma~\ref{lem:kernel-from-VD-PI}.

Let $u$ be positive and weakly harmonic for the time-changed form on $B_h(x,2r)$. The weak equation $\mathcal E(u,\phi)=0$ is the same for both forms. For each $z\in B$, the ball $B(z,r/b)$ lies in $B_h(x,2r)$. The original Cheng--Yau estimate on $B(z,r/(2b))$ and~\eqref{eq:time-change-form} yield
\begin{equation*}
 \sqrt{\Gamma_h(\log u)}\le \frac{2C\lambda}{r}\qquad\mu_h\text{-almost everywhere on }B(z,r/(2b))\,.
\end{equation*}
A countable subcover gives this bound on $B$. Theorem~\ref{thm:elliptic-LY}\textup{(ii)}$\Rightarrow$\textup{(i)} applies at scale $aR_0$. Applying the same argument to the reciprocal factor $h^{-1}$ gives the converse in the scale-invariant case.
\end{proof}

Corollary~\ref{cor:bounded-time-change} requires no derivatives of $h$. For example, the heat kernel of $h^{-2}\Delta$ on $L^2(\mathbb R^n,h^2\,dx)$ satisfies a scale-invariant Li--Yau inequality with constants depending only on $n$ and $b/a$. This follows by applying the corollary to the Euclidean heat kernel with $A=n/2$, $\delta=1$ and $R_0=\infty$. 

The use of time change is a powerful tool in the analysis of Dirichlet spaces. For instance,  Braun, Rigoni, Rose and Tewodrose construct a bounded time change under which a tamed space satisfies a classical Bakry--\'Emery bound and prove a differential Li--Yau inequality for the resulting diffusion~\cite[Theorem~3.6 and Proposition~4.2]{BRRT26}. They obtain volume doubling, Poincar\'e, parabolic Harnack and Gaussian bounds on the original space~\cite[Theorem~4.7]{BRRT26}. Corollary~\ref{cor:bounded-time-change} instead transfers an existing differential estimate under any change of speed bounded above and away from zero that keeps the energy form fixed. It does not address the question of proving the Li--Yau inequality on the original tamed space without constructing a time change~\cite[Remark~4.8]{BRRT26}.
%
%

\vspace{0.8cm}

We now turn to the last part of the paper, which concerns examples to which our general theory applies. A first class of examples is given by locally subelliptic operators on smooth manifolds. The second class of examples consists of branching metric measure spaces. These are outside the scope of the RCD theory, since every strong $\mathrm{CD}(K,\infty)$ space, in particular every $\mathrm{RCD}(K,\infty)$ space, is essentially non-branching~\cite[Theorem~1.1]{RajalaSturm14}.

\section{Locally subelliptic operators on manifolds}\label{sec:Hormander}

\subsection{The form and the subunit distance}\label{sec:manifold-form}

Let $M$ be a connected smooth manifold without boundary, let $\mu$ be a smooth positive density on $M$, and let $L$ be a smooth, symmetric diffusion operator with $L1=0$ which is locally subelliptic in the sense of~\cite{JSC87}. If $\mathsf a:T^*M\to TM$ denotes the symbol of $L$, then
\begin{equation*}
 Lf=\operatorname{div}_{\mu}(\mathsf a\,df)\,,\qquad
 \Gamma(f,g)=df(\mathsf a\,dg)\,.
\end{equation*}
We consider the closure $(\mathcal E,\mathcal F)$ of the form $\mathcal E(f,g)=\int_M\Gamma(f,g)\,d\mu$ on $C_c^\infty(M)$. In a coordinate neighborhood the nonnegative symbol has a factorization $\mathsf a=\sigma\sigma^{\mathsf T}$ with locally Lipschitz coefficients, also where its rank changes~\cite[(1.5)--(1.6)]{BG17}. If $Y_1,Y_2,\ldots$ denote the columns of $\sigma$, then $\Gamma(f)=\sum_j|Y_jf|^2$. Since $\operatorname{div}_{\mu}Y_j\in L^\infty_{\rm loc}$, each $Y_j$ is closable by local integration by parts. A partition of unity shows that $(\mathcal E,\mathcal F)$ is a regular, strongly local Dirichlet form whose energy measures are $\Gamma(f)\,\mu$.

For a tangent vector $v\in T_xM$, the \emph{subunit norm} is
\begin{equation*}
 |v|_L=\sup\{ |\xi(v)|:\xi\in T_x^*M,\ \xi(\mathsf a\,\xi)\le1\}\in[0,\infty]\,,
\end{equation*}
and the \emph{subunit distance} $d_L(x,y)$ is the infimum of $\int_0^1|\dot\gamma(s)|_L\,ds$ over the absolutely continuous curves $\gamma$ from $x$ to $y$. In this section we make the following assumptions:
\begin{itemize}
\item the distance $d_L$ is finite and complete, and it induces the topology of $M$;
\item the minimal heat kernel of $L$ is smooth and strictly positive.
\end{itemize}
These are hypotheses on the geometry and on the kernel. A bound for the logarithmic derivatives of the kernel is a further condition on $L$.

The identification below is classical for Lipschitz vector fields. We give the short argument for the form defined by the local factorizations of~$\mathsf a$.

\begin{proposition}\label{prop:intrinsic-id}
If~$d_L$ is finite and induces the topology of~$M$, then the intrinsic distance of~$(\mathcal E,\mathcal F)$ is~$d_L$.
\end{proposition}

\begin{proof}
In a coordinate chart, $|v|_L=\inf\{|u|:\sigma u=v\}$, with $\inf\varnothing=\infty$. The control distance of the $Y_j$ for curves confined to the chart therefore dominates $d_L$. For fixed~$x\in M$, the function $d_L(x,\cdot)$ is continuous by hypothesis, and $1$ is an upper gradient for this local control distance. By~\cite[Theorem~11.7]{HK}, the weak derivatives~$Y_jd_L(x,\cdot)$ have joint Euclidean norm at most one almost everywhere. Smooth approximation after localization by cutoffs~\cite[Theorem~11.9]{HK} gives~$d_L(x,\cdot)\in\mathcal F_{\rm loc}$ and~$\Gamma(d_L(x,\cdot))\le1$. Thus~$-d_L(x,\cdot)$ is admissible in~\eqref{eq:intrinsic-distance}, and~$d_L(x,y)\le d(x,y)$.

Conversely, let~$f$ be admissible in~\eqref{eq:intrinsic-distance}. Its chartwise mollifications~$f_\varepsilon$ converge locally uniformly to~$f$. The Friedrichs commutator estimate~\cite[(56)--(57)]{HK} gives~$\sqrt{\Gamma(f_\varepsilon)}\le1+o(1)$ uniformly on compact subsets of each chart, since the vector of weak derivatives~$(Y_jf)_j$ has norm at most one. For a smooth function~$g$, the definition of~$|v|_L$ gives~$|dg(v)|\le\sqrt{\Gamma(g)}\,|v|_L$ when~$|v|_L<\infty$. Integrate this bound for~$f_\varepsilon$ along each chart segment of an absolutely continuous curve from~$x$ to~$y$ of finite subunit length, and let~$\varepsilon\downarrow0$. Taking the infimum over such curves gives~$f(x)-f(y)\le d_L(x,y)$.
\end{proof}

The energy measures are $\Gamma(f)\,\mu$, so that $\mu$ is energy dominant. By Proposition~\ref{prop:intrinsic-id} and the assumption on the heat kernel, Assumption~\ref{ass:analytic} therefore holds with $d=d_L$. Thus Theorems~\ref{thm:geometry}, \ref{thm:main-semigroup-gradient} and~\ref{thm:elliptic-LY} apply. Where the kernel and the functions under consideration are smooth, the inequalities which hold almost everywhere hold everywhere, by continuity. 

We describe two ways to obtain this inequality: the curvature-dimension condition of the next corollary, and the interior estimates for sums of squares in Section~\ref{sec:Hormander-local}.

\begin{corollary}\label{cor:BG-LY}
Under the standing hypotheses of Baudoin and Garofalo~\cite{BG17}, suppose that $L$ satisfies $\mathrm{CD}(\rho_1,\rho_2,\kappa,N)$ with $N<\infty$. Then its heat kernel satisfies $\mathrm{LY}(A,\Lambda,\delta)$ for some $A>0$ and $\delta\ge1$ depending only on $\rho_2,\kappa,N$, with $\Lambda=A\max\{0,-\rho_1\}$.
\end{corollary}

\begin{proof}
The estimates of~\cite[Theorem~6.1 and~(6.1)]{BG17} pass from $P_tf$ to the heat kernel by approximating the initial point mass with nonnegative smooth densities. If $\rho_1\ge0$, (6.1) gives the result with $\Lambda=0$. If $\rho_1<0$, then for $0<t<|\rho_1|^{-1}$ the coefficient of $\partial_t\log p_t$ in Theorem~6.1 lies between $1$ and $\delta=1+3\kappa/(2\rho_2)+2/3$, and the additive term is bounded above by $C/t$. Multiplying the estimate by the ratio of $\delta$ to that coefficient and using $\Gamma\ge0$ gives~\eqref{eq:ana-LY} with $\Lambda=0$ on this interval. Remark~\ref{rem:small-times} then gives $\mathrm{LY}(A,A|\rho_1|,\delta)$.
\end{proof}

\begin{corollary}\label{cor:BG-Poincare}
Under the hypotheses of Corollary~\ref{cor:BG-LY}, there is a constant $C$ such that, for every ball $B=B(x,r)$ and every function $f$ smooth near $\overline B$,
\begin{equation*}
 \|f-f_B\|_{L^1(B)}
 \le Cr\,e^{C\sqrt{\Lambda}\,r}
 \bigl\|\sqrt{\Gamma(f)}\bigr\|_{L^1(B)}\,.
\end{equation*}
If $\rho_1\ge0$, the same-ball $(1,1)$-Poincar\'e inequality holds with constant $Cr$ at every radius.
\end{corollary}

\begin{proof}
Apply Theorem~\ref{thm:geometry}\textup{(d)} with $p=1$.
\end{proof}

The case of generalized nonnegative Ricci curvature gives the estimate discussed after Example~2.14 of~\cite{ARB20}.

\subsection{Local estimates for H\"ormander operators}\label{sec:Hormander-local}

Let $X_1,\ldots,X_m$ be smooth real vector fields on $M$ whose iterated brackets span the tangent space at every point, and let
\begin{equation}\label{eq:Hormander-L}
 L=-\sum_{j=1}^m X_j^*X_j
   =\sum_{j=1}^m\bigl(X_j^2+(\operatorname{div}_{\mu}X_j)\,X_j\bigr)\,,
 \qquad \Gamma(f)=\sum_{j=1}^m(X_j f)^2\,.
\end{equation}
The subunit distance $d$ of $L$ is the control distance of the vector fields. It is finite and induces the topology of $M$~\cite{ABB,NSW85}. By the bracket condition, $L$ is subelliptic, and $L$ and $\partial_t-L$ are hypoelliptic~\cite{Hormander,JSC87}. The minimal heat kernel is smooth, by parabolic hypoellipticity, and strictly positive by the strong maximum principle for $L-\partial_t$ and accessibility along horizontal curves~\cite[Th\'eor\`emes~3.1--3.2]{Bony69}. See also~\cite{JSC86} for the local kernel estimates. Hence, if the control distance is complete, the assumptions of Section~\ref{sec:manifold-form} hold. In this subsection completeness is not assumed. Solutions of the heat equation $\partial_tu=Lu$ are smooth, and we use the cylinders $Q_R(t,x)$ and $\overline Q_R(t,x)$ of Section~\ref{sec:mechanism-setting}.

We use the interior estimates for nonnegative solutions in~\cite[Theorem~1.1, p.~122]{DG08}, at spatial and temporal derivative orders $(s,k)=(0,0)$ and $(1,0)$. Appendix~\ref{app:DG} reduces the manifold case to their setting.

\begin{lemma}\label{lem:DG-local}
Let $b_0=4\sqrt2$. For every compact set $K'\subset M$ there are $r_1>0$ and $C\ge1$ such that, for all $y\in K'$, $t\in\mathbb R$ and $h>0$ with $b_0\sqrt h\le r_1$, the ball $\overline B(y,b_0\sqrt h)$ is compact and every nonnegative solution $v$ of the heat equation on $\overline Q_{b_0\sqrt h}(t,y)$ satisfies
\begin{equation}\label{eq:backward-local}
v(t-h,y)\le C\,v(t,y)\,,\qquad\sqrt{\Gamma(v(t-h))}(y)\le\frac{C}{\sqrt h}\,v(t,y)\,.
\end{equation}
\end{lemma}

\begin{proposition}[Local Li--Yau inequality]\label{prop:Hormander-local-LY}
For every compact set $K\subset M$ there are $r_K>0$, $C<\infty$ and $\delta\ge1$ such that, for all $x\in K$, $t\in\mathbb R$ and $0<R\le r_K$, the ball $\overline B(x,R)$ is compact and every positive solution $u$ of the heat equation on $\overline Q_R(t,x)$ satisfies
\begin{equation}\label{eq:local-LY}
 \Gamma(\log u)(t,x)-\delta\,\partial_t\log u(t,x)\le\frac C{R^{2}}\,.
\end{equation}
The rank of $\operatorname{span}(X_1,\ldots,X_m)$ and the bracket step may vary on $K$.
\end{proposition}
%
%
\begin{proof}
Let $K'$ be a compact neighborhood of $K$, and let $r_1$ and $C$ be the constants of Lemma~\ref{lem:DG-local} for $K'$. Choose $0<r_K\le r_1$ such that $\overline B(x,r_K)$ is compact and contained in $K'$ for every $x\in K$. Let $x\in K$ and $0<R\le r_K$, and put $b=b_0+1$. Let $\overline Q_{b\sqrt h}(s,z)\subset\overline Q_R(t,x)$ be a subcylinder, and let $v$ be a nonnegative solution on it. For every $y\in B(z,\sqrt h/2)$ we have $y\in K'$, $b_0\sqrt h\le r_1$ and $\overline Q_{b_0\sqrt h}(s,y)\subset\overline Q_{b\sqrt h}(s,z)$. Hence~\eqref{eq:backward-local} gives
\begin{equation*}
v(s-h,z)\le C\,v(s,z)\,,\qquad\sqrt{\Gamma(v(s-h))}(y)\le\frac{C}{\sqrt h}\,v(s,y)\quad\text{for all }y\in B(z,\sqrt h/2)\,.
\end{equation*}
Thus the two estimates of Theorem~\ref{thm:elliptic-LY}\textup{(vi)} hold on the subcylinders of $\overline Q_R(t,x)$ with $C_{\mathrm H}=C_\Gamma=C$ and $\eta=1/2$. The local implication, Proposition~\ref{prop:local-mechanism}, uses only compactness of this cylinder and the calculus of $\Gamma$. It therefore applies on the possibly incomplete manifold $M$. The resulting inequality holds at $(t,x)$ by smoothness, giving~\eqref{eq:local-LY}.
\end{proof}

\subsection{Compact manifolds}\label{sec:compact}

\begin{theorem}\label{thm:compact-LY}
Let $M$ be compact and let $L$ be the H\"ormander operator~\eqref{eq:Hormander-L}.
\begin{enumerate}
\item[\textup{(a)}] There are $A>0$ and $\delta\ge1$ such that the heat kernel satisfies $\mathrm{LY}(A,0,\delta)$. The same inequality holds for all positive solutions of the heat equation.
\item[\textup{(b)}] If $M$ has positive dimension and $\lambda_1$ denotes the first positive eigenvalue of $-L$, there is $C$ such that, for every $f\in\mathcal F$ and $t>0$,
\begin{equation}\label{eq:compact-semigroup-gradient}
 \sqrt{\Gamma(P_tf)}\le Ce^{-\lambda_1t}\,P_t\sqrt{\Gamma(f)}\qquad\mu\text{-almost everywhere}\,,
\end{equation}
and at every point if $f\in C^\infty(M)$. The exponent $\lambda_1$ is optimal.
\end{enumerate}
\end{theorem}

\begin{proof}
If $M$ is a point, every solution is constant. Otherwise the control distance is complete by compactness, so Assumption~\ref{ass:analytic} holds. With $K=M$, the proof of Proposition~\ref{prop:Hormander-local-LY} verifies Theorem~\ref{thm:elliptic-LY}\textup{(vi)} uniformly in the center at scale $r_M$. Theorem~\ref{thm:elliptic-LY} therefore gives~\eqref{eq:LY-R0} with $R_0=r_M$. Proposition~\ref{prop:compact-abstract} gives the scale-invariant kernel inequality and~\eqref{eq:compact-semigroup-gradient} with the optimal exponent $\lambda_1$. Proposition~\ref{prop:positive} extends the kernel inequality to every positive solution. For smooth $f$, both sides of~\eqref{eq:compact-semigroup-gradient} are continuous, so the estimate holds at every point.
\end{proof}

For the sub-Laplacian on $\mathrm{SU}(2)$ in the normalization of Baudoin and Bonnefont, the   estimate $\Gamma(P_tf)^{p/2}\le Ce^{-2pt}\,P_t (\Gamma(f)^{p/2})$   holds for $p>1$ by~\cite[Theorem~4.10]{BB09}. The case $p=1$ was left open as a conjecture. Theorem~\ref{thm:compact-LY}\textup{(b)} gives this endpoint for every $t>0$, with $\lambda_1=2$ in that normalization.

\subsection{Homogeneous H\"ormander operators}\label{sec:homogeneous}

Let $X_1,\ldots,X_m$ be smooth real vector fields on $\mathbb R^n$, $n\ge1$. For positive integers $1=\sigma_1\le\cdots\le\sigma_n$, let
\begin{equation*}
D_a x=(a^{\sigma_1}x_1,\ldots,a^{\sigma_n}x_n)\,,\qquad a>0\,.
\end{equation*}
Suppose that the vector fields are homogeneous of degree one, that is, $X_j(f\circ D_a)=a\,(X_jf)\circ D_a$, and that their iterated brackets span $\mathbb R^n$ at the origin. We take the Lebesgue measure, $L=\sum_j X_j^2$ and $\Gamma(f)=\sum_j(X_jf)^2$.

\begin{proposition}\label{prop:homogeneous-LY}
\begin{enumerate}
\item[\textup{(a)}] The heat kernel of $L$ satisfies $\mathrm{LY}(A,0,\delta)$, with constants which depend only on the vector fields. The same inequality holds for every positive solution on $(0,T)\times\mathbb R^n$.
\item[\textup{(b)}] The local estimate~\eqref{eq:local-LY} holds for all $x\in\mathbb R^n$, $t\in\mathbb R$ and $R>0$, with constants $C$ and $\delta$ which depend only on the vector fields.
\end{enumerate}
\end{proposition}

\begin{proof}
The bracket condition holds near the origin and hence, by dilation, at every point. The coefficient of $\partial_{x_i}$ in $X_j$ is homogeneous of degree $\sigma_i-1$. Its derivative with respect to $x_i$ is smooth and homogeneous of degree $-1$, so it vanishes. Thus each $X_j$ has zero divergence and $L$ is the symmetric operator~\eqref{eq:Hormander-L}. Its control distance $d$ induces the usual topology and satisfies $d(D_a x,D_a y)=a\,d(x,y)$. Put $\rho(x)=\max_i|x_i|^{1/\sigma_i}$. On the compact set $\{\rho=1\}$, $d(0,\cdot)$ has a positive minimum and a finite maximum. By homogeneity, $d(0,x)\asymp\rho(x)$, so $d$ is proper and complete. Section~\ref{sec:Hormander-local} therefore supplies a smooth positive heat kernel, and Proposition~\ref{prop:intrinsic-id} identifies $d$ with the intrinsic distance.

Fix a compact neighborhood $K$ of the origin and take $r_K$, $C$ and $\delta$ from Proposition~\ref{prop:Hormander-local-LY}. Let $u$ be a positive solution on $\overline Q_R(t,x)$. Since $D_a x\to0$ as $a\downarrow0$, we may choose $a>0$ such that $D_a x\in K$ and $aR\le r_K$. The function
\begin{equation*}
 v(s,z)=u(t+s/a^2,D_{1/a}z)
\end{equation*}
is a positive solution on $\overline Q_{aR}(0,D_a x)$ by the homogeneity of $L$ and $d$. Applying~\eqref{eq:local-LY} to $v$ gives
\begin{equation*}
 a^{-2}\bigl(\Gamma(\log u)-\delta\,\partial_t\log u\bigr)(t,x)
 =\bigl(\Gamma(\log v)-\delta\,\partial_s\log v\bigr)(0,D_a x)
 \le \frac{C}{(aR)^2}\,.
\end{equation*}
This proves~\textup{(b)}. For a positive solution on $(0,T)\times\mathbb R^n$, apply~\textup{(b)} at each $(t,x)$ with $R=\sqrt t/2$. This gives~\textup{(a)} with $A=4C$, in particular for every heat kernel section.
\end{proof}

\begin{remark}[Another proof of~\textup{(a)}]\label{rem:BB23}
Biagi and Bramanti prove global volume doubling and Gaussian upper bounds for horizontal derivatives of the kernel~\cite[Theorems~2.4 and~3.8]{BB23}. Their estimate for first spatial derivatives, Theorem~2.4(ii) with $(k,r)=(0,1)$, together with the volume estimate~(3.17) of~\cite{BB23}, verifies condition~\textup{(iv)} of Theorem~\ref{thm:elliptic-LY} at $R_0=\infty$. This gives another proof of Proposition~\ref{prop:homogeneous-LY}\textup{(a)}. For $n\ge2$, constant linear dependencies among the generators can first be removed by an orthogonal change preserving $L$ and $\Gamma$. Their control norm is equivalent to the Euclidean control norm, so doubling gives comparable ball volumes. Their kernel agrees with $p_t$ by uniqueness for the bounded Cauchy problem~\cite[Remark~3.1 and Theorem~3.5\textup{(vii)}]{BB23}, since $\|P_tf-f\|_\infty\le t\|Lf\|_\infty$ for $f\in C_c^\infty(\mathbb R^n)$. By symmetry their first derivative estimate gives
\begin{equation*}
 \sqrt{\Gamma_x(p_t(x,y))}
 \le \frac{C}{\sqrt t\,V(y,\sqrt t)}
       \exp\!\left(-\frac{d(x,y)^2}{Ct}\right),\qquad t>0\,.
\end{equation*}
When $n=1$, the fields are constant multiples of $\partial_x$ and this estimate follows from the Gaussian kernel.
\end{remark}

\begin{example}[Grushin operators]\label{ex:Grushin}
Let $k\ge1$ be an integer. The vector fields $X_1=\partial_x$ and $X_2=x^k\partial_y$ on $\mathbb R^2$ are homogeneous of degree one for the dilations $D_a(x,y)=(ax,a^{k+1}y)$. They span the tangent space where $x\ne0$. At $x=0$, the first bracket which is not zero in the direction of $y$ is $\operatorname{ad}_{X_1}^{k}X_2=k!\,\partial_y$, of length $k+1$. Thus Proposition~\ref{prop:homogeneous-LY} applies to the operator $L_k=\partial_x^2+x^{2k}\partial_y^2$, which is not equiregular, with constants which depend only on $k$. For $k=1$, projection from the Heisenberg group gives both the differential Li--Yau inequality and the first-power semigroup gradient estimate~\cite[Corollary~4.20]{BGS26}. The homogeneous argument applies also for $k\ge2$.

The flat Martinet structure on $\mathbb R^3$ is another example. Its vector fields are $X_1=\partial_x+\tfrac12 y^2\partial_z$ and $X_2=\partial_y$, with the weights $(1,1,3)$. Here the rank is constant, while the bracket step is two outside $\{y=0\}$ and three on $\{y=0\}$, since $[X_2,X_1]=y\,\partial_z$ and $[X_2,[X_2,X_1]]=\partial_z$.
\end{example}

\subsection{Left-invariant sub-Laplacians}\label{sec:Lie-setting}

Let $G$ be a connected Lie group with identity $e$, let $\mu$ be a left Haar measure, and let $X_1,\ldots,X_m$ be left-invariant vector fields which generate the Lie algebra of $G$. We consider the operator~\eqref{eq:Hormander-L} and write $\nabla_{\mathcal H}f=(X_1f,\ldots,X_mf)$. Each $c_i=\operatorname{div}_\mu X_i$ is constant, and $L=\sum_i(X_i^2+c_i\,X_i)$. The control distance and the operator are left-invariant. Consequently
\begin{equation*}
V(x,r)=V(e,r)\,,\qquad p_t(x,y)=p_t(y^{-1}x,e)\,.
\end{equation*}
The distance is complete: a small closed ball centered at $e$ is compact, and every Cauchy sequence is eventually contained in a translate of this ball. Hence the assumptions of Section~\ref{sec:manifold-form} hold.

\begin{theorem}\label{thm:Lie-groups}
Let $G$ be a connected Lie group, let $\mu$ be a left Haar measure, and let $X_1,\ldots,X_m$ be left-invariant vector fields which generate the Lie algebra of $G$.
\begin{enumerate}
\item[\textup{(a)}] There are $A>0$, $\Lambda\ge0$ and $\delta\ge1$ such that every positive solution $u$ of the heat equation on $(0,T)\times G$ satisfies
\begin{equation}\label{eq:group-LY}
 \Gamma(\log u)-\delta\,\partial_t\log u\le\Lambda+\frac At\,,\qquad 0<t<T\,.
\end{equation}
In particular, the heat kernel satisfies $\mathrm{LY}(A,\Lambda,\delta)$.
\item[\textup{(b)}] The heat kernel satisfies a scale-invariant Li--Yau inequality if and only if $G$ has polynomial volume growth. The same characterization holds for the inequality~\eqref{eq:group-LY} with $\Lambda=0$ for all positive solutions.
\item[\textup{(c)}] If the heat kernel satisfies $\mathrm{LY}(A,\Lambda,\delta)$, then
\begin{equation*}
 \Lambda\ge h_G^2\,,\qquad h_G=\limsup_{R\to\infty}\frac{\log V(e,R)}R\,.
\end{equation*}
\end{enumerate}
\end{theorem}

\begin{proof}
\textup{(a)} Let $r_1$, $C$ and $\delta$ be the constants of Proposition~\ref{prop:Hormander-local-LY} for $K=\{e\}$. By left-invariance, the same constants are valid at every point of $G$. Let $u$ be a positive solution on $(0,T)\times G$, let $0<t<T$ and $x\in G$, and take $R=\min\{r_1,\sqrt t/2\}$. Then~\eqref{eq:local-LY} gives~\eqref{eq:group-LY} with $A=4C$ and $\Lambda=C/r_1^2$.

\textup{(b)} Suppose that $G$ has polynomial volume growth. If $G$ is compact, the assertion follows from Theorem~\ref{thm:compact-LY}. If $G$ is not compact, then $G$ is unimodular~\cite[Proposition~II.1]{Guivarch73}, so that $c_i=0$. The volume is doubling at all scales~\cite[Chapter~VIII]{VSC92}. Saloff-Coste~\cite[Proposition~1, p.~316, with $k=0$]{SC90} proved that
\begin{equation*}
 |\nabla_{\mathcal H}p_t(z,e)|\le
 \frac{C}{\sqrt t\,V(e,\sqrt t)}
       \exp\!\left(-c\,\frac{d(z,e)^2}{t}\right),\qquad t>0\,.
\end{equation*}
By left-invariance, this is the Gaussian gradient bound~\eqref{eq:gaussian-gradient-R0} with $R_0=\infty$. Hence condition~\textup{(iv)} of Theorem~\ref{thm:elliptic-LY} holds, and the theorem gives the scale-invariant inequality for the kernel and for every positive solution. Conversely, if the kernel satisfies $\mathrm{LY}(A,0,\delta)$, then Theorem~\ref{thm:geometry}\textup{(b)} gives $V(e,R)\le C\,V(e,1)\,R^{2A/\delta}$ for $R\ge1$.

\textup{(c)} This is~\eqref{eq:main-entropy}. The growth dichotomy gives $h_G>0$ on every connected Lie group which does not have polynomial volume growth. See Guivarc'h~\cite[Th\'eor\`eme~II.3]{Guivarch73} and Jenkins~\cite{Jenkins73}.
\end{proof}

\begin{remark}[Right Haar measure]\label{rem:right-Haar}
The flows of left-invariant vector fields preserve a right Haar measure. For this measure, the symmetric operator is therefore $\sum_i X_i^2$. The heat equation and the control distance are still left-invariant. Translating the local estimate of Proposition~\ref{prop:Hormander-local-LY}, we obtain the inequality~\eqref{eq:group-LY} for this operator as well, also on groups which are not unimodular. Theorem~\ref{thm:main-semigroup-gradient} then gives the quasi Bakry--\'Emery estimate $\sqrt{\Gamma(P_tf)}\le Ce^{Ct}\,P_t\sqrt{\Gamma(f)}$.
\end{remark}

\subsection{Carnot groups}\label{sec:Carnot}

Let $G$ be a connected and simply connected Lie group whose Lie algebra is stratified:
\begin{equation*}
\mathfrak g=\bigoplus_{j=1}^s\mathfrak g_j\,,\qquad[\mathfrak g_1,\mathfrak g_j]=\mathfrak g_{j+1}\,,\qquad\mathfrak g_{s+1}=0\,.
\end{equation*}
Fix an inner product on $\mathfrak g_1$, and let $L=\sum_{i=1}^m X_i^2$ for a left-invariant orthonormal frame $X_1,\ldots,X_m$ of $\mathfrak g_1$. The dilations $D_a$ of the group multiply the control distance by $a$ and the Haar measure by $a^Q$, where $Q=\sum_j j\dim\mathfrak g_j$ is the homogeneous dimension. In particular $V(e,r)=r^Q\,V(e,1)$~\cite{FS82,BLU07}.

\begin{proposition}\label{prop:Carnot-LY}
There are constants $C=C(Q)$ and $\delta=\delta(Q)\ge1$ such that, on every Carnot group of homogeneous dimension $Q$ and for every inner product on $\mathfrak g_1$, every positive solution $u$ of the heat equation on a cylinder $\overline Q_R(t,x)$, with $x\in G$, $t\in\mathbb R$ and $R>0$, satisfies
\begin{equation}\label{eq:Carnot-local-LY}
 \Gamma(\log u)(t,x)-\delta\,\partial_t\log u(t,x)\le\frac C{R^2}\,.
\end{equation}
In particular, the heat kernel satisfies $\mathrm{LY}(4C,0,\delta)$.
\end{proposition}

\begin{proof}
The reverse Poincar\'e inequality of Baudoin and Bonnefont~\cite[Propositions~2.5--2.6]{BB16} gives, for $f\in C_c^\infty(G)$ and $t>0$,
\begin{equation*}
 \Gamma(P_tf)\le\frac Q{2t}\bigl(P_t(f^2)-(P_tf)^2\bigr)
                  \le\frac Q{2t}\,\|f\|_\infty^2\,.
\end{equation*}
Here $Q/(2t)$ is an upper bound for the optimal coefficient in the reverse Poincar\'e inequality. The weak Bakry--\'Emery estimate extends to bounded Borel functions with compact support by a bounded approximation in $L^2(G,\mu)$, since $P_t$ is continuous from $L^2(G,\mu)$ into $\mathcal F$. The doubling constant is $2^Q$. Thus condition~\textup{(iii)} of Theorem~\ref{thm:elliptic-LY} holds with $R_0=\infty$, with constants which depend only on $Q$. The quantitative equivalence in Theorem~\ref{thm:elliptic-LY} gives~\eqref{eq:LY-R0}, and Theorem~\ref{thm:local-characterizations}\textup{(b)} gives~\eqref{eq:Carnot-local-LY} with constants depending only on $Q$. The latter estimate holds at every point by smoothness. Taking $R=\sqrt t/2$ gives the assertion on the kernel.
\end{proof}

Consequently, on a Carnot group, the constants in the $(p,p)$-Poincar\'e inequalities and in the Gaussian bounds of Theorem~\ref{thm:geometry} depend only on $Q$, and on $\varepsilon$ for the upper Gaussian bound.

\begin{corollary}[Quasi Bakry--\'Emery estimates on Lie groups]\label{cor:poly-gradient}
Let $G$ and $L$ be as in Theorem~\ref{thm:Lie-groups}.
\begin{enumerate}
\item[\textup{(a)}] There is $C\ge1$ such that, for every $f\in\mathcal F$ and $t>0$,
\begin{equation}\label{eq:Lie-gradient}
 \sqrt{\Gamma(P_t f)}\le Ce^{Ct}\,P_t\sqrt{\Gamma(f)}\qquad\mu\text{-almost everywhere}\,.
\end{equation}
\item[\textup{(b)}] If $G$ has polynomial volume growth, there is $C\ge1$ such that, for every $f\in\mathcal F$ and $t>0$,
\begin{equation}\label{eq:poly-gradient}
 \sqrt{\Gamma(P_t f)}\le C\,P_t\sqrt{\Gamma(f)}\qquad\mu\text{-almost everywhere}\,.
\end{equation}
\item[\textup{(c)}] On a Carnot group, the constant $C$ in~\eqref{eq:poly-gradient} can be chosen depending only on the homogeneous dimension $Q$, for every inner product on $\mathfrak g_1$:
\begin{equation*}
 |\nabla_{\mathcal H}P_t f|\le C(Q)\,P_t|\nabla_{\mathcal H}f|\,,\qquad t>0\,.
\end{equation*}
\end{enumerate}
For $f\in C_c^\infty(G)$ these inequalities hold at every point.
\end{corollary}

\begin{proof}
Apply Theorem~\ref{thm:main-semigroup-gradient} to the kernel inequality of Theorem~\ref{thm:Lie-groups}\textup{(a)}, with $\Lambda=0$ on groups of polynomial volume growth by Theorem~\ref{thm:Lie-groups}\textup{(b)}, and with the constants of Proposition~\ref{prop:Carnot-LY} on Carnot groups. For $f\in C_c^\infty(G)$ both sides are continuous, since $P_tf$ is smooth and $\sqrt{\Gamma(f)}$ is continuous with compact support.
\end{proof}

Parts~\textup{(b)} and~\textup{(c)} of Corollary~\ref{cor:poly-gradient}, at every point for $f\in C_c^\infty(G)$, are Theorem~\ref{thm:intro-Li}.

\subsection{Sharpness and lower bounds for the constants}\label{sec:Lie-constants}

\begin{example}[The affine group of the line]\label{ex:affine}
Let $G=\{(x,y):x\in\mathbb R,\ y>0\}$ with the product $(x,y)(x',y')=(x+yx',yy')$, the left-invariant frame $X=y\,\partial_x$, $Y=y\,\partial_y$ and the left Haar measure $y^{-2}\,dx\,dy$. Then
\begin{equation*}
L=-X^*X-Y^*Y=y^2(\partial_x^2+\partial_y^2)
\end{equation*}
is the Laplacian of the hyperbolic plane, $V(e,r)=2\pi(\cosh r-1)$ and $h_G=1$. Let $A$, $\Lambda$ and $\delta$ be constants for which~\eqref{eq:group-LY} holds for all positive solutions. For $a\in\mathbb R$, the function $u_a(t,x,y)=e^{a(a-1)t}\,y^a$ is a positive solution, with $\Gamma(\log u_a)=a^2$ and $\partial_t\log u_a=a(a-1)$. Letting $t\to\infty$ in~\eqref{eq:group-LY} gives
\begin{equation*}
 \Lambda\ge(1-\delta)\,a^2+\delta\,a\qquad\text{for all }a\in\mathbb R\,.
\end{equation*}
Hence $\delta>1$ and $\Lambda\ge\delta^2/[4(\delta-1)]$. Conversely, Yu and Zhao~\cite[Theorem~1.3, (1.42)]{YZ22}, with $n=2$ and $\beta=1/\delta$, give~\eqref{eq:group-LY} for every positive solution with $A=3\delta/2$ and $\Lambda=\delta^2/[4(\delta-1)]$. Therefore, for a fixed $\delta>1$, the least admissible $\Lambda$ is $\delta^2/[4(\delta-1)]$. Its minimum over $\delta$ is $1=h_G^2$, attained at $\delta=2$. Thus the bound of Theorem~\ref{thm:Lie-groups}\textup{(c)} and the coefficient of $R$ in~\eqref{eq:main-doubling} are sharp.
\end{example}

\begin{remark}\label{rem:group-constants}
\emph{The constant $A$.} On a Carnot group, $V(e,r)=r^Q\,V(e,1)$. Hence Theorem~\ref{thm:geometry}\textup{(b)}, with $R$ fixed and $r\downarrow0$, shows that $\mathrm{LY}(A,\Lambda,\delta)$ implies $A\ge\delta\,Q/2$, for every $\Lambda\ge0$.

\emph{The constant $\delta$.} By Lemma~\ref{lem:LY-delta-lower-bound}, the restriction $\delta\ge1$ is necessary in every kernel inequality. On a Carnot group with more than one point, the same restriction for the inequality~\eqref{eq:group-LY} for all positive solutions is seen directly. Indeed, let $\pi_1:G\to\mathfrak g_1$ be the abelianization and let $\ell\in\mathfrak g_1^*$. The function $u=\exp(\ell\circ\pi_1+t\,|\ell|^2)$ is a positive solution with $\Gamma(\log u)=\partial_t\log u=|\ell|^2$, and it suffices to let $|\ell|\to\infty$.
\end{remark}

\begin{example}[Rigid motions]\label{ex:SE2}
Let $G=\mathbb R^n\rtimes\mathrm{SO}(n)$ with $n\ge2$. Take an orthonormal basis of left-invariant vector fields on $\mathrm{SO}(n)$ for a bi-invariant metric, together with the left-invariant vector field $Y=\langle k\,e_1,\nabla_x\rangle$ at the point $(x,k)$. The brackets of length two of these vector fields contain all the other directions of translation. The operator is $L=\Delta_{\mathrm{SO}(n)}+Y^2$, and the group has polynomial volume growth. For $\varepsilon>0$, let $\lambda_\varepsilon$ be the largest eigenvalue of $\Delta_{\mathrm{SO}(n)}+\varepsilon\,k_{11}^2$ and let $\varphi_\varepsilon>0$ be a corresponding eigenfunction. Then
\begin{equation*}
 u(t,x,k)=e^{\sqrt\varepsilon\,x_1+\lambda_\varepsilon t}\,
                  \varphi_\varepsilon(k)
\end{equation*}
is a positive solution of the heat equation. At $k=\mathrm{Id}$, we have $\Gamma(\log u)\ge(Y\log u)^2=\varepsilon$. Suppose that the heat kernel satisfies $\mathrm{LY}(A,0,\delta)$. By Proposition~\ref{prop:positive}, the inequality~\eqref{eq:group-LY} with $\Lambda=0$ and the same constants holds for $u$ on $(0,\infty)\times G$. Letting $t\to\infty$, we get $\varepsilon\le\delta\,\lambda_\varepsilon$. Since $0$ is a simple eigenvalue of $\Delta_{\mathrm{SO}(n)}$, perturbation theory at first order gives, for the normalized Haar measure $dk$,
\begin{equation*}
 \lambda_\varepsilon
   =\varepsilon\int_{\mathrm{SO}(n)} k_{11}^2\,dk+O(\varepsilon^2)
   =\frac\varepsilon n+O(\varepsilon^2)\,,
\end{equation*}
where the last equality follows from the invariance under rotations and from $\sum_j k_{j1}^2=1$. Therefore $\delta\ge n$.
\end{example}

\section{Further examples}\label{sec:nonsmooth-examples}

\subsection{Compact and unbounded Laakso spaces}\label{sec:laakso}

Laakso's construction~\cite{Laakso00} produces branching spaces of every Hausdorff dimension $Q>1$: one starts from a family of copies of an interval and identifies points of different copies at a countable set of heights. We prove that the heat kernel of the canonical Dirichlet form satisfies the scale-invariant Li--Yau inequality, in the compact and in the unbounded model (Theorem~\ref{thm:laakso}). By Theorem~\ref{thm:elliptic-LY}\textup{(ii)}, this amounts to the Cheng--Yau estimate~\eqref{eq:elliptic-CY}, which we derive from a symmetry of the harmonic equation. The space $X$ is covered by cells $K$ of every level $m$, and each cell carries isometries $S$ of $X$ which preserve the Dirichlet form, map $K$ onto itself, and fix pointwise a closed set $\partial_mK\subset K$ whose complement in $K$ is open in $X$. If $u$ is harmonic near $K$, then $u-u\circ S$ is harmonic on $K\setminus\partial_mK$ and vanishes on $\partial_mK$, so that $u\circ S=u$ on $K$ (Lemma~\ref{lem:laakso-symmetry}). Applied to the cells of all sufficiently high levels, this shows that $u$ is an affine function of the height on the preimage of an edge of a graph which approximates $X$ (Lemma~\ref{lem:laakso-affine}). On a ball of radius $r$ we use edges of length comparable to $r$, and the Cheng--Yau estimate follows from the elliptic Harnack inequality.

\paragraph{The two constructions.}
Fix an integer $k\ge1$ and a number $0<a<1/2$, put $D=\{0,1\}^k$, and let $j\ge2$ be the integer such that $1/(j+1)<a\le1/j$. The height interval $I$ and the set $\mathbb L$ of levels are
\begin{equation*}
\begin{aligned}
 &I=[0,1]\,,&\quad&\mathbb L=\{1,2,\ldots\}&\quad&\text{in the compact model,}\\
 &I=[0,\infty)\,,&\quad&\mathbb L=\mathbb Z&\quad&\text{in the unbounded model.}
\end{aligned}
\end{equation*}
Set $\mathbb L_0=\mathbb L\cup\{0\}$, and choose numbers $\ell_m>0$, $m\in\mathbb L_0$, with $\ell_0=1$ and
\begin{equation}\label{eq:laakso-mesh}
 \ell_{m-1}/\ell_m\in\{j,j+1\}\,,\qquad \ell_m\asymp a^m\quad(m\in\mathbb L)\,,
\end{equation}
where the comparison constants do not depend on $m$. We call the sequence $(\ell_m)$ the \emph{mesh}. Laakso constructs such a mesh for the levels $m\ge1$~\cite[(1.0) and Remark~3.1]{Laakso00}; for $\mathbb L=\mathbb Z$ one can take in addition $\ell_{-m}=1/\ell_m$, $m\ge1$. We put
\begin{equation*}
 Q=1+\frac{k\log2}{\log(1/a)}\,,\qquad\text{that is,}\qquad a^{Q-1}=2^{-k}\,.
\end{equation*}
By~\eqref{eq:laakso-Ahlfors} below, both models are Ahlfors $Q$-regular, so that $Q$ is their Hausdorff dimension. Every $Q>1$ is obtained: choose an integer $k>Q-1$ and set $a=2^{-k/(Q-1)}$. Figures~\ref{fig:laakso-compact} and~\ref{fig:laakso-unbounded} use $k=1$ and $\ell_m=3^{-m}$, for which $Q=1+\log2/\log3$.

Let $\Omega$ be the set of the sequences $\omega=(\omega_m)_{m\in\mathbb L}$ in $D$ such that, in the unbounded model, $\omega_m=0$ for all sufficiently negative $m$; here $0$ denotes the zero vector of $D$. For $\omega\in\Omega$ we call $I\times\{\omega\}$, and its image in the quotient $X$ defined below, the \emph{sheet} of $\omega$. In the compact model, $\nu$ is the uniform product probability measure on $\Omega=D^{\mathbb L}$. In the unbounded model, $\nu$ is the product of the counting measure on the countable set of the sequences $(\omega_m)_{m\le0}$ with finitely many nonzero terms and of the uniform product probability measure on the sequences $(\omega_m)_{m\ge1}$. In both models,
\begin{equation}\label{eq:laakso-cylinder}
 \nu\{\omega\in\Omega:\omega_i=\theta_i\text{ for all }i\le N\}=2^{-kN}
 \qquad(N\in\mathbb L_0,\ \theta\in\Omega)\,.
\end{equation}
For $m\in\mathbb L$, the set of \emph{identification heights of level $m$} is
\begin{equation*}
 W_m=(\ell_m\mathbb Z\setminus\ell_{m-1}\mathbb Z)\cap I^\circ\,.
\end{equation*}
The sets $W_m$ are pairwise disjoint, since $\ell_{m-1}\mathbb Z\subset\ell_m\mathbb Z$. On $I\times\Omega$ we identify $(s,\omega)$ with $(s,\omega')$ if $s\in W_m$ and $\omega_i=\omega'_i$ for all $i\ne m$. Thus at a height of $W_m$ one may change the coordinate $\omega_m$, and no other coordinate. We denote by $X$ the quotient space, by $[s,\omega]$ its points, by $h([s,\omega])=s$ the \emph{height}, and by $\mu$ the image of $ds\otimes\nu$. The points whose height belongs to $\bigcup_mW_m$ form a $\mu$-null set, so that $L^2(X,\mu)$ is identified with $L^2(I\times\Omega,ds\otimes\nu)$. For the compact construction see~\cite[Section~1 and p.~114]{Laakso00}.

An \emph{interval of level $N$} is an interval $[n\ell_N,(n+1)\ell_N]\subset I$ with $n\in\mathbb Z$. Its interior contains a height of every level $m>N$:
\begin{equation}\label{eq:laakso-W}
 n\ell_N+\ell_m\in W_m\cap(n\ell_N,(n+1)\ell_N)\qquad(m>N)\,.
\end{equation}

\paragraph{The length metric and its graph approximations.}
Let $x=[s,\omega]$ and $y=[s',\omega']$. We denote by $\mathcal I(x,y)$ the set of the compact intervals $[\alpha,\beta]\subset I$ which contain $s$ and $s'$ and which meet $W_m$ for every $m$ such that $\omega_m\ne\omega'_m$; we call these intervals \emph{admissible}. The length distance of $X$ is
\begin{equation}\label{eq:laakso-distance}
 d(x,y)=\min_{[\alpha,\beta]\in\mathcal I(x,y)}
 \bigl(2(\beta-\alpha)-|s-s'|\bigr)\,.
\end{equation}
Indeed, along a path from $x$ to $y$ the coordinate $\omega_m$ changes only at heights of $W_m$, so that the heights of the path fill an admissible interval. Conversely, the shortest walk in $[\alpha,\beta]$ from $s$ to $s'$ which visits $\alpha$ and $\beta$ has length $2(\beta-\alpha)-|s-s'|$, and it lifts to a path from $x$ to $y$ which changes each coordinate $\omega_m\ne\omega'_m$ at a height of $W_m$~\cite[Propositions~1.1--1.2]{Laakso00}, \cite[Section~3]{Capolli24}. The set $\mathcal I(x,y)$ is not empty: by~\eqref{eq:laakso-W}, an interval which contains an interval of level $N$ meets $W_m$ for every $m>N$, and in the unbounded model $\omega_m=\omega'_m=0$ for all sufficiently negative $m$. The minimum is attained, since a minimizing sequence of intervals has bounded endpoints and each condition $[\alpha,\beta]\cap W_m\ne\varnothing$ is closed, the set $W_m$ being closed. If $[\alpha,\beta]$ is a minimizing interval, then
\begin{equation}\label{eq:laakso-height}
 |h(x)-h(y)|\le\beta-\alpha\le d(x,y)\,.
\end{equation}
If $s$ and $s'$ belong to the same interval of level $N$ and $\omega_i=\omega'_i$ for all $i\le N$, then this interval is admissible, by~\eqref{eq:laakso-W}, and
\begin{equation}\label{eq:laakso-fiber}
 d(x,y)\le2\ell_N\,.
\end{equation}
In particular, the compact model has diameter at most $2$.

For $N\in\mathbb L_0$, let $G_N$ be the quotient of $X$ obtained by forgetting the coordinates $\omega_m$, $m>N$, and let $\pi_N:X\to G_N$ be the projection. The identifications at the levels $m\le N$ are retained, and $G_N$ is a metric graph: its vertices have heights in $\ell_N\mathbb Z$, its edges have length $\ell_N$, and each vertex has degree at most $2^{k+1}$. The graph distance $d_N$ is given by~\eqref{eq:laakso-distance}, where only the levels $m\le N$ are taken into account in the definition of the admissible intervals. If $[\alpha,\beta]$ is a minimizing interval for $d_N(\pi_N(x),\pi_N(y))$, then its union with an interval of level $N$ which contains $h(x)$ has length at most $\beta-\alpha+\ell_N$ and belongs to $\mathcal I(x,y)$, by~\eqref{eq:laakso-W}. Thus
\begin{equation}\label{eq:laakso-graph-distance}
 d_N(\pi_N(x),\pi_N(y))\le d(x,y)\le d_N(\pi_N(x),\pi_N(y))+2\ell_N\,.
\end{equation}
In Figure~\ref{fig:laakso-compact}, $G_1$ consists of two unit intervals identified at $1/3$ and $2/3$. To obtain $G_2$, take two copies of $G_1$ and identify corresponding points at the six heights $i/9$ with $1\le i\le8$ and $3\nmid i$.

For an open edge $e$ of $G_N$, let $J_e$ be the closure of its height interval, which is an interval of level $N$, and let $Y_e=\pi_N^{-1}(e)$. There is $\theta\in\Omega$ such that $Y_e=\{[s,\omega]:s\in J_e^\circ,\ \omega_i=\theta_i\text{ for all }i\le N\}$. By~\eqref{eq:laakso-cylinder} and~\eqref{eq:laakso-fiber},
\begin{equation}\label{eq:laakso-column}
 \operatorname{diam}Y_e\le2\ell_N\,,\qquad \mu(Y_e)=2^{-kN}\ell_N\,,\qquad \mu\Bigl(X\setminus\bigcup_e Y_e\Bigr)=0\,.
\end{equation}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1.12cm,y=1cm,font=\small,
  sheet/.style={draw=black!78,line width=.65pt,line cap=round},
  old vertex/.style={circle,draw=black,fill=black,inner sep=0pt,minimum size=4pt},
  new vertex/.style={circle,draw=black,line width=.65pt,fill=white,inner sep=0pt,minimum size=4pt}]
  \begin{scope}[yshift=21mm]
    \node[anchor=east] at (-.90,0) {$G_1$};
    \foreach \sgn/\addr in {1/0,-1/1} {
      \node[anchor=east,font=\scriptsize] at (-.07,{.33*\sgn}) {$\addr$};
      \draw[sheet] (0,{.33*\sgn}) -- (3,0)
        .. controls (4,{.43*\sgn}) and (5,{.43*\sgn}) .. (6,0)
        -- (9,{.33*\sgn});
    }
    \foreach \i in {3,6} \node[old vertex] at (\i,0) {};
  \end{scope}
  \node[anchor=east] at (-.90,0) {$G_2$};
  \foreach \t/\y/\a in {.88/.55/00,.24/.55/01,-.24/-.55/10,-.88/-.55/11} {
    \node[anchor=east,font=\scriptsize] at (-.07,\t) {$\a$};
    \draw[sheet] (0,\t) -- (1,\y);
    \draw[sheet] (8,\y) -- (9,\t);
  }
  \foreach \i in {1,4,7} {
    \foreach \y in {.55,-.55} {
      \foreach \sgn in {-1,1}
        \draw[sheet] (\i,\y) .. controls ({\i+.30},{\y+.28*\sgn})
          and ({\i+.70},{\y+.28*\sgn}) .. ({\i+1},\y);
    }
  }
  \foreach \i in {2,3,5,6} {
    \foreach \y in {.55,-.55} \draw[sheet] (\i,\y) -- ({\i+1},\y);
    \draw[sheet] (\i,-.55) -- ({\i+1},.55);
    \draw[sheet] (\i,.55) -- ({\i+.448},.0572);
    \draw[sheet] ({\i+.552},-.0572) -- ({\i+1},-.55);
  }
  \foreach \y in {.55,-.55} {
    \foreach \i in {3,6} \node[old vertex] at (\i,\y) {};
    \foreach \i in {1,2,4,5,7,8} \node[new vertex] at (\i,\y) {};
  }
  \draw[black!55,-{Stealth[length=4pt]}] (0,-1.17) -- (9.42,-1.17) node[right] {$s$};
  \foreach \i in {0,...,9} \draw[black!55] (\i,-1.12) -- (\i,-1.22);
  \foreach \i/\v in {0/0,3/{1/3},6/{2/3},9/1}
    \node[below,font=\footnotesize] at (\i,-1.22) {$\v$};
\end{tikzpicture}
\caption{The graphs $G_1$ and $G_2$ of the compact model for $k=1$ and $\ell_m=3^{-m}$. The labels on the left are $\omega_1$ for $G_1$ and $\omega_1\omega_2$ for $G_2$. At a filled vertex one may change $\omega_1$, and at an open vertex one may change $\omega_2$. Two edges which cross away from the marked vertices do not meet; one of them is drawn with a gap. Each edge of $G_2$ has length $1/9$.}
\label{fig:laakso-compact}
\end{figure}

\paragraph{Volume and Poincar\'e inequalities.}
Since $a^{Q-1}=2^{-k}$, the comparison~\eqref{eq:laakso-mesh} gives $\mu(Y_e)=2^{-kN}\ell_N\asymp\ell_N^Q$ for every edge $e$ of $G_N$, in both models. Let $x\in X$ and $0<r\le\operatorname{diam}X$, and choose $N$ such that $\ell_N\le r/4<\ell_{N-1}$. If $e$ is an edge of $G_N$ such that $x\in\overline{Y_e}$, then $Y_e\subset B(x,r)$, since $\operatorname{diam}Y_e\le2\ell_N$. On the other hand, by~\eqref{eq:laakso-graph-distance}, the set $\pi_N(B(x,r))$ is contained in a ball of $G_N$ of radius $r<4(j+1)\ell_N$, which meets a bounded number of edges, since the degrees of the vertices are at most $2^{k+1}$. With~\eqref{eq:laakso-column}, these two facts give
\begin{equation}\label{eq:laakso-Ahlfors}
 V(x,r)\asymp r^Q\qquad(x\in X,\ 0<r\le\operatorname{diam}X)\,.
\end{equation}
In particular, $\mu$ is comparable to the Hausdorff measure $\mathcal H^Q$. For the compact model, Laakso's construction of pencils of geodesics gives the $(1,1)$-Poincar\'e inequality with a dilated ball on the right-hand side~\cite[Theorem~2.6 and p.~115]{Laakso00}. By the comparability of the measures, it holds for $\mu$: there are $C$ and $\lambda\ge1$ such that, for every ball $B=B(x,r)$, every bounded continuous function $f$ on $\lambda B$ and every upper gradient $\rho$ of $f$ on $\lambda B$,
\begin{equation}\label{eq:laakso-11}
 \frac1{\mu(B)}\int_B |f-f_B|\,d\mu
 \le \frac{Cr}{\mu(\lambda B)}\int_{\lambda B}\rho\,d\mu\,.
\end{equation}
For fixed $k$, $a$ and $j$, the constants $C$ and $\lambda$ depend only on the comparison constants in~\eqref{eq:laakso-mesh}, by the estimate for the pencils in~\cite[(2.4), proof of Theorem~2.6 and Remarks~3.1 and~5.1.1]{Laakso00}.

The unbounded model is exhausted by rescaled compact models, as in~\cite[p.~115 and Theorem~2.7]{Laakso00}. For an integer $M\le0$, let
\begin{equation*}
 X^{(M)}=\{[s,\omega]\in X:0\le s\le\ell_M,\ \omega_i=0\text{ for all }i\le M\}\,.
\end{equation*}
Figure~\ref{fig:laakso-unbounded} shows $X^{(0)}\subset X^{(-1)}\subset X^{(-2)}$. For $x,y\in X^{(M)}$, the minimum in~\eqref{eq:laakso-distance} is attained by an interval contained in $[0,\ell_M]$. Indeed, the map $\tau(s)=\operatorname{dist}(s,2\ell_M\mathbb Z)$ is $1$-Lipschitz, it is the identity on $[0,\ell_M]$, and $\tau(W_i)\subset W_i$ for $i>M$, since the translation by $2\ell_M$ and the reflection $s\mapsto-s$ preserve the two lattices $\ell_i\mathbb Z$ and $\ell_{i-1}\mathbb Z$. Hence $\tau$ maps every interval of $\mathcal I(x,y)$ onto an interval of $\mathcal I(x,y)$ which is contained in $[0,\ell_M]$ and which is not longer. Consequently, the map
\begin{equation*}
 [s,\omega]\longmapsto\bigl[s/\ell_M,(\omega_{M+n})_{n\ge1}\bigr]
\end{equation*}
identifies $X^{(M)}$ with the compact model of mesh $(\ell_{M+n}/\ell_M)_{n\ge0}$. It divides the distance by $\ell_M$, and it maps the restriction of $\mu$ to $X^{(M)}$ to $2^{-kM}\ell_M$ times the measure of this compact model. The comparison $\ell_{M+n}/\ell_M\asymp a^n$ holds with constants which do not depend on $M$, and $2^{-kM}\ell_M^{1-Q}\asymp1$. Hence~\eqref{eq:laakso-Ahlfors} and~\eqref{eq:laakso-11} hold in each $X^{(M)}$, with constants which do not depend on $M$.

Let now $x=[s,\omega]\in X$ and $r>0$, and choose $M\le0$ such that $\omega_i=0$ for all $i\le M$ and $s+\lambda r<\ell_M$. Let $z\in X$ with $d(x,z)\le\lambda r$. By~\eqref{eq:laakso-height}, a minimizing interval of $\mathcal I(x,z)$ is contained in $[0,\ell_M)$, whereas $W_i\subset[\ell_M,\infty)$ for $i\le M$. Hence $z\in X^{(M)}$, that is, $\overline B(x,\lambda r)\subset X^{(M)}$. Since $X^{(M)}$ is compact, the space $(X,d)$ is proper, and~\eqref{eq:laakso-11} holds on $B(x,r)$. In particular, the dilation $\lambda$ and the constant $C$ are the same at all radii.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1.14cm,y=1cm,font=\small,
  level zero/.style={line width=.8pt},
  level one/.style={line width=.8pt,dash pattern=on 4pt off 2pt},
  level two/.style={line width=.8pt,densely dotted}]
  \fill[black!4] (0,-.17) rectangle (9,1.91);
  \fill[black!11] (0,.90) rectangle (3,1.91);
  \fill[black!21] (0,1.44) rectangle (1,1.91);
  \draw[black!65,level two] (0,-.17) rectangle (9,1.91);
  \draw[black!75,level one] (0,.90) rectangle (3,1.91);
  \draw[black,level zero] (0,1.44) rectangle (1,1.91);
  \node[anchor=east,font=\footnotesize] at (-.04,2.22) {$\omega_{-1}\omega_0$};
  \foreach \y/\a in {1.67/00,1.16/01,.61/10,.10/11} {
    \draw[black!65,line width=.55pt] (0,\y) -- (9,\y);
    \node[anchor=east,font=\footnotesize] at (-.08,\y) {$\a$};
  }
  \foreach \i in {1,2,4,5,7,8} {
    \foreach \y in {1.67,1.16} \fill[black] (\i,\y) circle[radius=1.75pt];
    \foreach \y in {.61,.10} \draw[line width=.6pt,fill=white] (\i,\y) circle[radius=1.65pt];
  }
  \foreach \i in {3,6} {
    \foreach \y in {1.67,.61} \fill (\i,\y) ++(-1.65pt,-1.65pt) rectangle ++(3.3pt,3.3pt);
    \foreach \y in {1.16,.10} \draw[line width=.6pt,fill=white]
       (\i,\y) ++(-1.5pt,-1.5pt) rectangle ++(3pt,3pt);
  }
  \draw[black!55,-{Stealth[length=4pt]}] (0,-.43) -- (9.42,-.43) node[right] {$s$};
  \foreach \i in {0,...,9} {
    \draw[black!55] (\i,-.39) -- (\i,-.48);
    \node[below,font=\footnotesize] at (\i,-.48) {$\i$};
  }
  \foreach \x/\sty/\lab in {.7/{level zero}/0,3.85/{level one}/{-1},7/{level two}/{-2}} {
    \draw[\sty] (\x,-1.29) -- ({\x+.55},-1.29);
    \node[right] at ({\x+.55},-1.29) {$X^{(\lab)}$};
  }
\end{tikzpicture}
\caption{The sets $X^{(0)}\subset X^{(-1)}\subset X^{(-2)}$ of the unbounded model for $k=1$ and $\ell_m=3^{-m}$. The rows are indexed by $(\omega_{-1},\omega_0)$, with $\omega_i=0$ for $i\le-2$; the coordinates $\omega_i$, $i\ge1$, are not shown. At a given height, two rows which carry the same symbol are identified, for each common choice of the coordinates $\omega_i$, $i\ge1$: at the heights $1,2,4,5,7,8$ of $W_0$ (circles) one may change $\omega_0$, and at the heights $3,6$ of $W_{-1}$ (squares) one may change $\omega_{-1}$. The three outlined regions are the subsets of $I\times\Omega$ whose images are $X^{(0)}$, $X^{(-1)}$ and $X^{(-2)}$.}
\label{fig:laakso-unbounded}
\end{figure}

\paragraph{The canonical Dirichlet form.}
For $N\in\mathbb L_0$, let $\mathcal C_N$ be the space of the functions $g\circ\pi_N$, where $g$ is a continuous function with compact support on $G_N$ whose restriction to each edge is piecewise affine with finitely many pieces. Since the projection $G_{N+1}\to G_N$ is affine on each edge, $\mathcal C_N\subset\mathcal C_{N+1}$. Let $\mathcal C=\bigcup_N\mathcal C_N$, let $\partial_s$ denote the derivative with respect to the height, and set
\begin{equation*}
 \mathcal E(f,f)=\int_X|\partial_s f|^2\,d\mu\,,\qquad f\in\mathcal C\,.
\end{equation*}

\begin{lemma}\label{lem:laakso-setting}
In both models $(\mathcal E,\mathcal C)$ is closable. Its closure $(\mathcal E,\mathcal F)$ is a regular, strongly local Dirichlet form with $\Gamma(f)=|\partial_sf|^2$ and intrinsic distance $d$. It satisfies Assumption~\ref{ass:analytic}, volume doubling~\eqref{eq:iii-doubling} and the $(2,2)$-Poincar\'e inequality~\eqref{eq:P-R0} with $R_0=\infty$.
\end{lemma}

\begin{proof}
\emph{Step 1: the form.} The weak derivative $\partial_s$ is a closed operator on $L^2(I\times\Omega,ds\otimes\nu)$. Its restriction to $\mathcal C$ is therefore closable, and
\begin{equation}\label{eq:laakso-form}
 \mathcal E(f,g)=\int_X\partial_sf\,\partial_sg\,d\mu\,,\qquad f,g\in\mathcal F\,.
\end{equation}
In particular, for $f\in\mathcal F$ and $\nu$-almost every $\omega$, the function $s\mapsto f([s,\omega])$ has a locally absolutely continuous version. The space $\mathcal C$ is stable under the truncation $f\mapsto0\vee(f\wedge1)$, which does not increase the energy. Hence the closure is a Dirichlet form~\cite[Theorem~3.1.1]{FOT}. The functions
\begin{equation}\label{eq:laakso-cone}
 \bigl(R-d_N(z,\pi_N(\cdot))\bigr)_+\,,\qquad N\in\mathbb L_0\,,\quad z\in G_N\,,\quad R>0\,,
\end{equation}
belong to $\mathcal C$. Indeed, $(R-d_N(z,\cdot))_+$ is piecewise affine on the edges of $G_N$, and it has compact support, because $(X,d)$ is proper and the preimage under $\pi_N$ of a bounded set is bounded, by~\eqref{eq:laakso-graph-distance}. Again by~\eqref{eq:laakso-graph-distance}, the functions~\eqref{eq:laakso-cone} separate the points of $X$, and for every $x\in X$ one of them does not vanish at $x$. Since $\mathcal C$ is a vector lattice, it is dense in $C_0(X)$ for the uniform norm, by the Stone--Weierstrass theorem for lattices, and the form is regular. It is strongly local by~\eqref{eq:laakso-form}. For bounded $f\in\mathcal F$ and $\phi\in\mathcal F\cap C_c(X)$, the formula~\eqref{eq:laakso-form} and the product rule for $\partial_s$ give
\begin{equation*}
 \mathcal E(f,f\phi)-\tfrac12\,\mathcal E(f^2,\phi)=\int_X\phi\,|\partial_sf|^2\,d\mu\,,
\end{equation*}
so that $\Gamma(f)=|\partial_sf|^2$; the case of an unbounded $f$ follows by truncation.

\emph{Step 2: the intrinsic distance.} Denote by $d_{\mathcal E}$ the intrinsic distance~\eqref{eq:intrinsic-distance} of $(\mathcal E,\mathcal F)$, and let $x,y\in X$. The functions~\eqref{eq:laakso-cone} satisfy $|\partial_sf|\le1$. With $z=\pi_N(y)$ and $R>d_N(\pi_N(x),\pi_N(y))$, they give, by~\eqref{eq:laakso-graph-distance},
\begin{equation*}
 d_{\mathcal E}(x,y)\ge d_N(\pi_N(x),\pi_N(y))\ge d(x,y)-2\ell_N\,,
\end{equation*}
and $d_{\mathcal E}\ge d$ follows by letting $N\to\infty$. Conversely, let $f\in C(X)\cap\mathcal F_{\rm loc}$ with $\Gamma(f)\le1$. By Step~1, applied on a countable exhaustion of $X$ by relatively compact open sets, for $\nu$-almost every $\omega$,
\begin{equation}\label{eq:laakso-sheet}
 |f([s,\omega])-f([s',\omega])|\le |s-s'|\,,\qquad s,s'\in I\,.
\end{equation}
For every $\omega\in\Omega$ and $N\in\mathbb L_0$, the set $\{\omega':\omega'_i=\omega_i\text{ for all }i\le N\}$ has positive measure, by~\eqref{eq:laakso-cylinder}, and $d([s,\omega],[s,\omega'])\le2\ell_N$ for $\omega'$ in this set and $s\in I$, by~\eqref{eq:laakso-fiber}. Since $f$ is continuous, \eqref{eq:laakso-sheet} holds for every $\omega\in\Omega$. Let now $x=[s,\omega]$ and $y=[s',\omega']$, let $[\alpha,\beta]$ be a minimizing interval in~\eqref{eq:laakso-distance}, and let $N\in\mathbb L_0$. The walk from $s$ to $s'$ in $[\alpha,\beta]$ of length $d(x,y)$ lifts to a path which starts at $x$, changes the finitely many coordinates $\omega_i\ne\omega'_i$, $i\le N$, at heights of $W_i$, and stays in one sheet between two such changes. It ends at a point $y_N=[s',\omega'']$ with $\omega''_i=\omega'_i$ for all $i\le N$. By~\eqref{eq:laakso-sheet} and~\eqref{eq:laakso-fiber},
\begin{equation*}
 |f(x)-f(y_N)|\le d(x,y)\,,\qquad d(y_N,y)\le2\ell_N\,.
\end{equation*}
Letting $N\to\infty$ gives $|f(x)-f(y)|\le d(x,y)$, that is, $d_{\mathcal E}\le d$.

\emph{Step 3: volume doubling and the $(2,2)$-Poincar\'e inequality.} Volume doubling follows from~\eqref{eq:laakso-Ahlfors}. Let $f=g\circ\pi_N\in\mathcal C_N$, and let $\rho$ be the function on $G_N$ which is equal to the absolute value of the slope of $g$ inside each affine piece, and to the largest absolute value of the adjacent slopes at the vertices and at the breakpoints. Then $\rho$ is an upper gradient of $g$. Since $\pi_N$ is $1$-Lipschitz, by~\eqref{eq:laakso-graph-distance}, the function $\rho\circ\pi_N$ is an upper gradient of $f$, and it is equal to $|\partial_sf|$ almost everywhere. By~\eqref{eq:laakso-11} and the Cauchy--Schwarz inequality, for every ball $B=B(x,r)$,
\begin{equation*}
 \frac1{\mu(B)}\int_B|f-f_B|\,d\mu\le Cr\Bigl(\frac1{\mu(\lambda B)}\int_{\lambda B}|\partial_sf|^2\,d\mu\Bigr)^{1/2}\,.
\end{equation*}
Since $\mu$ is doubling, the Sobolev--Poincar\'e inequality~\cite[Theorem~5.1]{HK} improves the left-hand side to an $L^2$ average, with the ball $5\lambda B$ on the right-hand side:
\begin{equation}\label{eq:laakso-22}
 \int_B|f-f_B|^2\,d\mu\le Cr^2\int_{5\lambda B}|\partial_sf|^2\,d\mu\,.
\end{equation}
By density, \eqref{eq:laakso-22} holds for every $f\in\mathcal F$. Let now $B$ be a ball, and let $f$ belong to the local form domain of a neighborhood of $\overline B$. Then $f$ agrees on a neighborhood of $\overline B$ with an element of $\mathcal F$ (Section~\ref{sec:form}), so that~\eqref{eq:laakso-22} holds for $f$ on every ball $U$ with $\overline{5\lambda U}\subset B$. By~\eqref{eq:laakso-Ahlfors}, Lemma~\ref{lem:remove-dilation} applies with $p=2$, with $|\partial_sf|$ in the role of $g$ and with $5\lambda$ in place of $\lambda$, and it gives~\eqref{eq:P-R0} with $R_0=\infty$.

\emph{Step 4: the standing assumption.} By Steps~1 and~2, $\mu$ is energy dominant and the intrinsic distance is $d$. The space $(X,d)$ is proper, hence complete. Thus parts~\textup{(a)} and~\textup{(b)} of Assumption~\ref{ass:analytic} hold, and part~\textup{(c)} follows from Step~3 and Lemma~\ref{lem:kernel-from-VD-PI}.
\end{proof}

No boundary condition is imposed on $\mathcal F$ at the endpoints of $I$, which corresponds to the Neumann condition for the generator. For the compact form and its inverse-limit construction see~\cite[Theorems~5.1 and~8.1 and Lemmas~6.1--6.2]{Steinhurst09}. Elliptic Harnack and two-sided heat-kernel bounds for this form were proved in~\cite[Theorems~3.3 and~4.2]{Steinhurst13}.

\paragraph{Symmetries and cells.}
For $m\in\mathbb L$ and a permutation $\sigma$ of $D$, let
\begin{equation*}
 S_{m,\sigma}([s,\omega])=[s,\omega']\,,\qquad\text{where }\omega'_m=\sigma(\omega_m)\text{ and }\omega'_i=\omega_i\text{ for }i\ne m\,.
\end{equation*}
By~\eqref{eq:laakso-distance}, $S_{m,\sigma}$ is an isometry of $X$ (see~\cite[Remark~5.1.2]{Laakso00}). It preserves the measure $\mu$, and
\begin{equation}\label{eq:laakso-fixed}
 S_{m,\sigma}(x)=x\qquad\text{if }h(x)\in W_m\,.
\end{equation}
Moreover, $f\circ S_{m,\sigma}\in\mathcal C$ and $\partial_s(f\circ S_{m,\sigma})=(\partial_sf)\circ S_{m,\sigma}$ for $f\in\mathcal C$. By closure,
\begin{equation}\label{eq:laakso-invariance}
 f\circ S_{m,\sigma}\in\mathcal F\,,\qquad
 \Gamma(f\circ S_{m,\sigma})=\Gamma(f)\circ S_{m,\sigma}\qquad(f\in\mathcal F)\,.
\end{equation}
For local symmetries of the compact form see~\cite[Section~2 and Lemma~6.1]{Steinhurst13}. A decomposition under sheet interchanges is also used in the computation of the spectrum in~\cite[Section~6]{RomeoSteinhurst09}.

Let $m\in\mathbb L$, and let $J$ be the closure of a connected component of $I\setminus W_m$. A \emph{cell of level $m$} over $J$ is a set of the form
\begin{equation*}
 K=\{[s,\omega]:s\in J,\ \omega_i=\theta_i\text{ for every }i\in\mathbb L\text{ such that }W_i\cap J=\varnothing\}\,,\qquad\theta\in\Omega\,,
\end{equation*}
and we write $\partial_mK=K\cap h^{-1}(W_m)$ (Figure~\ref{fig:laakso}). The interval $J$ is the union of one or two consecutive intervals of level $m$. Hence $W_i\cap J^\circ\ne\varnothing$ for every $i>m$, by~\eqref{eq:laakso-W}, and $W_i\cap J\ne\varnothing$ for finitely many $i\le m$ only, since the sets $W_i$, $i\le m$, are pairwise disjoint subsets of $\ell_m\mathbb Z$ and $J\cap\ell_m\mathbb Z$ is finite. Thus the sequences $(\omega_i)_{i\le m}$ which occur in $K$ form a finite set $F$, and $K$ is the image of the product of $J$, of $F$ and of the compact set of the sequences $(\omega_i)_{i>m}$. Therefore $K$ is compact, and it is open in $h^{-1}(J)$, because the set of the sequences $(\omega_i)_{i\le m}$ is discrete. Since $J\setminus W_m$ is open in $I$, also when $J$ contains an endpoint of $I$, the set $K\setminus\partial_mK=K\cap h^{-1}(J\setminus W_m)$ is open in $X$. Every point of $X$ belongs to a cell of level $m$. If $x,y\in K$, then $J\in\mathcal I(x,y)$. Hence~\eqref{eq:laakso-distance} and~\eqref{eq:laakso-fixed} give
\begin{equation}\label{eq:laakso-cell}
 \operatorname{diam}K\le2|J|\le4\ell_m\,,\qquad S_{m,\sigma}(K)=K\,,\qquad
 S_{m,\sigma}|_{\partial_m K}=\mathrm{id}\,.
\end{equation}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[scale=0.95,
  axl/.style={below,text height=1.6ex,text depth=0.4ex}]
 \draw[->] (-0.9,-1.7) -- (7.1,-1.7) node[right] {$s$};
 \draw[very thick] (0,-1.7) -- (6,-1.7);
 \draw (0,-1.6) -- (0,-1.8) node[axl] {$\alpha$};
 \draw (6,-1.6) -- (6,-1.8) node[axl] {$\beta$};
 \node[axl] at (3,-1.8) {$J$};
 \draw[dotted] (0,0) -- (0,-1.6);
 \draw[dotted] (6,0) -- (6,-1.6);
 \draw[thick] (0,0) .. controls (2,1.15) and (4,1.15) .. (6,0);
 \draw[thick] (0,0) .. controls (2,-1.15) and (4,-1.15) .. (6,0);
 \node[above] at (1.5,0.72) {$\omega_m=0$};
 \node[below] at (1.5,-0.72) {$\omega_m=1$};
 \draw[dashed] (-0.9,0.38) -- (0,0) -- (-0.9,-0.38);
 \draw[dashed] (6.9,0.38) -- (6,0) -- (6.9,-0.38);
 \fill (0,0) circle (2pt);
 \fill (6,0) circle (2pt);
 \draw[<->] (3.6,0.6) -- (3.6,-0.6);
 \node[right] at (3.6,0) {$S_{m,\sigma}$};
 \draw[decorate,decoration={brace,amplitude=5pt}] (0,1.35) -- (6,1.35)
   node[midway,above=5pt] {$\pi_m(K)$};
\end{tikzpicture}
\caption{The projection $\pi_m(K)$ of a cell $K$ of level $m$ over $J=[\alpha,\beta]$, for $k=1$ and $\beta-\alpha=\ell_m$. For the transposition $\sigma$ of $D=\{0,1\}$, the map $S_{m,\sigma}$ exchanges the two branches. It fixes $\partial_mK=K\cap h^{-1}(\{\alpha,\beta\})$, which projects to the two marked vertices.}\label{fig:laakso}
\end{figure}

\paragraph{Harmonic functions on cells.}
\begin{lemma}\label{lem:laakso-symmetry}
Let $K$ be a cell of level $m$ and let $u$ be continuous and weakly harmonic on an open set containing $K$. Then $u\circ S_{m,\sigma}=u$ on $K$ for every permutation $\sigma$ of $D$.
\end{lemma}

\begin{proof}
Put $S=S_{m,\sigma}$ and $V=K\setminus\partial_mK$, which is open in $X$. By~\eqref{eq:laakso-cell}, $S(V)=V$. Hence, for every $\phi\in\mathcal F$ with compact support in $V$, the invariance~\eqref{eq:laakso-invariance} of the form gives $\mathcal E(u\circ S,\phi)=\mathcal E(u,\phi\circ S^{-1})=0$. Thus $v=u-u\circ S$ is continuous on $K$ and weakly harmonic on $V$, and $v=0$ on $\partial_mK$ by~\eqref{eq:laakso-cell}.

Let $\varepsilon>0$. The set $K\cap\{v\ge\varepsilon\}$ is a compact subset of $V$. Let $w$ be the function which is equal to $(v-\varepsilon)_+$ on $V$ and to $0$ on $X\setminus V$. It is continuous, and it belongs to $\mathcal F$: by locality, it suffices to multiply $(v-\varepsilon)_+$ by a Lipschitz function with compact support in $V$ which equals $1$ on $K\cap\{v\ge\varepsilon\}$. No condition is needed at an endpoint of $I$ contained in $J$, where $w$ may be different from zero, since $\mathcal F$ carries no boundary condition there. As $\partial_sw=\mathbf 1_{\{v>\varepsilon\}}\,\partial_sv$ almost everywhere on $V$, testing the equation of $v$ against $w$ gives
\begin{equation*}
 \int_X|\partial_sw|^2\,d\mu=\mathcal E(v,w)=0\,.
\end{equation*}
By the $(2,2)$-Poincar\'e inequality of Lemma~\ref{lem:laakso-setting}, $w$ is constant on every ball, hence on $X$. Since $J\ne I$, the function $w$ vanishes on the nonempty open set $h^{-1}(I\setminus J)$. Therefore $w=0$, that is, $v\le\varepsilon$ on $K$. The same argument applies to $-v$, and letting $\varepsilon\downarrow0$ gives $v=0$ on $K$.
\end{proof}

\begin{lemma}\label{lem:laakso-affine}
Let $e$ be an open edge of $G_N$, $N\in\mathbb L_0$. Suppose that $u$ is continuous and weakly harmonic on an open set containing the closed $2\ell_N$-neighborhood of $Y_e$. Then there are $b_0,b_1\in\mathbb R$ such that
\begin{equation*}
 u=b_0+b_1h\quad\text{on }Y_e\,,\qquad
 \Gamma(u)=b_1^2\quad\text{almost everywhere on }Y_e\,.
\end{equation*}
\end{lemma}

\begin{proof}
Let $x=[s,\omega]\in Y_e$ and $m>N$, and let $K$ be a cell of level $m$ which contains $x$. By~\eqref{eq:laakso-cell}, $\operatorname{diam}K\le4\ell_m\le2\ell_N$, so that $u$ is weakly harmonic on an open set containing $K$. Lemma~\ref{lem:laakso-symmetry} gives $u(S_{m,\sigma}(x))=u(x)$ for every permutation $\sigma$ of $D$, and $S_{m,\sigma}(x)\in Y_e$. Hence $u(x)$ does not change when finitely many of the coordinates $\omega_m$, $m>N$, are modified. By~\eqref{eq:laakso-fiber}, the points obtained in this way are dense in $Y_e\cap h^{-1}(s)$. Since $u$ is continuous, $u=U\circ h$ on $Y_e$ for a continuous function $U$ on $J_e^\circ$.

By~\eqref{eq:laakso-form}, $U\in W^{1,2}_{\rm loc}(J_e^\circ)$ and $\partial_su=U'\circ h$ almost everywhere on $Y_e$. Let $\varphi\in C_c^\infty(J_e^\circ)$. The function $\varphi\circ h$ is Lipschitz on $Y_e$, by~\eqref{eq:laakso-height}, and it has compact support in $Y_e$. Extended by zero, it therefore belongs to $\mathcal F$, by Lemma~\ref{lem:Lipschitz-calculus}\textup{(a)}. Testing the equation of $u$ against this function and using the formula for $\mu(Y_e)$ in~\eqref{eq:laakso-column}, we get
\begin{equation*}
 0=\int_{Y_e}U'(h)\,\varphi'(h)\,d\mu=2^{-kN}\int_{J_e^\circ}U'(s)\,\varphi'(s)\,ds\,.
\end{equation*}
Thus $U$ is affine on $J_e^\circ$, say $U(s)=b_0+b_1s$, and $\Gamma(u)=|U'\circ h|^2=b_1^2$ almost everywhere on $Y_e$.
\end{proof}

\begin{theorem}\label{thm:laakso}
Let $Q>1$, and let $X$ be the compact or the unbounded Ahlfors $Q$-regular Laakso space constructed above, with the Dirichlet form $(\mathcal E,\mathcal F)$ of Lemma~\ref{lem:laakso-setting}. There exist $A>0$ and $\delta\ge1$ such that, for every $t>0$ and $x\in X$, the heat kernel satisfies
\begin{equation*}
 \bigl|\partial_s\log p_t(x,[s,\omega])\bigr|^2
 \le \delta\,\partial_t\log p_t(x,[s,\omega])+\frac At
 \qquad\text{for $\mu$-almost every $[s,\omega]$.}
\end{equation*}
The quasi Bakry--\'Emery estimate~\eqref{eq:subcommutation-R0} holds with $R_0=\infty$, that is, at all times. In the compact model its coefficient can be taken to be $C e^{-\lambda_1t}$, where $\lambda_1$ is the first positive eigenvalue of $-L$.
\end{theorem}

\begin{proof}
By Lemma~\ref{lem:laakso-setting} and the implication \textup{(ii)}$\Rightarrow$\textup{(i)} of Theorem~\ref{thm:elliptic-LY} with $R_0=\infty$, it suffices to prove the Cheng--Yau estimate~\eqref{eq:elliptic-CY} on every ball. Let $B=B(o,r)$, and let $u$ be a positive weakly harmonic function on $2B$; we use its continuous version (Lemma~\ref{lem:local-PHI}\textup{(a)}). In the compact model, if $r>1$, then $2B=X$ and $u\in\mathcal F$, so that $\mathcal E(u,u)=0$ and $\Gamma(u)=0$ almost everywhere. In all the other cases there is $N\in\mathbb L_0$ such that
\begin{equation*}
 \ell_N\le\frac r{16}<\ell_{N-1}\,,\qquad\text{hence}\qquad\ell_N>\frac r{16(j+1)}\,.
\end{equation*}
Indeed, $r/16<\ell_0$ in the compact model with $r\le1$, and $\ell_N\to\infty$ as $N\to-\infty$ in the unbounded model.

Let $e$ be an open edge of $G_N$ such that $Y_e\cap B\ne\varnothing$, and let $w\in Y_e\cap B$. Since $\operatorname{diam}Y_e\le2\ell_N$, by~\eqref{eq:laakso-column}, the closed $2\ell_N$-neighborhood of $Y_e$ is contained in $\overline B(w,4\ell_N)$, and
\begin{equation}\label{eq:laakso-inclusions}
 Y_e\subset B(w,4\ell_N)\,,\qquad \overline B(w,8\ell_N)\subset B(o,3r/2)\subset2B\,.
\end{equation}
Lemma~\ref{lem:laakso-affine} gives $u=b_0+b_1h$ on $Y_e$. This affine function of the height is positive on the interval $J_e^\circ$ of length $\ell_N$, so that $|b_1|\le(\sup_{Y_e}u)/\ell_N$. By~\eqref{eq:laakso-inclusions}, Lemma~\ref{lem:local-PHI}\textup{(c)} applies on $B(w,4\ell_N)$ and gives $\sup_{Y_e}u\le C\inf_{Y_e}u$. Hence
\begin{equation*}
 \sqrt{\Gamma(\log u)}=\frac{|b_1|}{u}\le\frac C{\ell_N}\le\frac{16(j+1)C}{r}
 \qquad\text{almost everywhere on }Y_e\,.
\end{equation*}
By~\eqref{eq:laakso-column}, the sets $Y_e$ which meet $B$ cover $B$ up to a $\mu$-null set. This proves~\eqref{eq:elliptic-CY} with $R_0=\infty$, and Theorem~\ref{thm:elliptic-LY} gives $\mathrm{LY}(A,0,\delta)$, which is the asserted inequality because $\Gamma(f)=|\partial_sf|^2$. Theorem~\ref{thm:main-semigroup-gradient} with $\Lambda=0$ then gives~\eqref{eq:subcommutation-R0} with $R_0=\infty$, and Proposition~\ref{prop:compact-abstract}\textup{(b)} gives the coefficient $Ce^{-\lambda_1t}$ in the compact model.
\end{proof}

\subsection{The energy form on a local tree}\label{sec:graph-tree}

A \emph{real tree} is a geodesic space in which any two points are joined by a unique simple arc. A geodesic space is a \emph{local tree} if every point has a neighborhood which is isometric to an open subset of a real tree. Throughout Sections~\ref{sec:graph-tree} and~\ref{sec:tree-linear}, $X$ is a proper geodesic local tree with more than one point, and $\mu=\mathcal H^1$ is the one-dimensional Hausdorff measure, which we assume to be locally finite. The \emph{skeleton} of $X$ is the union of its open geodesic segments, and $\ell$ denotes the arclength measure on it, that is, the restriction of $\mathcal H^1$ to the skeleton. For a Lipschitz function $f$ with compact support we consider the energy
\begin{equation}\label{eq:tree-energy}
 \mathcal E(f,f)=\int |\partial f|^2\,d\ell\,.
\end{equation}
Here $|\partial f|$ is the absolute value of the arclength derivative, defined in tree charts as in~\cite[Section~2]{BCY25}. On a metric graph, the form domain imposes continuity at the vertices. The associated generator has the Kirchhoff condition, which reduces to the Neumann condition at vertices of degree one. On real trees, the corresponding construction of Athreya, Eckhoff and Winter~\cite[Propositions~2.4 and~4.1]{AEW13} uses one half of the energy in~\eqref{eq:tree-energy}. For local trees with a uniform chart radius and uniform volume control, see~\cite[Lemma~4.1]{BCY25}.

\begin{lemma}\label{lem:tree-form}
\begin{enumerate}
\item[\textup{(a)}] The form~\eqref{eq:tree-energy} is closable in $L^2(X,\mu)$, and its closure $(\mathcal E,\mathcal F)$ is a regular, strongly local Dirichlet form.
\item[\textup{(b)}] Every $f\in\mathcal F$ has a continuous version, which is absolutely continuous along each compact geodesic segment, and $|f(x)-f(y)|^2\le d(x,y)\,\mathcal E(f,f)$ for all $x,y\in X$.
\item[\textup{(c)}] The measure $\mu$ is energy dominant, with $\Gamma(f)=|\partial f|^2$ on the skeleton and $\Gamma(f)=0$ outside it, and the intrinsic distance of $(\mathcal E,\mathcal F)$ is $d$.
\end{enumerate}
\end{lemma}

\begin{proof}
\textup{(a)} The skeleton is covered, up to an $\ell$-null set, by countably many compact geodesic arcs contained in tree charts. Let $(f_n)$ be a sequence which is Cauchy for the energy and tends to zero in $L^2(X,\mu)$. Then $f_n\to0$ in $L^2$ on each of these arcs, and the closability of the one-dimensional energy shows that the limit of the derivatives vanishes on each arc. Hence $\mathcal E(f_n,f_n)\to0$. The closure is regular, because Lipschitz functions with compact support are dense in $C_c(X)$, and it is strongly local, because the arclength derivative is a local operator.

\textup{(b)} For a Lipschitz function with compact support, integrating the derivative along a geodesic from $x$ to $y$ and using the Cauchy--Schwarz inequality gives $|f(x)-f(y)|^2\le d(x,y)\,\mathcal E(f,f)$. Hence a sequence of such functions which converges in $\mathcal F$ converges locally uniformly, and on each compact geodesic segment its derivatives converge in $L^2$.

\textup{(c)} The first assertion follows from~\eqref{eq:tree-energy}. If $f$ is continuous with $\Gamma(f)\le1$ almost everywhere, then $|\partial f|\le1$ almost everywhere on every arc, because $\ell$ is the restriction of $\mathcal H^1$ to the skeleton. Hence $f$ is $1$-Lipschitz. Conversely, every function $d(x,\cdot)$ is locally admissible in the definition of the intrinsic distance.
\end{proof}

\subsection{Linear volume growth and the Li--Yau inequality}\label{sec:tree-linear}

\begin{theorem}\label{thm:tree-linear}
Let $X$ be a proper geodesic local tree with more than one point, equipped with the measure $\mu=\mathcal H^1$, assumed locally finite, and with the Dirichlet form $(\mathcal E,\mathcal F)$ of Lemma~\ref{lem:tree-form}. Let $0<R_0\le\infty$.
\begin{enumerate}
\item[\textup{(a)}] Suppose that there is $K$ such that
\begin{equation}\label{eq:tree-linear}
 V(x,r)\le Kr\,,\qquad x\in X,\quad 0<r\le 2R_0\,.
\end{equation}
Then Assumption~\ref{ass:analytic} holds, and the heat kernel satisfies~\eqref{eq:LY-R0}, with constants $A$ and $\delta$ which depend only on $K$.
\item[\textup{(b)}] If $X$ is a real tree, the converse holds: if Assumption~\ref{ass:analytic} and~\eqref{eq:LY-R0} hold, then~\eqref{eq:tree-linear} holds with a constant $K$ which depends only on $A$ and $\delta$.
\end{enumerate}
In particular, on a proper real tree with locally finite measure $\mathcal H^1$, the scale-invariant Li--Yau inequality is equivalent to Ahlfors regularity of dimension one, that is, to $V(x,r)\asymp r$ uniformly in $x\in X$ and $0<r\le\operatorname{diam}X$.
\end{theorem}

The proof of~\textup{(a)} verifies condition~\textup{(ii)} of Theorem~\ref{thm:elliptic-LY}. The Cheng--Yau estimate follows from the next lemma. For an interior Lipschitz estimate on local trees based on integration along arcs, see also~\cite[Lemma~4.9]{BCY25}. The spatial heat-kernel gradient estimates in~\cite[Theorems~4.10 and~5.2]{BCY25} are a related result. In the case of an unbounded real tree with uniform linear volume growth, their global bound with $\Phi(r)=r$ gives condition~\textup{(iv)} of Theorem~\ref{thm:elliptic-LY} and hence another proof of sufficiency in that case. For comparison with part~\textup{(b)}, Kumagai~\cite[Proposition~5.1]{Kumagai04} relates uniform volume growth to two-sided heat-kernel estimates on tree resistance forms. The condition in~\textup{(b)} is the differential Li--Yau inequality.

\begin{lemma}\label{lem:tree-CY}
Assume~\eqref{eq:tree-linear}. Let $z\in X$ and $0<s\le R_0/2$, and let $u$ be a bounded weakly harmonic function on $B(z,4s)$. Then the continuous version of $u$ satisfies
\begin{equation}\label{eq:tree-Lipschitz}
 |u(x_1)-u(x_2)|\le\frac{C\,K}{s}\,\|u\|_{L^\infty(B(z,4s))}\,d(x_1,x_2)\,,\qquad x_1,x_2\in B(z,s/2)\,,
\end{equation}
where $C$ is a numerical constant.
\end{lemma}

\begin{proof}
Write $\|u\|_\infty=\|u\|_{L^\infty(B(z,4s))}$.

\emph{Step 1: an energy estimate.} Let $\chi_2$ be a Lipschitz function with values in $[0,1]$ which equals $1$ on $B(z,2s)$, is supported in $B(z,4s)$, and satisfies $|\partial\chi_2|\le1/s$. Testing the equation $\mathcal E(u,\phi)=0$ with $\phi=u\,\chi_2^2$ and using the Cauchy--Schwarz inequality gives $\int\chi_2^2\,|\partial u|^2\,d\ell\le4\int u^2\,|\partial\chi_2|^2\,d\ell$. By~\eqref{eq:tree-linear},
\begin{equation}\label{eq:tree-Caccioppoli}
 \int_{B(z,2s)} |\partial u|^2\,d\ell
 \le\frac{4}{s^{2}}\,V(z,4s)\,\|u\|_\infty^2\le\frac{16\,K}{s}\,\|u\|_\infty^2\,.
\end{equation}

\emph{Step 2: testing between two values.} Let $x_1,x_2\in B(z,s/2)$ with $a=u(x_1)<b=u(x_2)$, and let $T(v)=\min\{(v-a)_+,b-a\}$. Let $\chi_1$ be a Lipschitz function with values in $[0,1]$ which equals $1$ on $B(z,s)$, is supported in $B(z,2s)$, and satisfies $|\partial\chi_1|\le1/s$. Testing the equation with $\phi=\chi_1\,T(u)$, and using the product rule, the chain rule, the Cauchy--Schwarz inequality, \eqref{eq:tree-Caccioppoli} and $V(z,2s)\le2Ks$, we get
\begin{equation}\label{eq:tree-level}
 \int_{B(z,s)\cap\{a<u<b\}}|\partial u|^2\,d\ell
 \le (b-a)\int |\partial u|\,|\partial\chi_1|\,d\ell
 \le\frac{6\,K}{s}\,(b-a)\,\|u\|_\infty\,.
\end{equation}

\emph{Step 3: integration along an arc.} Let $\gamma$ be a geodesic from $x_1$ to $x_2$. Each of its points is at distance at most $d(x_1,x_2)/2<s/2$ from one of its endpoints, so that $\gamma\subset B(z,s)$. Along $\gamma$ the function $T(u)$ is absolutely continuous, it increases by $b-a$, and its derivative satisfies $|\partial T(u)|^2=\mathbf 1_{\{a<u<b\}}\,|\partial u|^2$ almost everywhere. By the Cauchy--Schwarz inequality along $\gamma$ and by~\eqref{eq:tree-level},
\begin{equation*}
(b-a)^2\le d(x_1,x_2)\int_{\gamma\cap\{a<u<b\}}|\partial u|^2\,d\ell\le d(x_1,x_2)\,\frac{6\,K}{s}\,(b-a)\,\|u\|_\infty\,.
\end{equation*}
Dividing by $b-a$ gives~\eqref{eq:tree-Lipschitz}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:tree-linear}]
\textup{(a)} \emph{Volume doubling.} If $B(x,r)\ne X$, then $B(x,r)$ contains a geodesic segment of length $r$ starting at $x$, except for its endpoint, so that $V(x,r)\ge r$. With~\eqref{eq:tree-linear} this gives $V(x,2r)\le2K\,V(x,r)$ for $0<r\le R_0$. If $B(x,r)=X$, then $V(x,2r)=V(x,r)$.

\emph{$(2,2)$-Poincar\'e inequality.} Let $B=B(o,r)$ with $r\le R_0$, and let $f$ belong to the local form domain of a neighborhood of $\overline B$. For $x\in B$, integrating along a geodesic from $o$ to $x$, which is contained in $B$, gives $|f(x)-f(o)|^2\le r\int_B|\partial f|^2\,d\ell$. Hence
\begin{equation*}
 \int_B|f-f_B|^2\,d\mu\le\int_B|f-f(o)|^2\,d\mu
 \le r\,V(o,r)\int_B|\partial f|^2\,d\ell\le K\,r^2\int_B\Gamma(f)\,d\mu\,.
\end{equation*}
This is~\eqref{eq:P-R0}.

\emph{The standing assumption.} By Lemma~\ref{lem:tree-form}, $\mu$ is energy dominant and the intrinsic distance is $d$, which is complete and induces the topology. Thus parts~\textup{(a)} and~\textup{(b)} of Assumption~\ref{ass:analytic} hold. By the two preceding steps and Lemma~\ref{lem:kernel-from-VD-PI}, part~\textup{(c)} holds as well.

\emph{Cheng--Yau estimate.} Let $0<r\le R_0$ and let $u$ be a positive weakly harmonic function on $B(o,2r)$. Let $c_0$ and $C_0$ be the constants of Lemma~\ref{lem:local-PHI}, which depend only on $K$, and let $s=c_1r$ with $c_1=\min\{1/16,c_0/4\}$. For $z\in B(o,r)$ we have $\overline B(z,8s)\subset B(o,2r)$, and Lemma~\ref{lem:local-PHI}\textup{(c)} gives $\sup_{B(z,4s)}u\le C_0\inf_{B(z,4s)}u$. By Lemma~\ref{lem:tree-CY} and Lemma~\ref{lem:tree-form}\textup{(c)},
\begin{equation*}
\sqrt{\Gamma(u)}=|\partial u|\le\frac{C\,K}{s}\,\sup_{B(z,4s)}u\le\frac{C\,K\,C_0}{c_1\,r}\,u\qquad\text{almost everywhere on }B(z,s/2)\,.
\end{equation*}
Countably many balls $B(z,s/2)$ cover $B(o,r)$, and~\eqref{eq:elliptic-CY} follows. Thus condition~\textup{(ii)} of Theorem~\ref{thm:elliptic-LY} holds, with constants which depend only on $K$, and the theorem gives~\eqref{eq:LY-R0}.

\textup{(b)} Let $X$ be a real tree which satisfies~\eqref{eq:LY-R0}. By Theorem~\ref{thm:elliptic-LY}, the conditions~\eqref{eq:iii-doubling} and~\eqref{eq:P-R0} hold, with constants which depend only on $A$ and $\delta$. Fix $o\in X$ and $0<r\le\min\{R_0,\operatorname{diam}X\}$. Since $X$ is proper and geodesic, there is $y\in X$ with $d(o,y)=r/2$. Let $a$ and $b$ be the points of the segment $[o,y]$ at the distances $r/8$ and $3r/8$ from $o$. Let $f$ be the function which is affine on $[a,b]$, with $f(a)=0$ and $f(b)=1$, and which is constant on each connected component of $X\setminus[a,b]$; that is, $f$ is the composition of this affine function with the nearest-point projection onto $[a,b]$. Since $X$ is a tree, $f=0$ on $B(o,r/16)$ and $f=1$ on $B(y,r/16)$. These two balls are contained in $B(o,r)$, and each of them has measure at least $c\,V(o,r)$, by~\eqref{eq:iii-doubling}. Moreover $\int_X|\partial f|^2\,d\ell=1/d(a,b)=4/r$. Hence~\eqref{eq:P-R0} gives
\begin{equation*}
 c\,V(o,r)\le \int_{B(o,r)}|f-f_{B(o,r)}|^2\,d\mu
 \le C\,r^2 \int_{B(o,r)}|\partial f|^2\,d\ell\le 4\,C\,r\,.
\end{equation*}
This proves~\eqref{eq:tree-linear} for $r\le\min\{R_0,\operatorname{diam}X\}$. Volume doubling extends it to $r\le2R_0$; if $\operatorname{diam}X<R_0$, one uses $V(o,2\operatorname{diam}X)\le C\,V(o,\operatorname{diam}X)$ for the radii larger than $\operatorname{diam}X$.

\emph{The last assertion.} For $r\le\operatorname{diam}X$, a geodesic segment starting at $o$ gives $V(o,r)\ge r/2$. Together with~\textup{(a)} and~\textup{(b)} for $R_0=\infty$, this proves the equivalence.
\end{proof}

\begin{example}[Metric graphs with finitely many edges]\label{ex:finite-graphs}
Let $X$ be a connected metric graph with $N$ edges, each of which is compact or a half-line, with the generator of Section~\ref{sec:graph-tree}, that is, with the Kirchhoff condition at the vertices. Then $X$ is a proper geodesic local tree, and
\begin{equation*}
V(x,r)\le2(N+1)\,r\,,\qquad x\in X,\quad r>0\,.
\end{equation*}
Indeed, a point of an edge which does not contain $x$, at distance less than $r$ from $x$, is at distance less than $r$ along this edge from one of its at most two endpoints. Hence such an edge contributes a length at most $2r$. The edge which contains $x$ contributes in addition the interval of length at most $2r$ centered at $x$. By Theorem~\ref{thm:tree-linear}\textup{(a)} with $R_0=\infty$, the kernel satisfies the scale-invariant inequality~\eqref{eq:LY-R0}, with constants $A$ and $\delta$ which depend only on $N$. This includes graphs with cycles, which are not real trees.
\end{example}

\subsection{Euclidean books}\label{sec:euclidean-books}

Let $n\ge1$ and $N\ge2$ be integers. The Euclidean book with $N$ pages is obtained by identifying the boundaries of $N$ copies of $\mathbb R^{n-1}\times[0,\infty)$ by the identity. We equip it with the length metric and with Lebesgue measure on each page. The energy is the sum of the Euclidean energies on the pages, with form domain consisting of the pagewise $W^{1,2}$ functions whose traces agree on the common boundary. The generator is the Laplacian on each page, with the Kirchhoff condition that the outgoing normal derivatives sum to zero. The book is unbounded and Ahlfors $n$-regular. Indeed, a ball of radius $\rho$ contains at least half a Euclidean ball of that radius in the page of its center, and its intersection with each page projects into a Euclidean ball of radius $\rho$.

The book is the metric product of $\mathbb R^{n-1}$ and the Kirchhoff star with $N$ half-lines. The heat kernel therefore factors into the Euclidean Gaussian and the star kernel of~\cite[Example~5.1]{BK19}. For the star, Camilli~\cite[Theorem~2.1]{Camilli25} proves a differential estimate with an additional term depending on the edge. For the uniform inequality~\eqref{eq:ana-LY}, the optimal coefficient depends only on the number of pages.

\begin{proposition}\label{prop:euclidean-books}
On the Euclidean book with $N$ pages of dimension $n$, the least $\delta$ for which the heat kernel satisfies $\mathrm{LY}(A,0,\delta)$ for some finite $A$ is $(N-1)^2$.
\end{proposition}

\begin{proof}
Write $x=(z,r)$ and $y=(w,s)$ in page coordinates, with $r,s$ the distances to the common boundary. Put $G_t(\xi)=(4\pi t)^{-n/2}\exp(-|\xi|^2/(4t))$ and $a=1-2/N$. The product formula gives
\begin{equation*}
p_t(x,y)=
\begin{cases}
 G_t(z-w,r-s)\bigl(1-ae^{-rs/t}\bigr) & \text{on the same page},\\
 (2/N)\,G_t(z-w,r+s) & \text{on different pages}.
\end{cases}
\end{equation*}
Assumption~\ref{ass:analytic} holds on the book. The energy measures have pagewise density $|\nabla f|^2$. The complete length metric agrees with the intrinsic metric. Distance functions are pagewise $1$-Lipschitz with matching traces, and conversely every continuous admissible function is $1$-Lipschitz on each page and hence for the glued length metric. The displayed kernel is strictly positive, and the two formulas agree on the spine, so it is jointly continuous.

On different pages the Gaussian formula gives $t\bigl(\Gamma_y(\log p_t)-\delta\,\partial_t\log p_t\bigr)\le n\delta/2$ for every $\delta\ge1$. On the same page put $v=rs/t$ and $q=a/(e^v-a)$. Differentiation gives
\begin{align*}
t\bigl(\Gamma_y(\log p_t)-\delta\,\partial_t\log p_t\bigr)
&=\frac{n\delta}{2}-\frac{\delta-1}{4t}\bigl(|z-w|^2+(r-s)^2\bigr)\\
&\quad+q(1+q)\frac{r^2}{t}+(\delta-1)qv\,.
\end{align*}
Take $\delta=(N-1)^2$. Since $0\le q\le(N-2)/2$, we have $4q(1+q)\le\delta-1$. Using $r^2\le(r-s)^2+2rs$ and $qv\le1$, we obtain an upper bound of $n\delta/2+(\delta+1+2q)qv\le n\delta/2+\delta+N-1$. This proves the inequality.

Conversely, an almost everywhere bound holds throughout each open page by smoothness. Set $w=z$, fix $r,t>0$ and let $s\downarrow0$ on the page of $x$. Then $q\to(N-2)/2$, and the displayed expression tends to
\begin{equation*}
 \frac{n\delta}{2}+\frac{(N-1)^2-\delta}{4}\,\frac{r^2}{t}\,.
\end{equation*}
A uniform upper bound as $r^2/t\to\infty$ requires $\delta\ge(N-1)^2$.
\end{proof}

\subsection{Weighted lines}\label{sec:weighted-lines}

Let $w$ be a measurable function on $\mathbb R$ such that $w>0$ almost everywhere and $w,w^{-1}\in L^1_{\rm loc}(\mathbb R)$, and let $d\mu=w\,dx$. On $L^2(\mathbb R,\mu)$ we consider the closure $(\mathcal E,\mathcal F)$ of the form
\begin{equation*}
 \mathcal E(f,g)=\int_{\mathbb R} f'(x)\,g'(x)\,w(x)\,dx\,,
 \qquad f,g\in C_c^\infty(\mathbb R)\,.
\end{equation*}
We call $(\mathbb R,\mu,\mathcal E,\mathcal F)$ the \emph{weighted line} of weight $w$. Its heat kernel satisfies the scale-invariant Li--Yau inequality if and only if $w$ is a Muckenhoupt $A_1$ weight (Proposition~\ref{prop:weighted-line-A1}). The weights $|x|^\alpha$, $0<\alpha<1$, which belong to $A_2$ and not to $A_1$, show that volume doubling and the $(2,2)$-Poincar\'e inequality at all radii do not imply the Cheng--Yau estimate.

We first describe the form. For a bounded interval $J$ and $f\in C_c^\infty(\mathbb R)$, the Cauchy--Schwarz inequality gives
\begin{equation*}
 \int_J|f|\,dx\le\Bigl(\int_Jw^{-1}\,dx\Bigr)^{1/2}\|f\|_2\,,\qquad
 \int_J|f'|\,dx\le\Bigl(\int_Jw^{-1}\,dx\Bigr)^{1/2}\mathcal E(f,f)^{1/2}\,.
\end{equation*}
Thus convergence in the form norm implies convergence in $W^{1,1}(J)$, and the form is closable. Its closure is a regular, strongly local Dirichlet form with $\Gamma(f)=|f'|^2$. The local form domain $\mathcal F_{\rm loc}$ consists of the locally absolutely continuous functions $f$ with $f'\in L^2_{\rm loc}(\mathbb R,\mu)$. Indeed, let $f$ be such a function, let $J$ be a bounded open interval and $x_0\in J$, and let $\psi_n$ be smooth functions which converge to $f'$ in $L^2(J,\mu)$. By the Cauchy--Schwarz inequality, as above, the functions $f_n(x)=f(x_0)+\int_{x_0}^x\psi_n(y)\,dy$ converge to $f$ uniformly on $J$. Hence, for every $\chi\in C_c^\infty(J)$, the functions $\chi f_n\in C_c^\infty(\mathbb R)$ converge to $\chi f$ in the form norm, so that $\chi f\in\mathcal F$. The converse inclusion follows from the convergence in $W^{1,1}(J)$. In particular, the intrinsic distance~\eqref{eq:intrinsic-distance} is $d(x,y)=|x-y|$: a function $f\in\mathcal F_{\rm loc}$ with $|f'|\le1$ almost everywhere is $1$-Lipschitz, and the function $f(x)=x$ is admissible. Thus $B(x,r)=(x-r,x+r)$, and parts~\textup{(a)} and~\textup{(b)} of Assumption~\ref{ass:analytic} hold.

\begin{proposition}\label{prop:weighted-line-A1}
The weighted line of weight $w$ satisfies Assumption~\ref{ass:analytic} and $\mathrm{LY}(A,0,\delta)$ for some $A>0$ and $\delta\ge1$ if and only if $w$ is a Muckenhoupt $A_1$ weight, that is, there is $K<\infty$ such that, for every bounded interval $I$ of positive length,
\begin{equation}\label{eq:weighted-line-A1}
 \frac{\mu(I)}{|I|}\le K\operatorname*{ess\,inf}_{I} w\,.
\end{equation}
In this case $A$ and $\delta$ may be chosen to depend only on $K$.
\end{proposition}

\begin{proof}
\emph{Sufficiency.} Assume~\eqref{eq:weighted-line-A1}. For a bounded interval $I$, let $2I$ be the interval with the same center and twice the length. Then
\begin{equation*}
 \mu(2I)\le2K\,|I|\operatorname*{ess\,inf}_{2I}w\le2K\,\mu(I)\,,\qquad
 \mu(I)\int_Iw^{-1}\,dx\le\frac{\mu(I)\,|I|}{\operatorname*{ess\,inf}_Iw}\le K\,|I|^2\,.
\end{equation*}
The first estimate is volume doubling at all radii. Let $f$ belong to the local form domain of a neighborhood of $\overline I$. For $x,y\in I$, the Cauchy--Schwarz inequality gives
\begin{equation*}
 |f(x)-f(y)|^2\le\int_I |f'|^2\,d\mu\int_I w^{-1}\,dx\,.
\end{equation*}
Averaging in $y$ and integrating in $x$, with respect to $\mu$, we obtain
\begin{equation*}
 \int_I|f-f_I|^2\,d\mu\le\mu(I)\int_Iw^{-1}\,dx\int_I\Gamma(f)\,d\mu\le K\,|I|^2\int_I\Gamma(f)\,d\mu\,,
\end{equation*}
which is~\eqref{eq:P-R0} with $R_0=\infty$. By Lemma~\ref{lem:kernel-from-VD-PI}, part~\textup{(c)} of Assumption~\ref{ass:analytic} holds.

Let now $I=(a-r,a+r)$, and let $u$ be a positive weakly harmonic function on $2I$. Then $(wu')'=0$ on $2I$ in the sense of distributions, so that $wu'=b$ almost everywhere on $2I$, for a constant $b\in\mathbb R$. Suppose that $b>0$. For $x\in I$, the positivity of $u(x-r)$ and the Cauchy--Schwarz inequality give
\begin{equation*}
 u(x)\ge b\int_{x-r}^{x}\frac{dy}{w(y)}
 \ge \frac{b\,r^2}{\mu((x-r,x))}\ge\frac{b\,r^2}{\mu(2I)}\,.
\end{equation*}
If $b<0$, integrating from $x$ to $x+r$ gives the same bound with $|b|$ in place of $b$. By~\eqref{eq:weighted-line-A1} for the interval $2I$, we have $w\ge\mu(2I)/(4Kr)$ almost everywhere on $I$. Hence, also when $b=0$,
\begin{equation*}
 \sqrt{\Gamma(\log u)}=\frac{|u'|}{u}=\frac{|b|}{w\,u}\le\frac{4K}{r}\qquad\text{almost everywhere on }I\,.
\end{equation*}
This is~\eqref{eq:elliptic-CY} with $R_0=\infty$, and the implication \textup{(ii)}$\Rightarrow$\textup{(i)} of Theorem~\ref{thm:elliptic-LY} gives $\mathrm{LY}(A,0,\delta)$, with $A$ and $\delta$ depending only on $K$.

\emph{Necessity.} Suppose that Assumption~\ref{ass:analytic} and $\mathrm{LY}(A,0,\delta)$ hold. By Theorem~\ref{thm:geometry}\textup{(b)} and~\textup{(d)}, the measure $\mu$ is doubling and, for every bounded interval $I$ and every Lipschitz function $f$ on $\mathbb R$,
\begin{equation*}
 \int_I|f-f_I|\,d\mu\le C\,|I|\int_I|f'|\,d\mu\,.
\end{equation*}
Thus $\mu$ is a $1$-admissible measure on $\mathbb R$, that is, a doubling measure which satisfies a $(1,1)$-Poincar\'e inequality~\cite[Definition~1]{BBK06}. By the characterization of Bj\"orn, Buckley and Keith~\cite[Theorem~2]{BBK06}, $w$ satisfies~\eqref{eq:weighted-line-A1}.
\end{proof}

For $0<\alpha<1$, the weight $w(x)=|x|^{-\alpha}$ belongs to $A_1$. The weight $w(x)=|x|^{\alpha}$ belongs to $A_2$, and the corresponding measure is doubling and satisfies the $(2,2)$-Poincar\'e inequality at all radii~\cite{FKS82}. However, the Cheng--Yau estimate~\eqref{eq:elliptic-CY} fails for every $R_0>0$. Indeed, the function
\begin{equation*}
 u(x)=2+\operatorname{sgn}(x)\,|x|^{1-\alpha}
\end{equation*}
is positive and weakly harmonic on $(-1,1)$, since $wu'=1-\alpha$, and $u'/u\ge(1-\alpha)\,|x|^{-\alpha}/3$ is not essentially bounded on any neighborhood of $0$. By Theorem~\ref{thm:elliptic-LY}, the heat kernel of this weighted line satisfies no inequality $\mathrm{LY}(A,\Lambda,\delta)$.

\subsection{Riemannian cones}\label{sec:torus-cones}

Let $(Y,g_Y)$ be a closed connected Riemannian manifold of dimension $n-1$, with $n\ge2$, let $\Delta_Y$ be its Laplacian, and let $\lambda_1(-\Delta_Y)$ be the first positive eigenvalue of $-\Delta_Y$. The cone $X=C(Y)$ is the metric completion of $(0,\infty)\times Y$ for the Riemannian metric $dr^2+r^2g_Y$. We denote its vertex by $o$, so that $X=\{o\}\cup\bigl((0,\infty)\times Y\bigr)$ and $d(o,(r,y))=r$. We use the measure $d\mu=r^{n-1}\,dr\,d\operatorname{vol}_Y$ and the closure $(\mathcal E,\mathcal F)$ of the form
\begin{equation*}
 \mathcal E(f,f)=\int_X\Bigl(|\partial_rf|^2+\frac{|\nabla_Yf|^2}{r^2}\Bigr)\,d\mu\,,\qquad f\in C_c^\infty\bigl((0,\infty)\times Y\bigr)\,.
\end{equation*}
On every cone, the measure is doubling and the $(2,2)$-Poincar\'e inequality holds at all radii. Whether the Li--Yau inequality holds is decided at the vertex. Let $\alpha_1>0$ be the positive solution of
\begin{equation}\label{eq:cone-indicial}
 \alpha_1(\alpha_1+n-2)=\lambda_1(-\Delta_Y)\,,
\end{equation}
so that $\alpha_1\ge1$ if and only if $\lambda_1(-\Delta_Y)\ge n-1$. If $\phi$ is an eigenfunction of $-\Delta_Y$ for the eigenvalue $\lambda_1(-\Delta_Y)$, then $r^{\alpha_1}\phi$ is weakly harmonic on $X$ (Step~5 of the proof below), and $\Gamma(r^{\alpha_1}\phi)$ is bounded near $o$ if and only if $\alpha_1\ge1$.

\begin{proposition}\label{prop:cone-spectral}
The heat kernel on $C(Y)$ satisfies $\mathrm{LY}(A,0,\delta)$ for some $A>0$ and $\delta\ge1$ if and only if $\lambda_1(-\Delta_Y)\ge n-1$. If $\lambda_1(-\Delta_Y)<n-1$, then~\eqref{eq:LY-R0} fails for every $R_0>0$. In both cases, the measure $\mu$ is doubling and~\eqref{eq:P-R0} holds at all radii.
\end{proposition}

\begin{proof}
\emph{Step 1: the form and the intrinsic distance.} For $0<\varepsilon<1$, let
\begin{equation*}
 \chi_\varepsilon=\min\bigl\{1,(2-r/\varepsilon)_+\bigr\}\quad\text{if }n>2\,,\qquad
 \chi_\varepsilon=\min\Bigl\{1,\Bigl(\frac{\log(\varepsilon/r)}{\log(1/\varepsilon)}\Bigr)_+\Bigr\}\quad\text{if }n=2\,.
\end{equation*}
Thus $\chi_\varepsilon=1$ on a neighborhood of $o$, and $\chi_\varepsilon=0$ for $r\ge2\varepsilon$. Moreover,
\begin{equation*}
 \int_X|\partial_r\chi_\varepsilon|^2\,d\mu=O(\varepsilon^{n-2})\quad\text{if }n>2\,,\qquad
 \int_X|\partial_r\chi_\varepsilon|^2\,d\mu=\frac{\operatorname{vol}(Y)}{\log(1/\varepsilon)}\quad\text{if }n=2\,,
\end{equation*}
which tends to $0$ as $\varepsilon\downarrow0$. Let $f$ be a Lipschitz function with compact support on $X$. The functions $(1-\chi_\varepsilon)f$ vanish near $o$, and they belong to $\mathcal F$, by smoothing on $(0,\infty)\times Y$. As $\varepsilon\downarrow0$, they are bounded in $\mathcal F$ and converge to $f$ in $L^2(X,\mu)$. Hence $f\in\mathcal F$. In particular, $\chi_\varepsilon\in\mathcal F$ and $\mathcal E(\chi_\varepsilon,\chi_\varepsilon)\to0$, that is, the vertex has zero capacity. It follows that $(\mathcal E,\mathcal F)$ is a regular, strongly local Dirichlet form with
\begin{equation*}
 \Gamma(f)=|\partial_rf|^2+r^{-2}\,|\nabla_Yf|^2\,,
\end{equation*}
and that its intrinsic distance is the distance $d$ of the cone. Indeed, the functions $d(x,\cdot)$ are $1$-Lipschitz, so that they satisfy $\Gamma\le1$. Conversely, a continuous function $f\in\mathcal F_{\rm loc}$ with $\Gamma(f)\le1$ is $1$-Lipschitz for the Riemannian distance of $(0,\infty)\times Y$, hence on its completion $X$. Thus parts~\textup{(a)} and~\textup{(b)} of Assumption~\ref{ass:analytic} hold.

\emph{Step 2: volume doubling.} For $a>0$, the dilation $D_a(r,y)=(ar,y)$ multiplies $d$ by $a$ and $\mu$ by $a^n$, and $\Gamma(f\circ D_a)=a^2\,\Gamma(f)\circ D_a$. Since the set $\{x:d(x,o)=1\}$ is compact, coordinate charts give constants $0<c_Y\le1/2$, $\lambda\ge1$ and $C$, with $\lambda c_Y\le1/2$, such that
\begin{equation}\label{eq:cone-local}
 C^{-1}s^n\le V(x,s)\le C\,s^n\,,\qquad
 \int_{B(x,s)}|f-f_{B(x,s)}|^2\,d\mu\le C\,s^2\int_{B(x,\lambda s)}\Gamma(f)\,d\mu
\end{equation}
for $d(x,o)=1$, $0<s\le c_Y$ and every $f$ in the local form domain of a neighborhood of $\overline B(x,\lambda s)$. By dilation, \eqref{eq:cone-local} holds for all $x\ne o$ and $0<s\le c_Y\,d(x,o)$. Let now $x\in X$ and $s>c_Y\,d(x,o)$. Then
\begin{equation*}
 B(x,s)\subset B\bigl(o,(1+c_Y^{-1})s\bigr)\,,\qquad \mu(B(o,R))=\frac{\operatorname{vol}(Y)}{n}\,R^n\,.
\end{equation*}
Moreover, if $x'$ is a point with $d(x',o)=d(x,o)+s/2$ and $d(x,x')=s/2$, then $B(x',c_Ys/2)\subset B(x,s)$, and~\eqref{eq:cone-local} applies to this ball, since $c_Ys/2\le c_Y\,d(x',o)$. Therefore $V(x,s)\asymp s^n$ for all $x\in X$ and $s>0$.

\emph{Step 3: the $(2,2)$-Poincar\'e inequality.} Let $R>0$, let $f$ belong to the local form domain of a neighborhood of $\overline B(o,R)$, and let
\begin{equation*}
 \bar f(r)=\frac1{\operatorname{vol}(Y)}\int_Yf(r,\cdot)\,d\operatorname{vol}_Y\,,\qquad0<r<R\,.
\end{equation*}
For almost every $r$, the Poincar\'e inequality of the connected manifold $Y$ applies to $f(r,\cdot)$. Integrating it against $r^{n-1}\,dr$ gives
\begin{equation*}
 \int_{B(o,R)}|f-\bar f|^2\,d\mu\le\frac1{\lambda_1(-\Delta_Y)}\int_{B(o,R)}|\nabla_Yf|^2\,d\mu
 \le\frac{R^2}{\lambda_1(-\Delta_Y)}\int_{B(o,R)}\frac{|\nabla_Yf|^2}{r^2}\,d\mu\,.
\end{equation*}
On the other hand, $z\mapsto\bar f(|z|)$ is a radial function on the Euclidean ball $\{z\in\mathbb R^n:|z|<R\}$, whose mean is $f_{B(o,R)}$, and $|\bar f'|^2\le\operatorname{vol}(Y)^{-1}\int_Y|\partial_rf|^2\,d\operatorname{vol}_Y$. The Poincar\'e inequality of this ball therefore gives
\begin{equation*}
 \int_{B(o,R)}|\bar f-f_{B(o,R)}|^2\,d\mu\le C_n\,R^2\int_{B(o,R)}|\partial_rf|^2\,d\mu\,.
\end{equation*}
Adding the two estimates, we obtain $\int_{B(o,R)}|f-f_{B(o,R)}|^2\,d\mu\le C\,R^2\int_{B(o,R)}\Gamma(f)\,d\mu$. If $s>c_Y\,d(x,o)$ and $R=(1+c_Y^{-1})s$, then $B(x,s)\subset B(o,R)\subset B(x,(1+2c_Y^{-1})s)$, and consequently
\begin{equation*}
 \int_{B(x,s)}|f-f_{B(x,s)}|^2\,d\mu\le\int_{B(o,R)}|f-f_{B(o,R)}|^2\,d\mu\le C\,s^2\int_{B(x,(1+2c_Y^{-1})s)}\Gamma(f)\,d\mu\,.
\end{equation*}
With~\eqref{eq:cone-local}, this is the $(2,2)$-Poincar\'e inequality on every ball, with a dilated ball on the right-hand side. By Step~2, Lemma~\ref{lem:remove-dilation} applies and gives~\eqref{eq:P-R0} with $R_0=\infty$. Lemma~\ref{lem:kernel-from-VD-PI} then gives part~\textup{(c)} of Assumption~\ref{ass:analytic}.

\emph{Step 4: the case $\lambda_1(-\Delta_Y)\ge n-1$.} Then $\alpha_1\ge1$, and the estimate of H.-Q.~Li for the heat semigroup~\cite[Theorem~3.3]{LiCone03}, with the H\"older exponent one, which is allowed also when $\alpha_1=1$, reads
\begin{equation*}
 \operatorname{Lip}(P_tf)\le C_Y\,t^{-1/2}\,\|f\|_\infty\,,\qquad t>0\,.
\end{equation*}
By Lemma~\ref{lem:Lipschitz-calculus}\textup{(a)}, this gives~\eqref{eq:iii-gradient} with $R_0=\infty$. With Step~2, condition~\textup{(iii)} of Theorem~\ref{thm:elliptic-LY} holds with $R_0=\infty$, and the theorem gives the scale-invariant Li--Yau inequality.

\emph{Step 5: the case $\lambda_1(-\Delta_Y)<n-1$.} Then $0<\alpha_1<1$. Let $\phi$ be an eigenfunction of $-\Delta_Y$ for the eigenvalue $\lambda_1(-\Delta_Y)$, with $\|\phi\|_\infty=1$. Since $\Delta=\partial_r^2+(n-1)r^{-1}\partial_r+r^{-2}\Delta_Y$ on $(0,\infty)\times Y$, the equation~\eqref{eq:cone-indicial} gives $\Delta(r^{\alpha_1}\phi)=0$ there, as in~\cite[(2.1)]{CollinsLi23}. Moreover, $\Gamma(r^{\alpha_1}\phi)\le C\,r^{2\alpha_1-2}$ is integrable near $o$, because $\int_0^1r^{2\alpha_1+n-3}\,dr<\infty$. Since the vertex has zero capacity, by Step~1, the function $r^{\alpha_1}\phi$ is weakly harmonic on $X$. Hence, for every $R>0$,
\begin{equation*}
 u=2+(r/R)^{\alpha_1}\phi
\end{equation*}
is weakly harmonic on $B(o,R)$, with $1\le u\le3$. On the open set $\{(r,y):0<r<R,\ |\phi(y)|>1/2\}$,
\begin{equation*}
 \sqrt{\Gamma(\log u)}\ge\frac{|\partial_ru|}{u}\ge\frac{\alpha_1}{6R^{\alpha_1}}\,r^{\alpha_1-1}\,,
\end{equation*}
which is unbounded as $r\to0$. Thus $\sqrt{\Gamma(\log u)}$ is not essentially bounded on $B(o,R/2)$, for any $R>0$, and~\eqref{eq:elliptic-CY} fails for every $R_0>0$. By Theorem~\ref{thm:elliptic-LY}, the inequality~\eqref{eq:LY-R0} fails for every $R_0>0$, and no inequality $\mathrm{LY}(A,0,\delta)$ holds.
\end{proof}

\begin{example}[Cones over flat tori]\label{ex:flat-torus-cone}
Let $Y=\mathbb R^2/(\ell\mathbb Z)^2$, $\ell>0$, with its flat metric. Then $n=3$ and $\lambda_1(-\Delta_Y)=(2\pi/\ell)^2$. By Proposition~\ref{prop:cone-spectral}, the heat kernel of $C(Y)$ satisfies the scale-invariant Li--Yau inequality if and only if $\ell\le\sqrt{2}\,\pi$. For every $\ell$, the Ricci curvature of the cone at $(r,y)$ is $-1/r^2$ in the unit directions tangent to the torus and zero in the radial direction~\cite[Section~1]{LiCone03}. Thus, for $\ell\le\sqrt{2}\,\pi$, the scale-invariant Li--Yau inequality holds although the Ricci curvature is not bounded from below near the vertex. For $\ell>\sqrt{2}\,\pi$, the measure is still doubling and the $(2,2)$-Poincar\'e inequality still holds at all radii, but the harmonic functions $2+(r/R)^{\alpha_1}\phi$ of the preceding proof violate the Cheng--Yau estimate.
\end{example}

\subsection{The harmonic Sierpi\'nski gasket}\label{sec:harmonic-gasket}

For the standard energy form on the Sierpi\'nski gasket and the Kusuoka measure, the measure is doubling and the heat kernel satisfies two-sided Gaussian bounds with respect to the intrinsic distance~\cite{Kigami08}. Nevertheless, no Li--Yau inequality holds, because the Cheng--Yau estimate fails at every scale (Proposition~\ref{prop:harmonic-gasket-no-LY}). The proof uses a harmonic function $h$ and intrinsic balls $B_k$ of radius $r_k\asymp(3/5)^k$ such that $|h|\le5^{-k}$ on $2B_k$, whereas the essential supremum of $\Gamma(h)$ on $B_k$ does not depend on $k$.

Let $K\subset\mathbb R^2$ be the Sierpi\'nski gasket with boundary vertices $p_1,p_2,p_3$, that is, the nonempty compact set such that $K=F_1K\cup F_2K\cup F_3K$, where $F_i(x)=(x+p_i)/2$. A \emph{cell} is a set $F_{i_1}\circ\cdots\circ F_{i_m}(K)$ with $m\ge0$ and $i_1,\ldots,i_m\in\{1,2,3\}$. We equip $K$ with its standard resistance form $(\mathcal E,\mathcal F)$, with the full form domain: no condition is imposed at $p_1,p_2,p_3$ (Neumann realization). A function of $\mathcal F$ is \emph{harmonic} if it minimizes the energy among the functions of $\mathcal F$ with the same values at $p_1,p_2,p_3$, which we call its boundary values. Let $g$ and $h$ be the harmonic functions with the boundary values
\begin{equation*}
 \bigl(g(p_1),g(p_2),g(p_3)\bigr)=(0,1,1)\,,\qquad\bigl(h(p_1),h(p_2),h(p_3)\bigr)=(0,1,-1)\,.
\end{equation*}
The energy of a harmonic function is proportional to the sum of the squares of the three differences of its boundary values. Hence $\mathcal E(g,h)=0$ and $\mathcal E(h,h)=3\,\mathcal E(g,g)$, that is, $g$ and $h/\sqrt3$ are orthogonal for the energy and have the same energy. We take the Kusuoka measure in the normalization
\begin{equation*}
 \mu=\boldsymbol\Gamma(g)+\tfrac13\boldsymbol\Gamma(h)\,,
 \qquad \Gamma(f)=\frac{d\boldsymbol\Gamma(f)}{d\mu}\,.
\end{equation*}
The image of $K$ under the embedding $(g,h/\sqrt3):K\to\mathbb R^2$ is the \emph{harmonic gasket} (Figure~\ref{fig:gasket-harmonic-cells}). This embedding identifies the intrinsic distance $d$ with the shortest-path distance on the harmonic gasket~\cite[Theorem~4.2]{Kajino12}. The space satisfies Assumption~\ref{ass:analytic}, the measure $\mu$ is doubling, and the heat kernel satisfies two-sided Gaussian bounds in $d$~\cite[Sections~2 and~4 and Theorems~6.1--6.3]{Kigami08}.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=3.35cm,y=-3.35cm,font=\small,
  mesh/.style={draw=black!65,line width=.34pt,line join=round},
  guide/.style={draw=black!44,densely dotted,line width=.35pt}]
  \def\harmcell#1#2#3#4#5{%
    \ifnum#1=0\relax
      \draw[mesh] (#3)--(#4)--(#5)--cycle;
    \else
      \coordinate (#2ab) at (barycentric cs:#3=2,#4=2,#5=1);
      \coordinate (#2bc) at (barycentric cs:#3=1,#4=2,#5=2);
      \coordinate (#2ca) at (barycentric cs:#3=2,#4=1,#5=2);
      \harmcell{\numexpr#1-1\relax}{#2a}{#3}{#2ab}{#2ca}%
      \harmcell{\numexpr#1-1\relax}{#2b}{#2ab}{#4}{#2bc}%
      \harmcell{\numexpr#1-1\relax}{#2c}{#2ca}{#2bc}{#5}%
    \fi}
  \coordinate (L1) at (0,0);
  \coordinate (L2) at ({1/sqrt(3)},1);
  \coordinate (L3) at ({-1/sqrt(3)},1);
  \harmcell{4}{L}{L1}{L2}{L3}
  \begin{scope}[mesh/.style={draw=black,line width=.72pt,line join=round}]
    \harmcell{2}{H}{L1}{Laab}{Laca}
  \end{scope}
  \fill (L1) circle[radius=.45pt];
  \draw[-{Stealth[length=3pt]},line width=.4pt]
    (-.40,.17) node[left] {$F_1^2K$} -- (-.014,.18);
  \node[above] at (L1) {$p_1$};
  \node[below right] at (L2) {$p_2$};
  \node[below left] at (L3) {$p_3$};
  \begin{scope}[xshift=6.00cm]
    \coordinate (R1) at (0,0);
    \coordinate (R2) at ({1/(9*sqrt(3))},1);
    \coordinate (R3) at ({-1/(9*sqrt(3))},1);
    \harmcell{4}{R}{R1}{R2}{R3}
    \draw[guide] (R1)--(.46,0);
    \draw[guide] (R2)--(.46,1);
    \draw[{Stealth[length=3pt]}-{Stealth[length=3pt]},line width=.42pt]
      (.41,.01)--(.41,.99) node[midway,right] {$1$};
    \node[above] at (R1) {$p_1$};
    \draw[guide] (R2)--({1/(9*sqrt(3))},1.13);
    \draw[guide] (R3)--({-1/(9*sqrt(3))},1.13);
    \draw[line width=.45pt] ({-1/(9*sqrt(3))},1.11)--({1/(9*sqrt(3))},1.11);
    \node[below,font=\footnotesize] at (0,1.12) {$2/(9\sqrt3)$};
  \end{scope}
\end{tikzpicture}
\caption{Left: the harmonic gasket in the coordinates $(h/\sqrt3,g)$, with $g$ increasing downwards, and the cell $F_1^2K$ in bold. The segments join the images of adjacent vertices of a graph approximation of $K$. Right: the image of $F_1^2K$, enlarged by the factor $(5/3)^2$ about the image of $p_1$. Since $g\circ F_1^2=(3/5)^2g$ and $h\circ F_1^2=5^{-2}h$, its extent in the direction of $g$ is $1$, and its extent in the direction of $h/\sqrt3$ is one ninth of that of the harmonic gasket.}
\label{fig:gasket-harmonic-cells}
\end{figure}

\begin{proposition}\label{prop:harmonic-gasket-no-LY}
On the harmonic gasket with the Kusuoka measure, the Cheng--Yau estimate~\eqref{eq:elliptic-CY} fails for every $R_0>0$. Consequently, the heat kernel satisfies no inequality $\mathrm{LY}(A,\Lambda,\delta)$.
\end{proposition}

\begin{proof}
\emph{Step 1: the cells $K_k=F_1^kK$.} A harmonic function with the boundary values $(a_1,a_2,a_3)$ takes the value $(2a_i+2a_j+a_l)/5$ at the midpoint of $p_i$ and $p_j$, where $l$ is the remaining index~\cite[Section~1]{BHS14}. By this rule, the harmonic functions $g\circ F_1$ and $h\circ F_1$ have the boundary values $(0,\tfrac35,\tfrac35)$ and $(0,\tfrac15,-\tfrac15)$. Since a harmonic function is determined by its boundary values,
\begin{equation*}
 g\circ F_1=\tfrac35\,g\,,\qquad h\circ F_1=\tfrac15\,h\,.
\end{equation*}
Figure~\ref{fig:gasket-harmonic-cells} illustrates these two contractions. By the maximum principle, $|h|\le1$ on $K$, hence $|h|\le5^{-k}$ on $K_k$. Moreover, $g$ takes the values $0$, $(3/5)^k$ and $(3/5)^k$ at the three vertices $p_1$, $F_1^kp_2$ and $F_1^kp_3$ of $K_k$.

\emph{Step 2: a ball in $K_k$.} Since $\boldsymbol\Gamma(g)\le\mu$, that is, $\Gamma(g)\le1$, the definition~\eqref{eq:intrinsic-distance} of $d$ gives $|g(x)-g(y)|\le d(x,y)$ for $x,y\in K$. Choose $z\in K$ with $g(z)=1/2$, and put
\begin{equation*}
 z_k=F_1^kz\,,\qquad r_k=\tfrac18\,(3/5)^k\,,\qquad B_k=B(z_k,r_k)\,.
\end{equation*}
Then $g(z_k)=\tfrac12(3/5)^k$, so that $z_k$ is at distance at least $\tfrac12(3/5)^k=4r_k$ from each of the three vertices of $K_k$. Every path from $z_k$ to $K\setminus K_k$ passes through one of these vertices, and $d$ is a length distance. Hence
\begin{equation*}
 \overline B(z_k,2r_k)\subset K_k\setminus\{p_1,F_1^kp_2,F_1^kp_3\}\,.
\end{equation*}

\emph{Step 3: failure of the Cheng--Yau estimate.} Since $h$ minimizes the energy among the functions of $\mathcal F$ with the same boundary values, it is weakly harmonic on $K\setminus\{p_1,p_2,p_3\}$. By Steps~1 and~2, the function $u_k=2\cdot5^{-k}+h$ is therefore weakly harmonic on $2B_k=B(z_k,2r_k)$, and $5^{-k}\le u_k\le3\cdot5^{-k}$ there. Suppose that~\eqref{eq:elliptic-CY} holds for some $R_0>0$, with a constant $C$. Then, for every $k$ such that $r_k\le R_0$, the chain rule gives
\begin{equation*}
 \bigl\|\sqrt{\Gamma(h)}\bigr\|_{L^\infty(B_k,\mu)}
 =\bigl\|u_k\sqrt{\Gamma(\log u_k)}\bigr\|_{L^\infty(B_k,\mu)}
 \le \frac{3C\,5^{-k}}{r_k}=24\,C\,3^{-k}\,.
\end{equation*}
On the other hand, Bell, Ho and Strichartz~\cite[Theorem~3.5]{BHS14} proved that, for the nonconstant harmonic function $h$, the essential supremum of $\Gamma(h)$ on a cell is a positive constant which depends only on $h$ and on the normalization of the measure, and not on the cell. See also~\cite[Remark~5.3]{HIN26} for the formulation in terms of the essential supremum. Since $d$ induces the topology of $K$, the cells which contain $z_k$ and have sufficiently small diameter are contained in $B_k$. Hence the left-hand side of the preceding estimate is bounded from below by a positive constant which does not depend on $k$. This is a contradiction for large $k$.

\emph{Step 4: the heat kernel.} An inequality $\mathrm{LY}(A,\Lambda,\delta)$ gives condition~\textup{(i)} of Theorem~\ref{thm:elliptic-LY} for some $0<R_0\le\infty$ (Section~\ref{sec:intro-characterization}), and the implication \textup{(i)}$\Rightarrow$\textup{(ii)} of this theorem then gives~\eqref{eq:elliptic-CY}, in contradiction with Step~3.
\end{proof}

\appendix

\section{The interior estimates of Danielli and Garofalo}\label{app:DG}

In this appendix we prove Lemma~\ref{lem:DG-local}. The setting is that of Section~\ref{sec:Hormander-local}: $X_1,\ldots,X_m$ are smooth vector fields on $M$ which satisfy the bracket condition, $L$ is the operator~\eqref{eq:Hormander-L}, and $d$ is the control distance. If $\dim M=0$, the solutions of the heat equation do not depend on time and the lemma is immediate. We assume $n=\dim M\ge1$ and we write $\mathbb B_\rho=\{z\in\mathbb R^n:|z|<\rho\}$.

\begin{proof}[Proof of Lemma~\ref{lem:DG-local}]
\emph{Step 1: the estimates of Danielli and Garofalo.} Let $Y_1,\ldots,Y_q$ be smooth vector fields on $\mathbb R^n$ whose coefficients are bounded together with all their derivatives and which satisfy a uniform H\"ormander condition. Let $d_Y$ be their control distance, with closed balls $\overline B_Y(y,r)$, and let $L_Y=-\sum_{j=1}^qY_j^*Y_j$, where the adjoints are taken with respect to the Lebesgue measure. Let $U\subset\mathbb R^n$ be a bounded open set. There are $R_U>0$ and $C_U\ge1$ such that, for all $y\in U$, $t\in\mathbb R$ and $0<r\le R_U$, every nonnegative solution $v$ of $\partial_tv=L_Yv$ on a neighborhood of $[t-4r^2,t]\times\overline B_Y(y,2r)$ satisfies
\begin{equation}\label{eq:DG-interior}
 v(s,y)+r\sum_{j=1}^q|Y_jv(s,y)|\le C_U\,v(t,y)\,,
 \qquad t-\frac{r^2}4<s<t-\frac{r^2}{16}\,.
\end{equation}
For $n\ge3$, apply the nonnegative-solution estimate of Danielli and Garofalo~\cite[Theorem~1.1, p.~122]{DG08} at orders $(s,k)=(0,0)$ and $(1,0)$. Their proof uses the doubling and heat-kernel bounds on a bounded spatial set containing the balls under consideration. Thus $R_U$ and $C_U$ may be chosen uniformly for $y\in U$, and time translation makes them independent of $t$.

For $n\in\{1,2\}$, we add two variables $w=(w_1,w_2)\in\mathbb R^2$ and apply the preceding case on $\mathbb R^n\times\mathbb R^2$ to the vector fields $Y_1,\ldots,Y_q,\partial_{w_1},\partial_{w_2}$, to the bounded open set $U\times\{|w|<1\}$ and to the solution $\widehat v(s,y,w)=v(s,y)$. The projection $(y,w)\mapsto y$ does not increase the control distance. Hence it maps the closed control ball of radius $2r$ centered at $(y,0)$ into $\overline B_Y(y,2r)$, and $\widehat v$ is a nonnegative solution on a neighborhood of the required set. Since $\partial_{w_i}\widehat v=0$ and $Y_j\widehat v=Y_jv$, the estimate~\eqref{eq:DG-interior} for $\widehat v$ at the points $(s,y,0)$ is the estimate~\eqref{eq:DG-interior} for $v$.

\emph{Step 2: a chart and an extension of the vector fields.} Let $p\in M$. In coordinates $\bar z=(\bar z_1,\ldots,\bar z_n)$ centered at $p$, we have $d\mu=\omega(\bar z)\,d\bar z$ with $\omega>0$ smooth. Replacing $\bar z_1$ by $z_1=\int_0^{\bar z_1}\omega(\xi,\bar z_2,\ldots,\bar z_n)\,d\xi$ gives coordinates $z$ centered at $p$ in which $\mu$ is the Lebesgue measure. We fix such a chart on a neighborhood $W$ of $p$, we identify $W$ with its image in $\mathbb R^n$, and we choose $\rho>0$ such that $\overline{\mathbb B}_{3\rho}\subset W$. On $W$, the adjoints $X_j^*$ with respect to $\mu$ are the adjoints with respect to the Lebesgue measure. Choose $\chi\in C_c^\infty(\mathbb B_{3\rho})$ and $\zeta\in C^\infty(\mathbb R^n)$, with values in $[0,1]$, such that $\chi=1$ on $\mathbb B_{2\rho}$, $\zeta=0$ on $\overline{\mathbb B}_\rho$, $\zeta>0$ outside $\overline{\mathbb B}_\rho$ and $\zeta=1$ outside $\mathbb B_{2\rho}$. Define $q=m+n$ smooth vector fields on $\mathbb R^n$ by
\begin{equation}\label{eq:extended-fields}
Y_j=\chi\,X_j\quad(1\le j\le m)\,,\qquad
Y_{m+i}=\zeta\,\partial_{z_i}\quad(1\le i\le n)\,.
\end{equation}
Their coefficients are bounded together with all their derivatives. Their iterated brackets span $\mathbb R^n$ at every point: on $\mathbb B_{2\rho}$ because $Y_j=X_j$ there for $j\le m$, and outside $\overline{\mathbb B}_\rho$ because $\zeta>0$ there. The bracket condition is uniform. On $\overline{\mathbb B}_{3\rho}$ a finite collection of brackets spans at every point by compactness, and its Gram matrix has least eigenvalue bounded away from zero. Outside that ball the fields include the Euclidean coordinate fields. On $\mathbb B_\rho$ we have $Y_j=X_j$ for $j\le m$ and $Y_{m+i}=0$. Hence, for every smooth function $f$,
\begin{equation}\label{eq:fields-coincide}
L_Yf=Lf\,,\qquad
\sum_{j=1}^q|Y_jf|=\sum_{j=1}^m|X_jf|\qquad\text{on }\mathbb B_\rho\,,
\end{equation}
and the subunit norms of the two systems of vector fields coincide on $\mathbb B_\rho$.

\emph{Step 3: the control balls.} The distances $d_Y$ on $\mathbb R^n$ and $d$ on $M$ induce the manifold topology~\cite{NSW85}, and $\overline{\mathbb B}_{\rho/2}$ is compact. Hence
\begin{equation*}
\rho_1=\min\Bigl\{d_Y\bigl(\overline{\mathbb B}_{\rho/2},\,\mathbb R^n\setminus\mathbb B_\rho\bigr),\ d\bigl(\overline{\mathbb B}_{\rho/2},\,M\setminus\mathbb B_\rho\bigr)\Bigr\}>0\,.
\end{equation*}
A curve which starts at a point $y\in\overline{\mathbb B}_{\rho/2}$ and whose length for $d_Y$, or for $d$, is less than $\rho_1$ stays in $\mathbb B_\rho$, where its two lengths are equal. Therefore
\begin{equation}\label{eq:ball-identification}
\overline B_Y(y,r')=\overline B(y,r')\subset\mathbb B_\rho\,,\qquad y\in\overline{\mathbb B}_{\rho/2}\,,\quad 0<r'<\rho_1\,.
\end{equation}
In particular these balls are compact.

\emph{Step 4: proof of~\eqref{eq:backward-local} near $p$.} Let $R_U$ and $C_U$ be the constants of Step~1 for the vector fields~\eqref{eq:extended-fields} and $U=\mathbb B_\rho$, and put $r_p=\min\{\rho_1/2,R_U\}$. Let $y\in\overline{\mathbb B}_{\rho/2}$, $t\in\mathbb R$ and $h>0$ with $b_0\sqrt h\le r_p$, let $v$ be a nonnegative solution of $\partial_tv=Lv$ on $\overline Q_{b_0\sqrt h}(t,y)$, and put $r=\sqrt{8h}$. Since $b_0=4\sqrt2$, we have $2r=b_0\sqrt h<\rho_1$, $r\le R_U$ and $4r^2=b_0^2\,h$. By~\eqref{eq:ball-identification},
\begin{equation*}
\overline Q_{b_0\sqrt h}(t,y)=[t-4r^2,t]\times\overline B_Y(y,2r)\subset\mathbb R\times\mathbb B_\rho\,.
\end{equation*}
For $\varepsilon>0$, the function $v+\varepsilon$ is positive on a neighborhood of this cylinder, where it satisfies $\partial_t(v+\varepsilon)=Lv=L_Y(v+\varepsilon)$, by~\eqref{eq:fields-coincide} and $L1=0$. Since $t-r^2/4=t-2h<t-h<t-h/2=t-r^2/16$, the estimate~\eqref{eq:DG-interior} at the time $s=t-h$ and~\eqref{eq:fields-coincide} give, after $\varepsilon\downarrow0$,
\begin{equation*}
v(t-h,y)+\sqrt{8h}\,\sum_{j=1}^m|X_jv(t-h,y)|\le C_U\,v(t,y)\,.
\end{equation*}
Since $\sqrt{\Gamma(v)}\le\sum_{j=1}^m|X_jv|$, this gives~\eqref{eq:backward-local} with $C=C_U$.

\emph{Step 5: uniformity on $K'$.} By Steps~2 to~4, every point $p\in M$ has a neighborhood on which~\eqref{eq:backward-local} holds for $b_0\sqrt h\le r_p$, with a constant $C_p$. The compact set $K'$ is covered by finitely many of these neighborhoods, and the lemma holds with the smallest of the corresponding radii $r_p$ and the largest of the constants $C_p$.
\end{proof}

\section*{Acknowledgements}

\begin{itemize}
\item F.B. was partially supported by grant 10.46540/4283-00175B from Independent Research Fund Denmark and by the Villum Investigator grant \emph{Stochastic Analysis in Aarhus}. F.B. also acknowledges funding from the European Research Council (ERC) under the European Union's Horizon Europe research and innovation programme (RanGe project, Grant Agreement No.~101199772). F. B. also thanks OpenAI for providing one year of complimentary access to ChatGPT through its ChatGPT for Academic Researchers program.

 \item G.Y. was supported by NSFC grant No. 12601263.
 \end{itemize}

\section*{AI disclosure}

Generative AI tools have been used in the preparation of the manuscript. The model Astra 6.2 was used for mathematical exploration, the model Sol 6.2 was used for polishing and proofreading and the model Fable 5.2 was used for proof presentation using the skill \url{https://github.com/amelieloher/math-paper-skills}.

\medskip
\noindent\begin{minipage}[t]{0.48\textwidth}
\small
\textsc{Fabrice Baudoin}\\
Department of Mathematics, Aarhus University, Denmark\\
\texttt{fbaudoin@math.au.dk}
\end{minipage}\hfill
\begin{minipage}[t]{0.48\textwidth}
\small
\textsc{Guang Yang}\\
Department of Mathematics, Southern University of Science and Technology, China\\
\texttt{yangg7@sustech.edu.cn}
\end{minipage}

\end{document}